\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,xcolor}
\definecolor{ink}{RGB}{23,63,95}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Rigidity, derived moduli and wall-crossing for Haydys--Witten fields on a three-torus times a curve}]{hyperref}
\usepackage{bookmark}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\vol}{\mathrm{vol}}
\newcommand{\cA}{\mathcal A}
\newcommand{\cD}{\mathcal D}
\newcommand{\cF}{\mathcal F}
\newcommand{\cH}{\mathcal H}
\newcommand{\cM}{\mathcal M}
\newcommand{\id}{\mathrm{id}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\dd}{\mathrm d}
\newcommand{\pa}{\partial}
\newcommand{\pp}[2]{\langle #1,#2\rangle}
\newcommand{\gE}{\mathfrak{su}(E)}
\newtheorem{result}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\allowdisplaybreaks[1]
\begin{document}

\begin{center}
\LARGE Rigidity, derived moduli and wall-crossing for\\[3pt]
Haydys--Witten fields on a three-torus times a curve
\end{center}

\begin{abstract}
We study the Haydys--Witten equations on a flat three-torus times a closed Riemann surface. A sharp lower bound for the squared residual forces the distinguished direction of a solution to align with its nonzero Chern vector. At zero charge the real derived stack of irreducible solutions is a character stack with two central labels. For each orbit label at positive charge the translation reduction is the realification of a finite quotient of the stable locus in a shifted cotangent stack. In rank two and genus $g\ge2$ we compute the change in the signed Euler integral of locally free stable pairs for product polarizations with elliptic area $0<\beta\le1$ and curve area one. A finite set of walls suffices for all charges. Only positive-length defects contribute to jumps between chambers. Their weights are Euler integrals on Hilbert schemes of points and, for reduced divisors, can be computed from local link polynomials. For $g\ge3$ one direction detects hyperellipticity at charge $2g-1$ and distinguishes some hyperelliptic curves at charge $2g$.
\end{abstract}

\section{Introduction}\label{intro}

The Haydys--Witten equations depend on a choice of unit vector field. On the product of a flat three-torus and a closed Riemann surface, we fix the metric and rotate a parallel unit vector in a coordinate plane of the torus. An arbitrarily small rotation can turn a closed orbit into a trajectory dense in a two-torus. Projecting the Poincar\'e dual of the second Chern class onto the torus gives an integral vector, the charge of the bundle. We prove that for every solution the charge is a nonnegative multiple of the chosen unit vector. A nonzero charge therefore fixes the oriented direction of the flow and forces every orbit to close.

We study the derived moduli of irreducible solutions of nonzero charge by descent along these circles. The quotient is the product of the original Riemann surface with an elliptic curve whose area, in our normalization, is the reciprocal of the orbit length. This area determines the relative weights of the two degrees in the slope stability condition for holomorphic pairs. To isolate its effect, we fix both complex curves and vary the area. In rank two and genus at least two, we show that the jump in the signed count between adjacent chambers comes entirely from singularities of rank-one quotients of locally free bundles.

\paragraph{The equation and its direction.}

Let $\Sigma=\Sigma_g$ be a closed connected Riemann surface of genus $g$ with a compatible metric of area one. Write $\T=\R/\Z$ and give
\[
 M=\T_t\times\T_y\times\T_x\times\Sigma
\]
the product metric with unit circle lengths and orientation
$\dd t\wedge\dd y\wedge\dd x\wedge\vol_\Sigma$.
We study the full five-dimensional equations with distinguished vector
\[
 v=v_\theta=\cos\theta\,\pa_t+\sin\theta\,\pa_y,\qquad
 w=w_\theta=-\sin\theta\,\pa_t+\cos\theta\,\pa_y .
\]
We use an oriented parameter $\theta\in\R/2\pi\Z$. On $[0,\pi]$ this is the angle from $\pa_t$ in the convention of Bleher~\cite[Remark~5.5 and \S6.1]{Bleher}. All fields may depend on all five coordinates.

Identify constant torus vectors with $\R^3$ in the order $(t,y,x)$. Set $\nu=v^\flat$, $H=v^\perp$ and orient $H$ by $\vol_M=\nu\wedge\vol_H$. For a Hermitian rank $r\ge2$ bundle $E$ with a unitary determinant trivialization, let $A$ be an $\SU(r)$ connection and $B$ a $\gE$-valued self-dual two-form on $H$, extended by $\iota_v B=0$. Here $\gE=\{a\in\operatorname{End}E:a^\dagger=-a,\ \tr a=0\}$ with $\dagger$ the Hermitian adjoint. In a unitary frame and for a determinant-one gauge $u$ we write
\[
 \nabla_A=\dd+A,\qquad F_A=\dd A+A\wedge A,\qquad
 u^*(A,B)=(u^{-1}Au+u^{-1}\dd u,u^{-1}Bu).
\]
Products of forms use matrix multiplication in the displayed order. Thus $[a,b]=a\wedge b-(-1)^{ij}b\wedge a$ in degrees $i,j$. We use the induced connection on tensor fields and write $d_{A,H}$ for exterior covariant differentiation along $H$. A star on an operator denotes its formal adjoint. For the oriented Hodge star $*_H$ set $F_H=F_A|_H$ and $F_H^\pm=(F_H\pm *_HF_H)/2$. In an orthonormal frame of $H$ put
\[
 Q(B)_{ij}=\tfrac14\sum_{\ell=1}^4[B_{i\ell},B_{j\ell}],\qquad 1\le i,j\le4 .
\]
In Witten's normalization~\cite[(5.28)--(5.29), (5.36)]{W} the Haydys--Witten equation is $S_v=0$, where
\begin{equation}\label{hw}
 S_v=P-G,\qquad
 P=(\iota_vF_A,\nabla_{A,v}B),\quad
 G=(d_{A,H}^*B,2(F_H^+-Q(B))).
\end{equation}
For adjoint-valued forms of the same degree set $(a,b)=-\sum_I\tr(a_I b_I)$ in an orthonormal coframe, summing over strictly increasing multi-indices. For ordered pairs of a horizontal one-form and a self-dual two-form use
\[
 \pp{(a,b)}{(a',b')}=\int_M\big((a,a')+\tfrac12(b,b')\big)\vol_M,\qquad
 \|P\|^2=\pp{P}{P}.
\]
Single form norms are unweighted. For a constant torus vector $U$ write
\[
 \tau_U=((\iota_UF_A)|_H,\nabla_{A,U}B),\qquad
 K\cdot U=\frac{1}{8\pi^2}\int_M U^\flat\wedge\tr(F_A\wedge F_A).
\]
Thus $P=\tau_v$ and $K=K(E)\in\Z^3$ since the three coordinate one-forms have integral periods and $\tr(F_A\wedge F_A)/(8\pi^2)$ represents $c_2(E)$. We call $K$ the charge. We allow all such bundles, with smooth determinant-preserving unitary gauge arrows covering the identity. Irreducible means that the stabilizer is the scalar centre $\mu_r=\{\zeta I:\zeta^r=1\}$.

Write $\cM^{\rm irr}_{v,K}$ for the groupoid of irreducible solutions with direction $v$ and charge $K$, with these gauge arrows.

\begin{result}[Quantitative angle rigidity]\label{mainangle}
For every smooth configuration,
\begin{equation}\label{gapmain}
 \|S_v(A,B)\|^2\ge 8\pi^2(|K|-K\cdot v).
\end{equation}
If $K\ne0$ and $\varphi=\arccos(K\cdot v/|K|)$, the right hand side is $16\pi^2|K|\sin^2(\varphi/2)$. It is the infimum on every fixed bundle for which the Poincar\'e dual of $c_2(E)$ has zero projection to $H_1(\Sigma,\Z)$ and $K\ne0$.

Every smooth solution satisfies $P=G=0$. For each unit constant torus vector $W\perp v$,
\begin{equation}\label{charge}
 4\pi^2 K=\|\tau_W\|^2 v .
\end{equation}
At fixed nonzero $K$ the only possible direction is $K/|K|$. For each $r\ge2$, allowing the bundle to vary, a nonzero-charge irreducible solution exists exactly when $v=(p,q,0)/\sqrt{p^2+q^2}$ for relatively prime integers $p,q$. For every such direction, each $K=k(p,q,0)$ with integer $k\ge2$ occurs. The multiplier $k=1$ occurs for irreducibles exactly when $g=0$.
\end{result}

Thus a misaligned direction at fixed nonzero charge rules out even a sequence with residual tending to zero. Propositions~\ref{off}--\ref{sharpfixed} prove the estimate by pairing the equation with transverse translations and completing squares. The argument extends the aligned energy calculation of~\cite[Lemma~2.1]{Xing} and also applies to dense flows. For a primitive direction put
\[
 N=p^2+q^2,\qquad \ell=\sqrt N,\qquad
 \alpha=\ell^{-1},\qquad C=\C/(\alpha\Z+i\Z).
\]
The orbit circle $S^1_v=\R v/(\Z\ell v)$ has length $\ell$. The quotient $Z=M/S^1_v=C\times\Sigma$, with complex coordinate $\alpha(-qt+py)+ix$ on $C$, supports the stationary Vafa--Witten equations, with one central holonomy label in $\mu_r$ along the orbit. The orthogonal mapping-torus cut covers $Z$ with degree $N$. Section~\ref{directions} proves rigidity, descent and existence for $k\ge2$. Propositions~\ref{gap} and~\ref{unitruled} settle $k=1$.

\paragraph{A count on the quotient surface.}
We first describe the numerical consequences of descent. Take $r=2$, $g\ge2$, $k>0$ and one orbit label. Keep $C$ fixed and vary the product polarization using the degree
\[
 \deg_\beta L=d_C(L)+\beta d_\Sigma(L),\qquad 0<\beta\le1,
\]
where the two degrees are taken on $C\times\{z\}$ and $\{x\}\times\Sigma$, respectively. The metric of the five-manifold gives $\beta=\alpha$. For a locally free bundle $E$ on $Z$ with trivial determinant and $c_2(E)[Z]=k$, take
\[
 \Phi\in H^0(Z,\operatorname{End}_0 E\otimes K_Z),\qquad K_Z=\Lambda^{2,0}T^*Z .
\]
The subscript denotes trace-free endomorphisms. Require $\deg_\beta L<0$ for each $\Phi$-invariant line subsheaf $L$ with torsion-free quotient. With $p_C:Z\to C$ the projection, fix the position
\[
 a(E)=(\det Rp_{C*}E)^{-1}=a_*\in\operatorname{Pic}^k(C),
\]
a degree-$k$ line bundle class. Write $Y_{\rm H}(\beta)$ for this stable moduli scheme after dividing the automorphisms by scalar matrices. The signed count at this label is
\begin{equation}\label{introdegree}
 d_k(\beta)=\frac{\chi_c(Y_{\rm H}(\beta))}{2k^2}.
\end{equation}
Here $\chi_c(X)=\sum_i(-1)^i\dim_{\mathbb Q}H_c^i(X,\mathbb Q)$ on the underlying space. For a constructible function $f$ with finitely many values we write
$\int_X f\,\dd\chi_c=\chi_c(X,f)=\sum_m m\chi_c(f^{-1}(m))$, coefficientwise for series. The denominator retains the scalar centre and accounts for the degree of the translation cover. At the metric value $\beta=\alpha$, Theorem~\ref{maincount} identifies this prescription with a signed virtual degree.

\paragraph{The contribution of a wall.}
A bundle lost at a wall $b$ has a saturated line $L$ of degrees $(-a,m)$ with $a,m>0$ and $a/m=b$. Its quotient is $I_WL^{-1}$ for a zero-dimensional scheme $W$. We call $h=|W|$ the defect length. To specify all possible lines, fix $z_0\in\Sigma$ and the origin in $C$. Write $\widehat C=\operatorname{Pic}^0(C)$ and let $\mathcal P$ be the Poincar\'e line on $C\times\widehat C$, trivial on the two axes. For each positive integer $a$ fix $P_0\in\operatorname{Pic}^{-a}(C)$. Use
\[
 \begin{aligned}
 L&=(P_0\boxtimes M)\otimes(\id_C,\gamma)^*\mathcal P,
       &M&\in\operatorname{Pic}^m(\Sigma),\\
 \gamma&:(\Sigma,z_0)\to(\widehat C,0),
       &h&=k-2am-2\deg\gamma ,
 \end{aligned}
\]
where $\gamma$ is a morphism of pointed curves, of degree zero if constant. Fixing $P_0$ replaces the position constraint and leaves $W$ unrestricted. In this calculation $M$ denotes a line bundle on the curve.

For a finite subscheme $V$ with ideal $I_V$, put
\[
 s(V)=\sum_{x\in\operatorname{Supp} V}\dim_\C
 \{u\in\mathcal O_{V,x}:\mathfrak m_xu=0\},
\]
where $\mathfrak m_x$ is the maximal ideal at $x$. Write $Z^{[j]}$ for the Hilbert scheme of length-$j$ subschemes, including the empty scheme at $j=0$. In generating functions $t$ is a formal variable. With $h^0$ denoting the dimension of global sections, set
\begin{equation}\label{introB}
 B_h(b,k)=
 \sum_{\substack{a/m=b,\ \gamma\\2am+2\deg\gamma=k-h}}
 \frac{[t^h]}{2a^2}
 \int_{\operatorname{Pic}^m(\Sigma)}
 \sum_{j=0}^h t^j\int_{Z^{[j]}}
 (1-t)^{s(V)} h^0(Z,K_ZL^{-2}\otimes I_V)\,\dd\chi_c\,\dd\chi_c .
\end{equation}
All positive integer representatives $(a,m)$ of $b$ enter the sum, which is empty at irrational $b$. Write $d_k(b\pm)$ for the adjacent chamber values.

\begin{result}[Wall-crossing in rank two]\label{mainwall}
For every $k\ge1$ and $0<b\le1$,
\begin{equation}\label{introchange}
 \begin{aligned}
 d_k(b)-d_k(b-)&=-\sum_{h\ge0}B_h(b,k),\\
 \Delta_b d_k:=d_k(b+)-d_k(b-)&=-\sum_{h>0}B_h(b,k) &&(b<1).
 \end{aligned}
\end{equation}
Over all charges, the positions where the count differs from an adjacent value form precisely
\[
 \mathcal S_g=\{a/m:1\le a\le m\le g-1,\ a,m\in\Z\}.
\]
Thus the initial formula~\eqref{sum7} holds simultaneously for every $k\ge2$ on $0<\beta<1/(g-1)$, and $d_1=0$. For $g\ge3$, $n=2g-2$ and $k>n$, the first wall gives
\[
 \Delta_{1/(g-1)}d_k
 =2^{2g}[t^{k-n}]\left(\frac1{(1+t)^{2n}}
                          -\frac2{(1+t+t^2)^n}\right).
\]
\end{result}

Propositions~\ref{wallproof} and~\ref{verticalseries} prove the theorem. At an interior wall the contribution of bundles with zero defect length is replaced, after integration, by that of nonzero fields on split bundles. Both objects fail strict stability at equality. In genus three the count at $1/2$ drops by $64$ at charge four and returns to its old value above the wall. At charge six a defect of length two gives a net increase of $1536$.

The extensions by rank-one sheaves recall the description of walls for torsion-free sheaves in Ellingsrud and G\"ottsche~\cite[(2.5.1), Proposition~2.7]{EG}. Here the middle term must be locally free. We enforce this by integrating over subspaces of the socles of the defect algebra. Reversing the order of integration gives the weight in~\eqref{introB}. Replacing sections by their divisors gives a second description. A flag calculation in the curve ring converts the local weights for a reduced divisor into the Jones specialization of the link formula conjectured by Oblomkov and Shende~\cite[Conjecture~$2'$]{OS} and proved by Maulik~\cite[Theorem~1.1]{Maulik}. Section~\ref{walllinks} also treats components with multiplicity directly.

Nesterov~\cite[\S\S2.1--2.2, Claim~2.3]{Nes} discusses independence of stability for Vafa--Witten invariants with even $\mu$-insertions in prime rank when the geometric genus is positive and there are no strictly semistable sheaves. The coprimality condition there fails here since $\gcd(2,0,0)=2$ for the rank and two determinant degrees. Our degree uses the locally free slope-stable open and only the translation action. We make no assertion about cancellation of the jumps by boundary contributions in a compactification.

\paragraph{Dependence on the curve.}
A hyperelliptic curve admits a degree-two map to $\mathbb P^1$. For $g\ge3$ its pencil is unique. Denote the branch values by $S_\Sigma$, and those of the quotient $C\to C/\{\pm1\}$ by $S_C$. Define
\[
 m_{\rm br}(C,\Sigma)=
 \#\{\psi:C/\{\pm1\}\xrightarrow{\sim}\mathbb P^1:
                         \psi(S_C)\subset S_\Sigma\}.
\]
We count projective isomorphisms, keeping the curves fixed.

\begin{result}[Detection of the branch data]\label{maindetect}
Let $g\ge3$ and $r=2$. Choose $(p,q)=(g-3,1)$ and use the actual polarization $\beta=((g-3)^2+1)^{-1/2}$. For a hyperelliptic and a nonhyperelliptic curve of genus $g$ the counts agree for $1\le k<2g-1$, and
\[
 d_{2g-1}^{\rm hyp}-d_{2g-1}^{\rm nonhyp}
      =-2^{2g+1}(2g+2)(2g+1)(2g).
\]
For two hyperelliptic curves $\Sigma_0,\Sigma_1$ the counts agree for $1\le k<2g$, and
\[
 d_{2g}(\Sigma_1)-d_{2g}(\Sigma_0)
 =-2^{2g-1}\big(m_{\rm br}(C,\Sigma_1)-m_{\rm br}(C,\Sigma_0)\big).
\]
For every such $g$ the latter difference can be nonzero.
\end{result}

Proposition~\ref{detectproof} computes the entire series in this direction. A divisor of bidegree $(2,2)$ can be the fibre product of the two double covers. An identification of their targets with three matched branch values is determined by those matches. A fourth match imposes a cross-ratio condition. This accounts for the two successive charges in Theorem~\ref{maindetect}.

\paragraph{From solutions to derived stacks.}
We return to all ranks $r\ge2$. The numerical problem uses the stable locus at a positive charge. The equations also determine the obstruction theory there and a different moduli problem at zero charge.

\paragraph{Zero charge.}
A harmonic flat pair on $\Sigma$ consists of an $\SU(r)$ connection $a$ on a bundle $E_\Sigma$ and a one-form $b$ with values in $\mathfrak{su}(E_\Sigma)$ satisfying
\begin{equation}\label{flat}
 F_a=b\wedge b,\qquad d_a b=0,\qquad d_a^*b=0.
\end{equation}
Thus $\mathcal A=a+i b$ is flat. Write $\cH^{\rm irr}(\Sigma)$ for the groupoid of irreducible pairs with unitary determinant-preserving arrows. For such a pair let $V$ be the underlying real vector space of $H^1_{\rm dR}(\Sigma,\ad\cA)$, where $\ad\cA$ is $\operatorname{End}_0 E_\Sigma$ (trace-free endomorphisms) with flat differential $d_{\cA}$. Write $V^\vee=\operatorname{Hom}_\R(V,\R)$. On harmonic representatives use the real Goldman form and the real-linear rotation

\[
 \Omega(u,z)=-\operatorname{Re}\int_\Sigma\tr(u\wedge z),\qquad
 \mathcal J_0u=*_\Sigma\bar u,\qquad
 \overline{\alpha+i h}=\alpha-i h\quad(\alpha,h\text{ skew-Hermitian}).
\]

\paragraph{Derived conventions.}
Use cochain complexes with $D[n]^j=D^{j+n}$ and $d_{D[n]}=(-1)^n d_D$. A real analytic test carries a sheaf $A$ of commutative differential graded (dg) real algebras in degrees $\le0$, with real residues and analytic substitution as in~\cite[\S1.2]{Xing}. We suppress the underlying space and use $A$ for coefficients when evaluating a stack. In the derived setting use homotopy fibres and stack quotients. Write $t_0$ for classical truncation and $\simeq$ for an equivalence or a homotopy of maps or forms. Write $\partial$ for the total coefficient differential, including simplex forms, and $\delta$ for exterior differentiation in the parameters.

In a local chart, $\mathbf{Sol}^{\rm irr}_{v,K}$ retains a closed field $u=(A_{\rm conn},B)$, a witness $\eta$ in the equation target and gauge arrows. Thus $|u|=0$, $|\eta|=-1$, $\partial u=0$ and $\partial\eta=-S_v(u)$, where vertical bars here denote cohomological degree. For a finite cell complex $Y$ we use
\[
 \mathbf{Loc}(Y)(A)=
 \operatorname{Map}\big(Y,(B\SL_r(\C))(A\otimes_\R\C)\big)^{\rm irr}
\]
locally on bounded tests, with descent and the truncation limit of Section~\ref{tests}. Here $B\SL_r(\C)$ classifies bundles with trivialized determinant and irreducibility is imposed on the residue representations. An underline on a finite set denotes its locally constant sheaf. A closed two-form $\omega$ of degree $-1$ on a stack $\mathbf X$ is symplectic if $\omega^\flat(u)=\omega(u,-)$ induces an equivalence $\mathbb T_{\mathbf X}\to\mathbb T_{\mathbf X}^\vee[-1]$ on its tangent complex.

\begin{result}[The character stack at zero charge]\label{mainzero}
For each angle there is an equivalence of ordinary smooth groupoids
\begin{equation}\label{eqzero}
 \cM^{\rm irr}_{v,K=0}\simeq \cH^{\rm irr}(\Sigma)\times\mu_r^3,
\end{equation}
where the labels are discrete. For $g\le1$ both sides are empty. The deformation and obstruction spaces at a corresponding point are $V$ and $V^\vee$. A finite-dimensional real analytic reduction in a gauge slice has identically zero residual section. On all the derived tests there is an equivalence
\[
 \mathbf{Sol}^{\rm irr}_{v,0}\simeq
 \underline{\mu_r^2}\times\mathbf{Loc}(\T_x\times\Sigma).
\]
The two separate labels come from $t,y$. The $x$-label and the scalar stabilizer remain in the character stack. The exact real $(-1)$-shifted symplectic form agrees with the circle integral of the real Goldman form after the odd tangent vector $\xi$ is replaced by $\mathcal J_0\xi$. For $g\ge2$ the unmodified comparison does not preserve this pairing.
\end{result}

Sections~\ref{zero}--\ref{local} prove the ordinary and infinitesimal assertions and compare the real analytic Koszul sheaves of germs globally. Propositions~\ref{derivedzero} and~\ref{rotate} give the family and pairing statements.

\paragraph{Positive charge.}
Fix $K=k(p,q,0)$ with $k>0$ and one orbit label. On $Z$ take the irreducible stationary stack $\mathbf{VW}_k$ of pairs $z=(a,B_Z)$ with
\[
 d_a^*B_Z=0,\qquad F_a^+=Q(B_Z).
\]
Use the equation section $-G$ of~\eqref{hw} on stationary fields and witnesses orthogonal to infinitesimal gauge directions. Let $T=\T^3/S^1_v$ be the real torus underlying $C$. For $s\in C$ put $t_s(c,z_0)=(c+s,z_0)$ on $Z$ and act by $t_s^*$. Write $L=\operatorname{Lie}(T)$ and let $g_\ell$ be the integrated pairing above on $Z$ multiplied by $\ell$. The real translation moment and the reduced stack are
\[
 \mu(z,\eta)(U)=g_\ell\big(\eta,(\iota_UF_a,\nabla_{a,U}B_Z)\big)
 \quad(U\in L),\qquad
 \mathbf Q_k=[\mu^{-1}(0)/T].
\]
The moment takes values in degree $-1$ cycles with coefficients in $L^\vee=\operatorname{Hom}_\R(L,\R)$. We retain all lifts of stabilizing translations, including the scalar centre.

For the complex comparison let $\mathbf B$ be the derived stack of rank-$r$ bundles on $Z$ with trivialized determinant and second Chern number $k$. Use the same position $a(E)$ and class $a_*$ as in the rank-two count. Set
\[
 \mathbf D=\mathbf B\times_{a,\operatorname{Pic}^k(C)}\{a_*\}.
\]

This fixes a Picard class without a frame. For a stack $\mathbf X$ with perfect cotangent complex $\mathbb L_{\mathbf X}=\mathbb T_{\mathbf X}^\vee$ the fibre of $T^*[-1]\mathbf X$ over $x:S\to\mathbf X$ is the mapping space $\operatorname{Map}_{\mathcal O_S}(\mathcal O_S,x^*\mathbb L_{\mathbf X}[-1])$. Put
\[
 \mathbf P=(T^*[-1]\mathbf B)^s,\qquad
 \mathbf U=(T^*[-1]\mathbf D)^s,\qquad G_k=C[k]=\ker(k:C\to C).
\]
The superscript $s$ imposes slope stability on geometric pairs $(E,\Phi)$, with $\Phi:E\to E\otimes K_Z$ trace free and $K_Z=\Lambda^{2,0}T^*Z$ the canonical line. For every saturated subsheaf $F\subset E$ (so $E/F$ is torsion free) with $0<\operatorname{rk}F<r$ and $\Phi(F)\subset F\otimes K_Z$ we require
\[
 \frac{d_C(F)+\alpha d_\Sigma(F)}{\operatorname{rk}F}<0 ,
\]
where $d_C,d_\Sigma$ are the degrees of $\det F$ on $C\times\{y\}$ and $\{x\}\times\Sigma$, respectively. The bundle alone may be unstable.

For the cotangent primitive $\lambda$ on $\mathbf P$ use the moment $\mu_{\rm alg}(u)=-\iota_{u^\#}\lambda$ for $u\in\operatorname{Lie}(C)$, where $u^\#$ differentiates pullback. Write $\mathbf X^{\rm an}$ for complex analytification. Realification of a complex analytic stack is $\mathcal X_\R(A)=\mathcal X(A\otimes_\R\C)$, without any fixed-point condition.

\begin{result}[Holomorphic translation reduction]\label{mainhol}
The determinant fibre of $\mathbf P$ is $V_{\rm odd}\times\mathbf U$, where $V_{\rm odd}$ is the linear stack of $\operatorname{Lie}(C)^\vee[-1]$, parametrizing degree $-1$ cycles in the complex dual of the translation Lie algebra. Taking the zero fibre of the translation moment on $\mathbf P$ and dividing by $C$ gives the quasi-smooth stack of virtual dimension zero
\[
 \mathbf R\simeq[\mathbf U/G_k]\simeq (T^*[-1]([\mathbf B/C]))^s .
\]
For a sufficiently large reduced divisor $\mathfrak b$ on $\Sigma$ there is a complex analytic stack $\mathcal Q_{\mathfrak b}$ constructed from the spatial equations by a holomorphic position constraint and one complex moment, with primitive $\lambda_{\mathfrak b}$, such that
\[
 \mathbf Q_k\simeq(\mathcal Q_{\mathfrak b})_\R,\qquad
 (\mathcal Q_{\mathfrak b},\lambda_{\mathfrak b})\simeq(\mathbf R^{\rm an},\lambda_{\rm red}),
\]
where $\lambda_{\rm red}$ is the reduced cotangent primitive. There are two exact real forms on $\mathbf Q_k$. With pullbacks to $(\mathcal Q_{\mathfrak b})_\R$ understood, their complex combination and the associated endomorphism are
\[
 \omega_{\rm R}+i\omega_{\rm I}\simeq 2\sqrt2\,\ell\,\delta\lambda_{\mathfrak b},\qquad
 \mathcal J=-(\omega_{\rm R}^{\flat})^{-1}\omega_{\rm I}^{\flat}.
\]
Every nonzero real linear combination is $(-1)$-shifted symplectic. The endomorphism $\mathcal J$ is multiplication by $i$ on the holomorphic derived tangent. In the same metric representatives for deformations and obstructions it acts by $i$ and $-i$, respectively.
\end{result}

The odd factor explains why fixing the position alone gives the right classical points but the wrong obstruction space. Propositions~\ref{positive}, \ref{quotstack} and~\ref{hamilton} relate the five-dimensional equation to the moment fibre. We use the metric integrated over $M$ without time averaging. Proposition~\ref{compareprop} compares this convention with the mapping-torus primitive. Starting with the spatial correspondence of~\cite[Theorems~D and E]{Xing}, we construct the position using $\mathfrak b$ on $\Sigma$ and remove the antiholomorphic part of the translation derivative by a homotopy. Propositions~\ref{split9}, \ref{statkh9} and~\ref{enh10} prove the equivalences and independence of $\mathfrak b$. Propositions~\ref{pencil10} and~\ref{sign10} recover the complex structure.

\paragraph{Counting on the open moduli space.}
Even after dividing by translations the nonempty irreducible positive-charge space is noncompact (Section~\ref{boundary} and Proposition~\ref{firstopen}). Let $Y$ be the scheme obtained from $t_0\mathbf U$ by dividing automorphism groups by $\mu_r$. The map $t_0\mathbf U\to Y$ is a $\mu_r$-gerbe. Write $\nu_Y$ for the intrinsic Behrend function of this scheme~\cite{Be}, before taking its reduction. On a proper variety we also write $\chi(X)=\chi_c(X)$. We work with rational Chow groups. In a completion $j:Y\hookrightarrow\overline Y$ the open is dense and $j_!f$ equals $f$ on $Y$ and zero elsewhere.

\begin{result}[The virtual class and its degree]\label{maincount}
The scheme $Y$ carries a $G_k$-equivariant symmetric perfect obstruction theory. For proper completions $j:Y\hookrightarrow\overline Y$ its virtual class has compatible extensions
\[
 \gamma_{\overline Y}=\{c_*^{\overline Y}(j_!\nu_Y)\}_0 ,
\]
the zero-dimensional component of the Chern--Schwartz--MacPherson class of the extension by zero. Thus $j^*\gamma_{\overline Y}=[Y]^{\rm vir}$ and $f_*\gamma_{\overline Y'}=\gamma_{\overline Y}$ for each proper refinement $f:\overline Y'\to\overline Y$ over $Y$. For $g\ge2$ the Behrend function is $-1$ at every point of $Y$ fixed by $(E,\Phi)\mapsto(E,t\Phi)$ for all $t\in\C^*$. For all genera the signed count per orbit label with the centre retained is
\[
 -\frac{\deg\gamma_{\overline Y}}{rk^2}
 =-\frac{\chi_c(Y,\nu_Y)}{rk^2}
 =\frac{\chi_c(Y)}{rk^2}.
\]
\end{result}

Propositions~\ref{signall7}, \ref{descpot9} and~\ref{csm9} prove these statements, using smoothness and odd complex dimension in low genus. The choice at infinity is part of the degree prescription. It does not furnish a compactified real gauge theory. Section~\ref{lowcounts} compares boundary choices.

For example, take $r=2$, $g=3$ and $k=4$. Write $d_4$ for the signed count above and $Q_4=Y/C[4]$ for the coarse quotient. Sections~\ref{ranktwo}--\ref{coarseorbits} give
\begin{equation}\label{exampleintro}
 \begin{array}{c|r|r|r}
 &\deg\gamma_{\overline Y}&d_4&\chi_c(Q_4)\\ \hline
 N=1&-507904&15872&30208\\
 N>1&188416&-5888&-13312
 \end{array}
\end{equation}

The two rows compare different Chern vectors. The last two columns differ even within a row because the degree weights stabilizers. Sections~\ref{finite} and~\ref{coarseorbits} determine the derived fixed loci and separate the exact stabilizers. Even commuting translations can have noncommuting lifts. At charge four both quaternion and dihedral groups occur.

\section{Direction, descent and existence}\label{directions}

\subsection{Energy and the transverse pairing}\label{identities}

The argument in this subsection works for any constant unit vector $v$ in the flat three-torus. The gradient controls the derivative in the $v$ direction. The second identity evaluates derivatives in every transverse direction.

Take a unit constant torus vector $W\perp v$. Put $s=W^\flat$ and $D=H\cap W^\perp$, with $\vol_H=s\wedge\vol_D$. Write $*_D$ for the Hodge star on $D$ and $b=\iota_W B$. In an oriented orthonormal coframe of $D$ one has
\begin{equation}\label{alg}
 B=s\wedge b+*_D b,\qquad
 Q(B)_{Wi}=Q(B)_{jk}=\tfrac12[b_j,b_k]
 \quad ((i,j,k)\text{ cyclic in }(1,2,3)).
\end{equation}
Indeed the two nonzero summands in $4Q(B)_{Wi}$ both equal $[b_j,b_k]$, and the indices $W,i$ give the same two terms in $4Q(B)_{jk}$. Thus $Q(B)=(b\wedge b)^+$ and the pointwise pairing of $Q(B)$ with $B$, divided by three, equals $-\tr(b_1[b_2,b_3])$.

\begin{lemma}\label{orth}
For every constant torus vector $U$, $\pp{G}{\tau_U}=0$. In particular
\[
 \|S_v\|^2=\|P\|^2+\|G\|^2 .
\]
\end{lemma}
\begin{proof}
Use ordinary pointwise form pairings $(\, ,\,)$ to define
\[
 \mathcal E(A,B)=\int_M \left((F_H^+,B)-\tfrac13(Q(B),B)\right)\vol_M .
\]
By~\eqref{alg} and cyclicity of trace, the variation of the cubic term including its factor $1/3$ is $(Q(B),\dot B)$. The curvature variation on $H$ is $d_{A,H}(\dot A|_H)$. Integration by parts gives the gradient $G$ with the stated weights. The horizontal divergence of a horizontal vector field equals its full divergence since $\nabla_vv=0$. No compactness of the leaves is required.

Translate by $U$ and identify fibres by $A$-parallel transport along the translation paths. The derivative of the pulled-back connection is $\iota_U F_A$ by the covariant Cartan formula, and that of $B$ is $\nabla_{A,U}B$ since $U$ is parallel. Translation preserves $\mathcal E$. Differentiation gives the first identity, and $U=v$ gives the second.
\end{proof}

For a horizontal one-form $\alpha$ and a self-dual form $\beta$, put
\[
 J_W(\alpha,\beta)=\big(\iota_W\beta,-2(s\wedge\alpha)^+\big),
 \qquad Z_W=\tau_W-J_W G.
\]
These formulas are linear in $W$, including at $W=0$. Since exterior multiplication by $s$ is adjoint to contraction with $W$, $J_W$ is skew-adjoint for the weighted pairing.

\begin{prop}\label{off}
For every field, every constant torus vector $U$, and every constant torus vector $W\perp v$,
\begin{align}
 \pp{\tau_U}{Z_W}
  &=4\pi^2\big((K\cdot v)(U\cdot W)-(K\cdot W)(U\cdot v)\big),\label{unified}\\
 \pp{S_v}{Z_W}&=-4\pi^2 K\cdot W .\label{offs}
\end{align}
\end{prop}
\begin{proof}
By linearity take $|W|=1$ and use~\eqref{alg}. Write $F_H=s\wedge E_1+F_D$ with $E_1=(\iota_W F_A)|_D$ and $F_D=F_A|_D$, and let $d_{A,D}$ denote differentiation along $D$. For $G=(G_1,G_2)$, expansion gives
\[
 G_1|_D=-\nabla_{A,W}b+*_D d_{A,D}b,\qquad
 \iota_WG_2=E_1+*_D(F_D-b\wedge b).
\]
In fact $G_1=-*_H d_{A,H}B$ and $2\iota_W F_H^+=E_1+*_D F_D$. Identify a self-dual second component with its contraction by $W$. This is an isometry for weight $1/2$. In these coordinates $Z_W$ has first component zero on $W$ and the following two components on $D$, written as a pair.
\begin{equation}\label{Z}
 \left(-*_D(F_D-b\wedge b),\ *_D d_{A,D}b\right).
\end{equation}

Extend $b$ by zero on $v,W$. Use the complex connection $\cA=A+i b$ on $M$, with curvature $\cF=F_A-b\wedge b+i d_A b$. Its restriction to $D$ is precisely $F_D-b\wedge b+i d_{A,D}b$. Parallelism of $U$ gives
\[
 \iota_U F_A+i\nabla_{A,U}b=\iota_U\cF+d_{\cA}(i b(U)).
\]
The commutators involving $b(U)$ cancel. Equation~\eqref{Z} and the metric $-\tr$ now give
\begin{align*}
 \pp{\tau_U}{Z_W}
 &=\operatorname{Re}\int_M\nu\wedge s\wedge
   \tr\big((\iota_U\cF+d_{\cA}(i b(U)))\wedge\cF\big)\\
 &=\tfrac12\operatorname{Re}\int_M\nu\wedge s\wedge\iota_U\tr(\cF\wedge\cF).
\end{align*}
The exact term integrates to zero by Bianchi and $\dd\nu=\dd s=0$. For any four-form $\Omega$ on $M$, contraction of the zero six-form $\nu\wedge s\wedge\Omega$ gives
\[
 \nu\wedge s\wedge\iota_U\Omega=((U\cdot W)\nu-(U\cdot v)s)\wedge\Omega .
\]
In the resulting integral we can replace $\tr(\cF^2)$ by $\tr(F_A^2)$. Indeed, for $\cA_l=A+i l b$ the derivative of $\tr(F_{\cA_l}^2)$ is $2i\,\dd\tr(b\wedge F_{\cA_l})$. This proves~\eqref{unified}. Lemma~\ref{orth} and skew-adjointness give $\pp{G}{Z_W}=0$. Subtract this from~\eqref{unified} with $U=v$.
\end{proof}

\begin{prop}[The angular error]\label{angulargap}
Let $K\ne0$, $u=K/|K|$ and $c=u\cdot v$. Take a constant unit torus vector $W\perp v$ such that $u=cv+\sigma W$ with $\sigma=\sqrt{1-c^2}$. If $\sigma=0$ any such $W$ will do. With $G_1=d_{A,H}^*B$ we have
\begin{equation}\label{gapidentity}
 \begin{aligned}
  \|S_v\|^2-8\pi^2(|K|-K\cdot v)
  &=\|P+\sigma Z_W\|^2+\|G_1(W)\|^2\\
  &\quad+\|J_WG+(1-c)Z_W\|^2 .
 \end{aligned}
\end{equation}
In particular a sequence with fixed $K$ and residual tending to zero must have $v\to u$.
\end{prop}
\begin{proof}
The splitting~\eqref{alg} gives $2|\iota_W\beta|^2=|\beta|^2$ for a self-dual form. Also $2|(s\wedge\alpha)^+|^2=|\alpha|^2-|\alpha(W)|^2$. Hence
\[
 \|J_WG\|^2=\|G\|^2-\|G_1(W)\|^2 .
\]
Put $R=4\pi^2|K|$. Taking $U=v,W$ successively in~\eqref{unified} gives
\[
 \pp{P}{Z_W}=-R\sigma,\qquad
 \pp{J_WG}{Z_W}=Rc-\|Z_W\|^2 .
\]
Expand the right hand side of~\eqref{gapidentity}. Since $\sigma^2+(1-c)^2=2(1-c)$, the terms in $\|Z_W\|^2$ cancel. The remaining cross terms give $-2R(1-c)$. Lemma~\ref{orth} proves the identity. In particular $2\pi\sqrt{|K|}\,|v-u|\le\|S_v\|$.
\end{proof}

Witten's expansion~\cite[\S5.3.3, (5.43)--(5.44)]{W} omits surface terms and a multiple of the instanton number for the purpose of computing local variations. On our closed product the topological term measures the cost of changing direction. The transverse pairing lets us retain it even for nonzero $B$. For $B=0$ the orthogonal curvature decomposition gives directly
\begin{equation}\label{curvaturegap}
 \|S_v(A,0)\|^2=\|\iota_v F_A\|^2+2\|F_H^+\|^2
               =\|F_A\|^2-8\pi^2 K\cdot v .
\end{equation}
Consequently a connection pulled back from an anti-self-dual connection on the quotient in direction $u$ attains the bound with the same $A$ and $B=0$ for every test direction $v$.

\begin{prop}[Sharpness on a fixed bundle]\label{sharpfixed}
Suppose that the Poincar\'e dual of $c_2(E)$ in
$H_1(M,\Z)=\Z^3\oplus H_1(\Sigma,\Z)$ is $(K,0)$ with $K\ne0$. With the infima taken over smooth fields on $E$,
\[
 \inf_{A,B}\|S_v(A,B)\|^2=\inf_A\|S_v(A,0)\|^2=8\pi^2(|K|-K\cdot v).
\]
\end{prop}
\begin{proof}
Write $K=k l$ with $k>0$ an integer and $l\in\Z^3$ primitive. The quotient along $u$ is a Riemannian submersion with circle length $|l|$. Orient the base by putting the oriented fibre first. We construct connections on the base of second Chern number $k$ whose curvature energies tend to $8\pi^2k$.

Fix $k$ distinct centres and disjoint oriented normal coordinate balls. In each use the upper $\SU(2)$ block. With quaternion coordinate $x$, $\rho=|x|$ and $w=x/\rho$, the connection of scale $\lambda>0$ is
\[
 A_\lambda=\frac{\rho^2}{\lambda^2+\rho^2}\,w^{-1}\dd w.
\]
It extends smoothly at zero. In the Euclidean coframe consisting of $\dd\rho$ and the three components of $\rho w^{-1}\dd w$, the Maurer--Cartan equation gives the three curvature components
\[
 \frac{2\lambda^2}{(\lambda^2+\rho^2)^2}
 (e^0\wedge e^i-e^j\wedge e^k)
 \quad\text{for cyclic }(i,j,k)\text{ in }(1,2,3).
\]
Each imaginary quaternion unit has squared norm two. Thus the curvature is anti-self-dual and its squared norm $48\lambda^4/(\lambda^2+\rho^2)^4$ integrates to $8\pi^2$ on $\R^4$. In the outer gauge the form is $-\lambda^2\dd w\,w^{-1}/(\lambda^2+\rho^2)$. Cut it off between radii $\varepsilon$ and $2\varepsilon$ with derivative bounded by a constant times $\varepsilon^{-1}$, and take the flat connection outside. The clutching map is unchanged, so each ball contributes one to the second Chern number. The energy in the annulus and the discarded tail are $O((\lambda/\varepsilon)^4)$. The metric changes the energy by $O(\varepsilon^2)$ since the flat energy is bounded. Let $\varepsilon\to0$ and $\lambda/\varepsilon\to0$.

Pullback multiplies the energy by $|l|$ and takes the Poincar\'e dual of a point to the fibre class $(l,0)$. To realize the construction on $E$, remove a small open five-ball in the flat region. Its complement has the homotopy type of a four-dimensional cell complex, as seen from a product cell structure with one top cell. On such a complex $c_2$ classifies $\SU(r)$ bundles. Indeed $B\SU(r)$ is $3$-connected with fourth homotopy group $\Z$, and the charge-one clutching construction evaluates $c_2$ on a generator. Thus the two bundles agree off the ball. The remaining difference is a clutching map $S^4\to\SU(r)$, which can be kept fixed as the scales vary. In a parallel frame use its radial pure gauge form down to radius $\eta$, then cut off to zero by radius $\eta/2$. The curvature is $O(\eta^{-2})$ on a region of volume $O(\eta^5)$ and vanishes elsewhere in the ball. This changes the energy by $O(\eta)$. Letting $\eta\to0$ gives the upper bound by~\eqref{curvaturegap}. Proposition~\ref{angulargap} gives the lower bound.
\end{proof}

\begin{proof}[Proof of the rigidity statement in Theorem~\ref{mainangle}]
At a zero, Lemma~\ref{orth} gives $P=G=0$. By~\eqref{offs}, $K$ is perpendicular to the transverse plane. Since $Z_W=\tau_W$, equation~\eqref{unified} with $U=W$ gives~\eqref{charge}. A nonzero integer vector parallel to $v$ forces a rational direction, including the vertical one. In the original angle family $K_x=0$ and
\[
 2\int_M\left(|\iota_w F_A|^2+\tfrac12|\nabla_{A,w}B|^2\right)\vol_M
 =8\pi^2(K_t\cos\theta+K_y\sin\theta).
\]
Here $\iota_w F_A$ has zero $v$ component since $P=0$.
\end{proof}

\subsection{The orbit surface and the mapping-torus cut}\label{rational}\label{cuts}

Fix relatively prime integers $p,q$ and set $N=p^2+q^2$, $v=(p,q,0)/\sqrt N$. The primitive orbit of $v$ has length $\sqrt N$. Its quotient is the Riemannian submersion
\begin{equation}\label{pi}
 \pi:M\longrightarrow Z=\T_\rho\times\T_x\times\Sigma,\qquad
 \rho=-qt+py,\qquad
 g_Z=N^{-1}\dd\rho^2+\dd x^2+g_\Sigma .
\end{equation}
The remaining coordinates are unchanged. Orient $Z$ by $\dd\rho\wedge\dd x\wedge\vol_\Sigma$. Thus $\pi^*\vol_Z=\iota_v\vol_M$. A scalar-free Vafa--Witten pair $(a,B_Z)$ on $Z$ means a connection and an adjoint self-dual form satisfying
\begin{equation}\label{VW}
 d_a^*B_Z=0,\qquad F_a^+=Q(B_Z).
\end{equation}
This is the stationary system in the conventions of~\cite[(5.37)]{W} with zero scalar.

\begin{prop}\label{quot}
Choose integers $a_0,b_0$ with $a_0p+b_0q=1$. The irreducible smooth solution groupoid for the direction $v$ is equivalent to the groupoid of irreducible pairs~\eqref{VW} on $Z$ times the discrete set $\mu_r$. The label $h$ is the positive orbit holonomy. If the quotient bundle has second Chern number $k$, then $K=k(p,q,0)$.
\end{prop}
\begin{proof}
Theorem~\ref{mainangle} gives $\iota_v F_A=\nabla_{A,v}B=0$. Parallel transport around one orbit defines a gauge transformation of the whole solution. Indeed, the pulled-back connection and field have zero derivative along this flow, and the flow returns to the identity on $M$. Thus the transformation is a constant central element $h$.

Write $L_h$ for the flat unitary line of character
$(n_t,n_y,n_x)\mapsto h^{a_0 n_t+b_0 n_y}$ on the torus, trivial on $\Sigma$, using $h$ as a scalar. Its $r$th power has the trivialization coming from the trivial character. Tensor by $L_h^{-1}$ to kill the orbit holonomy. Parallel transport now identifies fibres along each orbit independently of the path. In local sections of $\pi$ these identifications preserve the connection by $\iota_v F_A=0$. The field descends by horizontality and parallelism, and $G=0$ becomes~\eqref{VW} because the submersion is locally a product. The determinant trivialization also descends.

Conversely pull back and tensor by $L_h$. This gives a solution with the chosen holonomy. Arrows intertwine holonomy, and for a fixed label they descend uniquely by parallel transport. This proves the groupoid equivalence, including preservation of stabilizers. A different B\'ezout choice changes the description by a flat central twist from $Z$. Integrating $\dd t,\dd y,\dd x$ on the positive orbit gives $p,q,0$. Fibre integration of the Chern--Weil form, unchanged by the flat twist, gives the formula for $K$.
\end{proof}

For solutions, pairing $c_2(E)$ against a closed one-form pulled back from $\Sigma$ gives zero. Both that one-form and $F_A$ annihilate $v$, so their indicated product of degree five vanishes. Since the integral cohomology of this product is torsion-free, Poincar\'e duality shows that $K$ determines the entire second Chern class on solutions. We do not use $c_2$ to classify five-dimensional bundles. On a prescribed bundle only isomorphic pullback twists in Proposition~\ref{quot} are allowed.

A fixed $K\ne0$ selects at most one angle modulo $2\pi$. Over all bundles the directions supporting nonzero charge are dense and countable in each rank. Below any fixed positive bound on $\|\tau_w\|^2$, only finitely many such directions occur, since the corresponding nonzero lattice vectors lie in a bounded disk by~\eqref{charge}.

To compare with~\cite[\S1.1, Theorems A and C]{Xing}, use the map $pt+qy:M\to\T$ to make a cut transverse to the orbits. The fibre $X$ over zero has coordinates
\[
 (t,y)=(-qz,pz),\qquad
 X=\T_z\times\T_x\times\Sigma,\qquad
 g_X=N\dd z^2+\dd x^2+g_\Sigma.
\]
The flow of $v$ first returns to $X$ after time $1/\sqrt N$, by translation through $(p/N,q/N)$ on the original two-torus. The incoming endpoint is identified with this translated point at time zero. The order of the translation $f$ is exactly $N$, since $mp/N,mq/N$ are both integral precisely when $N$ divides $m$. The restriction of $\pi$ to $X$ is the degree $N$ map $\rho=Nz$. Consequently
\begin{equation}\label{charges}
 \int_Z c_2(E_Z)=k,\qquad \int_X c_2(E|_X)=Nk.
\end{equation}
The $N$-fold bundle return is the central orbit holonomy $h$ in the convention of positive parallel transport. Even when $f^N=\id$, one must still check the condition $h=1$ in applications requiring a normalized lift. A central twist as in Proposition~\ref{quot} gives the normalized problem after recording $h$.

Give $X$ the product complex structure defined by the flat coordinate $\sqrt N z+i x$ and the complex structure of $\Sigma$. The first factor is elliptic, $f$ is a holomorphic isometry, and the product K\"ahler form has periods $\sqrt N,1$ on the two factors. Its mixed component vanishes. It represents an ample integral class precisely when $\sqrt N$ is integral, since then it is the class of an exterior product of positive-degree line bundles. A finite cyclic action admits a linearized ample line by tensoring the translates of any ample line, and we use the trivial determinant lift. Thus for these directions the geometric hypotheses of the polarized mapping-torus comparison in~\cite{Xing} are met. The return and properness assumptions for any particular degree formula remain separate.

\begin{center}
\small
\begin{tabular}{@{}ccccc@{}}
\hline
$(p,q)$ & order of $f$ & orbit length & $\int_X c_2$ & integral product class on $X$\\
\hline
$(1,0)$ or $(0,1)$ & $1$ & $1$ & $k$ & yes\\
$(1,1)$ & $2$ & $\sqrt2$ & $2k$ & no\\
$(3,4)$ & $25$ & $5$ & $25k$ & yes\\
\hline
\end{tabular}
\end{center}
For example, in genus two Theorem~\ref{mainangle} gives $k=2$ in every rank. The direction $(3,4)/5$ then has $K=(6,8,0)$ and slice number $50$. At $(1,1)/\sqrt2$ the same existence argument applies despite the nonintegral product class. These distinctions depend on the fixed metric. No rescaling is used.

\subsection{A construction in every rank}\label{exist}\label{residues}\label{raising}

We prove existence on the quotient~\eqref{pi}. Write it as $Z=C\times\Sigma$ where $C$ is the elliptic curve with flat coordinate $\rho/\sqrt N+i x$. Its area is $\alpha=1/\sqrt N\le1$. In rank two Taylor's theorem~\cite[Theorem~1.1]{Taylor} already gives $k\ge2g+2$ since $b_2^+(Z)=1+2g$ and the adjoint Pontryagin number is $-4k$. The product geometry allows us to reach $k=2$ independently of rank and genus.

We use slope stability for the actual product K\"ahler form $\omega$, with slope $\int_Z c_1(V)\wedge\omega/\operatorname{rk}V$. By the Hermitian--Yang--Mills correspondence~\cite{UY}, a stable holomorphic bundle of trivial determinant carries an irreducible unitary connection with primitive $(1,1)$ curvature. The determinant metric can be normalized to the constant one, so this gives an $\SU(r)$ anti-self-dual (ASD) connection, meaning $F^+=0$. Conversely the degree-zero irreducible anti-self-dual connections used below give stable bundles. Integrality of $[\omega]$ is unnecessary here.

For a coherent sheaf $\mathcal F$ on a projective variety $X$ write $h^i(\mathcal F)=\dim_\C H^i(X,\mathcal F)$ and $\chi(X,\mathcal F)=\sum_i(-1)^i h^i(\mathcal F)$, suppressing $X$ when clear. For a complex use hypercohomology. Write $p_\Sigma:Z\to\Sigma$ for projection and suppress its pullback on bundles. Fix distinct points $P,Q\in\Sigma$, a line $M_0$ of degree $-1$, and $L_0=M_0(P+Q)$. Choose a reduced set $\Xi$ of $k\ge2$ points with distinct $C$ coordinates and with image exactly $\{P,Q\}$ in $\Sigma$. Denote its ideal by $I_\Xi$. Tensor products of lines or twists by a line are often written by juxtaposition, so $I_\Xi L_0=I_\Xi\otimes L_0$.

\begin{lemma}\label{ext}
Suppose $F$ is a bundle on $\Sigma$ of rank $s$ and degree $-1$ containing $M_0$ as a subbundle, allowing $F=M_0$. There is a locally free extension
\begin{equation}\label{extension}
 0\longrightarrow F\longrightarrow V\longrightarrow I_\Xi L_0\longrightarrow0 .
\end{equation}
On any one fibre $\{c\}\times\Sigma$ disjoint from $\Xi$ its extension class can be prescribed arbitrarily. We have $\int_Z c_2(V)=k$. Tensoring by a line from $\Sigma$ of degree zero can make the determinant trivial without affecting stability.
\end{lemma}
\begin{proof}
Start with $F=M_0$. Apply $\operatorname{Hom}(-,M_0)$ to the ideal sequence twisted by $L_0$. The relevant part is
\[
 0\to H^1(Z,M_0 L_0^{-1})\to\operatorname{Ext}^1(I_\Xi L_0,M_0)
 \to\bigoplus_{z\in\Xi} R_z\to H^2(Z,M_0 L_0^{-1}),
\]
where $R_z=\operatorname{Ext}^2(\C_z\otimes L_0,M_0)$ is one-dimensional. The local two-parameter Koszul resolution identifies a nonzero residue with a free middle term, since the extension of the maximal ideal by the local ring is then the sequence given by the two parameters. The last arrow is dual by Serre duality to evaluation of $K_Z L_0 M_0^{-1}$, the pullback of $K_\Sigma(P+Q)$. This is the surface extension criterion of~\cite[Theorem~5.1.1]{HL}.

The evaluation has rank one and each component is nonzero. Indeed Riemann--Roch gives $h^0(K_\Sigma(P+Q))=g+1$ and $h^0(K_\Sigma(P))=h^0(K_\Sigma(Q))=g$. Sections vanishing at either marked point have common subspace $H^0(K_\Sigma)$. Thus the kernel in the residue space is one hyperplane with all coefficients nonzero. Since $k\ge2$, it contains a vector with all entries nonzero. Lift this vector and push the extension out along $M_0\hookrightarrow F$. A local splitting shows that the new middle term is free. Adding the pullback of any class in $\operatorname{Ext}^1_\Sigma(L_0,F)$ changes the restriction to the chosen fibre by precisely that class and leaves all residues unchanged.

The point quotient contributes $k$ to $c_2$ and all products of divisor classes from the curve vanish. The determinant is the pullback of $\det F\otimes L_0$ of degree zero. Multiplication by $s+1$ is onto on the Jacobian, so the required inverse root exists.
\end{proof}

In rank two take $F=M_0$. A destabilizing line of degree at least zero must map nontrivially to $I_\Xi L_0$, since $\deg_\omega M_0=-\alpha$. It suffices to test lines, by saturation and extension to the double dual on a smooth surface. The resulting effective divisor would contain $\Xi$ and have degree at most $\alpha$. For an irreducible curve the degree equals $\alpha$ times its projection degree to $C$ plus its projection degree to $\Sigma$, with degree zero for a constant map. The only possible divisor is one fibre of one of the projections. Neither projection is constant on $\Xi$. Thus $V$ is stable.

For $g\ge2$ we arrange stability by choosing the restriction of~\eqref{extension} on one curve fibre. We give the dimension estimate since a general stable bundle of degree $-1$ need not have the specified line subbundle.

\begin{lemma}\label{curveext}
Let $g\ge2$ and $s\ge2$. There is a stable rank $s$ bundle $F$ of degree $-1$ containing $M_0$ such that, for any fixed degree-one line $L_0$, a general extension of $L_0$ by $F$ is stable.
\end{lemma}
\begin{proof}
Choose distinct general degree-zero lines $A_i$ for $1\le i\le s-1$ and put $A'=\bigoplus_i A_i$. We require $H^0(A_i M_0^{-1})=0$. For fixed $\ell$ and $z\in\Sigma$ require that at most one $i\ne\ell$ have $A_\ell A_i^{-1}(z)$ effective. Require the same with $i$ fixed and $\ell$ varying. For any fixed pair there should be only finitely many such $z$.

These conditions hold on a nonempty open set. The effective degree-one locus has dimension one. For a triple of distinct indices the two ratios can be chosen independently, whereas two simultaneous incidences are parametrized by three points $z,u,u'$ via $\mathcal O(u-z),\mathcal O(u'-z)$. Their dimension is at most $3<2g$. For the finiteness condition the Abel curve and its translate meet in finitely many points unless they agree. Its translation stabilizer is finite, since a positive-dimensional stabilizer would make the curve a translate of an elliptic curve.

Choose an extension of $A'$ by $M_0$ with every component $e_i\in H^1(M_0 A_i^{-1})$ nonzero and denote the middle term by $F$. A subbundle of degree at least zero would inject into $A'$ as a degree-zero direct summand. Indeed an intersection of positive rank with $M_0$ forces negative degree, and the degree-zero subbundles of a sum of distinct unitary lines are parallel by the second fundamental form formula, hence coordinate sums. No such sum lifts because the corresponding $e_i$ are nonzero. This proves stability.

We claim that for each $1\le j<s$ the saturated subbundles $K'\subset F$ of rank $j$ and degree $-1$ form a family of dimension at most one. Those containing $M_0$ are inverse images of coordinate sums and there are finitely many. Otherwise $K'$ injects into $A'$. Choose a nonzero $j$-row minor, giving an injection into $A_I=\bigoplus_{i\in I} A_i$ with $|I|=j$. Its cokernel has length one. Thus
\[
 K'\simeq\ker\big(A_I\xrightarrow{\ell}\C_z\big)
\]
for a point $z$ and a functional with all coordinates $\ell_i$ nonzero, since a zero coordinate would put a degree-zero line in $F$.

For $j=1$, $K'\simeq A_i(-z)$. Its maps to $M_0$ vanish by the choice of $A_i$. Apart from finitely many $z$, the map to $A'$ has only the chosen component. At an exceptional $z$ there is at most one further component of dimension one. After fixing the first component, these possibilities have dimension at most one.

For $j>1$, $\operatorname{Hom}(K',A_m)=0$ for $m\notin I$. Indeed applying $\operatorname{Hom}(-,A_m)$ to the displayed kernel sequence, a nonzero map would require the boundary of the point class to vanish in every $H^1(A_m A_i^{-1})$ for $i\in I$. As each $\ell_i\ne0$, this requires simultaneous effectiveness of $A_m A_i^{-1}(z)$ for all $i\in I$, which we excluded. The same sequence with $M_0$ in place of $A_m$ gives $\operatorname{Hom}(K',M_0)=0$, because $M_0 A_i^{-1}(z)$ is a nontrivial degree-zero line. The lift into $F$ is therefore unique if it exists. Its existence requires $(e_i)_{i\in I}$ to be a scalar multiple of $(\ell_i\delta_i(z))_{i\in I}$, where each $\delta_i(z)$ is the nonzero boundary of the point class with coefficients $M_0 A_i^{-1}$. At fixed $z$ this determines the projective functional. This proves the claim.

Finally $\operatorname{Ext}^1(L_0,F)$ has dimension $sg+1$ by Riemann--Roch. A line of nonnegative degree in the middle term must lift $L_0$ or $L_0(-z)$. The bad classes vary in dimension at most $s+1$, since for fixed $z$ the kernel of restriction has dimension at most $s$. A proper higher-rank destabilizer must surject onto $L_0$ with kernel a saturated $K'$ as above, since a nonzero subbundle of $F$ has degree at most $-1$. Here we take the destabilizer saturated. Such a lift requires the extension to vanish in $\operatorname{Ext}^1(L_0,F/K')$. The map to this group is surjective since $\operatorname{Ext}^2$ vanishes on a curve. The quotient $F/K'$ is semistable of degree zero, as a positive-degree subbundle would lift to a proper subbundle of $F$ of nonnegative degree. Thus the condition has codimension $g(s-j)>1$. The parameter spaces used here are finite type, for example the saturated loci of the indicated Quot schemes. The incidence bounds leave a nonempty open set of good classes.
\end{proof}

Apply Lemma~\ref{ext} with this $F$ and choose a stable restriction to a fibre $\{c\}\times\Sigma$. By openness of curve stability the general such restriction is stable. On a general $C\times\{z\}$ the restriction is an extension of trivial bundles and hence semistable. A proper saturated subsheaf has strictly negative degree on a general fibre of the first kind and nonpositive degree on one of the second kind. Its product degree is the former times $\alpha$ plus the latter, hence is negative. This proves stability on $Z$.

\paragraph{Raising the rank in low genus.}
We keep $k\ge2$ fixed. In genus one use the flat area-one metric in the given conformal class for the construction. Stability depends only on the K\"ahler class, so a stable bundle obtained this way works for the original metric as well. In genus zero we keep the given metric.

\begin{lemma}\label{raise}
For $g=0,1$, an irreducible $\SU(s)$ ASD connection $a$ of charge $k$ with $s\ge2$ yields irreducible $\SU(s+1)$ ASD connections of charge $k$. For the construction metric these can be chosen to converge smoothly in local gauges to $a\oplus\dd$.
\end{lemma}
\begin{proof}
Let $V_s$ be the stable holomorphic bundle of $a$ and put $a_0=a\oplus\dd$ on $V_s\oplus\mathcal O$. The determinant-one stabilizer is the circle $\operatorname{diag}(z I_s,z^{-s})$, $|z|=1$, with infinitesimal generator $H_0=i\operatorname{diag}(I_s,-s)$. Use the ASD complex
\[
 \Omega^0(\ad a_0)\xrightarrow{d_{a_0}}\Omega^1(\ad a_0)
 \xrightarrow{d_{a_0}^+}\Omega^{2,+}(\ad a_0)
\]
with trace-free skew-Hermitian coefficients. Denote the harmonic middle and final spaces by $H^1_0,H^2_0$. In a Coulomb slice, project the ASD equation onto $\im d_{a_0}^+$ and solve for the orthogonal complement of $H^1_0$ by the inverse function theorem. The restriction of $d_{a_0}^+$ to that complement in the slice is an isomorphism onto its image by elliptic Hodge decomposition. The correction has order at least two. The remaining analytic map $\kappa:H^1_0\to H^2_0$ has quadratic term
\[
 \kappa_2(u)=\operatorname{pr}_{H^2_0}(u\wedge u)^+ .
\]
All projections are circle-equivariant. The slice follows by inverting $d_{a_0}^*d_{a_0}$ perpendicular to its kernel. Uniqueness modulo the circle follows by gauge compactness as in Section~\ref{local}.

We recall the K\"ahler identifications used in the calculation. For a Hermitian ASD bundle $W_0$ of zero slope, a skew one-form is determined by its $(0,1)$ part. In $d^*\oplus d^+$ the gauge and K\"ahler rows combine to the $\bar\partial^*$ row and the $(0,2)$ row is $\bar\partial$, by the K\"ahler identities~\cite[VII, Theorem~1.1, p.~329]{Dem}. Consequently the middle group is the realification of $H^1(\operatorname{End}_0 W_0)$, while the last group consists of parallel skew endomorphisms times $\omega$ and the realification of $H^{0,2}(\operatorname{End}_0 W_0)$. Indeed the combined zero-form row has cokernel the holomorphic endomorphisms, which are parallel by the zero-slope Bochner identity. Its real gauge summand accounts for one copy of the skew parallel endomorphisms. The $(0,2)$ cokernel is the harmonic $(0,2)$ space. Apply this to $W_0=V_s\oplus\mathcal O$.

Let $U$ be the off-diagonal part of $H^1_0$. As a real space it is the realification of $H^1(V_s)\oplus H^1(V_s^*)$. Both complex dimensions are $k$. In fact $H^0$ vanishes by stability, $H^2$ by Serre duality since $K_Z$ is negative in degree or trivial, and Riemann--Roch gives $\chi(V_s)=\chi(V_s^*)=-k$ because $\chi(\mathcal O_Z)=0$.

In genus zero the canonical line has negative degree. Semistability gives $\operatorname{Hom}(W_0,W_0\otimes K_Z)=0$, so $H^2_0=\R H_0\omega$. Write the off-diagonal blocks of $u^{0,1}$ as $\gamma,\delta$. Since $u=u^{0,1}-(u^{0,1})^\dagger$, the two diagonal blocks of $(u\wedge u)^{1,1}$ paired with $H_0\omega$ give, up to a common nonzero factor,
\[
 \|\gamma\|_{L^2}^2-\|\delta\|_{L^2}^2 .
\]
Indeed the opposite blocks have circle weights $s+1$ and $-(s+1)$, and contraction with $\omega$ sums their squared coefficients in a unitary frame. Nonzero entries of equal norm give a regular zero of $\kappa_2|_U$.

In genus one the construction metric is flat. The last group is $H_0$ times the three parallel self-dual forms. This follows also by integrating the flat identity $2d_{a_0}^+d_{a_0}^{+*}=\nabla_{a_0}^*\nabla_{a_0}$ on self-dual forms, where the curvature correction involves only $F_{a_0}^+=0$. Take a parallel quaternionic triple of self-dual forms $\omega_j$ of squared norm two. On one-forms set $(I_j u)_b=\sum_a(\omega_j)_{ab}u_a$. The operators $I_j$ preserve $U$, since $d_{a_0}^* I_j u$ is the contraction of $d_{a_0}u$ with $\omega_j$ and the $I_j$ obey the quaternion relations. They commute with the orthogonal complex structure $J=\ad(H_0)/(s+1)$ on the off-diagonal coefficients. The operators $D_j=I_j J$ are symmetric anticommuting involutions. By invariance of the trace,
\[
 \pp{H_0\omega_j}{u\wedge u}_{\rm ord}
 =\tfrac12\int_Z\sum_{a,b}(\omega_j)_{ab}([H_0,u_a],u_b)\vol_Z
 =\tfrac{s+1}{2}\pp{D_j u}{u}_{\rm ord},
\]
using the ordinary unweighted form pairing throughout this calculation.

The two eigenspaces of $D_1$ each have dimension $2k$, since $D_2$ interchanges them. Choose a positive unit eigenvector $u_+$ and a negative unit eigenvector $u_-$ orthogonal to $D_2u_+,D_3u_+$. This is possible as $2k\ge4$. For $u=u_++u_-$ all three quadratic pairings vanish. Their gradients are independent because the three $D_j u$ are nonzero and pairwise orthogonal. This gives a regular zero in genus one as well.

In both cases $\epsilon^{-2}\kappa(\epsilon y)$ on $U$ extends analytically to $\epsilon=0$ with value $\kappa_2(y)$. The implicit function theorem at the regular zero gives solutions with nonzero off-diagonal harmonic projection for small $\epsilon\ne0$. The stabilizer in the original circle satisfies $z^{s+1}=1$ by that projection, so is exactly $\mu_{s+1}$. Elliptic regularity in the slice gives smooth convergence. The direct sum and the deformation preserve the second Chern number.
\end{proof}

\begin{proof}[Existence for $k\ge2$ in Theorem~\ref{mainangle}]
Rank two follows from Lemma~\ref{ext} and the divisor argument. For higher rank use Lemma~\ref{curveext} when $g\ge2$ and induction by Lemma~\ref{raise} otherwise. Take the resulting ASD connection on $Z$, set $B_Z=0$, and apply Proposition~\ref{quot} with any central label.
\end{proof}

\section{Deformation theory in the two charge sectors}\label{deform}

The two cases in Theorem~\ref{mainangle} lead to different uses of the linearized equation. When $K=0$, all three torus derivatives vanish and the harmonic modes come from $\Sigma$. When $K\ne0$, two of those derivatives identify precisely the obstructions removed by varying the direction.

\subsection{Flat pairs, central holonomy and the slice complex}\label{zero}\label{fred}\label{modes}

Use $W=w$ in~\eqref{alg} and $b=\iota_w B$. The choice of $w$ fixes the sign of the curve field. For $K=0$, Theorem~\ref{mainangle} gives $\tau_w=\tau_{\pa_x}=0$ and $P=0$. In particular the curvature annihilates all three torus vectors, and $B$ is parallel along them. These statements use the three coordinate translations even when the line through $v$ is irrational.

We first check the harmonic flat equations on $M$. With the notation from~\eqref{Z}, $G=0$ and $\tau_w=0$ imply $F_D=b\wedge b$ and $d_{A,D}b=0$. The $w$ component of $G_1$ is $-d_{A,D}^*b$. Parallelism along $v,w$ and $b(v)=b(w)=0$ now give
\begin{equation}\label{harmM}
 F_A=b\wedge b,\qquad d_A b=0,\qquad d_A^*b=0.
\end{equation}
In particular the complex connection $A+i b$ is flat.

\begin{proof}[Groupoid assertion of Theorem~\ref{mainzero}]
The section $b(\pa_x)$ is covariantly constant by $d_A b=0$ and $\nabla_{A,\pa_x} b=0$. It commutes with $b$ since $\iota_{\pa_x}F_A=0$. Its exponential for each real parameter therefore stabilizes $A,B$ by~\eqref{alg}. Irreducibility forces $b(\pa_x)=0$. Thus $b$ has only curve components.

Each positive coordinate holonomy is an automorphism of the solution by the same transport argument as in Proposition~\ref{quot}, hence belongs to $\mu_r$. Pull back to $\R^3\times\Sigma$ and use parallel transport from the origin of $\R^3$. Vanishing torus curvature makes this independent of path in the fibre. Vanishing mixed curvature makes the remaining connection constant in those three variables. The same holds for $b$. Equations~\eqref{harmM} become~\eqref{flat}. Every automorphism of the curve pair commutes with the three central identifications and descends. Hence the curve pair is irreducible.

Conversely, pull back a pair satisfying~\eqref{flat}, reconstruct $B$ by~\eqref{alg}, and identify positive unit translates with their starting fibres using the chosen central elements. The formulas for $G$ in Section~\ref{identities} give $G=0$, and $P=0$ by construction. The curvature comes from $\Sigma$, so $K=0$. Gauge arrows in the parallel frames are constant on $\R^3$ and intertwine the three labels. Equal labels give exactly the curve arrows, and distinct labels admit none. This proves~\eqref{eqzero}.
\end{proof}

For an irreducible curve pair write $H_b=i b$, a Hermitian one-form. If $a+H_b$ preserves a proper nonzero complex subbundle, its orthogonal projection $e$ satisfies
\[
 (1-e)(d_a e)e=-(1-e)H_b e .
\]
Differentiating $e^2=e$ shows $d_a e$ is off-diagonal. Using its Hermitian symmetry and $d_a^*H_b=0$ gives
\[
 0=\int_\Sigma\sum_{j=1}^2\tr\big((H_b)_j(d_a e)_j\big)\vol_\Sigma
   =-2\|(1-e)H_b e\|^2 .
\]
Thus both $a$ and $b$ preserve the orthogonal splitting. Trace-free diagonal scalars on the two summands produce a continuous stabilizer, a contradiction. The complex holonomy is irreducible. In particular, for $g=0,1$ the irreducible zero-charge groupoid is empty, since the fundamental group is abelian and $r\ge2$. This does not rule out reducible solutions.

Conversely, for $g\ge2$ and every $r\ge2$, take two of the first generators $a_1,a_2$ of a symplectic presentation $\prod_{j=1}^g[a_j,b_j]=1$ of the surface group. Send $a_1$ to a determinant-one unitary diagonal matrix with distinct eigenvalues and $a_2$ to a cyclic permutation matrix multiplied by a unit scalar to correct its determinant. Send all other generators to the identity. The relation holds. Any invariant subspace is a sum of eigenlines and the cyclic permutation is transitive on them. The resulting irreducible flat unitary connection, with $b=0$, gives a solution for every angle and every triple of central labels.

\paragraph{The linearized equation.}
We use Sobolev fields of order $m\ge4$, gauge transformations of order $m+1$ and outputs of order $m-1$, all based on $L^2$. Products and the local gauge action are real analytic in these orders by Sobolev multiplication in dimension five. The formulas proved on smooth fields extend by density. We study the slice at a smooth irreducible zero.

Write a variation as $(z,c)$ with $z=(\alpha,\beta)$ horizontal and $c=\dot A(v)$. Set $\partial_v^A=\nabla_{A,v}$ on the indicated tensor bundles, $d\xi=(d_{A,H}\xi,[B,\xi])$ and let $J$ be the derivative of $G$ in $z$. This $J$ is the horizontal Hessian and is distinct from the algebraic map $J_W$. As in the aligned calculation~\cite[(2.5)]{Xing}, the gauge derivative $\cD$, its adjoint and the equation derivative $P_1$ are
\begin{equation}\label{lin}
 \cD\xi=(d\xi,\partial_v^A\xi),\quad
 \cD^*(z,c)=d^*z-\partial_v^A c,\quad
 P_1(z,c)=\partial_v^A z-Jz-dc .
\end{equation}
Indeed variation of the $v$ component contributes $-d_{A,H}c$ and $[c,B]$. The operator $\partial_v^A$ is skew-adjoint. It commutes with $d,J$ by $P=0$, the product geometry and vanishing of the Riemannian curvature in a parallel direction. We have $J=J^*$ by Lemma~\ref{orth}'s gradient calculation and $Jd=0$ by equivariance at $G=0$.

\begin{lemma}\label{linlemma}
The restriction of $P_1$ to the Coulomb slice $\ker\cD^*$ is Fredholm of index zero. Its kernel and cokernel have the same smooth representatives
\[
 \mathcal K=\{z:\partial_v^A z=0,\ Jz=0,\ d^*z=0\},
\]
with $c=0$ for the kernel.
\end{lemma}
\begin{proof}
First, $\cD^*\cD$ is elliptic on zero-forms, with symbol $|\xi|^2$ at a covector $\xi$. Its kernel is the infinitesimal stabilizer and vanishes. The inverse and the analytic inverse function theorem give a local gauge slice. For the square system $(P_1,-\cD^*)$ the operator is $\partial_v^A$ minus the symmetric block with rows $(J,d)$ and $(d^*,0)$. At a horizontal covector $\eta$, suppressing the Fourier factor $i$, the block symbol sends $(\alpha,\beta,c)$ to
\[
 (-\iota_{\eta^\sharp}\beta+\eta c,\ 2(\eta\wedge\alpha)^+,\ -\iota_{\eta^\sharp}\alpha).
\]
Its square is $-|\eta|^2$ by decomposing along $\eta$ and its orthogonal complement. Adding the real vertical symbol therefore gives an invertible symbol away from zero. Ellipticity on the closed manifold gives Fredholmness and smooth kernel and adjoint kernel.

Expanding the norms in~\eqref{lin} gives
\begin{align*}
 \|P_1(z,c)\|^2+\|\cD^*(z,c)\|^2
 &=\|\partial_v^A z\|^2+\|Jz\|^2+\|dc\|^2+\|d^*z\|^2+\|\partial_v^A c\|^2,\\
 \|P_1^*Z\|^2&=\|\partial_v^A Z\|^2+\|JZ\|^2+\|d^*Z\|^2 .
\end{align*}
The mixed terms cancel by the commutations above, $Jd=0$ and skew-adjointness of $\partial_v^A$. Thus $c$ belongs to the infinitesimal stabilizer and is zero. The range of $P_1$ equals its range on the slice since $P_1\cD=0$ and $\cD^*\cD$ is invertible. A functional annihilating this range solves $P_1^*Z=0$ distributionally, hence is smooth by ellipticity of the adjoint square system on $(Z,0)$. The two identities prove the assertion.
\end{proof}
In an affine slice at a smooth zero, the displacement solves a first-order elliptic system with a derivative-free quadratic right-hand side. Since $H^j$ is an algebra for $j\ge m$, elliptic regularity raises the order from $j$ to $j+1$ at each step. Thus the nearby Sobolev solutions are smooth. The same argument applies to the curve slice below.

At a zero-charge point, take $W=w$ and identify the adjoint bundle with the pullback from $\Sigma$ using the central identifications. Let $D_\C=d_{A+i b}$ on $M$ with Hermitian adjoint $D_\C^\dagger$. Write $h=\iota_w\beta$ and $\zeta=\alpha+i h$. A horizontal variation with $\partial_v^A z=0$ has $D_\C\zeta=X+iY$ horizontal. For such variations the equations $Jz=0$, $d^*z=0$ are equivalent to
\begin{equation}\label{dual}
 X^+=0,\qquad Y^-=0,\qquad D_\C^\dagger\zeta=0 .
\end{equation}
Indeed the second row of $J$ is $2X^+$ by~\eqref{alg}. The restriction of the first row to $D$ is $-2\iota_w Y^-$, by the formula preceding~\eqref{Z}. In an orthonormal frame of $H$,
\[
 D_\C^\dagger\zeta
 = d_A^*\alpha-\sum_j[b_j,h_j]
   +i\left(d_A^*h+\sum_j[b_j,\alpha_j]\right).
\]
The real part is $d^*z$ with the weight $1/2$ on self-dual forms. The imaginary part is the negative of the $w$ component of the first row of $J$.

Since $D_\C^2=0$ on the adjoint bundle, Stokes' theorem and~\eqref{dual} give
\[
 0=\operatorname{Re}\int_M\nu\wedge\dd\tr(\zeta\wedge D_\C\zeta)
   =\int_M(|X|^2+|Y|^2)\vol_M .
\]
Thus $\zeta$ is harmonic for the flat differential. Conversely, the associated Laplacian $D_\C D_\C^\dagger+D_\C^\dagger D_\C$ is the sum of the flat torus Laplacian and the twisted curve Laplacian. This follows by the product rule, with the mixed terms cancelling because the two exterior differentials anticommute with the adjoints in the other factor. The metric on the adjoint bundle comes from $\Sigma$. Harmonic forms therefore have constant torus coefficients. A torus one-form component would require a parallel adjoint zero-form on the curve, excluded by irreducibility of complex holonomy. Every harmonic one-form thus comes from $\Sigma$ and determines an allowed $(\alpha,h)$ by real and imaginary parts in the unitary real form. Reconstructing $\beta$ by~\eqref{alg} gives the inverse of $z\mapsto\zeta$.

Elliptic Hodge decomposition identifies $\mathcal K$ with $V$. The weighted real pairing identifies the cokernel with $V^\vee$. By trace duality $H^2_{\rm dR}(\Sigma,\ad\cA)$ also vanishes. The Euler characteristic gives
\[
 \dim_\R V=(4g-4)(r^2-1)
\]
whenever an irreducible pair exists. No inverse for differentiation along a possibly dense line has been used.

\subsection{Real analytic germs of the character stack}\label{local}\label{global}

Here we compare finite real analytic germs, retaining the equations and the stabilizer. For a finite-dimensional section $f:U\to O$ in a trivialization over a smooth germ $U$, its Koszul algebra is $\mathcal O_U\otimes\bigwedge^\bullet O^\vee$ with $O^\vee$ in degree $-1$ and differential $\ell\mapsto\ell(f)$. A different analytic trivialization gives an isomorphic algebra. For a Fredholm equation we first solve the invertible part in a local slice and use the remaining finite section. The comparison below is for these models. In particular no infinite-dimensional exterior algebra is required.

On the curve, impose the affine Coulomb condition at the reference pair. On all variations $\alpha+i h$, the derivative of the flatness, moment and gauge equations, in the order encoded by their real and imaginary components, is
\[
 (D_\Sigma,D_\Sigma^\dagger):
 \Omega^1(\Sigma,\ad\cA)\longrightarrow
 \Omega^2(\Sigma,\ad\cA)\oplus\Omega^0(\Sigma,\ad\cA),
 \qquad D_\Sigma=d_{a+i b}.
\]
This follows from the adjoint formula in Section~\ref{modes}, with the real part of the second entry the fixed gauge row. It is surjective since the degree zero and two groups vanish. Its kernel is $V$ by Hodge decomposition. Use the analytic implicit function theorem to obtain a smooth real analytic germ $U$ of curve solutions in the slice, with tangent space $V$. The central group acts trivially.

Pull this family back to $M$ with the chosen labels and reconstruct $B$. It lies in the five-dimensional affine Coulomb slice because the curve gauge row equals the pullback gauge row on these variations. Its derivative is an isomorphism onto the entire kernel by Section~\ref{modes}. To see what this implies for equations, split the slice as $\mathcal K\oplus R$ and the target as $\im P_1\oplus O$, where $R$ is a closed complement and $O$ the smooth cokernel representatives. The projection to $\mathcal K$ together with the $\im P_1$ part of $S_v$ gives analytic coordinates $(u,y)$ by the inverse function theorem. In these coordinates the section is $(y,f(u,y))$. Projection of the pulled-back family to $u$ has invertible derivative, so its image contains a neighborhood of zero. Since this family solves the equation, $f(u,0)=0$ throughout that neighborhood. The identity
\[
 f(u,y)=\left(\int_0^1 \partial_y f(u,ly)\,\dd l\right)y
\]
even removes this term by an invertible triangular change of target. The residual model over $U$ has obstruction space $O$ and zero section.

For clarity, the local gauge description keeps the stabilizer. If two sequences of fields approaching the same smooth reference point are related by gauge transformations $g_n$, the connection equation gives $\dd g_n=g_n A'_n-A_n g_n$ in local frames. Unitarity bounds $g_n$ uniformly. Sobolev multiplication and this equation bound $g_n$ successively in $H^j$ up to $j=m+1$. Compactness in $H^m$ and the equation again give convergence of a subsequence in $H^{m+1}$ to a stabilizer element. After division by this element the slice inverse function theorem applies. Thus the only residual arrows in the local slice are the central ones. The same argument applies on the curve.

Use the Betti convention $\operatorname{Loc}_G(Y)=\operatorname{Map}(Y,BG)$ for the derived stack of local systems, as in~\cite[Corollary~2.6(4)]{PTVV}, with $G=\SL_r(\C)$ in this subsection. Complex coordinates and complex equations are both written in real and imaginary parts for the real analytic comparison.

At the irreducible holonomy $\rho_\Sigma$ of $a+i b$, the surface stack is locally a smooth analytic germ times $B\mu_r$, where $B\mu_r$ denotes the groupoid with one object and automorphism group $\mu_r$. Indeed, use the cell presentation of the genus $g$ surface with one vertex, $2g$ edges and one two-cell. Its mapping stack is given by imposing the product-of-commutators relation as a derived fibre in $G^{2g}$ and dividing by conjugation. The derivative of the relation is the last cellular differential with adjoint coefficients. This follows by differentiating each letter in the attaching word and transporting it by the preceding letters. Its cokernel is $H^2(\Sigma,\ad\rho_\Sigma)=0$. The relation is therefore a submersion at the point and leaves no derived equations. Conjugation modulo the centre has a local slice. Indeed, if two convergent sequences of irreducible tuples with irreducible limits are conjugate, normalize the conjugating matrices to norm one and pass to a subsequence. The limiting intertwiner is nonzero and hence invertible. This gives local properness for projective conjugation, and its stabilizer is trivial. The quotient slice has tangent $H^1(\Sigma,\ad\rho_\Sigma)$.

The holonomy map from $U$ is real analytic by parameter dependence of parallel transport. Along a generator $\gamma$ let $P(t)$ be parallel transport, so $P(0)=1$, $P'=-\cA(\dot\gamma)P$ and $H_\gamma=P(1)$. We compose paths in operator order, traversing the right factor first. Varying the transport equation in a parallel frame gives
\[
 H_\gamma^{-1}\dot H_\gamma
   =-\int_0^1 P(t)^{-1}\dot{\cA}(\dot\gamma(t))P(t)\,\dd t.
\]
Modulo infinitesimal conjugation this is the twisted de Rham isomorphism with the indicated sign. Thus the inverse function theorem identifies the two real analytic base germs at the given harmonic pair.

Mapping out of $\T_x\times\Sigma$ amounts to taking the derived loop stack of the surface stack, since a map from a product is a map to the mapping stack. At the specified central holonomy along $x$, the factor for $B\mu_r$ is again $B\mu_r$, since $\mu_r$ is finite and abelian. For the base $U$ the derived loop is the derived self-intersection of the diagonal in $U\times U$. Resolve the diagonal by the regular coordinate differences and restrict back to the diagonal. All differences become zero. The result is the Koszul algebra with degree $-1$ generators $T^*U$ and zero differential. Trivializing $TU$ over the germ and using the identification of $O$ with $V$ by harmonic representatives gives the same algebra as on the gauge side. The two unused labels in $\mu_r^2$ correspond to $t,y$. This proves the local comparison of Koszul germs.

\paragraph{Gluing the comparison.}
Local normal forms alone do not provide compatible maps on overlaps. We give such maps here. We use a ringed-stack convention throughout this comparison. On the gauge side use the real analytic slice groupoid with its sheaf of Koszul algebras of germs along the zeros. On the Betti side use ordinary real analytic coordinates for smooth charts and the derived self-intersection computed by the Koszul resolution of a regular embedding. Equivalence in this statement means equivalence of the underlying analytic stacks and a zigzag of multiplicative quasi-isomorphisms of these sheaves. All exterior generators have degree $-1$.

Let $\mathcal X$ be the irreducible surface character stack in real analytic coordinates and $X$ its coarse manifold. The map $\pi_X:\mathcal X\to X$ is a $\mu_r$-gerbe, locally $U\times B\mu_r\to U$, with the scalar identification independent of frames. The submersion and slice argument above gives these charts. We write $T^*\mathcal X$ for $\pi_X^*T^*X$.

\begin{lemma}\label{coarse}
Holonomy identifies the ordinary real analytic stack of irreducible harmonic flat pairs on $\Sigma$ with $\mathcal X$. With the three labels fixed, the same holds for the zero-charge gauge stack.
\end{lemma}
\begin{proof}
Irreducibility of a flat $\SL_r(\C)$ connection is precisely stability in the sense of Corlette~\cite[Definition~3.1 and Theorem~3.3]{Corlette}. His theorem on the closed curve gives a unique determinant-one harmonic metric. In the decomposition $a+i b$ the metric equation is $d_a^*b=0$. The pair is irreducible because its unitary stabilizer commutes with the irreducible complex holonomy. Every determinant-preserving flat isomorphism preserves the harmonic metrics by uniqueness. This gives essential surjectivity and full faithfulness on points.

Choosing determinant-one frames at a base point defines holonomy locally on families. Changing a frame gives the corresponding conjugation arrow, and scalars map to the same scalars. The local analytic isomorphisms above thus give a stack equivalence. In the other direction the construction from curve pairs to five-dimensional fields uses pullback, fixed central identifications and~\eqref{alg}. It is analytic in slices and induces the local isomorphism already proved. Theorem~\ref{mainzero}'s groupoid calculation gives the assertion globally.
\end{proof}

\paragraph{The gauge complex.}
Write $i:\mathcal X\to\mathcal B$ for the zero locus with fixed labels in the irreducible configuration quotient near this locus. On a slice, with equation bundle $\mathcal F$ of Sobolev order $m-1$, let $\mathsf{Koz}^{-q}$ consist of analytic sections of the bundle of continuous alternating $q$-linear forms on $\mathcal F$, for $q\ge0$. Use exterior product and contraction $\iota_{S_v}$ as differential. Changes of slice use the analytic gauge transformations, which conjugate the equation fibres linearly and carry the section to itself. These sheaves descend. We take the inverse image $i^{-1}\mathsf{Koz}$ of germs, before taking cohomology. Tensoring the terms with the functions on the zero locus first would lose the differential.

Along $\mathcal X$ let $\mathsf{Ob}$ denote the bundle of harmonic cokernel representatives of Lemma~\ref{linlemma}. It is real analytic. Indeed, the horizontal projection
\[
 \id-\cD(\cD^*\cD)^{-1}\cD^*
\]
takes the derivative of a local solution chart to the horizontal tangent representatives. In Sobolev orders $m+1,m,m-1$ its dependence on the solution is analytic by invertibility of the gauge Laplacian. At a zero the resulting horizontal component with $c=0$ is also the harmonic cokernel representative. This identifies $\mathsf{Ob}$ analytically and equivariantly with $T\mathcal X$. In particular the weighted $L^2$ metric on these representatives gives a real analytic Riemannian metric on $X$.

Restrict the coefficients to solutions and evaluate the multilinear forms only on $\mathsf{Ob}$. This defines a global multiplicative chain map
\begin{equation}\label{restrict}
 i^{-1}\mathsf{Koz}\longrightarrow
 \left(\bigwedge\nolimits^\bullet(\mathsf{Ob})^\vee,0\right)
 \simeq\left(\bigwedge\nolimits^\bullet T^*\mathcal X,0\right).
\end{equation}
The differential maps to zero since $S_v$ vanishes there. Unlike a chosen normal coordinate system, the restriction map respects every gauge arrow.

\begin{lemma}\label{contraction}
The map~\eqref{restrict} is a quasi-isomorphism.
\end{lemma}
\begin{proof}
Work locally with the straightened section $(y,0)$ constructed above in a target $R_1\oplus O$, where $R_1=\im P_1$ is a Banach space and $O$ is finite dimensional. The Koszul differential contracts the $R_1$ slots by the vector $y$. Decompose alternating forms by the number $p$ of $R_1$ slots, placing those slots first. On a summand $\omega$ use
\[
 (H\omega)(u,y)=\int_0^1 t^p(d_y\omega)(u,ty)\,\dd t ,
\]
where $d_y$ is the exterior derivative in the $R_1$ variables. It raises $p$ by one and the $O$ slots are coefficients. This is analytic as a germ by termwise integration on smaller balls of convergence. Cartan's formula for the radial vector field, or differentiation of $t^p\omega(u,ty)$, gives
\[
 \iota_y H+H\iota_y=\id-\operatorname{pr}_{p=0,\,y=0}.
\]
Here the projection is extended back constantly in $y$. Thus restriction to the fixed $O$ computes cohomology. Along the zero locus the image of the actual harmonic complement under the analytic change of target is complementary to $R_1$, so it projects isomorphically to $O$. On representatives with only $O$ slots, restriction to that complement gives precisely this induced isomorphism. The local homotopies need not agree on overlaps since~\eqref{restrict} does.
\end{proof}

\paragraph{The Betti complex.}
Write $\mathcal L$ for derived loops. The open part of the derived character stack of $\T_x\times\Sigma$ in question is $\mathcal L\mathcal X$. Indeed an irreducible representation of the product group has central circle generator by Schur's lemma, and its restriction to the surface is then irreducible. Conversely all such choices work. For each scalar $h_x$ consider the open and closed branch with this central value. Evaluation and projection give
\begin{equation}\label{gerbe}
 (\mathcal L\mathcal X)_{h_x}\longrightarrow
 \mathcal X\times_X\mathcal L X .
\end{equation}
The map is an equivalence locally over $X$, since for a finite abelian group $(\mathcal L B\mu_r)_{h_x}=B\mu_r$ without additional infinitesimal directions. The label is preserved on overlaps by the scalar band. Descent proves the assertion without assuming the gerbe globally trivial.

In the real analytic category the metric on $X$ identifies a germ of the zero section of $TX$ with a germ of the diagonal in $X\times X$ by $(x,\xi)\mapsto(x,\exp_x\xi)$. The derivative is invertible along the zero section and variable neighborhood sizes suffice. Resolve the zero section by the Koszul algebra of the tautological vector on $TX$ and pull back to the zero section. The differential vanishes and the algebra is $\bigwedge^\bullet T^*X$ with the grading above. Pulling this description back along~\eqref{gerbe} and using~\eqref{restrict} completes the global comparison of the two sheaves of Koszul algebras. There are two further discrete labels along $t,y$. This comparison uses real analytic diagonal germs. This sheaf calculation alone does not compare families over derived tests. Sections~\ref{tests} and~\ref{betti} supply that comparison by a separate construction.

\subsection{Angular obstructions and translation slices}\label{red}\label{crit}\label{clean}

For the partial reduction we allow $L$ to be any fixed linear subspace of $v^\perp\cap\R^3$. At rational slope the whole plane identifies by orthogonal projection with $\operatorname{Lie}(T)$, the choice in Theorem~\ref{mainhol}. The original one-parameter problem singles out $L=\R w$. Allowing the unit vector to vary in the full three-torus gives the entire two-plane.

Fix $K=\lambda v$ with $\lambda>0$. Denote the equation fibre by $\mathcal F$ and identify $L^*$ with $L$ by the Euclidean metric. Define
\[
 \sigma(Y)(W)=\pp{Y}{Z_W},\qquad
 \tau:L\longrightarrow\mathcal F,\quad U\longmapsto\tau_U.
\]

\begin{prop}[Reduction of the target]\label{targetsplit}
The maps $\sigma$ form a gauge-invariant family of surjections to $L^*$. On the entire configuration space one has
\begin{equation}\label{split}
 \sigma(S_v)=0,\qquad
 \sigma(\tau_U)(W)=4\pi^2\lambda\, U\cdot W\quad(U,W\in L).
\end{equation}
The section with target $\ker\sigma$ has the same zeros. At each irreducible zero it retains the kernel in a gauge slice and removes exactly $\dim L$ dimensions from the cokernel. Its real Fredholm index is $\dim L$. The removed classes are the derivatives with respect to the distinguished direction. Locally the problem with direction varying on the unit sphere of $\R v\oplus L$ is the fixed-direction reduced problem with an invertible finite-dimensional block.
\end{prop}

\begin{proof}
The fields entering $Z_W$ in Section~\ref{identities} have at most one derivative. These are analytic bundle maps in the Sobolev orders of Section~\ref{fred}. Gauge conjugation preserves the trace pairing, so the maps respect the gauge action. Equations~\eqref{unified} and~\eqref{offs} prove~\eqref{split} for every field. In particular
\begin{equation}\label{projection}
 \mathcal F=\ker\sigma\oplus\tau(L),\qquad
 \Pi=\id-(4\pi^2\lambda)^{-1}\tau\sigma
\end{equation}
gives the projection to the first summand. This splitting is orthogonal at solutions since there $Z_W=\tau_W$.

Regard $S_v$ as a section of $\ker\sigma$. Equation~\eqref{projection} shows that in the split target the original equation reads $(S_v,0)$. In particular the ordinary equation ideal is unchanged. Equivalently the equation $S_v-\tau_U=0$ with auxiliary variable $U\in L$ reads $(S_v,-U)=0$ in the splitting with second coordinate in $L$. At a zero, differentiating $\sigma(S_v)=0$ gives $\sigma P_1=0$ since the term differentiating $\sigma$ is multiplied by $S_v$. Thus the reduced derivative has the old kernel and its cokernel is the old cokernel modulo the image of $\tau(L)$. This proves the index statement by Lemma~\ref{linlemma}.

For $W\in L$, vary the unit vector at velocity $W$, transporting the horizontal frame at velocity $e\mapsto-(W\cdot e)v$ and carrying the coefficients of $B$ in that frame. This infinitesimal rotation is parallel. All frame derivatives in $G$ involve $\iota_v F_A$ or $\nabla_{A,v}B$, which vanish at a solution. The derivative of $P$ is $\tau_W$ in the transported frame. Hence the direction derivative represents the stated cokernel class. Changing the field identification changes the derivative by a term in $\im P_1$. Formula~\eqref{split} proves independence of these classes.

For the nonlinear statement put $v(u)=(v+u)/|v+u|$ for $u$ near zero in $L$. Choose parallel rotations $R_u$ of $\R v\oplus L$ depending analytically on $u$, with $R_0=\id$ and $R_u v=v(u)$. Extend them by the identity on the orthogonal complement. These rotations identify field fibres and require no rotation of the period lattice. Use the moving plane $R_u L$ to define $\sigma_u,\tau_u$. By~\eqref{unified} the scalar in the splitting is now $4\pi^2 K\cdot v(u)>0$. Use the moving projection onto $\ker\sigma_u$ for the first target component and $\sigma_u$ for the second. By~\eqref{offs} the latter component evaluated on $R_u W$ is
\[
 h(u)(W)=-4\pi^2 K\cdot R_u W .
\]
It is independent of all field variables. Differentiating $v(u)\cdot R_u W=0$ gives $\dd h_0(\delta u)(W)=4\pi^2\lambda\,\delta u\cdot W$. Thus $h$ is a local analytic coordinate. Trivialize the first target summand locally using its analytic projection, and write the section as $(f(z',h),h)$ with $z'$ denoting the remaining slice coordinates. Subtracting $\int_0^1(\partial_h f)(z',lh)\,\dd l$ times the second row from the first gives $(f(z',0),h)$, as claimed.
\end{proof}

\paragraph{Removing the translation directions.}
At a solution, $\tau_W$ is also an infinitesimal translation of the fields, with zero $v$ component for the connection variation. In particular it solves the linearized equations. Its orthogonality to gauge directions follows from $Z_W=\tau_W$ and~\eqref{offs} by differentiating at the zero, which puts it in $\ker P_1^*$, and then using Lemma~\ref{linlemma}. For an orthonormal basis $(W_j)$ of $L$, impose the additional scalar slice equations
\[
 \pp{z}{\tau_{W_j}}=0
\]
on the horizontal displacement $z$ from this zero, keeping the test vectors fixed at the zero. Their derivative on the translation modes is $4\pi^2\lambda$ times the identity. Restricting the reduced equation to this subspace removes exactly $\dim L$ kernel dimensions without changing the image. This gives a local Fredholm problem of index zero. It cuts the translation directions locally and does not assert a global free quotient.

\paragraph{Translation slices.}
Assume $K=k(p,q,0)$ with $k>0$ and the direction in Theorem~\ref{mainangle}. In Sections~\ref{crit}--\ref{boundary} take the entire plane $L=\operatorname{span}(w,\pa_x)$. Use the translation torus $T=\T^3/S^1_v$ on the quotient $Z$, where $S^1_v$ is the primitive orbit subgroup. Its Lie algebra is identified with $L$ by orthogonal projection. Using the two coordinate flows of $w,\pa_x$ with their periods on $M$ instead would introduce an extra kernel of order $N$.

Fix an irreducible solution and the orbit label, and trivialize the adjoint bundle along the orbit by Proposition~\ref{quot}. The action of the orbit circle on adjoint fields is periodic even for a nontrivial label. Let $T_0=\tau_0(L)\subset\mathcal K$ denote the translation space at this solution, where the subscript on $\tau_0$ indicates evaluation at the reference field. We identify horizontal variations and equation fibres by their two components.

\begin{prop}\label{potential}
The reduced equation in the Coulomb and translation slices admits a finite-dimensional model $\nabla f=0$ for a real analytic function on a neighborhood of zero in
\[
 V_0=\mathcal K\cap T_0^\perp .
\]
The function can be taken to be the restriction of the negative functional $-\mathcal E$ of Section~\ref{identities} to an analytic graph of invariant fields. The construction is equivariant for the finite group of lifts of quotient translations preserving the descended pair.
\end{prop}
\begin{proof}
Use the orthogonal projection onto $T_0^\perp$ to trivialize $\ker\sigma$ near the reference field. This is an isomorphism there by~\eqref{projection} and is equivariant under the orbit circle. Decompose domain and target into their averages and the kernels of averaging. At the reference point the derivative respects this splitting. By Lemma~\ref{linlemma} its kernel and cokernel consist of invariant modes, also after removal of the two translation rows and columns. Consequently the derivative on the zero-average complement is an isomorphism. By the implicit function theorem those variables can be solved uniquely. Their solution is identically zero, since an invariant input has invariant output. This argument works with bounded averaging and does not differentiate translations on a fixed Sobolev space.

In the invariant block write $z$ for a horizontal displacement and $c$ for the vertical component. The slice conditions become $z\in H_0=\ker d_0^*\cap T_0^\perp$, where $d_0$ is the reference horizontal gauge derivative on the quotient. Write $d_z$ for the derivative at the displaced horizontal field. Include the reference field in the notation $G(z)$. Equation~\eqref{hw} now reads $-G(z)-d_zc$. To isolate $c$, use the following coordinates on the moving target for invariant inputs, with $R$ a target vector.
\[
 R\longmapsto
 \left(\operatorname{pr}_{H_0}R,\ (d_z^*d_z)^{-1}d_z^*R\right)
 \in H_0^{m-1}\oplus H^m(Z,\ad E_Z),
\]
where the superscript on $H_0$ means its Sobolev order and $\ad E_Z$ denotes the skew trace-free coefficients. At the reference point $T_0^\perp=H_0\oplus\im d_0$ and $d_0^*d_0$ is invertible by quotient irreducibility. The inverse here acts from order $m-2$ to $m$. The map remains invertible locally by openness and the preceding trivialization. Gauge invariance gives $d_z^*G(z)=0$. The second coordinate is therefore $-c$ and one triangular change removes the term $-\operatorname{pr}_{H_0}d_z c$ from the first.

The remaining equation is the weighted $L^2$ gradient of $-\mathcal E$ on the affine $H_0$ slice, with the constant orbit-length factor retained in both pairing and functional. Its linearization is symmetric with kernel $V_0$ and cokernel represented by $V_0$. In the $L^2$ orthogonal complement solve the image equation by the implicit function theorem to obtain a graph $z=u+r(u)$ over $V_0$. The derivative of $r$ has image perpendicular to the remaining gradient. The chain rule therefore identifies the residual equation exactly with the gradient of
\[
 f(u)=-\mathcal E\big|_{z=u+r(u),\,c=0}.
\]
Translations with connection-preserving lifts fixing the reference pair preserve all the splittings. The graph is equivariant by uniqueness.
\end{proof}

Let $F_T\subset T$ be the stabilizer of the gauge class of the descended pair. It is closed by the gauge compactness argument in Section~\ref{local}, applied after locally lifting translations by a smooth reference connection. Translating a fixed smooth solution and returning to the Coulomb slice gives a smooth map of the translation parameter. Its derivative is $\tau_0$ by the horizontality established above. The Gram matrix is $4\pi^2\lambda I_2$ in an orthonormal basis of $L$. Thus the identity is isolated in $F_T$, which is finite by compactness. For determinant-preserving lifts on $Z$ the stabilizer $\Gamma$ fits in
\[
 1\longrightarrow\mu_r\longrightarrow\Gamma\longrightarrow F_T\longrightarrow1 .
\]
These are lifts of translations on $Z$, with the orbit label kept fixed.

The two linear phase conditions above give a local slice on ordinary solutions. To justify dependence on the translation parameter, first perform finite-dimensional reduction without imposing the phase conditions. Representatives in its finite parameter space take values analytically in order $m+1$ after shrinking. Indeed the image equation has the same elliptic inverse one order higher, with the same finite-dimensional smooth complement, so uniqueness identifies the two implicit graphs. Translation from order $m+1$ to $m$ is continuously differentiable in the parameter. After returning to the gauge slice, the phase equations have invertible derivative in the two translation parameters. The implicit function theorem gives the unique small translation into the phase slice. Any other sequence of returning translations has a subsequence tending to an element of $F_T$. Composing by a fixed lift reduces to the small case. Thus the local ordinary quotient with lifts is represented by the critical locus of $f$ modulo $\Gamma$.

If the critical point is isolated, the chosen finite gradient model has local weight
\begin{equation}\label{degree}
 \frac{\deg_0(\nabla f)}{|\Gamma|}
 =\frac{1}{r\,|F_T|}\sum_{\nabla f(u)=b}
             \operatorname{sign}\det\operatorname{Hess}_u f
\end{equation}
for a sufficiently small regular value $b$ and a fixed small isolating ball. This is the regular-value formula for the Brouwer degree, using the same orientation on the two copies of $V_0$. Rigidifying the scalar centre removes the factor $r$. Formula~\eqref{degree} is a statement in the chosen finite gradient chart. In particular the existence results for ASD connections do not imply that the corresponding critical points are isolated.

Call a translation-invariant smooth locus \emph{clean} here if it is open in the ordinary irreducible solution moduli and its tangent spaces are exactly the slice kernels in Lemma~\ref{linlemma}. Fix the orbit label and denote such a locus, with scalar automorphisms suppressed, by $C_0$. Write $\mathcal Q=[C_0/T]$ for its orbifold quotient, retaining finite translation stabilizers. The finite-parameter regularity argument above, repeated at each order, gives smoothness of the action on this locus.

At each point the harmonic representatives identify the original cokernel with the tangent space of $C_0$. These form smooth bundles by the horizontal projection of Section~\ref{global} applied to tangent vectors. The splitting~\eqref{split} removes exactly the translation subbundle from the obstruction bundle. Imposing the phase conditions does not change its fibre. The identifications commute with translations and gauge arrows. Consequently the reduced obstruction bundle on $\mathcal Q$ satisfies
\begin{equation}\label{cleanEuler}
 \operatorname{Ob}_{\rm red}\simeq T\mathcal Q,\qquad
 e(\operatorname{Ob}_{\rm red})=e(T\mathcal Q).
\end{equation}
Here $e$ is the ordinary orbifold Euler class, with orientation coefficients if necessary. In a clean chart the remaining finite section vanishes identically by the inverse function argument of Section~\ref{local}. The excess bundle for that zero section is precisely the reduced cokernel. The constant zero-section model gives the Euler contribution by pullback of its Thom class. On a compact isolated clean component without boundary, using~\eqref{cleanEuler} for relative orientation, the resulting degree is $\int_{\mathcal Q}e(T\mathcal Q)$ with the usual reciprocal stabilizer weights. Keeping the central gerbe divides it by $r$. This calculation gives a class on each clean locus. No compactness of the whole locus is assumed.

\subsection{The flat torus and the noncompact locus}\label{flatcase}\label{boundary}

Suppose now that $\Sigma$ is a flat elliptic curve. The computations of Section~\ref{identities} apply to all parallel torus vectors in $\R^5$ with $K$ extended by the two additional Chern pairings. Its two new entries vanish on solutions as shown in Section~\ref{rational}. Choose a parallel orthonormal basis $W_1,\ldots,W_4$ of $H$. Summing~\eqref{charge} over the four vectors gives
\[
 2\|F_H\|^2+\tfrac12\|\nabla_{A,H}B\|^2
 =16\pi^2 K\cdot v
 =2\left(\|F_H^-\|^2-\|F_H^+\|^2\right),
\]
where individual form norms are unweighted. The last equality is the Chern--Weil identity on $H$ with coefficient metric $-\tr$. It follows that
\begin{equation}\label{flatvan}
 4\|F_H^+\|^2+\tfrac12\|\nabla_{A,H}B\|^2=0.
\end{equation}
Together with $P=G=0$ this says $B$ is parallel and $Q(B)=0$. In a parallel self-dual frame its three coefficient sections commute by~\eqref{alg}. Each generates a stabilizer of the pair. At an irreducible point all three vanish. Thus all irreducible positive-charge solutions are exactly the central twists of the ASD pullbacks in Proposition~\ref{quot}. The flat quotient $Z$ has no ASD bundle with $c_1=0$ and $k=1$ by Braam and van Baal~\cite[Corollary~1.4, p.~270]{BB}. Section~\ref{unit} treats all positive genera.

\paragraph{Smoothness and a vanishing Euler class.}
At an irreducible ASD connection $a$ on $Z$, a self-dual adjoint form $\beta$ with $d_a^*\beta=0$ is parallel. For completeness choose orthogonal parallel self-dual forms $\omega_j$ of squared norm two and write $\beta=\sum_j b_j\omega_j$. Then $d_a^*\beta=-\sum_j I_j d_a b_j$ in the convention of Section~\ref{raising}. Cross terms in its squared norm integrate to zero since for $j\ne l$, $I_j^* I_l$ is up to sign another $I_i$, and $d_a^*I_i d_a b_l$ contracts $[F_a,b_l]$ with $\omega_i$. Thus $\|d_a^*\beta\|^2=\sum_j\|d_a b_j\|^2$. Irreducibility forces $\beta=0$.

The ASD operator $d_a^+$ is therefore surjective in the Coulomb slice. The ASD moduli are smooth, and the linearization of~\eqref{VW} at $(a,0)$ has exactly their tangent space, since its two rows are $d_a^*\beta$ and $d_a^+\alpha$ up to a nonzero factor. By Lemma~\ref{linlemma} these are also all the five-dimensional deformation modes. For the complex bundle $V$ of $a$, stability and trivial canonical line give $h^0(\operatorname{End}_0 V)=h^2(\operatorname{End}_0 V)=0$. Riemann--Roch on the abelian surface gives $\chi(\operatorname{End}_0 V)=-2rk$, so the real dimension is $4rk$ by the K\"ahler identification of Section~\ref{raising}. This locus is clean, and the quotient by the two translations of Section~\ref{crit} has dimension $4rk-2$.

Two independent translations along the elliptic curve $\Sigma$ remain. Their tangent representatives are orthogonal to the removed translations, and their Gram matrix is $4\pi^2\lambda I_2$ by~\eqref{unified}. They commute with the translation action and give a trivial real plane in $T\mathcal Q$. Hence
\[
 e(\operatorname{Ob}_{\rm red})=0
\]
for the two-direction reduction on this smooth locus. This is an ordinary Euler-class statement. A reduction by \emph{all four} directions removes this plane as well and has a different obstruction bundle.

\paragraph{A check on stabilizer weights.}
If a translation of order $n$ on $Z$ fixes an irreducible ASD class, choose a unitary lift preserving the connection. Its $n$th power is scalar. Multiplication by a constant phase gives a unitary lift of order $n$ and the bundle descends to the quotient flat torus. The determinant downstairs is flat, hence has zero first Chern class since the torus has torsion-free cohomology. The quotient ASD connection has second Chern number $k/n$. Thus $n$ divides $k$ and $k/n\ne1$ by~\cite[Corollary~1.4]{BB}. In particular the translation stabilizer for prime $k$ is trivial. For $r=2$, $k=2$ the two-direction quotient has real dimension $14$, with only the scalar stabilizer before rigidification.

\paragraph{Degeneration to the reducible locus.}
We return to an arbitrary closed curve $\Sigma$. The obstruction to a global degree already appears among nonsingular connections. We prove noncompactness at every $k\ge2$ even with one central label fixed. All limits used in the argument below are limits of holomorphic bundles, or of ASD connections when convergence in the smooth quotient is hypothesized.

\begin{lemma}\label{limit}
Suppose stable bundles $V_n$ with trivial determinant converge, as smooth Dolbeault operators on an identified bundle, to a semistable but nonstable bundle $V_*$ for the same product class. Their corresponding ASD classes have no subsequence converging in the smooth irreducible ASD moduli.
\end{lemma}
\begin{proof}
Otherwise choose gauges so the ASD representatives converge to one with stable holomorphic bundle $V_\infty$. Normalize holomorphic isomorphisms from $V_n$ to these representatives to $L^2$ norm one using fixed background metrics. The Dolbeault operators on the Hom bundles converge smoothly. Elliptic estimates for $\bar\partial^*\bar\partial$ and compactness give a nonzero holomorphic map $V_*\to V_\infty$. A lower-rank image has slope at least zero as a quotient of a semistable bundle, contradicting stability of the target. At full rank the determinant is a nonzero constant, so the map is an isomorphism. This contradicts nonstability of $V_*$.
\end{proof}

For $g=0,1$ and $r\ge3$, the final step of Lemma~\ref{raise} gives precisely such a sequence with limit $V_{r-1}\oplus\mathcal O$. In genus one the flat construction and the given metric have the same product class. Thus this argument does not require convergence of Hermitian--Yang--Mills metrics after changing the representative of that class.

It remains to treat $r=2$ in all genera and higher rank for $g\ge2$. Fix $F$ as in Lemma~\ref{curveext} in the latter case and take $F=M_0$ in rank two. Move $P_\epsilon,Q_\epsilon$ holomorphically in a small disk, distinct for $\epsilon\ne0$ and coincident at a point $R$ for $\epsilon=0$. Keep the $k$ distinct $C$ coordinates fixed, assigning the $\Sigma$ coordinates to the two moving points in two nonempty groups. Denote the resulting set by $\Xi_\epsilon$ and put $L_\epsilon=M_0(P_\epsilon+Q_\epsilon)$.

The residue construction in Lemma~\ref{ext} extends over the disk. Indeed the points remain disjoint on $Z$. The evaluation maps for $K_\Sigma(P_\epsilon+Q_\epsilon)$ have rank one throughout, also at zero since $h^0(K_\Sigma(2R))=g+1$ and $h^0(K_\Sigma(R))=g$. At zero all entries evaluate at the single point $R$, with no derivatives. The residue kernels are therefore vector bundles, and a vector with all entries nonzero at zero extends after shrinking. More explicitly, the relative Ext sequence for the disjoint point graphs has the same terms as in Lemma~\ref{ext}, with the two cohomology groups replaced by their direct images in degrees one and two. They are bundles by constant dimensions and base change, since $M_0L_\epsilon^{-1}$ has degree $-2$ on $\Sigma$. The point terms are lines by the local Koszul resolutions. Hence the chosen residues lift locally through the extension bundle. On the Stein disk the relative class gives an extension on the product by the local-to-global Ext sequence. Push out to $F$ as before.

At zero, multiplication by the defining section of $R$ gives a map $L_0'(-R)\to I_{\Xi_0}L_0'$ where $L_0'=M_0(2R)$. We arrange for this map to lift to the middle term. Its pullback extension class can be changed arbitrarily because
\[
 H^1(Z,F(L_0')^{-1})\longrightarrow
 H^1(Z,F(L_0')^{-1}(R))
\]
is surjective with kernel of dimension $s$. Indeed the two groups come from $\Sigma$ by K\"unneth since both coefficient bundles have negative slope and are stable. The point exact sequence on $\Sigma$ gives the assertion. After killing the pullback class, use the kernel to make the extension on one fixed fibre $\{c\}\times\Sigma$ avoiding the points nonsplit. Restriction of the free extension parameters to this fibre is an isomorphism. These parameters extend over the small disk by constant cohomology dimensions.

The central bundle is semistable. On general $C$ fibres it is an extension of trivial bundles. On a general $\Sigma$ fibre it is nonsplit by the chosen restriction and openness of nonvanishing of the extension class. A positive-degree subbundle would have to map isomorphically onto the degree-one quotient, since a nonzero intersection with $F$ has strictly negative degree. This would split the extension. The two fibre tests imply product semistability. The lifted degree-zero line $L_0'(-R)$ rules out stability.

In rank two the nearby bundles are stable by the divisor argument. In higher genus and rank take a sequence $\epsilon_n\to0$ and perturb the free curve extension parameters by amounts tending to zero so that the restriction at $c$ is stable. Lemma~\ref{curveext} gives a dense open choice on each such fibre. These bundles are stable on $Z$. The perturbations can be taken in a local family of bundles over the extension parameters, by adding the pulled-back curve extensions. Thus after smooth identifications the Dolbeault operators converge. Choose inverse determinant roots locally on the disk, which is possible since multiplication by $r$ on the Jacobian is a covering. Lemma~\ref{limit} applies.

Finally $B_Z=0$ is a closed condition under smooth gauge convergence. On $M$ a hypothetical irreducible limit would descend by Proposition~\ref{quot} after the same central twist. Descent is continuous here, for the orbit projection admits a smooth section by primitivity, and restricting the twisted connections to that section recovers the quotient representatives. The compact translation torus cannot restore compactness, since a convergent sequence of translated classes has a subsequence with convergent translation parameters. This proves noncompactness for $k\ge2$.

The degree in~\eqref{degree} and the Euler class in~\eqref{cleanEuler} have specified local or clean-locus meanings. The sequences above prevent a direct integration over the full irreducible locus. A global numerical invariant would require a prescription at reducible or singular limits, control of curvature concentration and of the extra field, and compatible orientations. Section~\ref{logboundary} gives a boundary rule for $g\le1$. We make no claim of priority.

\section{Derived families and the translation quotient}\label{families}

\subsection{Real analytic tests and equation witnesses}\label{tests}

The ringed stacks of Section~\ref{global} describe the structure along the zeros. To compare families, one must also compare the spaces of witnesses for the equations. We do this on the tests of~\cite[\S1.2, (1.6)--(1.7)]{Xing}. We recall the construction since the order of extension matters. All limits, fibres and colimits of spaces in the rest of the paper are homotopical.

A test $(D,A)$ has a topological space $D$ and a sheaf $A$ of commutative differential graded real algebras in nonpositive cohomological degrees. The symbol $A$ here denotes coefficients. At $a\in D$ there is a dg residue $A_a\to\R$ local in degree zero. Degree-zero sections have continuous residue values and admit substitution of real analytic functions on opens containing these values. Substitution is a ring homomorphism in the function, preserves coordinates and residues, and respects composition and restrictions. Strict maps are continuous maps with local pullbacks of dg sheaves preserving this data. Use open hyperdescent and localize at homeomorphisms inducing stalkwise quasi-isomorphisms. We refer to hypersheaves of spaces in this convention as stacks.

A bounded test has a lower degree bound $-n$. A finite chart is bounded with $A^0$ locally a quotient of analytic functions on a ball by finitely many equations and each negative term finitely presented over $A^0$. Restrict to the common zeros of the equations and degree-zero boundaries, keeping the specified ideals. Put $I=\ker(A\to H^0 A)$. Start on finite charts with $I^p=0$ for some $p$. We call these nilpotent charts. No splitting of $A\to H^0 A$ is assumed.

For a bounded cochain complex $N$ let
\[
 P^b_j(N)=(\Omega_{\rm pol}(\Delta^j)\otimes N)^b,\qquad
 Z^b_j(N)=\ker(\partial:P^b_j(N)\to P^{b+1}_j(N)).
\]
Here $\Omega_{\rm pol}$ consists of polynomial differential forms in barycentric coordinates $t_i$ with $\sum t_i=1$, $\sum\dd t_i=0$, and $\partial$ is the tensor differential with forms first. Use the usual simplicial pullbacks. We use this notation on sections and then take associated hypersheaves, denoting hypersheafification by $\#$. For coefficients in a real Banach space $B$, use analytic $B$-valued germs modulo the same extended ideal in degree zero and tensor with the given finite modules over $A^0$ in negative degrees. This convention is exact on finite modules by~\cite[Lemma~4.2]{Xing}. All the field spaces below have fixed Sobolev orders as in Section~\ref{fred}.

Let $s$ be an analytic equation in a local bundle chart. On nilpotent charts use closed total degree-zero fields $u$ and a degree $-1$ witness $\eta$ in the target at $u$, with
\begin{equation}\label{witness}
 \partial u=0,\qquad \partial\eta+s(u)=0 .
\end{equation}

In the Koszul convention of Section~\ref{local} the degree $-1$ generator for a constant linear functional $l$ evaluates on this chart as $-l(\eta)$. Indeed $\partial(-l(\eta))=l(s(u))$. The change from contraction by $s$ to contraction by $-s$ multiplies exterior degree $q$ by $(-1)^q$.
Take the indicated open condition on residues. Reduction modulo $I$ makes $u$ constant on the simplex. In particular $s(u)$ is evaluated by ordinary analytic substitution on a lift of this reduction and finite Taylor expansion in the difference. Changing the lift translates the Taylor polynomial and leaves the value unchanged, including for maps mixing ordinary and negative parameters. One can take the value at a vertex as a lift. The chain rule shows that every analytic target change $M(u)$ is closed and sends witnesses to $M(u)\eta$. Include all closed degree-zero gauge arrows, acting on witnesses by the target action. Take the diagonal nerve of these simplicial groupoids and hypersheafify. For $s=S_v$ this defines the initial values of $\mathbf{Sol}$, with the irreducible reduction and the charge understood. For $s$ in a gauge slice one keeps the residual arrows. Indeed the local gauge product map given by the slice theorem has an analytic inverse. Its identities hold after the same substitutions. Near a fixed irreducible orbit the residual group is $\mu_r$ by Section~\ref{local}, with the same discrete centre on nilpotent charts by the local inverse.

\paragraph{Extension.}
Write $F$ for any such prescription. On a finite chart take $\operatorname{holim}_p F(A/I^p)$ in hypersheaves. On bounded tests use the hypersheaf associated to
\begin{equation}\label{extend}
 U\longmapsto \operatorname*{hocolim}_{(U,A|_U)\to C} F(C)
\end{equation}
over strict maps to finite charts, including their open restrictions. Here $F(C)$ denotes the space of sections and a refinement $C'\to C$ acts by pullback. On unbounded tests take the limit in hypersheaves over the good truncations $\tau_{\ge -n}A$, quotienting the lowest retained degree by incoming boundaries. On a test take global sections last. Write $\mathbf Z^b(B)$ for the extension of $Z^b_\bullet(A\otimes B)^\#$ for finite-dimensional $B$ and $b\le0$. Write $\underline H$ for the locally constant sheaf of a finite set $H$.

\begin{lemma}\label{charttest}
Suppose that locally at each residual point a prescription on nilpotent charts is given by~\eqref{witness} for a finite-dimensional real analytic map $f:U\subset\R^a\to\R^b$, possibly modulo a finite group acting on the chart. Then its extension is a stack on the localized tests. A natural equivalence on nilpotent charts extends to an equivalence there. The extension preserves limits of diagrams of prescriptions indexed by finite simplicial sets. A block of the form $y=0$ in independent Banach variables, including its witness, can be removed before extension.
\end{lemma}

\begin{proof}
For the last assertion, the witness $\zeta$ is free and $y=-\partial\zeta$. The simplicial vector space $P^{-1}_\bullet$ is contractible by multiplication by
$t_\alpha=\sum_{\alpha(i)=1}t_i$ for $\alpha:[j]\to[1]$. This contraction is linear in the witness and respects linear symmetries. A target change giving such a block is legitimate by~\eqref{witness}.

On a nilpotent chart the finite equation has the local description
\begin{equation}\label{hfib}
 \operatorname{hofib}_0\left(
   (Z^0_\bullet(A)^a)_U\xrightarrow{f} Z^0_\bullet(A)^b\right).
\end{equation}
The subscript restricts residues. Indeed $\partial:P^{-1}_\bullet\to Z^0_\bullet$ is a Kan fibration with contractible source. To lift a horn opposite vertex $i$, extend the prescribed forms face by face, retracting to face $t_j=0$ by adding $t_j$ to $t_i$ for $j\ne i$. Correct the discrepancy on each successive face, which preserves those already set. The remaining closed error vanishes on the horn, so contraction to $i$ and integration in the contraction parameter give a relative polynomial primitive. This also works for the tensor differential. We use $\pi_l Z^b_\bullet(N)=H^{b-l}N$ for $l\ge0$, by the polynomial simplex resolution~\cite[\S4.2]{Xing}.

For a general finite chart, the two linear spaces in~\eqref{hfib} extend to the corresponding cycle hypersheaves for $A$ itself. Indeed these hypersheaves invert quasi-isomorphisms by the homotopy group calculation. Proposition~4.1 of~\cite{Xing} applies to them. Its local Artin--Rees argument interleaves the powers of $I$ with acyclic differential ideals, uniformly on a neighbourhood. We apply it only to the linear terms, including their open residue conditions. The arrow $f$ between them is induced by the tower. In particular we never substitute an analytic series directly into polynomial simplex forms over a nonnilpotent ideal. Limits preserve the fibre. A quasi-isomorphism now gives equivalences at both ends of this natural arrow, hence also on the fibre.

For clarity, the bounded extension uses the following germ calculation from~\cite[\S5.3]{Xing}. At a point $a$ use finite chart germs $(C,c)$ receiving the test germ. One can use the same bound $-n$ by truncating the chart. The refinement category is filtered. Combine two finite presentations in the union of their variables, with the degree bound, and equalize parallel maps by imposing their differences on generators and on their differentials. All operations take place after shrinking. The ordinary filtered colimit of the coefficient germs is $A_a$. Indeed one adjoins a coordinate for a degree-zero element and a generator with its differential for a negative element. Equalities hold after the finite quotients just described. This computes the stalk of~\eqref{extend} with chart values replaced by their stalks. Finite strings of germ arrows lift to actual arrows after shrinking, their finitely many equalities can be imposed on a refinement, and shrinking a target about the image point is itself a refinement.

Filtered colimits of spaces commute with finite limits, and cycles here commute with filtered colimits of complexes. Thus the two linear terms at this stalk are the corresponding terms for $A_a$. This proves invariance for bounded tests. A finite group quotient can be checked in its nerve, taking the quotient after the underlying calculation. More explicitly, the torsors are locally trivial, the group is constant through the tower and the tower index has contractible nerve. The limit of the constant $BH$ is therefore $BH$, and pulling back to the trivial torsor computes the limit of the underlying spaces. Here $H$ denotes the finite group. The filtered step commutes with realization. Finally the good truncations preserve quasi-isomorphisms. Take their limit without exchanging stalks with inverse limits. The same construction preserves finite limits by the filtered calculation and left exactness of hypersheafification. Equivalences pass through every step. The universal property of localization gives the stated functors and equivalences.
\end{proof}

In applying the lemma, neighbourhoods and branch conditions are selected on residue fields. The underlying point and its open restrictions persist at each stage. For a Fredholm section in a slice, project onto the image of its derivative and use this component as coordinate $y$ on a complement of the kernel. The remaining section $f(x,y)$ can be replaced by $f(x,0)$ by subtracting
$\int_0^1\partial_y f(x,ty)\,\dd t$ times the $y$ row. This also acts on witnesses. It proves the local hypothesis of Lemma~\ref{charttest} for $\mathbf{Sol}$ by Lemma~\ref{linlemma}, and for its target reduction by Proposition~\ref{targetsplit}. Finite stabilizers allow equivariant complements by averaging. For a finite-dimensional real analytic function $f$ we write $\mathbf{Crit}(f)$ for~\eqref{witness} with section $\dd f$, extended by the same rule.

\subsection{The Betti comparison on families}\label{betti}

For a finite cell complex $Y$ and $G_{\C}=\SL_r(\C)$ let $\mathbf{Loc}(Y)$ be the real analytic realization of the irreducible Betti stack for $G_{\C}$. On a bounded test this is the hypersheafification of
\begin{equation}\label{betdef}
 U\longmapsto
 \operatorname{Map}\big(Y,(BG_{\C})(A(U)\otimes_\R\C)\big)^{\rm irr}.
\end{equation}
Here $BG_{\C}$ classifies rank $r$ vector bundles with determinant trivialization over the coefficient algebra, and we retain the components irreducible at every residue. Use degreewise sections and on unbounded tests the good truncation limit as above. This is the Betti mapping stack convention of~\cite[Corollary~2.6(4)]{PTVV} with the test realization of~\cite[\S4.1]{Xing}. In particular complexification is applied to the test.

\begin{lemma}\label{bettichart}
Formula~\eqref{betdef} is the extension of its restriction to nilpotent charts. On those charts $\mathbf{Loc}(\Sigma)$ is computed by evaluating the analytic groupoid of $\mathcal X$ on closed total degree-zero coordinates.
\end{lemma}
\begin{proof}
We first explain the frame calculation. At a bounded germ the ring $H^0(A_a)\otimes\C$ is local with residue $\C$, by inversion of a nonzero squared modulus. A rank $r$ bundle admits a frame there. A basis over $H^0$ lifts to a map from the free module and is an equivalence by connectivity and local freeness. Its determinant can be corrected on one column. These assertions hold locally on the site after hypersheafification. Indeed a derived vector bundle is locally a finite projective module, described over an affine algebra by a projective retract of a finite free module. At the residue one can choose columns giving a basis and shrink until the corresponding minor is invertible. Equivalences of frames are detected on $H^0$. Thus we can compute with the classifying space of the automorphisms of the framed model with determinant one.

More explicitly the space of matrices before imposing invertibility is the product of $r^2$ copies of the degree-zero cycle space for the complexified coefficients, with multiplication given by the polynomial simplex resolution. Keep the components invertible over $H^0$ and take the homotopy fibre of determinant at one. This description follows by evaluating maps of free modules and their top exterior powers, as in~\cite[\S5.1, proof of Proposition~5.1]{Xing}. It commutes with filtered colimits at a fixed bound, as does the classifying space. The same calculation applies to the stalk computed from neighbourhood sections since frames exist after shrinking. Mapping out of a finite cell complex uses finite limits, by building it one cell at a time. Irreducibility is open on the residual tuple, for the incidence of an invariant proper subspace projects from a finite union of Grassmannians. This proves the stalk formula with $A_a$ in~\eqref{betdef} and invariance under quasi-isomorphisms. Proposition~4.1 of~\cite{Xing} on finite charts and the filtered germ calculation of Lemma~\ref{charttest} give the first assertion.

On nilpotent charts the above group of determinant-one changes of frame is modelled locally by the simplicial group
\[
 \SL_r\big(Z^0_\bullet(A\otimes\C)\big).
\]
In fact the invertible components have strict inverses by nilpotence about the ordinary reduction. The determinant has the simplicial section $u\mapsto\operatorname{diag}(u,1,\ldots,1)$, so its strict kernel computes the homotopy kernel. These models use all changes of frame and hence are compatible on intersections.

The surface cell presentation now gives the homotopy fibre of the product of commutators at the identity, modulo conjugation. This follows by framing at the unique vertex, mapping out of the attaching circle and then forgetting the frame. At an irreducible residual point the relator is a submersion by Section~\ref{local}. In analytic product coordinates it is a projection. Evaluating these coordinates on closed elements gives a product projection of simplicial spaces in the germ, so the strict fibre computes the homotopy fibre. The same substitution in the projective conjugation slice leaves just the central arrows. These local identifications are induced by the inclusion of actual tuples with relation and their frame changes. Thus the calculation respects all slice transitions.
\end{proof}

\begin{prop}\label{derivedzero}
For every angle there is a natural equivalence on the localized tests
\begin{equation}\label{zeroequiv}
 \mathbf{Sol}^{\rm irr}_{v,0}
 \simeq
 \underline{\mu_r^2}\times\mathbf{Loc}(\T_x\times\Sigma).
\end{equation}
Its classical truncation is the holonomy equivalence with the three labels.
\end{prop}

\begin{proof}
Work first on nilpotent charts. Use $\mathcal X_A$ for the closed simplicial evaluation of $\mathcal X$, and $X_A$ for that of $X$. We include all changes of charts, using the chain rule for the tangent bundle. For a fixed triple of labels form a stack of pairs
\[
 (u,\xi),\qquad u\in\mathcal X_A,\qquad
 \xi\in Z^{-1}_\bullet(u^*T\mathcal X).
\]
The cycle notation in a frame means degree $-1$ total cycles in the coefficients of the tangent vector at the simplex $u$. The scalar arrows are retained. The transition matrices are closed.

\paragraph{From vectors to witnesses.}
Pull the analytic family of harmonic pairs back to the five-manifold with the given labels by Lemma~\ref{coarse}. Denote the resulting field by $F(u)$. The analytic identification in~\eqref{restrict} supplies a map $h_u$ of the tangent bundle into the equation bundle by harmonic cokernel representatives. Send the pair to
\[
 (F(u),h_u\xi).
\]
These are solutions of~\eqref{witness}. The first entry solves the equation identically, and the second is closed. Representatives on overlapping charts are related by the analytic gauge arrows of the ordinary stack. The horizontal projection in Section~\ref{global} removes the derivative of a changing gauge, so the witnesses transform by conjugation. This gives a global map.

In the straightened coordinates of Section~\ref{local} the equation is $(y,0)$. Discard $y$ and its witness as in Lemma~\ref{charttest}. The resulting map on the base is an analytic isomorphism and the map on degree $-1$ cycles is induced by the projection of the harmonic representatives to the residual target. This is a bundle isomorphism since they complement the image. Its analytic inverse evaluates on the same closed elements. Thus the map is an equivalence.

\paragraph{From vectors to loops.}
Write $\bar u$ for the projection of $u$ to $X_A$. The same pairs map to
$\mathcal X_A\times_{X_A}\mathcal L X_A$. In a coordinate chart the based loop on a $j$-simplex is given for each $\alpha:[j]\to[1]$ by
\begin{equation}\label{dtloop}
 \bar u+\dd t_\alpha\,\xi .
\end{equation}
Here the simplex one-form is on the left. The expression is closed and both endpoints are $\bar u$. Products of two correction terms vanish because $\dd t_\alpha$ occurs twice. Hence a change of coordinates acts on the correction by its derivative, exactly the tangent transition. This proves naturality without a choice of exponential map.

In each coordinate the induced map from $Z^{-1}_\bullet$ to the based loops of $Z^0_\bullet$ inverts the connecting equivalence for the fibration $\partial:P^{-1}_\bullet\to Z^0_\bullet$ at zero. Indeed $t_\alpha\xi$ lifts the loop difference and runs from zero to $\xi$. The source of the fibration is contractible. These are loops in simplicial vector spaces, so the simplicial circle with its endpoints identified computes the required based loops. The same argument works over each residue chart after subtracting the base point.

By Lemma~\ref{bettichart} and mapping out of a product, $\mathbf{Loc}(\T_x\times\Sigma)$ is $\mathcal L\mathcal X_A$ on these charts. The restriction of an irreducible residual representation to $\Sigma$ is irreducible and the circle generator is central as in Section~\ref{global}. Formula~\eqref{gerbe} applies on tests as well. Locally the stack is $U_A\times B\mu_r$, and the component of $\mathcal L B\mu_r$ with prescribed $h_x$ evaluates equivalently to $B\mu_r$. The scalar band identifies these labels on overlaps. Thus evaluation and projection give the other arrow of the comparison, without trivializing the gerbe globally.

Taking all three labels gives~\eqref{zeroequiv} on nilpotent charts. The assignments commute with pullback, including changes of the lift of an ordinary parameter. Lemmas~\ref{charttest} and~\ref{bettichart} extend the equivalence to all tests.
\end{proof}

For example, for the square-zero coefficients $\R\oplus\R[1]$ with the second term in degree $-1$, a tangent vector times the degree $-1$ generator is a witness at a fixed field. Formula~\eqref{dtloop} detects it by the endpoint of a lift. It is invisible on the residue. In general the equivalence compares the spaces of lifts with a given identification after any base change, by taking homotopy fibres.

\subsection{Stationary descent with witnesses}\label{pos}

Fix $K=k(p,q,0)$, $k>0$, with the primitive direction of Section~\ref{rational}, and fix the B\'ezout choice there. Work near irreducible solutions. For a pair $z=(a,B_Z)$ on the orbit quotient $Z$ let $d_z$ be its infinitesimal gauge action. Write $G(z)=(d_a^*B_Z,2(F_a^+-Q(B_Z)))$, the horizontal gradient in~\eqref{hw} on $Z$. The relevant target for the stationary equation is
\[
 \mathcal H_z=\ker d_z^*\ \subset H^{m-1}
   (Z,(\Lambda^1\oplus\Lambda^+)\otimes\ad E_Z),\qquad
 p_z=1-d_z(d_z^*d_z)^{-1}d_z^* .
\]
Here the inverse acts from order $m-2$ to $m$. Irreducibility gives invertibility at the reference pair and thus on a neighbourhood. The projections are analytic, gauge equivariant and orthogonal in the weighted pairing. In this subsection we multiply integrals on $Z$ by the orbit length so that pullback preserves pairings. Gauge invariance of the functional in Lemma~\ref{orth} gives $d_z^*G(z)=0$ identically. Define $\mathbf{VW}_k$ by~\eqref{witness} for $-G(z)$ with target $\mathcal H_z$, retaining gauge arrows and using the extension of Section~\ref{tests}. The sign agrees with $S_v$ on pullbacks. This is the critical equation for $-\mathcal E$ on the gauge quotient in the indicated Sobolev target. Using unrestricted witnesses in the larger target would retain the identity $d_z^*G(z)=0$ as extra derived directions.

For $L\subset v^\perp\cap\R^3$, use the lifts of vectors in $L$ to evaluate $\tau,\sigma$ of Section~\ref{red} on pullbacks. Set
\begin{equation}\label{basictarget}
 t_z=p_z\tau,\qquad
 \mathcal W_z=\mathcal H_z\cap t_z(L)^\perp .
\end{equation}
Denote by $\mathbf{VW}_{k,L}$ the equation with target $\mathcal W_z$ and by $\mathbf{Sol}_{v,K;L}$ the five-dimensional equation with target $\ker\sigma$ of Proposition~\ref{targetsplit}. We keep the translations at this stage. The index $L=0$ denotes no target reduction. Write $\mathbf Z^{-1}(L)$ for the space of closed degree $-1$ witnesses with coefficients in $L$.

\begin{prop}\label{positive}
On the localized tests, with irreducibility understood, there are equivalences
\begin{align}
 \mathbf{Sol}_{v,K;L}
     &\simeq \underline{\mu_r}\times\mathbf{VW}_{k,L},
        \label{dequiv}\\
 \mathbf{Sol}_{v,K;0}
     &\simeq \mathbf{Sol}_{v,K;L}\times\mathbf Z^{-1}(L).
        \label{dfactor}
\end{align}
In particular $\mathbf{VW}_{k,0}=\mathbf{VW}_k$. The ordinary truncation of~\eqref{dequiv} extends Proposition~\ref{quot} to real analytic families. All these statements retain the scalar gauge stabilizers.
\end{prop}

\begin{proof}
The splitting~\eqref{projection} is analytic on the whole field space and commutes with the gauge action. By~\eqref{witness}, the two witness components for $(S_v,0)$ are a witness for the reduced equation and an independent closed degree $-1$ element of $L$. This proves~\eqref{dfactor} first on nilpotent charts. In the Koszul convention the corresponding factor is $(\bigwedge^\bullet L^\vee,0)$ with generators of degree $-1$.

\paragraph{The map from the quotient.}
Apply the pullback and twist of Proposition~\ref{quot} with label $h$. In this trivialization along the orbit a general invariant connection has the additional term $c\nu$, with $c$ an adjoint zero-form on $Z$. For invariant inputs the section and its projection satisfy
\[
 S_v=-G(z)-d_zc,\qquad
 \sigma_z G(z)=0,\qquad \sigma_z d_z=0 .
\]
Indeed the formula for $S_v$ follows by contracting curvature and differentiating $B$. The functional $\sigma$ only uses horizontal derivatives and is independent of $c$ on these inputs. Apply $\sigma(S_v)=0$ for every $c$, then use density to pass from $c$ of order $m$ to all arguments in the displayed operators. Consequently
\[
 \sigma_z t_z=4\pi^2\lambda\,\id_L,\qquad
 \lambda=|K|,\qquad G(z)\in\mathcal W_z ,
\]
where the last assertion uses Lemma~\ref{orth}. Thus $\mathcal W_z$ and $\mathcal H_z\cap\ker\sigma_z$ are two complements to $t_z(L)$ inside $\mathcal H_z$. In fact $t_z$ is injective and the weighted Gram matrix is invertible. The map
\[
 D_z=1-(4\pi^2\lambda)^{-1}t_z\sigma_z
\]
identifies the first complement with the second and fixes $G(z)$. For~\eqref{dequiv} take $c=0$, send a witness $\eta$ to the pullback of $D_z\eta$, and pull back arrows. This correction matters off the zero locus. The maps are analytic and respect~\eqref{witness}, since $\partial D_z=0$ on closed inputs.

\paragraph{Verification in a slice.}
At a pullback solution use the orbit splitting in the proof of Proposition~\ref{potential}, omitting the translation slice. Trivialize the reduced target by projection along the reference $\tau_0(L)$. Averaging splits both the slice and the fixed target into invariant and zero-average parts. Lemma~\ref{linlemma} puts all kernel and cokernel representatives in the invariant part, also after target reduction. The derivative on the other part is therefore invertible. Use its output as coordinate $y$ there. For invariant inputs the output is invariant, so $y=0$ sets the noninvariant field to zero. The triangular change of Section~\ref{tests} removes dependence on $y$ in the first row. It acts as the identity on witnesses with vanishing second component. Thus the map from invariant fields and invariant witnesses is an equivalence in this step.

The remaining slice condition is $d_0^*(z-z_0)=0$, with $c$ free. For $R$ in the invariant reduced target use coordinates
\[
 R\longmapsto
 \big(\operatorname{pr}_{\mathcal W_{z_0}}R,\,
        (d_z^*d_z)^{-1}d_z^*R\big).
\]
At the reference solution $t_{z_0}=\tau_0$ by Section~\ref{red}. The reduced target there is the direct sum of $\mathcal W_{z_0}$ and $\im d_0$. Thus these coordinates are invertible at the reference point and nearby. The second row of the equation is $-c$. Subtract its contribution to the first row. On the first row the resulting identification with the stationary target is $\operatorname{pr}_{\mathcal W_{z_0}}D_z$ on $\mathcal W_z$, an isomorphism near $z_0$. The map above sets $c$ and the second witness to zero. Lemma~\ref{charttest} removes this block as well.

The stationary equation in its slice is now Fredholm, by the two block decompositions. The maps are defined before making any slice choices. Proposition~\ref{quot} covers the ordinary points with the correct arrows, and the slice calculation gives the equivalence over every such neighbourhood. This proves the assertion on nilpotent charts, including the part of degree zero with nonreduced coefficients. Lemma~\ref{charttest} gives both assertions on all tests. The equivalence respects the choice of a locally constant orbit label. The inverse label on a family is obtained from its residual points, so no energy inequality has been applied to nilpotents.
\end{proof}

For the one-dimensional angle family the factor removed in~\eqref{dfactor} has one generator. For variation in the entire transverse plane it has two. In contrast, allowing the direction itself to vary near $v$ gives the moving equation of Section~\ref{red}. Its additional block is $h=0$, with $h$ a coordinate. Lemma~\ref{charttest} contracts that block with its witness. Thus the derived germ of the moving problem is equivalent locally to the fixed-direction reduced equation.

\subsection{The translation action and local quotients}\label{translate}

Take $L$ to be the full transverse plane and use the effective torus of translations $T=\T^3/S^1_v$ on $Z$ as in Section~\ref{crit}. An action by a fixed translation is bounded on each Sobolev space. Differentiating an arbitrary translated field in the translation parameter would lose a derivative. To allow the translation itself to be a test coordinate, we give a presentation in which this operation is analytic.

Use smooth bundles represented as subbundles of a trivial Hermitian bundle on $Z$, with orthogonal projection and unit determinant section analytic in the torus directions. Here this means that small translations give real analytic maps into each required Sobolev space. Such presentations exist. Embed isometrically using local frames and a smooth partition by squares. Approximate the projection by finite Fourier sums in the torus variables, keeping it Hermitian. The spectral projection about $1$ obtained by a small contour is analytic under translations and close to the original projection in any prescribed finite smooth norm. The projected inclusion followed by polar normalization gives a smooth unitary isomorphism. Approximate the transported unit determinant section by the same Fourier procedure, project and normalize it. Correct the isomorphism by a scalar using the root of the resulting phase close to $1$. The projected connection with determinant corrected supplies a reference connection of the indicated regularity.

For a section of order $l$ write $B^l$ for its Sobolev space, using the embedding for bundle indices. Call a section \emph{analytic along $T$} if its translates are analytic in $B^l$ for small real displacement. For connections subtract the reference connection. This condition is equivalently tested by pulling back along translations and identifying fibres by reference transport along the translation segments. Indeed this transport depends analytically on the displacement and on an additional small translation, by its ordinary differential equation with translated coefficients. We denote this local operation by $U_s$ for $s$ near zero in the Lie algebra of $T$. Two choices of segment lift differ by a gauge of the same regularity. For arbitrary displacements one can use a fixed segment and then a short segment. Transport preserves the determinant. Projecting Fourier approximations shows density of sections analytic along $T$ in the orders used below.

For parameter germs require joint analyticity in the parameters and the displacement. Work modulo the original parameter relations. We give two details of this convention.
\begin{enumerate}
\item The resulting coefficients embed in the ordinary Banach coefficients and are exact on finite parameter modules. Indeed take the union over decreasing radii of the Banach spaces of sections whose translated ambient representatives extend holomorphically to a complex displacement polydisk, continuously on its closure, with the supremum Sobolev norm there. Completeness follows by convergence on the real displacements and uniqueness of analytic continuation. Joint analytic germs have values in such a space after shrinking, by convergent power series. For each radius apply the Banach division of~\cite[Lemma~4.2]{Xing}. For a presentation by a finite relation matrix the remainder commutes with the inclusion into the ordinary Sobolev space. The supports selected by the leading scalar monomials are the same, and the convergent division commutes with bounded linear maps. A remainder that vanishes in the larger space therefore already vanishes in the smaller one. Filtered union now gives the assertion.
\item In operations on these germs one can solve an analytic implicit equation whenever its transported equation has jointly analytic coefficients and its ordinary Banach derivative in the unknown is invertible. Apply the analytic implicit function theorem with displacement as an additional parameter. For real displacements the translates of the original output solve this new equation and stay in its uniqueness neighbourhood by strong continuity. They are therefore the analytic solution. The same argument applies to an inverse on a kernel complement by adjoining finite rows and columns. For closed simplicial inputs one first uses ambient representatives, then passes to the quotient and makes the finite Taylor substitution of Section~\ref{tests}.
\end{enumerate}

\begin{lemma}\label{analyticT}
Every smooth irreducible stationary solution on $Z$ admits a representative analytic along $T$. Restricting $\mathbf{VW}_{k,L}$ on nilpotent charts to fields, witnesses and gauges analytic along $T$ gives an equivalence of hypersheaves.
\end{lemma}
\begin{proof}
Choose a reference pair $z_*$ analytic along $T$ sufficiently close to the smooth solution in order $m$. Move the latter into the Coulomb slice of $z_*$ and denote the result by $z_0$. The gauge inverse theorem with varying reference gives this move with $z_0$ still close. Write $d_*=d_{z_*}$. To prove the assertion about $z_0$ introduce a zero-form $c$ of order $m$ and use the square map
\begin{equation}\label{squareT}
 (z,c)\longmapsto
 \big(G(z)+d_*c,\ d_*^*(z-z_*)\big).
\end{equation}
At $(z_0,0)$ the derivative is elliptic Fredholm of index zero from order $m$ to order $m-1$. For $d_*=d_{z_0}$ this is the horizontal symmetric block in Section~\ref{fred}. Changing the reference adds only terms of order zero. The extra column $d_*c$ is needed here.

Adjoin finitely many fixed output columns with new scalar unknowns and the same number of scalar tests on $(z-z_*,c)$ to make this derivative invertible. Indeed columns spanning the cokernel modulo the image and tests separating the kernel suffice. The columns and the test vectors can be chosen analytic along $T$ by density and openness of invertibility, using smooth integral pairings for the tests. The right side at the solution with new variables zero consists of two zeros and constant scalars. Transport the augmented equation. The covariant operator $G$ is unchanged in the transported variables, while $d_*$, the reference, the columns and the tests are transported analytic data. The preceding implicit argument proves analyticity of $U_s z_0$ in order $m$. Ordinary elliptic regularity gives smoothness in this gauge.

We detail the corresponding statement for witnesses. Reset $z_*=z_0$ in~\eqref{squareT} and choose the border for this operator. At this reference, kernel elements of the square linearized operator are analytic along $T$. Use its bordered inverse with zero main output and the finite values of the tests on each kernel element. Transporting this linear problem proves the assertion. These elements include the representatives of $\mathcal K$ in Lemma~\ref{linlemma}. Translation vectors also have this regularity since $U_s z_0$ is analytic. All finite-dimensional projections used in Section~\ref{crit} can thus be made with analytic representatives.

In a neighbourhood of $z_0$ take the ordinary Coulomb slice. The gauge inverse, the inverse of $d_z^*d_z$, and the maps identifying the varying targets with a fixed complement preserve this regularity. For the gauge inverse, transport the slice equation and its reference together, with the gauge as unknown. Its derivative is the invertible gauge Laplacian at the centre. For the other maps transport the defining linear equations. The orthogonal projections use only these inverses, pairings and inverses of finite Gram matrices. The translation vectors $t_z$ involve one spatial derivative, which acts continuously from order $m$ to the target order $m-1$. In the finite reduction the remaining inverse is the derivative on complementary spaces, with the fixed finite projections transported as well. Thus the second observation above applies to each inverse. Derivatives of these analytic operations on analytic inputs have the same property by adding a scalar parameter. This includes the triangular changes on witnesses, by integration over the compact unit interval after shrinking.

Consequently the ordinary and restricted constructions in a germ reduce to the very same finite equation. In each removed block the contraction of Lemma~\ref{charttest} preserves the restricted coefficients. The residual gauge arrows are the same scalars. To see that choosing a different analytic representative loses no arrows, let a Sobolev gauge carry one such reference solution to another. Translating this equation gives a continuous family of gauges near that gauge. The local inverse for the gauge action with slice coordinates, based at the given arrow, recovers them analytically from the two translated fields. Explicitly one can fix the source as a parameter and solve the target Coulomb condition relative to the translated target, using the invertible gauge Laplacian in the gauge variable. The actual translated arrow solves this condition. The same inversion applies to nearby arrows with parameters. This proves full compatibility on overlaps and the lemma.
\end{proof}

Define $\mathbf Q_k$ first on nilpotent charts. Use the presentation in Lemma~\ref{analyticT} with section $-G$ in $\mathcal W_z$. Enlarge its arrows to include closed degree-zero translations in $T$ with determinant-preserving unitary lifts, carrying the witness as well as the field. Locally write a lift as reference transport followed by a gauge analytic along $T$. Joint analyticity permits substitution of the translation parameter, with the same Taylor rule for degree-zero corrections. The two successive reference transports differ from the chosen transport of the sum by transport around a triangle, analytic in both displacements and subsequent small translations. Composition is actual composition of lifts, so the resulting nerve has the required descent maps without a choice of splitting of the lift group. Hypersheafify and extend by Section~\ref{tests}.

\begin{prop}\label{quotstack}
The stack $\mathbf Q_k$ is the translation quotient of $\mathbf{VW}_{k,L}$ in the test convention above. It has local presentations
\begin{equation}\label{criticalchart}
 \left[\mathbf{Crit}(f)/\Gamma\right]
\end{equation}
with the function of Proposition~\ref{potential} and the full finite group of lifts of Section~\ref{crit}. In particular the reduced five-dimensional problem with translations divided out on the descended fields has one such stack for each central orbit label.
\end{prop}

\begin{proof}
Use a representative analytic along $T$ and the phase rows of Section~\ref{red} together with the Coulomb condition. On an analytic family the displacement is now an analytic parameter. First solve the gauge condition near the identity. At the reference solution the derivative in the remaining displacement, paired with the phase rows, is the invertible Gram matrix $4\pi^2\lambda I_2$. Indeed changing the lift adds an infinitesimal gauge and the translation representatives are horizontal there. The finite-dimensional inverse theorem solves the phases jointly with the parameters. The resulting identities extend to closed simplices by Taylor substitution. Equivalently one may apply the inverse theorem with field parameter in a fixed positive-radius space from the first observation above and gauge variable in order $m+1$, shrinking the radius for translations. The gauge obtained is analytic along $T$ by the transported slice equation.

For ordinary inputs the uniqueness neighbourhood can be taken open in the Sobolev topology. In fact $(s,z)\mapsto U_s z$ is $C^1$ from displacement times order $m$ to order $m-1$. In the ambient bundle this follows by differentiating translations in one lower order, with strong continuity on each derivative and operator norm continuity from $H^m$ to $H^{m-1}$. The transport factors are smooth. Use order $m$ for the gauge unknown and $m-2$ for the Coulomb row. On the four-dimensional quotient $m-1>2$, so the products in this system are $C^1$. Its gauge block and the two phase rows after gauge elimination are invertible at the centre. The $C^1$ inverse theorem gives uniform local uniqueness. For analytic input germs the higher-order inverse agrees with this one by uniqueness. Near the centre the higher-order gauge block stays invertible and the remaining two-dimensional derivative agrees in both orders.

The remaining local arrows are $\Gamma$. At the reference orbit this follows from the extension by scalars in Section~\ref{crit}, and the lifts are analytic along $T$ by the last argument of Lemma~\ref{analyticT} applied after a fixed translation. They preserve the phase and Coulomb conditions. Near any one lift, composing with its inverse reduces uniqueness to the identity calculation, also on closed simplices. There are no other returns after shrinking. Otherwise one could take a sequence of returns between representatives tending to the centre. Compactness gives a convergent subsequence of displacements, and strong continuity and the gauge compactness argument in Section~\ref{local} give convergence of a subsequence of lifts to a stabilizer. This contradicts local uniqueness. This argument uses the ordinary Sobolev topology for compactness. The analytic inverse for each parameter germ needs a radius only for that germ.

On this slice project $\mathcal W_z$ to the fixed space $\ker d_{z_0}^*\cap t_{z_0}(L)^\perp$ in target order. This is invertible nearby. The projected section is precisely the gradient of $-\mathcal E$ restricted to the affine slice, since all its test vectors are tangent to that slice. The orthogonal reduction of Proposition~\ref{potential} followed by the triangular witness change of Lemma~\ref{charttest} gives~\eqref{criticalchart}, using the metric to identify $\nabla f$ with $\dd f$. The finite group preserves the pairings and acts on these operations. This proves the local assertion, hence invariance on the localized tests. All charts map into the same groupoid of fields with witnesses and lifts, which supplies the identifications on overlaps.

To check the quotient assertion, write $\mathbf T$ for the closed analytic points of the torus extended by the same test rule. Include the gauge arrows as the arrows of zero displacement. This gives a map from the gauge stack to $\mathbf Q_k$. We compute its nerve before extension.

At a nilpotent test germ fix the smooth bundle type and an analytic presentation along $T$. Any smooth isomorphism between two presentations can be replaced by an isomorphism analytic along $T$ using the Fourier approximation, projection, polar normalization and determinant correction above. Write $P_\bullet$ for the simplicial fields with witnesses, $H_\bullet$ for gauges, $\widehat H_\bullet$ for lifts of translations and $D_\bullet$ for the closed points of $T$ on this germ. The sequence
\[
 1\longrightarrow H_\bullet\longrightarrow\widehat H_\bullet
   \longrightarrow D_\bullet\longrightarrow 1
\]
is exact degree by degree. The residual displacement is constant on each simplex, so a segment lift near that displacement can be evaluated on the entire simplex. A degreewise surjection of simplicial groups is a Kan fibration. With brackets denoting homotopy quotients, we get
\[
 [P_\bullet/H_\bullet]\simeq
 [(P_\bullet\times D_\bullet)/\widehat H_\bullet]
 \simeq [P_\bullet/\widehat H_\bullet]\times_{BD_\bullet}* .
\]
Indeed $D_\bullet$ is the homogeneous space $\widehat H_\bullet/H_\bullet$. In the bar construction the first equivalence is induction from this stabilizer, and the second pulls the universal $D_\bullet$-torsor back along the displacement map. In particular the double homotopy fibre product of the gauge stack over the translation quotient is the gauge stack times $\mathbf T$. The higher products give its action nerve. These maps are given by projecting each lift to its displacement, hence agree under changes of bundle presentation. The germ calculation proves the identities of hypersheaves.

Extend each finite fibre product by Lemma~\ref{charttest}. This step uses no exchange of realization with an inverse limit. Local lifting persists on all tests since~\eqref{criticalchart} is a quotient by a fixed finite group and its chart maps to the gauge stack. Indeed the finite torsor is determined locally on the residual base and the tower is taken over the same $B\Gamma$. Thus the map is locally surjective on components. Descent along its nerve proves the quotient assertion. Now use~\eqref{dequiv} with the chosen label and the action on the descended side.
\end{proof}

\paragraph{A test distinguishing the two reductions.}
Take the flat five-torus, $r=k=2$ and a fixed orbit label. At an irreducible point consider lifts to the square-zero algebra $A=\R\oplus\R[1]$, with a specified identification on reduction to $\R$. In a clean chart with tangent space $U$ and residual target $O$ the section is zero. The marked fibre is the product of the degree-zero cycles with coefficients in $U\otimes\R[1]$ and the degree $-1$ cycles with coefficients in $O\otimes\R[1]$. Marking removes the residual finite automorphisms from this calculation. Thus $\pi_0$ identifies with $O$, $\pi_1$ with $U$, and all higher homotopy groups vanish. Sections~\ref{clean} and~\ref{flatcase} give
\[
\begin{array}{lcc}
 \hline
 \text{Marked lift space} & \dim_{\R}\pi_0 & \dim_{\R}\pi_1\\
 \hline
 \text{Fixed direction, full target} &16&16\\
 \text{Two target directions removed} &14&16\\
 \text{Translation quotient after target reduction} &14&14\\
 \hline
\end{array}
\]
The first step changes which witnesses can be distinguished. The second changes the tangent directions. Their effects are already separate on this one test.

This construction compares the derived equations with their specified Sobolev targets. It supplies a global stack with finite critical charts. Section~\ref{stationform} constructs a global shifted form on this quotient. On the clean loci the obstruction bundle is the one in~\eqref{cleanEuler}, after rigidifying the scalar centre. The noncompactness in Section~\ref{boundary} persists for the ordinary truncation.

\section{Exact shifted forms and their normalization}\label{exactforms}

\subsection{Closed forms on equation charts}\label{forms}

We use the real analytic forms of~\cite[\S\S1.3, 6.2--6.3]{Xing}, with an unaveraged integral on $M$. We write $\delta$ for exterior differentiation in the parameters. Before shifting exterior degrees, $\delta$ preserves internal degree and commutes with the internal differential $\partial$. We put coefficients on the left. Thus for an even coordinate $u$ and an odd coordinate $p$ of internal degree $-1$, the value of $-\delta p\wedge\delta u$ on the $u$ direction followed by the $p$ direction times a left coefficient $\epsilon$ of degree $-1$ is $+\epsilon$.

Use a free analytic resolution $P\to A$ at test germs and its analytic differentials $\Omega_P^j$. A free germ uses convergent degree-zero coordinates, allowing unions over finite lists, and graded free generators in negative degrees with differential in earlier generators. Use the chain rule for analytic functions. For a complex $C$ put $C[i]^a=C^{a+i}$ with differential $(-1)^i d_C$. Set
\[
 E(j)=\Omega_P^j[j],\qquad
 C_{\rm cl}(j)^a=\prod_{i\ge0}E(j+i)^{a-2i},\qquad
 (D\beta)_i=d_E\beta_i+\delta\beta_{i-1},\quad \beta_{-1}=0 .
\]
Here $\delta$ on the shifted terms lowers degree by one. Use derived sheaves completed by good truncations for each finite window of exterior weights, then take the limit of the windows. For a complex $C$, its space means the derived space of maps of real complexes from $\R$ to $C$, with descent. A degree $-1$ one-form takes values in the space of $E(1)[-2]$, naturally in all test objects and homotopies. Its derivative has closed lift $(\delta\lambda,0,\ldots)$ in the space of $C_{\rm cl}(2)[-3]$. A closed form of this degree is symplectic if its leading pairing identifies the perfect tangent with its dual shifted by $[-1]$. We call it exact when it is the exterior derivative of such a one-form, including the closed lift. We use only these exact forms.

\begin{lemma}\label{evaluation}
On the stacks of Sections~\ref{betti}--\ref{translate}, an analytic rule on nilpotent charts taking a square-zero variation with coefficients in a module $J$ linearly to a total degree $-1$ cycle in $J$ gives a degree $-1$ one-form if it is natural in the coefficient pair, the simplex and all arrows. Equalities of such operations give equalities of one-forms and of their exterior derivatives with closed lifts.
\end{lemma}
\begin{proof}
Use the universal substitution of~\cite[Lemma~6.1 and (6.2)]{Xing}. We explain the extension needed to apply it. A variation is an object on $A\ltimes J$ reducing to the given one on $A$, with the reduction identified. Here $J$ is connective, $J^2=0$, and substitution in the square-zero term uses the first derivative. On finite charts start with bounded modules having finitely presented terms. When $I=\ker(A\to H^0A)$ is nilpotent, the split test again has nilpotent augmentation ideal. On general finite charts use the pairs
\[
 (A/I^p,\ J/I^{p-1}J),\qquad p\ge2.
\]
Indeed $(I\oplus J)^p=I^p\oplus I^{p-1}J$, and the augmentation ideal of the split algebra lies between $(I\oplus J)^2$ and $I\oplus J$. The towers are cofinal in one another. The target $Z^{-1}_\bullet(J)^\#$ is recovered in this limit by the module argument of~\cite[Lemma~6.3]{Xing}. The acyclic ideals used in the finite recovery split into base and module parts, since the powers of the boundary ideal and the differential preserve this decomposition.

For bounded pairs use the filtered germ argument of Lemma~\ref{charttest} with module generators as well. For products of presentations take the sum of the extended modules with the degree bound. Equalize by the differences on generators and their differentials. Adjoining an element and its differential realizes each module germ. This recovers the split test, and the source is recovered on stalks by the finite chart descriptions and the finite limit calculation in that lemma. For unbounded pairs take the compatible limits, since good truncation of a split algebra is split. Thus the rule gives an operation on variations on all tests. On a groupoid presentation one may compute variations with marked reduction. The changes of frame on the base lift by the splitting, and varying those lifts gives precisely the module parts of the arrows.

For the free resolution use $P\to P\ltimes\Omega_P^1$, $a\mapsto(a,\delta a)$. Pull back the object to $P$ using the inverse of the equivalence on tests induced by $P\to A$. Applying the operation gives the required form. Resolution independence and compatibility with exterior differentiation follow from~\cite[Lemma~6.1]{Xing}. In particular this construction uses differentials before taking ordinary truncation.
\end{proof}

\paragraph{A local criterion.}
For a finite critical chart with potential $f$ use orthonormal coordinates $u_i$ and witnesses $p_i$ with $\partial p_i=-\partial_i f$. Its free germ is the analytic coordinate ring with these odd generators. The tangent is the two-term complex of the Hessian, in degrees zero and one, up to the sign of the chosen witness. Indeed over a square-zero extension the additional equations are
\[
 \partial\dot u=0,\qquad
 \partial\dot p+\operatorname{Hess}_u(f)\dot u=0 .
\]
They compute variations with any module coefficients by the preceding extension argument. The pairing
\begin{equation}\label{chartform}
 -\sum_i\delta p_i\wedge\delta u_i
\end{equation}
is perfect in this complex. Its two off-diagonal blocks are inverse up to sign and the cochain condition is Hessian symmetry. This check applies over the free germ and after base change. A finite stabilizer introduces no infinitesimal term, so an invariant pairing of this form also passes the test on the quotient. In particular the argument works for singular critical loci. To evaluate a square-zero formula on the free chart one may first use every quotient by $I^p$ with differential module modulo $I^{p-1}$. The derivative of $I^p$ lies in $I^{p-1}\Omega^1$, so the universal substitution factors at each stage, and Lemma~\ref{evaluation} recovers its value.

\subsection{The stationary primitive and its Hamiltonians}\label{stationform}\label{moments}

Use the circle quotient of Section~\ref{rational} and write $\ell=\sqrt N$ for the orbit length. We allow $k=0$ when using the unreduced stationary equation. In that case the argument of Proposition~\ref{positive} with $L=0$ uses only averaging and the vertical block, without dividing by $|K|$. It therefore still gives the equivalence to $\mathbf{VW}_0$ with the orbit label. The full plane reduction will only be used at $k>0$.

Write $z=(a,B_Z)$. For stationary pairs and their variations let $g_\ell$ denote the weighted metric integrated on $Z$ and multiplied by $\ell$, so it equals the five-dimensional pairing on pullbacks. The subscript records the orbit weight. On a witness of the horizontal equation we have
\begin{equation}\label{naive}
 \partial\eta=G(z),\qquad
 \alpha_{\rm met}=g_\ell(\eta,\delta z),\qquad
 \partial\alpha_{\rm met}=\delta\mathcal E .
\end{equation}
Thus $\alpha_{\rm met}$ need not be a cycle. We construct a correction before taking the exterior derivative.

Write $\omega$ for the product K\"ahler form and use the real coordinates
\[
 B_Z=s\omega+\sqrt2(\Phi-\Phi^\dagger),\qquad
 s=\tfrac12\Lambda_\omega B_Z,\qquad y=(\bar\partial_a,\Phi).
\]
Here $\dagger$ includes conjugation of form type and $\Lambda_\omega$ is adjoint to $\omega\wedge(-)$. In a unit frame of the canonical line write $\Phi=b_0\theta_0$. Put
\[
 W(y)=\int_Z\tr(\Phi\wedge F_a^{0,2}),\quad
 M_y=i\Lambda_\omega F_a+[b_0,b_0^\dagger],\quad
 R_y h=(\bar\partial_a h,[\Phi,h]).
\]
Use the Hermitian $L^2$ pairing $(\, ,\,)_y$ on pair variations, linear in the first slot, and the real $L^2$ pairing $(\, ,\,)_s$ on skew scalars, both without the orbit factor. For complex endomorphism coefficients the pointwise product is $\tr(a b^\dagger)$, summed over an orthonormal form frame. In particular $\|M_y\|^2=\int_Z\tr(M_y^2)\vol_Z$ since $M_y$ is Hermitian. Denote the Hermitian representative of $dW$ by $g_y$, so $(u,g_y)_y=dW(u)$. The identities of~\cite[\S2.1, (2.2)]{Xing} in these coordinates read
\begin{align}
 g_\ell((u,a_1),(u',a'_1))
   &=\ell\big(2\operatorname{Re}(u,u')_y+(a_1,a'_1)_s\big),\notag\\
 \mathcal E&=\ell\big(-2\sqrt2\operatorname{Re}W+(s,-iM_y)_s\big),\notag\\
 G&=(-\sqrt2 g_y-iR_y s,-iM_y),\qquad R_y^*g_y=0,\label{kahform}\\
 dM_y(u)&=-R_y^*u-(R_y^*u)^\dagger .\notag
\end{align}
For clarity, in a self-dual frame $\omega,\omega_2,\omega_3$ of squared lengths two with $\theta_0=(\omega_2+i\omega_3)/2$, the last two skew coefficients $b_2,b_3$ give $b_0=(b_2-i b_3)/\sqrt2$ and $[b_2,b_3]=i[b_0,b_0^\dagger]$. Substitution into the cubic of Lemma~\ref{orth} gives the displayed energy. The variation of $i\Lambda_\omega F_a$ uses $i\Lambda_\omega\partial_a u^{0,1}=-\bar\partial_a^*u^{0,1}$, and variation of the commutator supplies the Higgs term in $dM_y$. Taking the weighted gradient gives $G$. Complex gauge invariance of $W$ gives the last identity in~\eqref{kahform} involving $g_y$. These are K\"ahler identities and use no integrality.

At a zero, the squared norm of $G$ divided by $\ell$ is
$4\|g_y\|^2+2\|R_y s\|^2+\|M_y\|^2$. Thus $s$ is a parallel skew scalar commuting with $\Phi$ and must vanish by irreducibility. The operator $\Delta_y=R_y^*R_y$ on trace-free complex endomorphisms is then invertible. Indeed at $M_y=0$, the identity for $dM_y$ on unitary gauge variations implies that $\Delta_y$ preserves skew endomorphisms. Any skew kernel element stabilizes the solution and vanishes. Complex linearity excludes the whole kernel, and the elliptic self-adjoint operator has index zero. Consequently
\[
 P_y=1-R_y\Delta_y^{-1}R_y^*
\]
is an analytic projection near the zeros. For witnesses the inverse is used from order $m-2$ to $m$. For data one order higher the same inverse acts from $m-1$ to $m+1$. These assertions follow from elliptic regularity at the smooth reference and openness of invertibility. Transporting the inverse equation as in Lemma~\ref{analyticT} preserves analyticity along $T$.

Write $\eta=(\eta_y,\eta_s)$ in the real coordinates above. Pairings with graded coefficients mean the extensions of the indicated real bilinear maps with coefficients on the left. Define
\begin{equation}\label{correction}
 F(z,\eta)=\ell\left(2\operatorname{Re}\big((0,\Phi),P_y\eta_y\big)_y
                         +(s,\eta_s)_s\right).
\end{equation}
This is linear in the witness. Because $P_yR_y=0$ and $P_yg_y=g_y$, substituting $G$ for $\eta$ gives the energy by $dW(0,\Phi)=W$. Hence
\begin{equation}\label{primitive}
 \partial F=\mathcal E,\qquad
 \Lambda_Z=\delta F-\alpha_{\rm met},\qquad
 \partial\Lambda_Z=0 .
\end{equation}
Only the combination $\Lambda_Z$ is needed as a one-form.

\begin{prop}\label{sympVW}
The one-form $\Lambda_Z$ defines an exact $(-1)$-shifted symplectic structure $\omega_Z=\delta\Lambda_Z$ on the irreducible stationary stack $\mathbf{VW}_k$. At positive charge the same formula with witnesses in $\mathcal W_z$ for the full plane defines an exact $(-1)$-shifted symplectic structure on $\mathbf Q_k$. In both cases the local form in the finite critical charts is~\eqref{chartform}.
\end{prop}
\begin{proof}
On a nilpotent test and a square-zero variation $(\dot z,\dot\eta)$ use
\[
 dF_{(z,\eta)}(\dot z,\dot\eta)-g_\ell(\eta,\dot z).
\]
Its differential is zero by~\eqref{naive} and~\eqref{primitive}. The identity $F(z,G(z))=\mathcal E(z)$ holds on a neighbourhood of the residual solutions. The function $F$ is invariant since the projection is natural under unitary gauges and lifted translations. A varying gauge contributes a gauge direction to $\dot z$, annihilated by $\eta\in\mathcal H_z$. A varying translation contributes a $\tau_U$ direction up to gauge, annihilated by $\eta\in\mathcal W_z$. The latter computation is valid on the presentation of Section~\ref{translate}. Lemma~\ref{analyticT} works also before target reduction by omitting the finite translation projections. Thus the operations respect arrows, including their module parts, and all simplex pullbacks. Lemma~\ref{evaluation} gives the asserted one-forms.

Use the fixed affine slice with tangent $H_0$ in Proposition~\ref{potential}, dropping the phase conditions in the unreduced case. In target order let $P_0$ be orthogonal projection to $H_0$. Its restriction to the moving target is an isomorphism near the reference point. In the unreduced case this follows at the centre from $\mathcal H_{z_0}=\ker d_{z_0}^*$. After the two phase conditions it follows from~\eqref{basictarget}. In both cases $-P_0G$ represents the gradient of the restricted negative energy. As in Proposition~\ref{potential}, write $V$ for the kernel and $z(u)=z_0+u+r(u)$ for the graph obtained by solving the complementary gradient equation. Thus $r$ takes values orthogonal to $V$, and
\[
 f(u)=-\mathcal E(z(u)),\qquad P_0G(z(u))=-\nabla f(u)\in V .
\]
In the finite chart the witness $p\in V$ with $\partial p=-\nabla f$ maps to $(P_0|_{\rm target})^{-1}p$. This is the inclusion with zero witness in the invertible block. Since the graph derivative takes values in the fixed slice, $\alpha_{\rm met}$ pulls back to
\[
 g_\ell(p,\delta u+\delta r)=\sum_i p_i\,\delta u_i .
\]
The correction contributes nothing to the two-form since $\delta^2 F=0$. We obtain~\eqref{chartform} with zero higher components. The local criterion in Section~\ref{forms} proves nondegeneracy, including after the finite quotient. The global form was defined before these choices.
\end{proof}

In these charts $f$ belongs to its analytic Jacobian ideal. In fact the pullback of $F$ is $\sum_i a_i(u)p_i$ for analytic coefficients $a_i$. Its internal differential is $-f$ by~\eqref{primitive}. Hence $f=\sum_i a_i\partial_i f$. This identity uses the normalization $f=-\mathcal E$ without adding a constant.

\paragraph{Translation Hamiltonians.}

Fix $k>0$ and the full transverse plane $L$. Let $U^\#$ denote the action vector of $U\in L$ for pullback by translations, so that its field part is represented by $\tau_U$ up to gauge. Define
\begin{equation}\label{moment}
 \mu(z,\eta)(U)=g_\ell(\eta,t_z U)=g_\ell(\eta,\tau_U)
 \quad\text{on }\mathbf{VW}_k .
\end{equation}
Here the action and pairing are taken on the quotient surface, and $t_z$ is as in~\eqref{basictarget}.

\begin{prop}\label{hamilton}
The map $\mu:\mathbf{VW}_k\to\mathbf Z^{-1}(L^\vee)$ is translation invariant and satisfies
\[
 \iota_{U^\#}\Lambda_Z=-\mu(U),\qquad
 \iota_{U^\#}\omega_Z=\delta\mu(U).
\]
Its homotopy fibre at zero is $\mathbf{VW}_{k,L}$, and the translation quotient of this fibre is $\mathbf Q_k$. The restricted primitive is the pullback of the one on $\mathbf Q_k$. Under the descent of Proposition~\ref{positive}, the inclusion of the five-dimensional reduced equation in the full equation agrees up to natural homotopy with inclusion of the zero fibre of $\mu$.
\end{prop}

\begin{proof}
The metric is invariant and $\partial\mu(U)=g_\ell(G,\tau_U)=0$ by Lemma~\ref{orth}. Thus~\eqref{moment} gives closed cycles on nilpotent charts and extends by Lemma~\ref{charttest}. Invariance of $F$ and the field component of $U^\#$ give the first contraction formula. The second follows by Cartan's formula since $\Lambda_Z$ is invariant. These identities may be evaluated by differentiating the action in a square-zero parameter on the analytic presentation of Section~\ref{translate}. They then extend by Lemma~\ref{evaluation}.

Define the invertible Gram map $C_z:L\to L^\vee$ by $(C_zU)(W)=g_\ell(t_zU,t_zW)$. Injectivity of $t_z$ was proved in Proposition~\ref{positive}. The decomposition
\[
 \eta\longmapsto
 \big(\eta-t_z C_z^{-1}\mu(z,\eta),\ \mu(z,\eta)\big)
\]
has inverse given by adding $t_z C_z^{-1}$ applied to the second entry. All the coefficients depending on $z$ are closed. The decomposition gives an equivariant product on nilpotent charts and hence on all tests. Thus the strict condition $\mu=0$ models the homotopy fibre. Proposition~\ref{quotstack} identifies its quotient, and the formula for $\Lambda_Z$ restricts to the operation used there in Proposition~\ref{sympVW}. On this fibre before taking the quotient the two-form has the translation directions in its kernel. For example, the tangent and obstruction dimensions there differ by two. On the full stack the mixed pairing of an ordinary translation $\tau_U$ with a witness variation $\epsilon\tau_W$ at a solution is
$4\pi^2|K|\epsilon\, U\cdot W$ by~\eqref{unified}.

There are two different complements to account for. The map to the full equation through the five-dimensional reduced target sends the stationary witness to $D_z\eta$, whereas the moment fibre uses $\eta$ itself. On the full stationary target put
\[
 q(\eta)(W)=\tfrac12 g_\ell(\eta,J_W\eta).
\]
This has degree $-2$. Skew-adjointness and the odd degree of $\eta$ give
\[
 \partial q(\eta)(W)
  =\tfrac12\big(g_\ell(G,J_W\eta)-g_\ell(\eta,J_WG)\big)
  =-g_\ell(\eta,J_WG),\qquad
 \sigma_z\eta=\mu(z,\eta)+\partial q(\eta).
\]
Identify $L^\vee$ with $L$ by its Euclidean metric. On $\mu=0$ use the witness
\begin{equation}\label{momentpath}
 \eta_\alpha=\eta-(4\pi^2|K|)^{-1}
       \partial\big(t_\alpha\,t_z q(\eta)\big)
\end{equation}
for each simplex map $\alpha:[j]\to[1]$, with $t_\alpha$ as in Lemma~\ref{charttest}. It stays in $\mathcal H_z$ and has differential $G$. Its endpoints are $\eta$ and $D_z\eta$. This is a simplicial homotopy compatible with gauges, translations and parameter maps. Extension preserves this homotopy. In particular the comparison of the pulled-back primitives does not require identifying the two complements away from the zeros.
\end{proof}

Thus the reduction has a description by Hamiltonians and a homotopy zero fibre in the stated tests. The computation specifies the action, its sign and the descended form directly.

\subsection{The circle integral at zero charge}\label{gold}

We now use the metric on the curve to compare two degree $-1$ forms. The comparison of stacks in Proposition~\ref{derivedzero} admits several choices on the odd coordinates. We determine which one identifies the symplectic forms.

Keep the three central labels fixed. Use $\mathcal X$ and its coarse manifold as in Section~\ref{global}. Represent tangent vectors by harmonic forms $u=\alpha+i h$ and $z=\gamma+i k'$ as in Section~\ref{modes}. Conjugation relative to the unitary real form is denoted by a bar, so $\bar u=\alpha-i h$. Define
\begin{align}
 g_{\mathcal X}(u,z)&=-\operatorname{Re}\int_\Sigma\tr(u\wedge *_\Sigma\bar z),
 &
 \Omega(u,z)&=-\operatorname{Re}\int_\Sigma\tr(u\wedge z),\notag\\
 \mathcal J_0 u&=*_\Sigma\bar u,
 &
 \Omega(u,z)&=g_{\mathcal X}(\mathcal J_0 u,z).
 \label{goldmetric}
\end{align}
We use this sign for the real Goldman form. The metric $g_{\mathcal X}$ is the one from $M$. Indeed the self-dual variation associated to $h$ is $w^\flat\wedge h-\dd x\wedge *_\Sigma h$, with squared norm $2|h|^2$, and the torus has volume one. The variation in the connection is $\alpha$.

Conjugation takes the flat differential of $\mathcal A$ to that of $\overline{\mathcal A}$. On one-forms the Hermitian adjoint is $- *_\Sigma d_{\overline{\mathcal A}} *_\Sigma$. Consequently $\mathcal J_0$ preserves harmonic representatives. The Hodge identities give $\mathcal J_0^2=-1$ and~\eqref{goldmetric}. The operator is real analytic on the tangent bundle by the harmonic identification in Section~\ref{global}. Equivalently it is the restriction of $J_{\pa_x}J_w$ from Section~\ref{identities}. In fact $J_w$ acts by $-i$ and $J_{\pa_x}$ by $-i\mathcal J_0$ in these coordinates. The two-form $\Omega$ is closed. Before quotienting, its expression on the affine space of complex connections is constant. On the flat locus integration by parts against a closed variation annihilates the infinitesimal gauge directions. Invariance then gives the claimed closed form on the stack, and the last identity in~\eqref{goldmetric} proves nondegeneracy.

Write
\[
 H(u_0)=\tfrac12\int_\Sigma |b|^2\,\vol_\Sigma
\]
at the harmonic pair $u_0=[a,b]$. This function is real analytic in the solution charts and insensitive to the scalar arrows. On the common presentation of Proposition~\ref{derivedzero} write $u_0$ for the closed base point and $\xi$ for its degree $-1$ tangent cycle. Define the five-dimensional primitive at zero charge by
\begin{equation}\label{zeroprimitive}
 \Lambda_0=-g_{\mathcal X}(\xi,\delta u_0)+\delta\big((dH)_{u_0}\xi\big).
\end{equation}
This formula defines an operation as in Lemma~\ref{evaluation}. The second summand fixes a primitive for comparison with a cut. The exterior derivative is symplectic, since the analytic fibre isomorphism $\xi\mapsto g_{\mathcal X}(\xi,-)$ reduces it to~\eqref{chartform} on a zero-potential chart. It applies even when the distinguished flow is dense.

\begin{lemma}\label{zerostation}
At every rational direction, the equivalence to the stationary model with its orbit label takes $\Lambda_Z$ at $k=0$ to~\eqref{zeroprimitive}.
\end{lemma}
\begin{proof}
On the zero-charge presentation the reconstructed fields and harmonic witnesses descend along the orbit after the central twist. This uses parallelism in the torus variables for the representatives of Section~\ref{modes}. The witness is gauge horizontal on $Z$, since it is horizontal on $M$ and both the adjoint data and the coefficients descend. The two reconstructions on $M$ therefore agree, with the labels converted by the circle quotient. This is an equality of maps on the common presentation, also on closed simplices.

For the product complex structure the K\"ahler form is $w^\flat\wedge\dd x+\vol_\Sigma$ in horizontal coordinates. Thus $s=0$, and the self-dual variations above also have zero scalar component. For a real harmonic tangent representative $v'$ the derivative of $M_y=0$ gives $R_y^*v'_y$ skew-Hermitian. Gauge horizontality makes it Hermitian, hence zero. This applies to the harmonic representatives used for the witnesses, by real linearity followed by extension of coefficients. It follows that $P_y\eta_y=\eta_y$ here. The first term of~\eqref{correction} now pairs the self-dual field with its variation with weight $1/2$. It is $\int_\Sigma (b,h_\xi)\,\vol_\Sigma=(dH)_{u_0}\xi$, writing $h_\xi$ for the variation of $b$. Both the central twists and the choice of gauge leave the result unchanged. The horizontal projection of a varying solution representative gives its harmonic tangent. Hence $\alpha_{\rm met}$ gives $g_{\mathcal X}(\xi,\delta u_0)$. This proves the identity on variations and thus on the stated tests.
\end{proof}

Use the positive orientation of $\T_x$. We specify the Betti form by integrating the surface form~\eqref{goldmetric} around this circle. This is the iterated integration convention for Betti mapping stacks, cf.~\cite[Theorem~2.5 and Corollary~2.6(4)]{PTVV}. We compute the integration in our real analytic model, so that the sign does not depend on an implicit identification of shifted complexes.

On the loop presentation of Section~\ref{betti} denote the odd vector by $\zeta$. The circle primitive and the integrated two-form are
\begin{equation}\label{circleform}
 \lambda_{\rm circ}=\Omega(\zeta,\delta u_0),\qquad
 \omega_{\rm circ}=\delta\lambda_{\rm circ}.
\end{equation}
To verify the formula, use a degree-one symbol $e$ on the left with $e^2=0$ and $\int_{\T_x}e=1$. The map $e\mapsto\dd t$ models the form on the interval with endpoints identified. Indeed polynomial forms with matching endpoint restrictions have constant degree-zero cohomology, and integration identifies their degree-one cohomology with $\R$ since every form of integral zero has a primitive with equal endpoints. On simplices of the circle this is $e\mapsto\dd t_\alpha$ of~\eqref{dtloop}. Thus the universal loop in these coordinates is evaluated at $u_0+e\zeta$. Relative parameter differentiation keeps $e$ fixed. Writing $u^i$ for coordinates of $u_0$, and $\Omega=\tfrac12\Omega_{ij}\delta u^i\wedge\delta u^j$ with repeated coordinate indices summed, the coefficient of $e$ is
\[
 \Omega_{ij}\,\delta\zeta^i\wedge\delta u^j
 +\tfrac12(\partial_k\Omega_{ij})\zeta^k\delta u^i\wedge\delta u^j
 =\delta\big(\Omega_{ij}\zeta^i\delta u^j\big).
\]
The last equality uses closedness of $\Omega$. This calculation uses the relative exterior algebra, with internal coefficients commuting past ordinary exterior degree and with the internal Koszul sign amongst themselves. The substitution is intrinsic since its correction is square-zero. The surface form is an ordinary closed form with no higher components, so taking the circle coefficient gives the strict closed lift in~\eqref{circleform}. Equivalently this calculation can be made on free test resolutions, leaving the circle form in the coefficient factor and differentiating only the test variables. The primitive is a cycle and the identities commute with restrictions and variations. Lemma~\ref{evaluation} extends the primitive, with its closed derivative, to all tests. The calculation pulls back from the coarse coordinates on each scalar branch by~\eqref{gerbe}.

\begin{prop}\label{rotate}
Replace~\eqref{dtloop} in the zero-charge comparison by
\begin{equation}\label{rotloop}
 \pi_X(u_0)+\dd t_\alpha\,\mathcal J_0\xi ,
\end{equation}
where $\pi_X$ projects to the coarse manifold of Section~\ref{global}. The resulting equivalence takes $\omega_{\rm circ}$ to $\delta\Lambda_0$. It has the same ordinary truncation. If $g\ge2$, the unmodified map~\eqref{dtloop} does not identify these two forms.
\end{prop}
\begin{proof}
The bundle automorphism $\mathcal J_0$ respects closed coordinates and every scalar arrow. It therefore gives an automorphism of the intermediate stack of pairs, including on arbitrary tests by extension. Since
$\Omega(\mathcal J_0\xi,\delta u_0)=-g_{\mathcal X}(\xi,\delta u_0)$,
the pulled-back primitive differs from $\Lambda_0$ by the explicit exterior differential in~\eqref{zeroprimitive}. Their closed derivatives agree. For the last assertion take a nonzero harmonic tangent $u$ at one of the irreducible examples of Section~\ref{zero}. Such tangents exist by Section~\ref{modes}. Evaluate at the zero witness on the ordinary variation $u$ followed by the odd variation $\epsilon u$. The unmodified loop gives $\epsilon\Omega(u,u)=0$ whereas the gauge pairing gives $\epsilon g_{\mathcal X}(u,u)\ne0$. Distinct pairings on these cohomology classes preclude a homotopy of the two forms.
\end{proof}

\subsection{Normalization on the mapping-torus cut}\label{comparecut}

We compare the unreduced forms, including the correction to their primitives. Return to the orthogonal cut $X$ of Section~\ref{cuts}, with the complex structure specified there. Denote the return time by $a_{\rm cut}=1/\sqrt N$ and the orbit length by $\ell=\sqrt N$. Thus the covering $X\to Z$ has degree $N=\ell/a_{\rm cut}$. The label $h$ records the central transport after $N$ returns. We choose the same twist as in Proposition~\ref{quot}. The adjoint fields, gauges and witnesses are unaffected by a central twist.

On $Z$ use the coordinates of~\eqref{kahform} and impose
\begin{equation}\label{common}
 s=0,\qquad M_y=0,\qquad
 \eta_s=0,\qquad R_y^*\eta_y=0 .
\end{equation}
Use the gauge arrows and the witness equation of the unreduced stationary stack. These conditions are the spatial version of~\cite[(4.6)]{Xing} with temporal component zero. We give the reduction on $Z$ so that the analytic comparison does not require an integral K\"ahler class.

\begin{lemma}\label{normal}
Inclusion of~\eqref{common} induces an equivalence onto the unreduced irreducible stationary stack on the tests of Section~\ref{tests}.
\end{lemma}
\begin{proof}
At a solution $s=M_y=0$. The field normals are $(s,M_y)$ in orders $m,m-1$. They are independent since $dM_y R_y h=-2\Delta_y h$ for Hermitian $h$ at that point. Here $\Delta_y$ preserves Hermitian sections by complex linearity and preservation of skew sections. The same independence holds in a gauge slice since the normal derivative kills gauge tangents there.

In the horizontal target use the normal rows
\[
 (\eta_y,\eta_s)\longmapsto
 \left(\tfrac12\big(R_y^*\eta_y+(R_y^*\eta_y)^\dagger\big),\ \eta_s\right)
\]
of orders $m-2,m-1$. At $s=0$ horizontality says $R_y^*\eta_y$ is Hermitian. At the reference point the first row is onto by using $R_y\Delta_y^{-1}$ on Hermitian inputs, and the scalar row is independent. These are analytic split rows nearby. Along the constrained fields their kernel is exactly the witness condition in~\eqref{common}. They annihilate $G$ there by~\eqref{kahform}.

On the field normals $(\dot s,\dot M)$ the derivative of these rows evaluated on $G$ at the solution is
\[
 (\dot s,\dot M)\longmapsto(-i\Delta_y\dot s,-i\dot M).
\]
Indeed $R_y^*g_y$ vanishes identically and multiplication by $-i$ identifies skew with Hermitian endomorphisms. This is an isomorphism in the displayed orders. The negative section $-G$ changes both signs. Use its two output rows as normal coordinates and straighten the other rows by the triangular change of Section~\ref{tests}. Their common zero in the normal variables is the constrained submanifold by uniqueness of the inverse. The inclusion sets the two normal coordinates and their witnesses to zero, hence is an equivalence by Lemma~\ref{charttest}. These inclusions are defined before slicing and respect gauge arrows. This proves descent.
\end{proof}

Pull back~\eqref{common} to $X$. The deck generator is the first return. In the normalized bundle description, invariant fields and arrows descend along this finite covering. Before killing $h$ the same assertion for adjoint objects follows by the chosen twist. Thus we obtain the stationary cut presentation of the five-dimensional stack with the given orbit label, by Lemma~\ref{normal} and Proposition~\ref{positive}. Conversely a fixed reference gluing on an irreducible stationary solution has $N$-fold return $h$ by Proposition~\ref{quot}. After the twist it is an honest cyclic lift, so its invariant variations are those on $Z$. This checks the identification of local presentations even when the original lift does not have order $N$.

On $X$ let the trace-dual witness $\Theta=(\Theta_0,\Theta_1)$ be specified by
\[
 \ell_\Theta(\alpha',\psi)
 =\int_X\tr(\psi\wedge\Theta_0-\Theta_1\wedge\alpha')
 =\frac1{\sqrt2}\big((\alpha',\psi),\eta_y\big)_{y,X}.
\]
Here $(\alpha',\psi)$ varies $(\bar\partial_a,\Phi)$, $\Theta_0$ has type $(0,2)$, and $\Theta_1$ is a $(0,1)$-form with values in the canonical line. The Hermitian pairing on $X$ has no time factor. This is the real-linear trace identification in~\cite[(4.7)]{Xing}, extended to graded coefficients. Write $\beta$ for $\bar\partial_a$ relative to a fixed origin, so only its variation is used. The real time-averaged cut primitive on this presentation is
\begin{equation}\label{average}
 \Lambda_{\rm av}
  =\operatorname{Re}\int_X\tr\big(
       \Phi\wedge\delta\Theta_0+\Theta_1\wedge\delta\beta\big).
\end{equation}
In fact the integrand in the time average of~\cite[(6.4)]{Xing} is stationary. Taking the component of Dolbeault degree two with the coefficients on the left gives~\eqref{average}. We can also use this formula to define the analytic cut operation directly.

\begin{prop}\label{compareprop}
Under the equivalences above, on the irreducible stack with fixed orbit label,
\begin{equation}\label{normalized}
 \Lambda_{\rm av}\simeq
 \frac{1}{2\sqrt2\,a_{\rm cut}}\Lambda_Z
 =\frac{\sqrt N}{2\sqrt2}\Lambda_Z .
\end{equation}
The same coefficient relates their closed derivatives. For $k=0$ one can replace $\Lambda_Z$ by $\Lambda_0$. If $\sqrt N$ is integral, this identifies the pullback of the real part of the algebraic Liouville form in~\cite[Theorem~E]{Xing} in the stated normalization.
\end{prop}
\begin{proof}
On the common presentation put $F_X=\operatorname{Re}\int_X\tr(\Phi\wedge\Theta_0)$. The product rule in~\eqref{average} gives
\[
 \Lambda_{\rm av}
 =\delta F_X-\operatorname{Re}\ell_\Theta(\delta y).
\]
Both terms can be read in the field metric. In particular
\[
 F_X=\tfrac1{\sqrt2}\operatorname{Re}((0,\Phi),\eta_y)_{y,X},
 \qquad
 \operatorname{Re}\ell_\Theta(\delta y)
     =\tfrac1{\sqrt2}\operatorname{Re}(\delta y,\eta_y)_{y,X}.
\]
Every integral here is $N$ times its value on $Z$ without the orbit weight. On~\eqref{common}, $P_y\eta_y=\eta_y$ and the scalar terms vanish. By~\eqref{kahform} and~\eqref{correction} the factors in $F$ and $\alpha_{\rm met}$ are each $2\ell$ times the real part of the corresponding unweighted integral on $Z$. The ratio is $N/(2\sqrt2\,\ell)$. This calculation with variations gives equality on the common presentation, and Lemma~\ref{evaluation} and descent give~\eqref{normalized}. It proves in particular that~\eqref{average} gives a cycle on this presentation. Lemma~\ref{zerostation} handles $k=0$.

For the last assertion use Section~\ref{cuts}. The cut has the required ample integral class, trivial determinant and cyclic algebraic action with a linearized ample line. The return is a generator of this finite group. The cover of the acting group in~\cite[Theorem~B]{Xing} retains the scalar return. Its Theorems~C--E compare on the same tests by the stationary constraint and the trace identification used above. Hence~\eqref{average} is the specified pullback. For the cut $X$ at nonintegral $\sqrt N$ we assert only the analytic formula.
\end{proof}

At zero charge, replacing $\mathcal J_0$ in~\eqref{rotloop} by
$\sqrt N\,\mathcal J_0/(2\sqrt2)$ matches the \emph{two-form} in the averaged convention. The difference of the corresponding primitives is the same multiple of the exterior differential in~\eqref{zeroprimitive}. At positive charge the averaged pairing on a translation and the corresponding witness at a solution is
\[
 \frac{\sqrt N}{2\sqrt2}\,4\pi^2 |K|\,\epsilon\, U\cdot W
 =\sqrt2\,\pi^2 N k\,\epsilon\, U\cdot W .
\]
For the cut $(p,q)=(3,4)$ this distinguishes the degree $25$ of the covering from the orbit length $5$.

There is also a discontinuity if one uses the first-return average to compare different directions. Fix a zero-charge irreducible harmonic pair in genus at least two and all three labels. Use the same harmonic coordinates and witnesses in~\eqref{zeroprimitive} for every angle. For even integers $m\ge2$ the vectors $(m^2-1,2m)$ are primitive, have length $m^2+1$, and approach the horizontal direction after normalization. All of these cuts are polarized. On a fixed unit tangent and its odd copy the coefficient in the averaged two-form is $(m^2+1)/(2\sqrt2)$, while at the horizontal direction it is $1/(2\sqrt2)$. Thus these averaged forms have no continuous extension in this identification. Multiplying by the return time gives the single form $\delta\Lambda_0/(2\sqrt2)$, which is defined at every angle.

The computations above fix the scale of the shifted forms. To obtain a numerical degree we will also need a choice of extension at infinity, as explained in Sections~\ref{degree9} and~\ref{lowcounts}.

\section{Stable pairs on the orbit surface}\label{stablesurface}

The circle quotient puts both the existence question at charge one and the construction of the positive-charge moduli space on the same surface. We first use the field equation to control subsheaves, then construct the algebraic spaces for the metric induced by the direction.

\subsection{The charge-one dichotomy}\label{unit}

We complete Theorem~\ref{mainangle}. Write $\alpha=1/\sqrt N$, let $p_C,p_\Sigma$ be the two projections of $Z=C\times\Sigma$, and use $d_C,d_\Sigma$ for degrees on the respective curve fibres. The degree for the product class is $d_C+\alpha d_\Sigma$. We often suppress pullbacks. The bundle on $Z$ will again be called $E$. Fix a nonvanishing holomorphic differential on $C$ so $K_Z=p_\Sigma^*K_\Sigma$.

By~\eqref{kahform} and the vanishing of $s$ at an irreducible solution, we have
\begin{equation}\label{holpair}
 F_a^{0,2}=0,\qquad \bar\partial_a\Phi=0,\qquad
 i\Lambda_\omega F_a=-[b_0,b_0^\dagger].
\end{equation}
The pair $(E,\Phi:E\to E\otimes K_Z)$ is slope stable. Thus every $\Phi$-invariant subsheaf of intermediate rank has negative degree. Indeed, off the singularities of a saturated invariant subsheaf $S$ let $P$ be its orthogonal projection. In the splitting with first summand $S$, $b_0$ is upper triangular by blocks. Thus $\tr(P[b_0,b_0^\dagger])$ is the squared norm of the off-diagonal block. The curvature formula for a holomorphic subbundle gives
\[
 2\pi\deg_\omega S
 =-\int_Z\bigl(|P b_0(1-P)|^2+|\bar\partial_a P|^2\bigr)\vol_Z .
\]
For the formula at singularities one may resolve the rational Grassmannian section by blowups~\cite[Theorem~1.0.1]{Wlod} and use the tautological bundle upstairs with the pulled-back K\"ahler form. Exceptional divisors have zero intersection with that form and the curvature integral off the exceptional set gives the displayed expression. Equality makes $P$ parallel and commuting with the field. It extends across the finite exceptional image by parallelism in the smooth bundle, contradicting irreducibility for an intermediate rank. The dual pair is stable as well, by taking annihilators.

\begin{lemma}\label{pushgap}
Let $k=c_2(E)[Z]>0$. For $L\in\operatorname{Pic}^0(C)$ put
\[
 A_L=p_{\Sigma*}(E\otimes L),\qquad
 T_L=R^1p_{\Sigma*}(E\otimes L).
\]
If their common rank is positive, then $\deg A_L\le-1$ and $\deg T_L\ge1$. If $k=1$, for every $L$ one has $A_L=0$ and $T_L$ has length one.
\end{lemma}
\begin{proof}
The ranks agree by Riemann--Roch on $C$. The torsion-free sheaf $A_L$ inherits a $K_\Sigma$-valued endomorphism by projection. Suppose $A_L$ is nonzero of nonnegative degree. Choose an invariant subsheaf $D$ of maximal slope and then minimal positive rank. The slopes are bounded above by the usual bundle bound and have bounded denominators. Saturation preserves invariance. Thus $D$ is a stable pair of nonnegative slope on $\Sigma$.

The pair $p_\Sigma^*D\otimes L^{-1}$ is stable on $Z$. On a general $\Sigma$ fibre a proper invariant subsheaf of smaller rank has strictly smaller slope, and on a general $C$ fibre its slope is at most zero. Both coefficients in the product degree are positive. The evaluation map from this pair to $E$ is nonzero. Stability forces an isomorphism. Indeed the image as a quotient has slope at least that of the source and as a subsheaf has slope at most zero. Equality forces full rank on both sides, and the determinant has no zeros since its divisor has degree zero. But the source has second Chern number zero. This proves $\deg A_L\le-1$ when the rank is positive.

Relative duality identifies $T_L^\vee$ with $p_{\Sigma*}(E^\vee\otimes L^{-1})$, up to the constant line of differentials on $C$. Equivalently one can dualize a two-term vector bundle complex computing the pushforward and take the kernel of the transposed differential. The dual pair gives
\[
 \deg T_L=-\deg T_L^\vee+\operatorname{length}(T_{L,\mathrm{tors}})\ge1 .
\]
By Riemann--Roch and Leray,
\[
 -k=\chi(Z,E\otimes L)=\deg A_L-\deg T_L .
\]
At $k=1$ the common rank must be zero. Now $A_L$ is torsion-free and the length assertion follows.
\end{proof}

\begin{prop}\label{gap}
For every $g\ge1$ and every rank $r\ge2$ the irreducible locus with $k=1$ is empty.
\end{prop}
\begin{proof}
Let $Q_L$ be the support of $T_L$ at $k=1$. Then
\[
 \mathcal O_\Sigma(Q_L)=(\det Rp_{\Sigma*}(E\otimes L))^{-1}
 \quad\text{in }\operatorname{Pic}^1(\Sigma).
\]
This line class is independent of $L$. Twisting by one point on $C$ changes the determinant by $\det E|_{\{x\}\times\Sigma}$ up to a constant line, and every divisor is a difference of effective divisors. A degree-one effective divisor on a positive-genus curve is unique in its linear system, since two distinct members give a degree-one map to the sphere. Thus $Q_L=Q$ for every $L$.

Choose $q\ne Q$. Top-degree base change gives $H^1(C,E_q\otimes L)=0$ for all $L$, where $E_q=E|_{C\times\{q\}}$. The same holds for $H^0$ by Riemann--Roch. Yet every degree-zero bundle $V$ of rank $r$ on $C$ has a section after some degree-zero twist. Choose $r$ linearly independent sections of $V(x)$, possible by Riemann--Roch. Their wedge has positive degree and vanishes at some $z$, allowing also the identically zero wedge. A nonzero constant linear combination is then a section of $V(x-z)$. This contradiction proves the claim.
\end{proof}

In genus zero the support in the preceding proof can move. We describe all the bundles at $k=1$, including the stability condition on that motion.

\begin{lemma}\label{lowvanish}
For $g=0,1$ every irreducible solution of~\eqref{holpair} has $\Phi=0$. This holds for any of the compatible area-one metrics in Section~\ref{intro}.
\end{lemma}
\begin{proof}
Give $K_Z$ an auxiliary Hermitian metric pulled back from $\Sigma$, with strictly negative contracted curvature for $g=0$ and flat for $g=1$. In the latter case choose a holomorphic unit frame. Write $c$ for the squared norm in this metric of a unit frame for the original one. The integrated Bochner formula for the holomorphic section $\Phi$ of $\operatorname{End}_0 E\otimes K_Z$, with the auxiliary connection on the last factor, gives
\[
 \|\nabla'\Phi\|^2
 =\int_Z\bigl(-c\,|[b_0,b_0^\dagger]|^2+
       (i\Lambda_\omega F_{K_Z})|\Phi|_{\rm aux}^2\bigr)\vol_Z.
\]
Indeed the endomorphism curvature acts by commutator and~\eqref{holpair} uses the original metric. This forces vanishing in genus zero. In genus one the coefficient in the flat frame is a parallel normal endomorphism. Its skew-Hermitian real and imaginary parts commute with the pair and are trace-free, so irreducibility forces both to vanish.
\end{proof}

\begin{prop}\label{unitruled}
On $C\times\mathbb P^1$ the stable bundles of determinant $\mathcal O$ and $k=1$ are given by the following data up to isomorphism.
\begin{itemize}
\item Choose $x\in C$ and a stable bundle $V$ of rank $r$ and determinant $\mathcal O_C(-x)$.
\item Choose a linear injection $\C^2\to V_x$ up to scale, with image contained in none of the hyperplanes $\ker(V_x\to M_x)$ from nonzero maps $V\to M$, $M\in\operatorname{Pic}^0(C)$.
\end{itemize}
These data exist for every $r\ge2$ and give stable bundles simultaneously for every product polarization.
\end{prop}
\begin{proof}
Use $\mathbb P(V)=(V\setminus\{0\})/\C^*$ for the space of lines. Take $\mathbb P^1=\mathbb P(\C^2)$ and denote the inclusion of the fibre over $x$ by $i_x$. The injection specifies a subline $\mathcal O(-1)$ in the constant bundle with fibre $V_x$, also in $V(x)_x$ after a scalar choice. Take its inverse image in $p_C^*V(x)$ under restriction to the fibre. Thus
\begin{equation}\label{modline}
 0\longrightarrow p_C^*V\longrightarrow E
 \longrightarrow i_{x*}\mathcal O(-1)\longrightarrow0.
\end{equation}
In a local frame this allows a simple pole in one direction. The bundle is locally free, with determinant trivial and $\operatorname{ch}_2(E)[Z]=-1$.

If $W\subset E$ is saturated of intermediate rank, then $F=W\cap p_C^*V$ is saturated in $p_C^*V$. Its two fibre degrees satisfy $d_C(F)\le-1$ and $d_\Sigma(F)\le0$. Passage to $W$ adds at most one to the first and leaves the second unchanged. Nonnegative degree requires the pair $(-1,0)$ for $F$ and a nonzero quotient $W/F$. In this case $F=p_C^*F_0$ for a saturated subbundle $F_0\subset V$. Indeed the classifying map to the Grassmannian on a general sphere fibre has Pl\"ucker degree zero, hence is constant, and saturation determines the extension from the generic point. Multiplication by a local parameter at $x$ shows that the moving line lies in $(F_0)_x$ at the generic point of the sphere and hence everywhere.

The degree-zero quotient $V/F_0$ is semistable, since a positive-degree subbundle would lift to a proper subsheaf of $V$ of nonnegative degree. It has a degree-zero line quotient by the section argument in Proposition~\ref{gap} applied to its dual, followed by semistability. This contradicts the hyperplane condition. Conversely if the image lies in such a hyperplane, the map to $M$ extends over the allowed poles to a surjection $E\to p_C^*M$, violating stability.

For existence and uniqueness of $V$ with this determinant, start with $\mathcal O_C(-x)$ and successively take the unique nonsplit extension of $\mathcal O_C$ by the previous stable bundle. Its extension space has dimension one by Riemann--Roch. A proper subbundle of nonnegative degree must project isomorphically onto $\mathcal O_C$, since a nonzero proper kernel has negative degree. This would split the extension. Conversely every stable $V$ of degree $-1$ and rank at least two maps onto each $M$ as above, uniquely up to scale. Riemann--Roch and stability give one map, and a zero of the map would make its kernel have nonnegative degree. For $M=\mathcal O_C$ the kernel is stable of degree $-1$, giving uniqueness by induction. These hyperplanes vary algebraically in at most one dimension by base change. Containment of a two-plane in a fixed hyperplane has codimension two in the Grassmannian when $r>2$ and is impossible when $r=2$. A permissible injection therefore exists.

To prove exhaustiveness put $U_j=p_{C*}E(j)$ and $T_j=R^1p_{C*}E(j)$, with twists on the sphere and $j=0,-1$. For every flat line $L$ on $C$, stability and Serre duality give
\[
 h^\bullet(Z,E(j)\otimes L)=(0,1,0).
\]
Here the dual twist on the sphere has degree $-2-j<0$, and the Euler characteristic is $-1$. Thus no $U_j$ has sections under any flat twist. If nonzero it has negative degree by the elliptic section argument and Riemann--Roch. Leray then forces degree $-1$ and $T_j=0$ since every flat twist of $T_j$ has both cohomology groups zero. Indeed such a sheaf has no torsion and cannot be a nonzero degree-zero bundle. The rank differences are $r(j+1)$, so $U_0$ has rank $r$, $U_{-1}=0$, and $T_{-1}$ has length one at some $x$. Every nonzero subbundle of $U_0$ has negative degree by the same argument, hence $U_0$ is stable.

The diagonal resolution on the two sphere factors, with kernel $\mathcal O(-1,-1)\to\mathcal O$, now gives~\eqref{modline} with $V=U_0$ by tensoring with $E$ and pushing along the first sphere. In particular $\det V=\mathcal O_C(-x)$. Locally the extension class is a map from $\mathcal O(-1)$ to $V(x)_x\otimes\mathcal O$. Local freeness requires it to be nowhere zero, equivalently the corresponding two columns are independent. Changing the identification of either term acts only by scalars. This recovers precisely the listed data.
\end{proof}

Apply Proposition~\ref{quot} with each orbit label. This completes the existence and exclusion assertions in Theorem~\ref{mainangle}.

\subsection{Low genus and the smooth bundle quotient}\label{logdeg}

Throughout this subsection $g=0$ or $1$, $k>0$ and the orbit label is fixed. Let $U$ denote the space of slope-stable bundles on $Z$ with determinant $\mathcal O$ and second Chern number $k$, for the actual product polarization. We first rigidify the scalar automorphisms. Let $B_0=C$ act by pullback under translations. When $\Sigma$ is flat elliptic we also allow $B_0=A=C\times\Sigma$. Set $b=\dim_\C B_0$. We use the real tangent orientation of~\eqref{cleanEuler} in both reductions.

\begin{prop}\label{cotopen}
The ordinary rigidified quotient is the real analytic orbifold underlying $[U/B_0]$. The reduction by the $2b$ Hamiltonians and translations on the rigidified stationary derived stack is equivalent, with primitive, to
\begin{equation}\label{cotident}
 T^*[-1]\bigl([U/B_0]_{\R}\bigr).
\end{equation}
Its base has complex dimension $2rk-b$ when nonempty. Here $T^*[-1]$ means the derived zero locus of the zero section of the real cotangent bundle with its tautological one-form.
\end{prop}
\begin{proof}
By Lemma~\ref{lowvanish} the ordinary solutions are precisely the irreducible ASD connections with $B_Z=0$. The slope correspondence identifies their rigidification with $U$. Simplicity gives $H^0(\operatorname{End}_0 E)=0$ and Serre duality gives $H^2(\operatorname{End}_0 E)=0$, since $K_Z$ has negative degree or is trivial. The K\"ahler identifications of Section~\ref{raising} now give vanishing of the last group of the ASD complex. In particular a variation of the two-form satisfying $d_a^*\beta=0$ vanishes. Thus the stationary equation is clean, and so is the five-dimensional equation by Lemma~\ref{linlemma}. Riemann--Roch with $\chi(\mathcal O_Z)=0$ gives $h^1(\operatorname{End}_0 E)=2rk$.

For the analytic assertion use the map to the $(0,1)$ part in a Coulomb slice and put this part in a complex gauge slice by $\bar\partial_a^*$. Inverting $\bar\partial_a^*\bar\partial_a$ on trace-free endomorphisms makes the slice map analytic. The integrability equation in the complex slice has surjective derivative by the $H^2$ vanishing. These are the local deformation coordinates of a simple bundle with fixed determinant. The derivative from the ASD slice is the real isomorphism of Section~\ref{raising}. Equivalently the inverse is given by solving $M_y=0$ in Hermitian gauge directions using $-2\Delta_y$ as in Section~\ref{comparecut}. Uniqueness up to unitary gauges makes these identifications compatible with translations and their lifts.

For $b=2$ we spell out why the reduction extends to the additional directions. All four constant horizontal vectors are parallel. The two additional Chern pairings vanish on the bundle of a descended solution, and hence throughout its configuration space. Thus~\eqref{unified}--\eqref{offs} give the splitting for $L=\operatorname{Lie}A$. The Gram matrix at a zero is $4\pi^2|K|I_4$. The proof of Lemma~\ref{analyticT} uses Fourier approximation and translated elliptic inverses, now in all four flat variables. The same square operator~\eqref{squareT} and estimates apply since the coefficients of the product metric are constant there. Replacing the two phase rows by four independent rows therefore gives the finite lift groups and charts of Proposition~\ref{quotstack}. The Gram splitting of Proposition~\ref{hamilton} removes all four witness components. The reduction in Theorem~\ref{mainhol} uses only the translations of $C$.

Here is the global map in~\eqref{cotident}, directed from the shifted cotangent to the reduced equation. At an ordinary solution take the representative of each tangent vector orthogonal to gauge and translation directions. These representatives are analytic in a local family, by the gauge inverse and the finite Gram inverse. They are the kernel representatives in the slice, and by self-adjointness also represent the cokernel. Identify a cotangent vector with the representative $\eta$ by the pairing $-g_\ell(\eta,\cdot)$. Use the same formula on closed odd coefficients and include this witness over the ordinary solution. This is intrinsic under change of lift, since differentiating a varying lift contributes only a gauge or translation vector. The maps therefore descend, with the finite stabilizer actions, and are defined on the tests of Section~\ref{tests} by analytic substitution.

To check equivalence, eliminate the invertible block in a finite critical chart. Cleanness makes the graph of ordinary solutions open in the kernel coordinates, so the residual gradient vanishes identically. Projection of the included witnesses to the residual target is an isomorphism at the chart centre and remains one after shrinking. The component in the invertible block is contractible by Lemma~\ref{charttest}. This proves a local equivalence and hence an equivalence of the descended stacks. Finally $F$ in~\eqref{correction} pulls back to zero since $s=\Phi=0$ on these families. Formula~\eqref{primitive} pulls back to the tautological one-form by the signed metric identification.
\end{proof}

We give the details allowing an irrational product class or a class on a wall. Write $H$ for the polarization in $\operatorname{NS}(Z)_\R$ in this discussion. In a compact neighbourhood inside the ample cone there are only finitely many possible nontrivial walls for slope semistability with our invariants.

Indeed for any \emph{fixed} torsion-free sheaf, the numerical determinant classes of subsheaves potentially of at least its slope in that neighbourhood are finite. For each rank embed the corresponding exterior power modulo torsion into a sum of copies of a sufficiently positive line, using the double dual. Taking determinants gives an effective difference from that fixed line class. Its intersection with some polarization in the neighbourhood is bounded above. Uniform ampleness then bounds its intersection with a fixed ample class, and small perturbations of that class in a basis of directions bound all coordinates. This also shows that for the fixed sheaf a real semistability test can be replaced by a nearby rational one preserving all relevant equalities and signs. In particular Bogomolov's inequality applies at a real semistable class by rational replacement.

At equality for a saturated subsheaf of rank $s$ in a semistable sheaf, both it and the quotient are semistable. If its determinant class is $D$, Bogomolov's inequality on the two terms and additivity of the Chern character give
\begin{equation}\label{wallbound}
 D\cdot H=0,\qquad -k\le\frac{D^2}{2s}+\frac{D^2}{2(r-s)},
 \qquad D^2\ge-2ks(r-s)/r .
\end{equation}
By the Hodge index theorem negativity on the orthogonal spaces is uniform on the compact neighbourhood. This bounds the lattice vectors $D\ne0$ independently of the sheaf. Along a segment starting at a stable class for a fixed sheaf, the first loss of stability occurs at such an equality, by the fixed-sheaf finiteness. A numerically zero class cannot cause a first change. Thus one may take a nearby rational point on the same wall face without changing stability. One may also take a nearby general rational ray $H'$ so that every $H$-stable sheaf stays stable and every $H'$-stable sheaf is $H$-semistable. In the latter assertion only an equality at the endpoint is possible.

We use here the usual projective moduli of Gieseker semistable sheaves, openness of slope stability and local freeness, and Bogomolov's inequality for torsion-free sheaves on smooth projective surfaces~\cite[\S\S2.3, 3.4, 3.A and 4.3]{HL}. In particular $U$ is a smooth quasi-projective variety. It is the fixed determinant, locally free, slope-stable open in the fixed determinant Gieseker moduli for the rational replacement, and also an open in the corresponding moduli for $H'$. The two descriptions agree by the moduli property on stable families.

For each elliptic factor $J$ in $B_0$ choose an origin $0$. We identify $x\in J$ with $\mathcal O_J([x]-[0])\in\operatorname{Pic}^0(J)$. In additive Picard notation, for $L\in\operatorname{Pic}^d(J)$,
\[
 t_x^*L=L-dx ,
\]
since pullback takes the divisor $[y]$ to $[y-x]$. For the projection $p_J:Z\to J$ use the determinant coordinate
\begin{equation}\label{detcoord}
 a_J(E)=(\det Rp_{J*}E)^{-1}\in\operatorname{Pic}^k(J).
\end{equation}
Its degree is $k$ since $\chi(Z,E)=-k$ and $J$ has genus one. The determinant of cohomology defines this morphism on families. Twisting the family by a line from its parameter space changes the determinant only by a line from that space, so the map descends to $U$. Translation by $x\in J$ changes the coordinate by $-kx$ and translations on the other factor preserve it.

Write $a=(a_J)_{J\text{ a factor of }B_0}$, so $a=a_C$ for $B_0=C$. Fix a value $a_*$ of this tuple, let $Y=a^{-1}(a_*)$, and put $G_0=B_0[k]$. The orbit derivatives surject onto the coordinate tangent spaces, so $Y$ is smooth of dimension $2rk-b$. Pulling back by the isogeny $x\mapsto a_*-kx$ trivializes the family as $B_0\times Y$ by translation. In particular
\begin{equation}\label{finitequot}
 [U/B_0]\simeq[Y/G_0],\qquad |G_0|=k^{2b}.
\end{equation}
The slice value does not affect the quotient. In general the action on $Y$ need not be free.

\subsection{Canonical pairs, polarization and Euler integrals in higher genus}\label{pairnum}\label{allweights}

Assume $g\ge2$, $r=2$ and $k>0$, and fix one orbit label. The reduction uses the two translations of $C$. On $Z=C\times\Sigma$ let $\mathcal P_k$ be the moduli space of locally free pairs
\[
 (E,\Phi),\qquad \det E\simeq\mathcal O,\quad c_2(E)[Z]=k,\qquad
 \Phi\in H^0(Z,\operatorname{End}_0 E\otimes K_Z)
\]
that are slope stable for the product class, with scalar automorphisms rigidified. Stability tests every saturated invariant line for strict negativity of its degree. We retain the scheme structure of the stable moduli space. Set
\begin{equation}\label{pairfibre}
 Y_{\rm H}=\{(E,\Phi)\in\mathcal P_k:(\det Rp_{C*}E)^{-1}=a_*\},
 \qquad Y_0=\{\Phi=0\}\subset Y_{\rm H},
\end{equation}
where $a_*\in\operatorname{Pic}^k(C)$ is fixed. Write $\nu_X$ for the intrinsic Behrend function of a complex scheme $X$~\cite{Be}. For a constructible integer-valued function $\rho$, $\chi_c(X,\rho)=\sum_n n\chi_c(\rho^{-1}(n))$. Define two numbers with the centre retained by
\begin{equation}\label{weights6}
 e_k=\frac{\chi_c(Y_{\rm H})}{2k^2},\qquad
 d_k=-\frac{\chi_c(Y_{\rm H},\nu_{Y_{\rm H}})}{2k^2}.
\end{equation}
Thus $-d_k$ uses the usual complex Behrend sign. The minus in $d_k$ makes it agree with the real Euler convention on a smooth slice of complex dimension $4k-1$. No sign adjustment depending on an individual stratum is made.

The field equations~\eqref{holpair} give precisely the vortex equation of the one-vertex one-loop quiver with twisting bundle $K_Z^{-1}$, vertex weight one and parameter zero. Indeed the morphism $K_Z^{-1}\otimes E\to E$ contributes the difference $b_0b_0^\dagger-b_0^\dagger b_0$ at the vertex. By the correspondence of \'Alvarez-C\'onsul and Garc\'ia-Prada~\cite[(2.2) and Theorem~3.1]{AGP} stable pairs admit a solution for the actual K\"ahler metric. The trace equation makes the metric on the trivial determinant constant, and scalar normalization fixes it. Uniqueness then gives the inverse on isomorphism classes to the construction in Section~\ref{unit}. Together with Proposition~\ref{quot} this identifies the irreducible solutions at the given orbit label with the stable pairs with trivialized determinant, before imposing the position constraint or dividing out the scalars. The scalar stabilizer before rigidification is $\mu_2$.

For clarity about algebraicity, the possible rank-one equalities in this argument have a particularly simple bound. For a line $L$ of fibre degrees $a,b$ the restrictions to $C$ define, after subtraction of a constant, a map $\gamma:\Sigma\to\widehat C=\operatorname{Pic}^0(C)$. Normalizing along the two axes expresses the mixed line as the pullback of the Poincar\'e line by $(\id_C,\gamma)$. Hence
\begin{equation}\label{mixed6}
 c_1(L)^2=2ab-2\deg\gamma,\qquad
 \deg_\omega L=a+\alpha b,\qquad\alpha=N^{-1/2}.
\end{equation}
The first identity follows from the square $-2$ on $C\times\widehat C$, with constant maps contributing zero. For any saturated line in $E$, $c_1(L)^2\ge-k$ since the quotient is a line times an ideal of points. The fixed-sheaf finiteness and Hodge index argument of Section~\ref{logdeg} now applies to invariant lines, with this bound in place of~\eqref{wallbound}. A rational polarization on the same face gives exactly the same stability condition.

For that polarization use the spectral construction on the total space of $K_Z$ as in Tanaka--Thomas~\cite[Proposition~2.2 and Lemma~2.9]{TT}. A pair corresponds to a sheaf finite over $Z$, with the fibre coordinate acting as $\Phi$. In a projective completion of the line bundle, tensoring a sufficiently positive base polarization with the infinity divisor gives an ample polarization restricting to the base polarization on the open. Thus the reduced Hilbert polynomials test invariant subsheaves. Slope stability implies Gieseker stability. We take the open of locally free pushforward and slope-stable pairs in the stable sheaf space with support disjoint from infinity, then fix determinant and trace. Openness for the invariant test follows from the usual bounded-quotient argument for slope stability~\cite[\S2.3]{HL}, since invariance of a kernel is closed on each relative Quot scheme. This gives the quasi-projective moduli used in~\eqref{pairfibre}, including its possibly nonreduced structure.

Translations and scaling $\Phi$ act algebraically and commute. As in~\eqref{finitequot}, pulling back the determinant coordinate along $x\mapsto a_*-kx$ gives $C\times Y_{\rm H}$. Thus the translation quotient is $[Y_{\rm H}/C[k]]$ after rigidification. This explains both factors in the denominator of~\eqref{weights6}. For comparison, Nesterov~\cite[\S3.1, (2)]{Nes} considers a determinant-preserving group of translations and tensor operations in a quasimap problem on a product with an elliptic curve. Our quotient uses translations alone. Also we integrate over the locally free slope-stable open, without the torsion-free boundary of a Gieseker moduli space.

\paragraph{Arbitrary rank.}
Take $g\ge2$, $r\ge2$ and $k>0$. Extend the definitions of $\mathcal P_k$ and $Y_{\rm H}$ in~\eqref{pairfibre} to rank $r$, testing stability on all invariant subsheaves of intermediate rank. We continue to use the locally free, trace-free, trivial-determinant problem. For clarity, write
\begin{equation}\label{rankcount}
 e_{r,k}=\frac{\chi_c(Y_{\rm H})}{rk^2},\qquad
 d_{r,k}=-\frac{\chi_c(Y_{\rm H},\nu_{Y_{\rm H}})}{rk^2}.
\end{equation}
Thus $d_{2,k}=d_k$. Before comparing the two integrals we verify that the moduli scheme is defined for the actual product degree, including irrational values of $\alpha$.

The moduli argument for rank two extends to arbitrary rank once one has the following rational replacement for slope stability. Work on a compact neighbourhood of the product class in the real ample cone of numerical divisor classes. For an ample class $H$ write $\mu_H$ for slope.

\begin{lemma}\label{wallpair}
For fixed $r,k$ only finitely many nonzero determinant classes of saturated invariant subsheaves can give equality at a semistable pair in this neighbourhood. Slope stability at the product class agrees with stability at a nearby rational class in the same face.
\end{lemma}
\begin{proof}
Let $(F,\phi)$ be a torsion-free semistable pair of rank at most $r$ and slope zero. Take the ordinary Harder--Narasimhan factors $F_i$ of the underlying sheaf, of ranks $r_i$ and slopes $\mu_i$. This filtration exists for the real class as well. The determinant bound for a fixed sheaf in Section~\ref{logdeg} gives a maximal slope, and one proceeds by taking the maximal-rank maximizer and iterating on the quotient. If a consecutive slope gap exceeds $K_Z\cdot H$, there is no map from the corresponding prefix to the complementary quotient tensored by $K_Z$. That prefix would be invariant and of positive slope. Thus every $|\mu_i|$ is uniformly bounded by $(r-1)K_Z\cdot H$.

By the ordinary Bogomolov inequality and the Hodge index theorem,
\[
 \operatorname{ch}_2(F)[Z]\le\sum_i\frac{c_1(F_i)^2}{2r_i}
 \le\frac{1}{2H^2}\sum_i r_i\mu_i^2.
\]
The difference between the rightmost and middle quantities is a sum of nonnegative terms
\[
 \sum_i\frac{-1}{2r_i}
       \left(c_1(F_i)-\frac{r_i\mu_i}{H^2}H\right)^2.
\]
At equality of slopes for an invariant subsheaf of a semistable pair, apply this to both the subsheaf and its quotient. They are semistable pairs of slope zero, and their second Chern characters sum to $-k$. Thus the displayed sums are uniformly bounded. Uniform negativity on $H^\perp$ and the slope bounds give bounded numerical classes for all the factors, proving finiteness. The fixed-sheaf and first-equality argument of Section~\ref{logdeg}, restricted to invariant subsheaves, proves the second assertion.
\end{proof}

Consequently the stable pair scheme and its determinant coordinate are available for the actual metric. The quiver correspondence used above applies in every rank. The coordinate again changes by $-kx$ under translation by $x\in C$. In particular the normalizations in~\eqref{rankcount} account for the isogeny of degree $k^2$ and the scalar group of order $r$.

\section{Holomorphic translation reduction}\label{holreduction}

There are two equations on the holomorphic side. Fixing a point of the Picard variety removes the translation parameter up to finitely many choices. A second equation removes its odd cotangent coordinate. We construct both equations on spatial fields and compare their simultaneous fibre with the algebraic reduction.

\subsection{The determinant fibre and cotangent reduction}\label{algred9}\label{picconventions}

We return to arbitrary $r\ge2$ and take $k>0$. The surface is the orbit quotient $Z=C\times\Sigma$ at a primitive direction $(p,q)$, with its actual degree $a+\alpha b$, $\alpha=N^{-1/2}$. We reduce by the elliptic factor $C$, even when $\Sigma$ is itself elliptic. The scalar centre is retained. Only one central orbit label is being considered.

Use derived affine tests $T=\operatorname{Spec} A$ for connective commutative dg algebras over $\C$ and \'etale descent. Write $T_0=\operatorname{Spec} H^0 A$. We first use bounded tests and for unbounded $A$ take the limit over the Postnikov truncations. All quotients of stacks, actions, fibres and fixed points here are homotopy coherent. In particular $X^{hG}$ is the limit of the action diagram over $BG$.

Here are details of the determinant conventions on these tests. Use the determinant of perfect complexes~\cite[Definition~3.1 and Proposition~3.2]{STV}. The pushforward along $\Sigma$ is perfect and commutes with derived base change. Indeed over an affine base a finite affine \v Cech cover of the separated curve computes the pushforward by a finite alternating complex and gives base change and a uniform upper cohomological bound. Reduction to the ordinary base gives a perfect complex by proper flat projection of a vector bundle on a projective curve. For an arbitrary ordinary affine base one can first descend the bundle to a finitely generated base, where coherent finiteness and the flat \v Cech complex of bounded length give perfection. For the derived base, a bounded-above module with perfect reduction to $H^0$ is perfect. Locally lift finite free generators of the highest cohomology and pass to the cone, repeating down to the bottom of the Tor amplitude of the reduction. At the last step lift a basis of the remaining locally free module. The residual cone is zero since a highest nonzero cohomology group would survive reduction.

The rigidified Picard functor of the elliptic curve is its ordinary smooth Picard scheme evaluated on derived tests. Indeed the normalized Poincar\'e bundle gives the comparison. It is an equivalence on ordinary tests after removing base lines. For square-zero lifts the complex governing line deformations is $R\Gamma(C,\mathcal O_C)[1]$ by the sequence of units. Removing the base line leaves $H^1(C,\mathcal O_C)$ in degree zero, and the Poincar\'e family induces the identity in these coordinates. Induction along the Postnikov tower proves the comparison. In particular preimages of a prescribed label under a pullback isogeny of elliptic Picard varieties remain discrete finite \'etale choices. Both twisting and base change in the determinant identities used below hold on the derived functors. For example, the rule for tensoring by a line is natural on filtered vector bundles, with exponent the rank. It respects composition of twists and extends with the virtual rank by the $K$-theory construction of~\cite[\S3.1]{STV}. The coordinate is insensitive to lines from the test, since the resulting factor is itself a base line.

Let $\mathbf B$ be the complex derived stack of rank-$r$ bundles on $Z$ with a determinant identification with $\mathcal O_Z$ and second Chern number $k$. For a family $E$ and projection $p_T:Z\times T\to T$ the tangent and shifted cotangent are
\begin{equation}\label{basecot9}
 \mathbb T_{\mathbf B,E}=Rp_{T*}\operatorname{End}_0 E[1],
 \qquad
 \mathbb L_{\mathbf B,E}[-1]=Rp_{T*}(\operatorname{End}_0 E\otimes K_Z).
\end{equation}
Indeed the determinant fibre removes the scalar summand by trace, and the second identification is relative Serre duality. We use the Serre trace normalized by Dolbeault integration. The algebraicity and perfection assertions are those of~\cite[Proposition~3.2]{Xing} with trivial group. The whole bundle stack is needed here. In a stable pair the bundle need not be stable, as the split examples in~\eqref{fixed6} show.

For a perfect cotangent complex write $T^*[-1]$ for the stack of sections of its shift by $-1$. Thus
\[
 \mathbf P=(T^*[-1]\mathbf B)^s
\]
is the stack of bundles with a derived trace-free canonical-line-valued field, restricted to stable geometric pairs. Its Liouville form $\lambda$ evaluates the shifted covector on the projected variation. Its exterior derivative is the canonical $(-1)$-shifted symplectic form~\cite[Theorem~2.2]{Cal9}. The stable open is algebraic at the given product degree. For $g\ge2$ use Lemma~\ref{wallpair} and the argument of Section~\ref{pairnum}. For $g\le1$ the first destabilizing term of an unstable bundle would be invariant, since the canonical line has nonpositive degree. On a semistable bundle a negative canonical degree excludes a field. For trivial canonical line simplicity of a stable pair forces the field to be scalar and then zero by trace. The open on geometric points is therefore the stable bundle locus in these cases, and the rational replacement of Section~\ref{logdeg} applies.

Let $\mathfrak c=\operatorname{Lie} C$, $G_k=C[k]$, and define
\begin{equation}\label{slices9}
 a:\mathbf B\longrightarrow\operatorname{Pic}^k(C),\quad
 a(E)=(\det Rp_{C*}E)^{-1},\qquad
 \mathbf D=\mathbf B\times_{\operatorname{Pic}^k(C)}\{a_*\}.
\end{equation}
Here $p_C$ includes the test factor in a family. The target is the Picard scheme, with no choice of a frame for $a(E)$. We continue to write $a$ for the map from $\mathbf P$. Write $V=V_{\rm odd}$ for the linear derived stack associated to $\mathfrak c^\vee[-1]$. Its points on a dg algebra $A$ are the space of degree $-1$ cycles with coefficients in $\mathfrak c^\vee$, including their homotopies. In particular $t_0V$ is a point.

The following description is the cotangent reduction of Anel and Calaque~\cite[Example~2.6 and Remark~2.7]{AC9} in coordinates adapted to the two determinants. We take the negative of covector evaluation as moment map to match~\eqref{moment}.

\begin{prop}\label{split9}
Put $\mathbf U=(T^*[-1]\mathbf D)^s$, where stability is read on the corresponding geometric pair. There are natural equivalences
\begin{align}
 \mathbf P\times_{\operatorname{Pic}^k(C)}\{a_*\}
      &\simeq V\times\mathbf U,\label{excess9}\\
 \mathbf R:=\big[(\mathbf P\times_{\mu_{\rm alg},V}\{0\})/C\big]
      &\simeq [\mathbf U/G_k]
       \simeq \big(T^*[-1]([\mathbf B/C])\big)^s ,
       \qquad \mu_{\rm alg}(u)=-\iota_{u^\#}\lambda .\label{quot9}
\end{align}
Here $u\in\mathfrak c$ indexes the components of $\mu_{\rm alg}$. The reduced primitive is the Liouville form $\lambda_{\rm red}$ of the right hand side. Its restriction to the finite cover is the Liouville form $\lambda_{\mathbf D}$ on $\mathbf U$.
\end{prop}
\begin{proof}
The identity $a(t_x^*E)=a(E)-kx$ holds in families by base change and the translation law on the degree-$k$ Picard scheme. The Picard comparison above identifies the rigidified derived Picard functor of a curve with the smooth scheme on derived tests. Thus the translation law is the pullback of an identity of morphisms of ordinary schemes, also on these tests. Base change of the finite \'etale map $C\to\operatorname{Pic}^k(C)$, $x\mapsto a_*-kx$, gives
\[
 C\times\mathbf D\xrightarrow{(x,F)\mapsto t_x^*F}\mathbf B .
\]
The inverse over the specified root $x$ uses $t_{-x}^*$. The deck transformations are $(x,F)\mapsto(x+h,t_{-h}^*F)$ for $h\in G_k$. The translation action of $C$ lifts to the first coordinate. In particular $[\mathbf B/C]\simeq[\mathbf D/G_k]$, and $\mathbf D$ has perfect cotangent by this product description.

Shifted cotangent commutes with \'etale pullback by the cotangent triangle. The pullback of $\mathbf P$ is consequently
\begin{equation}\label{coordinates9}
 C\times V\times\mathbf U,\qquad
 \lambda=\langle \xi,\theta_C\rangle+\lambda_{\mathbf D},\qquad
 \mu_{\rm alg}=-\xi ,
\end{equation}
where $\theta_C$ is the translation-invariant $\mathfrak c$-valued one-form equal to the identity at the origin and $\xi$ is the coordinate of $V$. These equalities are evaluation on the two summands of the product tangent. Stability on geometric points is independent of $\xi$, which explains the superscript $s$ on $\mathbf U$. The first formula~\eqref{excess9} is the restriction to $x=0$ with the specified root, retaining the covector of the ambient base. Restricting the primitive there kills the first summand in~\eqref{coordinates9}.

The derived zero fibre of $-\xi$ simply removes the factor $V$. Taking the translation quotient removes $C$, leaving the indicated $G_k$-quotient. The corresponding \'etale cotangent identity for $\mathbf D\to[\mathbf D/G_k]$ proves the last equivalence in~\eqref{quot9}. The primitive on the zero fibre is pulled back from $\lambda_{\mathbf D}$, compatibly with the deck action. This proves the claim on forms, including the closed lifts obtained by exterior differentiation.
\end{proof}

For rank two and $g\ge2$ the stack $\mathbf M$ of Section~\ref{fixedder8} is the left side of~\eqref{excess9}. Its classical truncation agrees with that of $\mathbf U$. But on the marked square-zero test $\C\oplus\C[1]$ the factor $V$ contributes a copy of $\mathfrak c^\vee$ to $\pi_0$ of the lift space. Its tangent is concentrated in cohomological degree one. Thus the determinant fibre alone has virtual dimension $-1$ in complex dimensions. In particular the ordinary isomorphism of truncations cannot justify using that entire fibre as the shifted symplectic reduction.

\begin{lemma}\label{qs9}
For $g\le1$ let $Y_{\rm H}$ denote $Y$ of Section~\ref{logdeg} with $B_0=C$. The stacks $\mathbf P$, $\mathbf U$ and $\mathbf R$ are quasi-smooth on their stable loci, of virtual dimension zero. The truncation of $\mathbf U$ is the scalar gerbe of the slice $Y_{\rm H}$ and the truncation of $\mathbf R$ is its quotient by $G_k$, with the full lift groups.
\end{lemma}
\begin{proof}
At a geometric stable pair the tangent to $\mathbf P$ is the shifted derived global sections of the two-term complex $\operatorname{End}_0E\to\operatorname{End}_0E\otimes K_Z$ in degrees zero and one, with differential $[\Phi,\cdot]$. Its possible degrees are $-1$ through $2$. The first group vanishes by trace-free simplicity and the last by Serre duality. The middle groups are dual, giving virtual dimension zero. The cotangent is perfect by~\eqref{basecot9} and the cotangent triangle of the stack of sections. The fibrewise amplitude bound hence applies in families. The same tangent bound holds for $\mathbf U$ by splitting off the dual pair $\mathfrak c\oplus\mathfrak c^\vee[-1]$ in~\eqref{coordinates9}, and for $\mathbf R$ by finite \'etale descent. The truncation assertions follow from~\eqref{excess9} and~\eqref{quot9}. A quotient by $G_k$ of a gerbe retains the lifts of a stabilizing translation, without choosing a splitting of their extension.
\end{proof}

\subsection{The stationary correspondence before reduction}\label{bridge9}

We first compare the stationary equation with $\mathbf P$, before fixing either the determinant of cohomology or the translation moment. The return used for this step is the identity on $Z$. In particular the comparison does not require an integral K\"ahler class for the orthogonal cut $X$.

For a complex algebraic stack in this section the subscript $\R$ denotes analytic realization on the real tests of Section~\ref{tests}. On the good truncation $A_{\langle i\rangle}$ of a test sheaf $A$, evaluate on the complexified algebra of sections over each open, imposing stability at the residue points. Hypersheafify, take the limit over $i$ and then take sections, as in~\cite[\S1.2]{Xing}. This convention keeps the real parameters. It does not take the complex Taylor extension of the real equations. We use the same letter for an algebraic one-form and its evaluation with the analytic chain rule.

\begin{prop}\label{statkh9}
With $G_k$ acting by the constant translations on $Z$, there is a $G_k$-equivariant equivalence and a comparison of primitives
\begin{equation}\label{statpr9}
 F:\mathbf{VW}_k\xrightarrow{\ \sim\ }\mathbf P_\R,\qquad
 \Lambda_Z\simeq 2\sqrt2\,\ell\, F^*\operatorname{Re}\lambda ,
 \qquad \ell=\sqrt N.
\end{equation}
It induces the usual correspondence of pairs on geometric points and is the identity on the scalar band. We use equivariance for the finite group and naturality on ordinary points under all translations.
\end{prop}
\begin{proof}
We factor the comparison through the spatial Dolbeault equation. The two arrows can use different metrics.

\paragraph{The holomorphic arrow.}
Use the same complex surface $Z$. Choose a rational polarization giving precisely the same stable pairs as the actual class, as in Section~\ref{algred9}, and scale it to an ample integral class. One can take a product class since on the product ray a nonconstant wall equation in the ratio has rational coefficients. If the given ratio is irrational, finitely many wall equations suffice near it, and all equalities at that ratio hold identically on this ray. The auxiliary metric can be taken translation invariant along $C$.

Apply the holomorphic arrow of~\cite[Theorem~D and \S5]{Xing} with this integral class, $f=\id_Z$, trivial determinant line and lift, and the trivial algebraic acting group. In the notation of~\cite[(1.4)]{Xing} the covering group is then $\Z/r$. Take the identity return component. Its bundles have just the trivial character. Indeed the character projections decompose a linearized family, and a summand of rank zero at all residue points vanishes locally by Nakayama, also for vector bundles on derived tests. Equivalently this is the trivial-character open on the ordinary truncation. The invariant endomorphism and field complexes are unchanged. Thus the algebraic target of that arrow is precisely $\mathbf P$. Choosing this component is a way of applying the stationary comparison. It does not impose a new return constraint on the original five-manifold, where we have already separated the orbit label.

More explicitly, the source of the holomorphic arrow is the spatial model of~\cite[\S1.3]{Xing}. In a reference Dolbeault frame with operator $\bar\partial_0$ it has
\[
 D'=\partial+\bar\partial_0+\beta',\qquad (D')^2=0,\qquad
 [D',\Psi]=0 .
\]
Here $\partial$ is the test and simplex differential, and $\beta',\Psi$ have total degrees one and zero respectively, including Dolbeault degree. The bundle coefficients have trace zero and the field has values in $K_Z$. One uses complex frame changes with the determinant fixed. The metric enters this model only through the norms and frames. On the compact surface these norms at each fixed order are equivalent. A change of the reference pair changes the affine origin, and changes of frame use the same complex gauge arrows. Thus changing the auxiliary metric leaves this arrow available for our spatial model.

\paragraph{The metric arrow.}
Use the actual metric from now on. Lemma~\ref{normal} gives the constrained presentation~\eqref{common}. On ordinary fibres use the quiver correspondence of Section~\ref{pairnum}, including the normalization of the determinant metric. To see the assertion in a family, choose a frame near a reference point and solve $M_y=0$ by a Hermitian gauge correction. The derivative on traceless Hermitian parameters is $-2\Delta_y$ at the solution, invertible by~\eqref{kahform} and simplicity. The analytic inverse theorem applies in ambient parameters and the result descends modulo the parameter ideal. A complex arrow between moment zeros is unitary. At the reference point this follows from uniqueness of the normalized metric. In a germ, polar decomposition followed by uniqueness of the Hermitian correction gives the assertion also with nilpotents. 

For clarity, the comparison on witnesses is the last arrow of~\cite[(4.6)--(4.7), Propositions~4.6--4.7]{Xing}. Set the temporal variable to zero and use the trace-dual witness $\Theta$ determined by
\begin{equation}\label{thetaz9}
 \int_Z\tr\big(\psi\wedge\Theta_0-\Theta_1\wedge\alpha'\big)
     =\frac1{\sqrt2}\big((\alpha',\psi),\eta_y\big)_y .
\end{equation}
Extend over real test coefficients as in Section~\ref{comparecut} and set the spatial degree-three variable to zero. The witness equation on~\eqref{common} is $\partial\eta_y=-\sqrt2 g_y$. The trace pairing carries its right hand side to minus the holomorphic curvature and field equations. Integration by parts identifies the next row on $\Theta$ with the condition that the functional in~\eqref{thetaz9} vanish on $R_y$, precisely $R_y^*\eta_y=0$. This holds before imposing integrability.

In the linear comparison the additional complex gauges modulo the unitary ones are Hermitian parameters. They map to variations of the moment equation by $-2\Delta_y$. The quotient of the trace-dual equation row by the image of the constrained witnesses maps isomorphically to the last row, by the same integration by parts and the right inverse $R_y\Delta_y^{-1}$ of $R_y^*$. Both blocks have bounded contractions in the orders of Lemma~\ref{normal}. These contractions are analytic over the entire ordinary parameter germ. They remain contractions on tensoring with the complex of any successive layer of the test ideal, by~\cite[Lemma~4.2]{Xing}. The obstruction and lift argument of~\cite[Lemma~4.3 and Proposition~4.7]{Xing} therefore applies to the constrained arrow. At each step the errors correspond, and the complexes of corrections and their higher homotopies are quasi-isomorphic. Ambient changes of frame lift in exponential coordinates. This gives the equivalence over the groupoid of ordinary reductions and hence after descent, including on nonsplit tests. The extension of Section~\ref{tests} and~\cite[\S5.3]{Xing} gives~\eqref{statpr9} on all tests.

\paragraph{Constant translations and forms.}
The constraint and trace operations commute with translations and frame changes. For the holomorphic arrow, the local comparison~\cite[(5.2), Proposition~5.3]{Xing} is by restriction, evaluation of regular functions and the Dolbeault resolution. To retain the finite action, take the cover together with all its $G_k$-translates, keeping indices even when two opens coincide. Include their intersections and all changes of frame. The evaluation maps commute with pullback and the group permutes this diagram with its composition law. Partitions of unity and bounded inverses used to check an equivalence are not part of these maps. This gives equivariance of the comparison with the bundle arrows retained. On ordinary points the same argument works for any fixed translation.

By~\cite[Theorem~E and Proposition~6.2]{Xing} the spatial primitive is evaluation of the algebraic Liouville form with the stated Serre trace. On~\eqref{common} its real part is
\[
 \operatorname{Re}\int_Z\tr\big(\Phi\wedge\delta\Theta_0+
                                      \Theta_1\wedge\delta\beta'\big).
\]
By the product rule and~\eqref{thetaz9} this equals $(\delta F_{\rm corr}-\alpha_{\rm met})/(2\sqrt2\,\ell)$, where $F_{\rm corr}$ and $\alpha_{\rm met}$ denote the correction~\eqref{correction} and the metric one-form of~\eqref{naive}. This is exactly the calculation of Proposition~\ref{compareprop} with integration on $Z$ instead of $X$. No covering factor enters. The identity on square-zero variations is compatible with the finite action. Lemma~\ref{evaluation} gives the comparison of forms. In particular~\eqref{normalized} gives $\Lambda_{\rm av}\simeq N F^*\operatorname{Re}\lambda$ for the averaged cut.
\end{proof}

\subsection{A holomorphic position from the spatial equations}\label{pos10}

A realification forgets part of the structure of a complex stack. We ask how to recover that structure from the fields. We first give a construction on complex analytic tests, using a family of operators on $\Sigma$ to fix the position and a first derivative on $C$ to impose the moment equation. Later we give a second real two-form directly on the gauge stack. The algebraic comparison will verify both constructions.

Keep $k>0$, $r\ge2$, one orbit label and the reduction by $C$ alone. In particular $L$ is the real translation plane and $G_k=C[k]$. Use the complex version of Section~\ref{tests}, with holomorphic substitution and residue $\C$. For a complex analytic stack $\mathcal X$ write $\mathcal X_\R(A)=\mathcal X(A\otimes_\R\C)$, suppressing the underlying space of the test. For a complex algebraic stack we denote its complex analytic realization by a superscript $\mathrm{an}$. This gives the convention of Section~\ref{bridge9} on restriction to real tests. At a real point of the parameter space the residue of the complexified test is $\C$. No fixed-point condition is imposed.

Use the constrained stationary fields on the quotient surface $Z=C\times\Sigma$. Separate the equations $F_a^{0,2}=0$, $\bar\partial_a\Phi=0$ from the choice of Hermitian metric. On complex tests the system including its witnesses is the spatial system of~\cite[\S1.3]{Xing} with identity return. Write $\mathcal H$ for its stack. In a reference frame its equations are
\begin{equation}\label{dol10}
 D'=\partial+\bar\partial_0+\beta',\qquad (D')^2=0,\qquad [D',\Psi]=0 .
\end{equation}
Here $\partial$ includes the simplex differential. The endomorphism coefficients of $\beta'$ and the $K_Z$-valued endomorphism coefficients of $\Psi$ are trace free. In Dolbeault degree $i=0,1,2$ they have coefficient degrees $1-i$ and $-i$ and Sobolev orders $l+1-i$ and $l-i$ respectively. The canonical line has degree zero in this grading. Take simplex-constant stable pairs modulo the test ideal, with the given charge and trivialized determinant. Allow complex determinant-preserving changes of frame of total and Dolbeault degree zero, acting by conjugation of the operators. Conjugation differentiates the frame. Use the nerve, descent and extension of Section~\ref{tests}.

The maps to be constructed are holomorphic in the coefficients. One can start at arbitrarily high finite $l$ and lower it in the output. Indeed the inclusions of orders are equivalences by~\cite[\S6.1]{Xing}. The linear comparison there contracts the cone of the inclusion at a smooth point by elliptic splitting, inverts a small perturbation on the ordinary parameter germ and then uses the successive test ideals. We use this also for the real spatial presentation, as in Section~\ref{bridge9}. On nilpotent charts inversion of a family of invertible operators is holomorphic on ordinary lifts and uses the finite inverse series in the remaining increments.

Write $F_h$ and $F_{\rm alg}$ for the metric and holomorphic comparisons of Proposition~\ref{statkh9}, respectively, in the factorization
\begin{equation}\label{arrows10}
 \mathbf{VW}_k\xrightarrow{F_h}\mathcal H_\R,\qquad
 \mathcal H\xrightarrow{F_{\rm alg}}\mathbf P^{\rm an}.
\end{equation}
Both arrows are equivalences and $F=(F_{\rm alg})_\R\circ F_h$. We use their compatibility with finite translations. The position construction itself uses neither arrow.

Choose a reduced divisor $\mathfrak b$ of sufficiently many points on $\Sigma$. We require
\begin{equation}\label{acyc10}
 H^1(\Sigma,E|_{\{x\}\times\Sigma}(\mathfrak b))=0
 \quad\text{for every residual bundle and every }x\in C .
\end{equation}
Such a common choice exists. The stable pairs form a bounded family by Sections~\ref{logdeg} and~\ref{pairnum}. Take a finite type presentation carrying families and include the parameter $x$. Over a finite affine cover of the parameter scheme, one common twist by a power of a very ample line on $\Sigma$ makes the bundles globally generated by~\cite[Tag 01Q3, (7)]{Stacks10}. Each fibre is thus a quotient of a sum of copies of a fixed negative line. After a further sufficiently large twist those lines have vanishing $H^1$ by Serre duality, which passes to the quotients on a curve. Take a reduced divisor of the resulting degree. The choice of a common divisor simplifies the construction. The same argument works locally by openness of surjectivity and compactness of $C$.

Here and below use finite regularity in the horizontal variables, for instance $C^{3-p}$ coefficients in horizontal form degree $p=0,1$. On sections of $E(\mathfrak b)$ use the fixed Dolbeault operator on the twisting line. Split the resulting operator by vertical Dolbeault degree along $\Sigma$ as
\[
 D'_{\mathfrak b}=D_h+V_{\mathfrak b}.
\]
The first summand preserves vertical degree and includes $\partial$. The second increases vertical degree by one. In particular the mixed component of $\beta'_2$ belongs to $V_{\mathfrak b}$. Over the graded ring of test and simplex coefficients with the $(0,*)$-forms of $C$, $V_{\mathfrak b}$ is graded linear of degree one. The only vertical degrees are zero and one. Thus
\[
 D_h^2=0,\qquad D_h V_{\mathfrak b}+V_{\mathfrak b} D_h=0 .
\]
In what follows the kernel $K_{\mathfrak b}$ is taken from vertical degree zero to vertical degree one. Write $J_{\mathfrak b}$ for the sum of the restrictions of $E(\mathfrak b)$ to the points of $\mathfrak b$, viewed over $C$ with the restricted horizontal differential. The line we need is
\begin{equation}\label{posline10}
 \mathcal L_{\mathfrak b}=(\det K_{\mathfrak b})^{-1}\otimes\det J_{\mathfrak b}.
\end{equation}

\begin{lemma}\label{line10}
The kernel $K_{\mathfrak b}$ is locally graded free on degree-zero generators, of rank $r(\deg\mathfrak b+1-g)$. Its horizontal differential induces a flat total Dolbeault operator on~\eqref{posline10}. These constructions respect changes of frame, simplex maps and base change on nilpotent charts. On an ordinary point $\mathcal L_{\mathfrak b}$ represents $a(E)$.
\end{lemma}
\begin{proof}
At a residual parameter and $x\in C$ the vertical operator is a surjective Dolbeault operator by~\eqref{acyc10}. Choose a closed complement of its kernel in vertical Sobolev order $h$, say $h=4$, with target order $h-1$. Use local smooth bundle identifications in the $C$ direction. The restricted operator remains invertible near this point. For the term of positive horizontal form degree this follows also from the square-zero horizontal ideal. If $Q$ denotes the resulting right inverse with image in the chosen complement, the kernel is the graph given by $u\mapsto u-QV_{\mathfrak b}u$ on the original kernel. These are graded coordinates because $QV_{\mathfrak b}$ has degree zero. The rank follows from Riemann--Roch on $\Sigma$, where $E$ has degree zero.

Here the spatial differentiations need only finitely many orders. For example, start with $l\ge20$. Sobolev embedding on the compact four-manifold gives at least six continuous derivatives in $C$ with values in vertical $H^{h+1}$ for the coefficients. The inverses in orders $h,h+1$ agree on the common domain by uniqueness on a common complement, chosen by projection off the smooth reference kernel. Differentiating the inverse uses $dQ=-Q(dV_{\mathfrak b})Q$ in the fixed complement. Hence the kernel frames have more than two continuous horizontal derivatives, and the horizontal calculations can be made in the lower order. These estimates hold for analytic parameters by bounded multiplication and inversion. They also apply to the simplex operations after finite expansion. The choices only exhibit local freeness of an intrinsic kernel, so the descriptions glue and commute with substitution.

Anticommutation preserves the kernel under $D_h$. Its square is zero there, and the induced line operator in a local basis adds the trace of the matrix part to the coefficient differential. The trace of a graded commutator vanishes, giving flatness. Restriction to a point of $\mathfrak b$ is compatible with the horizontal differential since the latter preserves vertical degree and has no vertical derivative. A frame change of Dolbeault degree zero intertwines both parts separately. At an ordinary point the kernel with its induced Dolbeault operator is the direct image of $E(\mathfrak b)$. Its holomorphic sections are exactly sections holomorphic in both variables. Applying the determinant~\cite[Tag 0FJW]{Stacks10} to
\[
 0\longrightarrow E\longrightarrow E(\mathfrak b)\longrightarrow E(\mathfrak b)|_{C\times\mathfrak b}
       \longrightarrow0
\]
and using~\eqref{acyc10} proves the last assertion. In particular the line has degree $k$ on $C$.
\end{proof}

We spell out the operation on a differential graded line. Simply taking its isomorphism class at the vertices would lose the homotopies needed for the position fibre.

\pagebreak[3]
\begin{prop}\label{positionmap10}
There is a $G_k$-invariant map on complex analytic tests
\[
 p_{\mathfrak b}:\mathcal H\longrightarrow\operatorname{Pic}^k(C)^{\rm an}
\]
given by~\eqref{posline10}. At ordinary complex points it is $a(E)$ and hence satisfies $p_{\mathfrak b}(t_x^*E)=p_{\mathfrak b}(E)-kx$ for $x\in C$.
\end{prop}
\begin{proof}
Use a fixed holomorphic line $L_*$ in the class $a_*$. Locally on the test, identify the underlying graded line in~\eqref{posline10} with that of $L_*$. Such identifications exist on each simplex. At a residue this follows from equality of degrees. Identify nearby graded lines in horizontal regularity $C^{3-p}$ by lifting a smooth reference isomorphism in local frames and adding the lifts with a partition of unity on $C$. The result is invertible after shrinking, by compactness and nilpotence. The ordinary lift can be taken constant on the simplex. We may include all these choices as markings, retaining all arrows between the underlying objects. Forgetting the markings is then a local equivalence of groupoids in every simplex degree and hence after realization.

In this identification the differential is $\partial+\bar\partial_{L_*}+c+u$, with $c$ of horizontal degree zero and $u$ of horizontal degree one. Write $P$ for projection of $(0,1)$-forms to their harmonic part on the flat elliptic curve. Flatness gives $\partial Pu=0$ since the remaining term in horizontal degree one is $\bar\partial$-exact. Use the usual presentation of $\operatorname{Pic}^k(C)$ with origin $L_*$ by harmonic forms modulo the lattice of $P(f^{-1}\bar\partial f)$ for maps $f:C\to\C^*$, using the Dolbeault normalization of the exponential sequence~\cite[VI, (9.4)--(9.6)]{Dem}. Indeed the exponential gauge removes the exact part of a Dolbeault form, and the components of maps to $\C^*$ give the period lattice. These are holomorphic local coordinates since the family of Dolbeault operators obtained by adding harmonic forms is holomorphic and its derivative gives $H^1(C,\mathcal O_C)$. On derived tests the coordinates are closed cycles of degree zero by Section~\ref{tests} over $\C$.

A graded line change has the form $g=g_0(1+b)$ with $b$ of horizontal degree one and coefficient degree $-1$. With right pullback the change of $Pu$ is
\[
 P(g_0^{-1}\bar\partial g_0)+\partial P b .
\]
The first term is a constant lattice element. Indeed divide by a fixed representative at the residue and take a local logarithm of the remaining factor, using nilpotence for simplex increments. The second term matters on a simplex. For a string of arrows let $b_{0i}$ be the horizontal correction of the composite change from the initial marking to the $i$th in the right pullback convention. Put $b_{00}=0$. In barycentric coordinates output, relative to $a_*$,
\begin{equation}\label{nervepos10}
 Pu_0+\partial\left(\sum_i t_i P b_{0i}\right)
      \pmod{\text{periods}} .
\end{equation}
Here the total differential includes the new simplex differential and we take the diagonal with any existing simplex. Since the corrections add under products, changing the initial vertex preserves the formula modulo periods. All other faces restrict the sum, and degeneracies add the repeated weights. This gives the required map on the nerve.

For $h\in G_k$ choose holomorphic identifications $t_h^*L_*\simeq L_*$. Their composition defects are constant scalars and contribute nothing in~\eqref{nervepos10}. Both the vertical construction and the line calculation commute with these translations, since $P$ is translation invariant. Equivalently one may use the same formula on strings including the translations, pulling the forms to the initial copy of $C$. This proves coherent invariance. Descent and the chart extension over $\C$ now give the map on all tests. The last assertion follows from Lemma~\ref{line10} and the ordinary Picard translation law.
\end{proof}

We will need agreement with the algebraic determinant on complex points only. The proof of the comparison below does not infer agreement of two operations on derived families from their agreement on points.

\subsection{The complex translation moment}\label{jets10}

Write $\mathfrak c=\operatorname{Lie}C$ and let $I_C$ be the complex structure of the real translation plane $L$. We identify $U\in L$ with $U^{1,0}\in\mathfrak c$ so that $(I_CU)^{1,0}=iU^{1,0}$. On $\mathcal H$ use the spatial primitive
\begin{equation}\label{liou10}
 \lambda_{\rm sp}(\dot\beta',\dot\Psi)
      =\int_Z\tr(\Psi\wedge\dot\beta').
\end{equation}
The displayed operation uses the Dolbeault degree-two component and extended frames. Its meaning on the nerve, and its agreement with the cotangent primitive under the second map of~\eqref{arrows10}, are given by~\cite[Theorem~E and Proposition~6.2]{Xing}. The verification in Section~\ref{bridge9} applies on the identity component of the return.

Let $v$ be a constant complexified translation vector. We use $J_v$ here for a translation derivative, distinct from the algebraic operator of Section~\ref{identities}. In each smooth presentation choose a first-order operator $T_v$ lifting differentiation along $v$ by a determinant-preserving connection. On form indices use the derivative of pullback. Thus the symbol is scalar, the action on the determinant is ordinary differentiation and $T_v$ commutes with the coefficient differential. Lifts are chosen complex linearly in $v$. Set
\begin{equation}\label{actionjet10}
 J_v(D',\Psi)=([T_v,D'],[T_v,\Psi]),\qquad
 J_v g=T_v^{E}g-gT_v^{E'}
\end{equation}
for a frame map $g:E'\to E$. The right hand sides are of order zero as operators on sections. They differentiate the coefficients at most once. In particular the commutator on $\Psi$ includes the translation derivative on the canonical line.

\begin{lemma}\label{jetlemma10}
Formula~\eqref{actionjet10} defines a tangent operation on $\mathcal H$, independent of the lifts up to coherent homotopy. For $v\in\mathfrak c$ it corresponds to the algebraic translation vector under~\eqref{arrows10}.
\end{lemma}
\begin{proof}
Use an even square-zero parameter $e$ and take the order of the input one higher than the output order. Apply $1+eJ_v$ to the objects and arrows. The commutator rule preserves~\eqref{dol10} to first order, and the arrow rule preserves composition and conjugation. The symbol terms cancel because the translation preserves the complex structure. In particular the variation of the principal Dolbeault operator is tensorial. For changes $T_v\mapsto T_v+h$ use the right pullback by $1-eh$. This intertwines the arrows as well as the objects. These maps compose by addition. We use the split-test convention of~\cite[Proposition~6.2, proof]{Xing}, in which the whole square-zero summand can be put in the test ideal, including its degree-zero part. As explained there, allowing the ordinary reduction over the smaller base gives an equivalent presentation. This handles simplex-dependent increments in the even parameter.

For compatibility with the algebraic action use the common local frames in~\cite[\S\S5.1--5.2, (5.2)]{Xing}. An infinitesimal translation has identity underlying map, so the open cover stays fixed. On each algebraic open and its intersections it acts on functions by $1+ev$ for the invariant holomorphic vector field $v$. In a presentation by an idempotent matrix apply this map to the entries of the idempotent, the matrices on intersections and the section, including pullback on its canonical factor. Evaluation of regular functions commutes with this derivation. On the Dolbeault resolution the same rule in holomorphic coordinates commutes with $\bar\partial$, since the coefficients of $v$ are holomorphic. It commutes also with the coefficient differential and restriction. The two operations therefore agree on the common diagram, including its frame arrows. To express this in a fixed smooth bundle, identify a first-order translate by parallel transport. In a local frame its derivative adds a zero-order term to the derivative on components, giving exactly~\eqref{actionjet10}. Changing this identification is the frame change just treated. Thus the comparison holds on the diagram presenting the equivalence, prior to taking descent. The order comparison of Section~\ref{pos10} absorbs the one derivative. The split module and truncation argument of Lemma~\ref{evaluation} extends the calculation to all tests over $\C$.
\end{proof}

For $v\in\mathfrak c$ define
\begin{equation}\label{musp10}
 \mu_{\rm sp}(v)=-\lambda_{\rm sp}(J_v).
\end{equation}
This is a map to the degree $-1$ cycle space with coefficients in $\mathfrak c^\vee$. It agrees with $\mu_{\rm alg}$ under~\eqref{arrows10} by Lemma~\ref{jetlemma10}. It is invariant under the finite group $G_k$ with the comparison homotopies, since constant translations preserve the derivative and carry lifts to lifts. We give a direct formula also for the contraction on a general complexified translation.

For a string of frame maps $g_i:E_i\to E_{i-1}$ set $G_0=1$, $G_i=g_1\cdots g_i$ and write
\[
 T_\Delta=\sum_i t_i G_i T_v^{E_i}G_i^{-1}.
\]
All the summands have the same symbol before multiplication by $t_i$. On the initial frame the contraction with a minus sign is represented by
\begin{equation}\label{nervejet10}
 -\int_Z\tr\big(\Psi[T_\Delta,D']\big).
\end{equation}
The differential in $D'$ includes differentiation of the weights. To verify the formula, put $w_i=(J_v G_i)G_i^{-1}=T_v^{E_0}-G_i T_v^{E_i}G_i^{-1}$. In right pullback convention the variations in the subsequent frames, transported to the first, change the initial variation by $[D',w_i]$. The geometric intertwiners from the initial to the subsequent frames have increment $-w_i$. The cocycle interpolation of~\cite[\S6.3, proof of Proposition~6.2]{Xing} thus gives
\[
 [T_v^{E_0},D']+[D',\textstyle\sum_i t_i w_i]=[T_\Delta,D'].
\]
This also checks the sign in~\eqref{nervejet10}. The trace is closed by $D'^2=0$, $[D',\Psi]=0$ and integration on the closed surface. Dropping the first vertex conjugates the restricted expression, and other faces and degeneracies use the barycentric identities.

\begin{lemma}\label{antijet10}
If $v$ has type $(0,1)$, the operation~\eqref{nervejet10} is naturally null-homotopic.
\end{lemma}
\begin{proof}
Use contraction $\iota_v$ on the Dolbeault forms, with the total Koszul sign. The operator
\[
 H_v=T_\Delta-[D',\iota_v]
\]
is tensorial, since the commutator with the principal Dolbeault operator has symbol $v$. It can have positive Dolbeault components. As $[D',[D',\iota_v]]=0$, expression~\eqref{nervejet10} is
\[
 \int_Z\tr\big(\Psi[D',H_v]\big)
     =\partial\int_Z\tr(\Psi H_v).
\]
The primitive on the right has degree $-2$. The formula is compatible with the nerve since the frame maps have Dolbeault degree zero, and intertwining $D'$ intertwines its commutator with $\iota_v$. It also works with translations in the strings, using their lifts on forms, since the constant vector $v$ is invariant. The resulting boundary specifies a null-homotopy by the cycle-space convention of Lemma~\ref{charttest}. Equivalently multiply its primitive by a simplex interval coordinate and apply $\partial$. This argument uses no interpretation of $H_v$ as an ordinary gauge transformation.
\end{proof}

The derivative of pullback along a real $U$ is carried by $F_h$ to~\eqref{actionjet10} for the full real vector $U$. Indeed on~\eqref{common} the inner products, type projections, trace identification~\eqref{thetaz9} and the equations are natural under determinant-preserving unitary lifts of real translations. Use the lift by a fixed unitary connection. Differentiating the translated fields, witnesses and arrows in the smooth reference frame gives the stated commutators. This can be done on the presentation of Lemma~\ref{analyticT}, or by the one-order drop of Lemma~\ref{jetlemma10} on the split variation. This is a first-order calculation and uses no holomorphic action of complex displacements on a Sobolev space of smooth fields.

Put $c_\ell=2\sqrt2\,\ell$. By~\eqref{statpr9}, Proposition~\ref{hamilton} and Lemma~\ref{antijet10} we obtain a homotopy of moment maps
\begin{equation}\label{realjet10}
 \mu(U)\simeq c_\ell\operatorname{Re}
      F_h^*\mu_{\rm sp}(U^{1,0}).
\end{equation}
All terms on~\eqref{common} are compatible with constant translations and hence the homotopy descends through Lemma~\ref{normal}, equivariantly for $G_k$. The two real components together identify the whole odd coordinate, since taking the real part of a complex-linear covector is an isomorphism onto $L^\vee$. Write $\rho(\xi)(U)=\operatorname{Re}\xi(U^{1,0})$ for this real-linear identification.

\subsection{The simultaneous fibre and its primitive}\label{enhance10}\label{match9}

We first justify a change of coordinates on derived tests. The displacement of a position is an ordinary coordinate, whereas the translation moment is a coordinate of degree $-1$. The same argument handles both.

Work at a nilpotent chart germ $A$ as in Section~\ref{tests} and put $R_0=H^0A$. Fix any further parameter over $A$ and pull it back throughout. In the next lemma an operation means a map of space-valued functors on nilpotent chart germs under $A$. The map of algebras points from $A$ to the new coefficients. A branch for ordinary coordinates means a choice of open germs in the source and target at specified residue values.

\begin{lemma}\label{inverse9}
Let $b=0$ or $-1$. Consider an operation between two copies of $\mathbf Z^b(\R^m)$, in a chosen branch if $b=0$. Suppose it is invertible on ordinary germs under $A$ in this branch. At the ordinary input over $R_0$, form the map on components of increments in the split test $R_0\oplus R_0[-b]$ with square-zero second summand. If its matrix is invertible at the residue, the operation is an equivalence over $A$ in this branch. For $b=-1$ the ordinary condition is automatic.
\end{lemma}
\begin{proof}
For a finite bounded nonpositive complex $J$ over $R_0$, pass to the split extension $R_0\oplus J$ via the zero section. The space of increments at the indicated ordinary input is $Z^b_\bullet(J)^m$ by subtraction of the constant lift. The induced map is pointed and natural in $J$. On $\pi_0$ it is a single $R_0$-linear matrix on $H^b(J)^m$. Indeed a cycle is represented by a chain map $R_0[-b]\to J$. Use the coordinate projections from a direct sum of copies of $R_0[-b]$, followed by arbitrary maps of that sum into $J$. Naturality first determines the value on the universal tuple and then on every tuple. Invertibility at the residue gives invertibility over the local ring. Indeed reduction of split extensions gives the same residual matrix at every ordinary input with that residue.

The same matrix acts on $H^{b-i}(J)^m$ for $i>0$. To check this on a generator, use successively the sequences
\[
 0\longrightarrow D\longrightarrow\operatorname{Cone}(\id_D)
   \longrightarrow D[1]\longrightarrow0,
 \qquad D=R_0[j-b],\quad 0\le j<i .
\]
On increments each gives a natural identification $Z^b_\bullet(D)\simeq\Omega Z^b_\bullet(D[1])$ at zero. Indeed the middle complex is acyclic, and a surjection of complexes induces a fibration of the cycle spaces by the relative horn argument of Lemma~\ref{charttest}. These fibre diagrams arise from the corresponding split algebras, so the operations respect them. Map $R_0[i-b]$ into $J$ to conclude. The assertion at other components follows by using $J\oplus J$, its projections and its sum map. Thus the increment operation is an equivalence.

We detail the passage to a nonsplit layer since it also accounts for paths between lifts. Write $I=\ker(A\to R_0)$, $A'=A/I^{p+1}$, $A''=A/I^p$ and $J=I^p/I^{p+1}$ for $p\ge1$. The $A'$-action on $J$ factors through $R_0$. If the operation is an equivalence over $A''$, it is one over $A''\oplus J[1]$. In fact on fibres over any old input, reduction to $R_0\oplus J[1]$ is the identity on the increment spaces in both source and target, using the zero sections to choose origins. This step uses the projection $A''\to R_0$ only.

Let $\iota:J\to A'$ be the inclusion. Give $\widetilde A=A'\oplus J[1]$ the split graded multiplication and the differential
\[
 \partial(a,j)=(\partial a+\iota j,-\partial j).
\]
This is a dg algebra since $J$ acts trivially on the second summand and $J^2=0$. It is again a nilpotent chart germ. The projection to $A''$ is a quasi-isomorphism with contractible kernel. There is a pullback
\[
 A'=\widetilde A\times_{A''\oplus J[1]} A'',
\]
where the first arrow records the reduction and $j$, and the second is the zero section. All are algebras under $A$ by way of $A'$. The first arrow is degreewise surjective. Applying the cycle spaces gives a homotopy pullback, by the same horn lifting, and the open conditions restrict this square by residue. The operation over $\widetilde A$ is an equivalence by naturality and invariance of the coordinate spaces under quasi-isomorphism. It is therefore an equivalence over $A'$. Induction from $R_0$ proves the lemma.
\end{proof}

Let $\mathcal H_0$ be the derived zero fibre of~\eqref{musp10}. With the line $L_*$ and the divisor $\mathfrak b$ of Section~\ref{pos10} define
\begin{equation}\label{newmodel10}
 \mathcal S_{\mathfrak b}=\mathcal H_0\times_{p_{\mathfrak b},\operatorname{Pic}^k(C)^{\rm an}}\{a_*\},
 \qquad \mathcal Q_{\mathfrak b}=[\mathcal S_{\mathfrak b}/G_k].
\end{equation}
Take $\lambda_{\mathfrak b}$ to be the restriction of $\lambda_{\rm sp}$ with its finite descent data. The formulas defining this stack and one-form use spatial fields, a vertical kernel and first-order translations. In particular there is no choice of an inverse to either equivalence in~\eqref{arrows10} in the definition.

\begin{prop}\label{enh10}
There are equivalences
\begin{equation}\label{enhspan10}
 \mathbf Q_k\xleftarrow{\sim}(\mathcal Q_{\mathfrak b})_\R,\qquad
 \mathcal Q_{\mathfrak b}\xrightarrow{\sim}\mathbf R^{\rm an}.
\end{equation}
The real primitive pulls back to $c_\ell\operatorname{Re}\lambda_{\mathfrak b}$. The algebraic cotangent primitive pulls back to $\lambda_{\mathfrak b}$. In particular $\delta\lambda_{\mathfrak b}$ is holomorphic $(-1)$-shifted symplectic. Different choices of $\mathfrak b$ yield equivalent holomorphic stacks with primitive.
\end{prop}
\begin{proof}
The analytic and algebraic comparisons each require an atlas and a position equation. We first record the general calculation in the form used here.

\paragraph{The position equation on a torsor.}
Let $M\to X$ be a torsor of the elliptic curve or its underlying real torus in the corresponding test category. We use the term torsor for a cover whose action nerve presents its target, allowing $M$ and $X$ to be stacks. Suppose $p$ maps $M$ to the corresponding Picard space, is coherently invariant under $G_k$ and satisfies
\[
 p(t_s^*z)=p(z)-ks
\]
on residue points. Suppose also that the map of the displacement at an ordinary parameter germ is analytic. Then
\begin{equation}\label{root10}
 \big[(M\times_{p}\{a_*\})/G_k\big]\longrightarrow X
\end{equation}
is an equivalence. Indeed after pullback to $M$ the fibre at $z$ is the space of displacements carrying $z$ to the prescribed position, with a path to that position, modulo the finite group. At the residue there are $k^2$ roots. At each root the derivative in the displacement is $-k$ by analyticity on the smooth residual displacement chart. The inverse theorem with parameters and Lemma~\ref{inverse9} give a contractible space of lifts in that branch. Over $\C$ use the holomorphic inverse theorem. All the linear and cone computations of that lemma work over $\C$ unchanged. The finite group permutes the branches simply transitively. The argument on nilpotent charts extends by Lemma~\ref{charttest} whenever the atlases and the position fibres are computed by the chart extension. We check this condition in the applications.

\paragraph{The real comparison.}
By~\eqref{realjet10} and the real-linear isomorphism $\rho$ above, the first arrow of~\eqref{arrows10} identifies $\mathbf{VW}_{k,L}$ with $(\mathcal H_0)_\R$, equivariantly for $G_k$. On $\mathbf{VW}_{k,L}$ impose the position $p_{\mathfrak b} F_h$. Its displacement map on ordinary germs is analytic by Lemma~\ref{analyticT} and Proposition~\ref{positionmap10}. On residue points the position law holds since real translations act by pullback on the corresponding holomorphic pairs. Apply~\eqref{root10} to the atlas of Proposition~\ref{quotstack}. Fibre products and realification commute here by evaluation, and the finite quotient commutes with realification by local triviality of the finite torsors. More explicitly the complexified germs have complex residue, and the realification of the spatial model on nilpotent charts is the one in~\cite[\S6.1]{Xing}. The new fibres are finite limits using smooth coordinates and linear cycles. Lemma~\ref{charttest} and its finite torsor argument therefore give the same extension on both sides. This proves the first equivalence. It is written using the inverse of the metric comparison on the simultaneous fibre. No action of variable complex displacements on the original real equation has been required.

\paragraph{The complex comparison.}
Let $\mathbf P_0$ denote the zero fibre of $\mu_{\rm alg}$ on $\mathbf P$. By Lemma~\ref{jetlemma10} and~\eqref{liou10} the holomorphic arrow of~\eqref{arrows10} identifies $\mathcal H_0$ with $\mathbf P_0^{\rm an}$ with its constant $G_k$-action. The map
$\mathbf P_0^{\rm an}\to\mathbf R^{\rm an}$ is a $C^{\rm an}$-torsor. Indeed over the finite atlas $\mathbf U^{\rm an}$ it is the product with $C^{\rm an}$ by~\eqref{coordinates9}. The finite atlas remains a cover on these tests. Choose a local sheet over the complex residue by the analytic inverse theorem. It lifts across derived layers up to contractible choice by \'etaleness. Descent and Lemma~\ref{charttest} give the assertion on general tests.

For the proof transport $p_{\mathfrak b}$ to this atlas of the translation quotient, namely $\mathbf P_0^{\rm an}$. For ordinary germs, apply the group action to a coordinate displacement on the product with a small complex ball, then evaluate the transported position. This produces a holomorphic germ by the test definition. Its pullbacks give the entire ordinary operation. At complex points we have the required position law by Proposition~\ref{positionmap10}. The argument of~\eqref{root10} applies. Indeed the complex spatial stack has the chart extension by~\cite[\S\S5.3, 6.1]{Xing}, the moment and position are maps to linear cycles and smooth charts, and the torsor is a product after the finite cover. This proves the second equivalence in~\eqref{enhspan10}. In particular there is no need to identify the two position operations on general derived tests.

\paragraph{The primitives.}
On the real simultaneous fibre, the primitive from $\mathbf Q_k$ is the restriction of $\Lambda_Z$ by Proposition~\ref{hamilton}. By the trace calculation of Proposition~\ref{statkh9} this is $c_\ell\operatorname{Re}\lambda_{\rm sp}$ there. On the complex moment fibre the primitive pulled back from $\mathbf R^{\rm an}$ is $\lambda_{\rm sp}$, by~\eqref{coordinates9} and~\eqref{liou10}. These comparisons hold before imposing position, and descend under the finite group afterwards. This proves the assertions on forms including their closed lifts. Nondegeneracy follows from the cotangent presentation, with the analytic variation convention of~\cite[\S6.2]{Xing}. Comparing through the same $\mathbf R^{\rm an}$ gives the asserted independence.
\end{proof}

\paragraph{The determinant position.}
The same comparison can be made with the algebraic position instead of $p_{\mathfrak b}$. This gives an explicit map from the real simultaneous fibre to the cotangent slice.

Put $S=a_\R F$ and define the derived stack
\begin{equation}\label{both9}
 \mathbf H=\mathbf{VW}_{k,L}\times_{S,\operatorname{Pic}^k(C)_\R}\{a_*\}.
\end{equation}
Here $S$ on the moment fibre means its restriction from $\mathbf{VW}_k$. Use the finite group $G_k$ acting on $\mathbf H$ by pullback. This is possible by Proposition~\ref{statkh9} and the translation formula for $a$. On the determinant fibre the coordinate $x=0$ in~\eqref{coordinates9} is specified using the path to $a_*$. Let
\[
 b_0:\mathbf H\longrightarrow\mathbf U_\R
\]
be given by forgetting the moment path, applying $F$ and projecting off $V_\R$ in~\eqref{excess9}. It is equivariant, with $h$ acting by $t_h^*$ on the slice. The inverse deck convention in the proof of Proposition~\ref{split9} describes a change of root, not this action on the slice.

\begin{prop}\label{twoinv9}
Both $b_0$ and the map $[\mathbf H/G_k]\to\mathbf Q_k$ induced by the inclusion of groups are equivalences on all tests.
\end{prop}
\begin{proof}
The first assertion follows by taking the two fibres of~\eqref{statpr9}. On the determinant fibre the moment is, up to homotopy, the projection on $V_\R$ followed by $-c_\ell\rho$, by~\eqref{coordinates9}, Lemma~\ref{jetlemma10} and~\eqref{realjet10}. In particular at a residue point its differential in an odd increment $\epsilon\xi$ is
\begin{equation}\label{odd9}
 -2\sqrt2\,\ell\,\epsilon\rho(\xi),\qquad |\epsilon|=-1 .
\end{equation}
The homotopy fibre of this projection over zero is $\mathbf U_\R$, with equivalence given by $b_0$. For the second assertion use~\eqref{root10} with $S$. The displacement is real analytic on ordinary germs by Lemma~\ref{analyticT} and the comparison of Proposition~\ref{statkh9}. On points it changes position by $-ks$. The chart extension applies as in the proof of Proposition~\ref{enh10}, since the position takes values in the smooth Picard space. This argument compares the reductions without identifying $p_{\mathfrak b}$ with $a^{\rm an} F_{\rm alg}$ on arbitrary test algebras.
\end{proof}

Combining the equivalences gives a specified comparison, written as a span
\begin{equation}\label{span9}
 \mathbf Q_k\xleftarrow{\ \sim\ }[\mathbf H/G_k]
       \xrightarrow{\ \sim\ }[\mathbf U_\R/G_k]\simeq\mathbf R_\R.
\end{equation}

\begin{prop}\label{form9}
Under~\eqref{span9} the primitive on $\mathbf Q_k$ corresponds to
$2\sqrt2\,\ell\,\operatorname{Re}\lambda_{\rm red}$. The closed $(-1)$-shifted symplectic forms agree with the same normalization.
\end{prop}
\begin{proof}
Pull both primitives to $\mathbf H$. On the left the result is the restriction of $\Lambda_Z$ by Proposition~\ref{hamilton}. On the right the path specifying the position identifies the pullback of $\theta_C$ in~\eqref{coordinates9} with zero by the constant choice $x=0$. The remaining term is $b_0^*\lambda_{\mathbf D}$. The required homotopy is thus the restriction of~\eqref{statpr9}. All operations are compatible with the constant group $G_k$, including the specified root on the determinant fibre with its pullback action. This gives descent of the comparison of primitives and hence of their exterior derivatives as closed forms by Lemma~\ref{evaluation}.
\end{proof}

As a normalization check, before reduction take the translation $\tau_U$ and the witness $\epsilon\tau_W$ of Proposition~\ref{hamilton}. In these arguments $F^*\operatorname{Re}\delta\lambda$ evaluates to
$\sqrt2\,\pi^2 k\,\epsilon\, U\cdot W$, since $|K|=k\ell$. Neither the orbit length nor the degree of the cut occurs in this last quantity. By Propositions~\ref{positive} and~\ref{quotstack}, the stack in~\eqref{span9} describes the reduced five-dimensional equation modulo translations on the descended fields, for each orbit label. Before this reduction the appropriate algebraic stack is $\mathbf P$, with the extra pair of coordinates in~\eqref{coordinates9}.

\paragraph{The marked complex Taylor extension.}
A concrete distinction between realification and complex Taylor extension follows. For a finite local augmented complex dg algebra $A$ in nonpositive degrees with nilpotent augmentation ideal $\mathfrak m=\ker(A\to\C)$, put $A^+=\R\times_\C A=\R\oplus\mathfrak m$, using the underlying real vector space of the ideal. For a marked real point $z$ of $\mathbf Q_k$ and corresponding point $q$ of $\mathcal Q_{\mathfrak b}$, use hats for the fibre of reduction to that point, with the identification at the residue included. Write $\overline{\mathcal Q}_{\mathfrak b}$ for the conjugate functor, so that $\overline{\mathcal Q}_{\mathfrak b}(A)=\mathcal Q_{\mathfrak b}(\bar A)$, where $\bar A$ has scalar action $c\cdot u=\bar c u$.

\begin{prop}\label{double10}
The marked complex Taylor extension of the reduced real equation satisfies
\begin{equation}\label{twofactors10}
 \widehat{\mathbf Q}^{\,\C}_{k,z}(A)
  \simeq \widehat{\mathcal Q}_{\mathfrak b,q}(A)
      \times\widehat{\overline{\mathcal Q}}_{\mathfrak b,\bar q}(A).
\end{equation}
Conjugation exchanges the two factors as one passes from $A$ to $\bar A$. Changing the marking by a residual automorphism acts on the factors by the corresponding automorphism and its conjugate.
\end{prop}
\begin{proof}
In a real critical chart of Proposition~\ref{quotstack}, complex Taylor evaluation of the marked equations, witnesses and arrows is precisely real evaluation on $A^+$. Indeed each increment ranges in $\mathfrak m$ with its given multiplication and the Taylor coefficients are real. The marking removes the constant finite group from the fibre, leaving its action by change of marking. This is the reduced counterpart of~\cite[Theorem~D]{Xing}. In particular we do not need an unmarked real test with complex residue.

Use the first equivalence of~\eqref{enhspan10}. There is an isomorphism of augmented complex dg algebras
\[
 A^+\otimes_\R\C\simeq A\times_{\C}\overline A .
\]
On the ideal this is the splitting of the complexification of a real vector space with complex structure. The map sends $u\otimes c$ to $(cu,\bar c u)$ in the two underlying copies of the ideal. The formula is multiplicative and the constants have the same complex residue under the respective augmentations. Evaluation of the marked holomorphic stack takes this pullback to a product of marked spaces. To see this directly, use the second equivalence of~\eqref{enhspan10} and the finite presentation~\eqref{quot9}. Markings lift across finite \'etale covers and finite gerbes. For the ambient pair stack use local frames, transition functions, determinant identifications and the complex of sections as in Sections~\ref{algred9} and~\ref{fixedder8}. Over the split pullback the lifts of each such datum with its specified reduction are pairs of lifts. In the linear terms the projections to the residue are surjective with sections and hence compute homotopy pullbacks on cycle spaces. The frame changes near the identity use the same split calculation in exponential coordinates. Descent takes limits and the additional position and odd fibres in~\eqref{excess9} commute with these limits. This proves~\eqref{twofactors10}. Both identifications respect the exchange of scalar projections and the change of the original marking, proving the last assertions.
\end{proof}

In particular the holomorphic equations of~\eqref{newmodel10} select a single complex factor. Taking the real part of their form keeps both real components of a complex cotangent vector through its values on $U$ and $I_CU$.

\section{The complex structure and the virtual class}\label{virtual}

The holomorphic description has two consequences. On real tangent complexes it gives a second shifted form, which we now express in gauge variables. On the complex moduli scheme it gives a symmetric obstruction theory whose degree can be computed by scaling the field.

\subsection{A symplectic pencil and its tangent endomorphism}\label{imag10}\label{lin10}

We now work on the real gauge side. Write $\Lambda_{\rm R}$ for the reduced primitive of Proposition~\ref{sympVW} and $\omega_{\rm R}=\delta\Lambda_{\rm R}$. The construction below uses the complex structure of the orbit surface and its metric. It gives an endomorphism of the derived tangent of the reduced stack. We do not choose complex coordinates on the full space of real five-dimensional fields.

Use the notation of~\eqref{kahform} and the Hermitian pairing linear in the first variable. On $\mathbf{VW}_k$ set
\begin{equation}\label{imaginary10}
 \begin{aligned}
 F_{\rm I}&=2\ell\operatorname{Im}\big((0,\Phi),P_y\eta_y\big)_y,\\
 \alpha_{\rm I}(\dot z)&=2\ell\operatorname{Im}(\dot y,P_y\eta_y)_y,\qquad
 \Lambda_{\rm I}^{\,0}=\delta F_{\rm I}-\alpha_{\rm I}.
 \end{aligned}
\end{equation}
Each imaginary part is taken on the coefficient pairing before extension over the real test. The projection $P_y=1-R_y\Delta_y^{-1}R_y^*$ annihilates the full complex gauge directions. It is essential away from the common presentation.

\begin{lemma}\label{second10}
Equation~\eqref{imaginary10} gives a degree $-1$ one-form $\Lambda_{\rm I}^{\,0}$ on the stationary stack. It corresponds to $c_\ell\operatorname{Im}\lambda_{\rm sp}$ under $F_h$. Write $\mu_{\rm I}$ for the imaginary moment. For $U\in L$ let
\[
 u_U=\big((\iota_U F_a)^{0,1},\nabla_{a,U}\Phi\big),\qquad
 \mu_{\rm I}(U)=2\ell\operatorname{Im}(u_U,P_y\eta_y)_y .
\]
Here the covariant derivative includes the canonical line. Then
\begin{equation}\label{nu10}
 \iota_{U^\#}\Lambda_{\rm I}^{\,0}=-\mu_{\rm I}(U),
 \qquad \mu_{\rm I}(U)\simeq-\mu(I_C U).
\end{equation}
The last comparison is a homotopy of degree $-1$ cycles.
\end{lemma}
\begin{proof}
The fields are internally closed, so $\partial(P_y\eta_y)=-\sqrt2 g_y$ by~\eqref{kahform}. Since $(u,g_y)_y=dW(u)$,
\[
 \partial F_{\rm I}=-c_\ell\operatorname{Im} W,\qquad
 \partial\alpha_{\rm I}=-c_\ell\operatorname{Im}\delta W .
\]
Thus the primitive is closed for the internal differential. It is invariant under unitary gauges, and the gauge part of a varying arrow pairs trivially with $P_y\eta_y$. This proves descent by Lemma~\ref{evaluation}. On~\eqref{common} we have $P_y\eta_y=\eta_y$. By~\eqref{thetaz9} the complex expression
\[
 2\ell\left(\delta\big((0,\Phi),\eta_y\big)_y-(\delta y,\eta_y)_y\right)
\]
is $c_\ell$ times~\eqref{liou10} there. In fact differentiating the term with $\Phi$ cancels the variation of the field in the second term, leaving the two summands in the calculation of Proposition~\ref{statkh9}. The imaginary part gives the assertion.

The function $F_{\rm I}$ is translation invariant and $u_U$ is the pair component of $\tau_U$ up to gauge, giving the contraction formula. The same real first-order translation calculation as in~\eqref{realjet10}, now applied to the imaginary part, gives
\[
 \mu_{\rm I}(U)\simeq c_\ell\operatorname{Im}F_h^*\mu_{\rm sp}(U^{1,0}).
\]
Complex linearity and~\eqref{realjet10} give the second formula in~\eqref{nu10}, with the homotopy of Lemma~\ref{antijet10}. These comparisons are $G_k$-equivariant.
\end{proof}

On the strict representative $\mu=0$ of the moment fibre, let $C_z$ be the Gram map of Proposition~\ref{hamilton}. Use the $L$-valued one-form
\begin{equation}\label{connection10}
 A_z(\dot z)=C_z^{-1}\big[U\mapsto g_\ell(t_zU,\dot z)\big].
\end{equation}
It vanishes on gauges and takes the value $U$ on translation by $U$. It has degree zero and is internally closed. Write $\mu_{\rm I}(A_z)$ for evaluation in the plane index.

\begin{prop}\label{pencil10}
On $\mathbf Q_k$ the formula
\begin{equation}\label{horizontal10}
 \Lambda_{\rm I}=\Lambda_{\rm I}^{\,0}+\mu_{\rm I}(A_z)
\end{equation}
defines a degree $-1$ primitive. Under the real arrow in~\eqref{enhspan10} one has
\[
 \Lambda_{\rm R}+i\Lambda_{\rm I}\simeq c_\ell\lambda_{\mathfrak b}
\]
as complex-valued forms on the realification, with pullbacks understood. Put $\omega_{\rm I}=\delta\Lambda_{\rm I}$. On the perfect derived tangent define
\begin{equation}\label{J10}
 \mathcal J=-(\omega_{\rm R}^{\flat})^{-1}\omega_{\rm I}^{\flat},
 \qquad \omega^\flat(u)=\omega(u,-).
\end{equation}
Then $\mathcal J^2\simeq-\id$, and $\mathcal J$ is induced by multiplication by $i$ in~\eqref{newmodel10}. Every $a\omega_{\rm R}+b\omega_{\rm I}$ for real $(a,b)\ne(0,0)$ is exact $(-1)$-shifted symplectic.
\end{prop}
\begin{proof}
For a varying translation the added displacement in~\eqref{connection10} is its logarithmic derivative, because projection to gauge horizontals takes $\tau_U$ to $t_zU$. The added term in $\Lambda_{\rm I}^{\,0}$ is minus $\mu_{\rm I}$ on that derivative by~\eqref{nu10}. The two terms cancel. The scalar components of $\mu_{\rm I}$ are invariant under the abelian translations, and the construction is gauge invariant. The calculation works on the analytic presentation of Section~\ref{translate} with its lifted arrows. Both summands of~\eqref{horizontal10} are internally closed, so Lemma~\ref{evaluation} applies.

After pullback to the simultaneous slice in~\eqref{newmodel10} over $\R$, use its equivalent real presentation from Proposition~\ref{enh10}. Here $\mu$ has a specified path to zero, so~\eqref{nu10} gives a path from $\mu_{\rm I}$ to zero. Multiplying by the closed $A_z$ shows that the correction is null-homotopic there. This homotopy descends along the finite group. Lemma~\ref{second10} and Proposition~\ref{enh10} now give the complex comparison of primitives and of their closed derivatives. In particular the real construction~\eqref{J10} uses neither $\mathfrak b$ nor the choice of $a_*$.

On the realification the tangent of the holomorphic stack is read as a real complex of modules, by evaluation on split tests. Write $J$ for multiplication by $i$ on it. For a complex-bilinear pairing $\Omega$,
\[
 \operatorname{Re}\Omega(Ju,v)=-\operatorname{Im}\Omega(u,v).
\]
Applying this to $c_\ell\delta\lambda_{\mathfrak b}$ gives $\mathcal J\simeq J$ by nondegeneracy of $\omega_{\rm R}$. In particular the endomorphism is integrated by the holomorphic presentation even at singular points in the derived sense. Finally the flat map of the asserted combination is $\omega_{\rm R}^{\flat}(a\,\id-b\mathcal J)$, whose second factor has inverse $(a\,\id+b\mathcal J)/(a^2+b^2)$. Its closed lift is the derivative of the corresponding linear combination of primitives.
\end{proof}

There is a small test on which $\mu=0$ holds strictly but $\mu_{\rm I}$ is a nonzero boundary. Work at an irreducible anti-self-dual connection with $\Phi=0$, for example at $g=1$ and $k\ge2$ by Theorem~\ref{mainangle} and Lemma~\ref{lowvanish}. Choose $0\ne U\in L$ and a smooth trace-free canonical field $\chi$ for which
\[
 r_U=\nabla_{a,U^{0,1}}\chi\ne0 .
\]
Such a field exists by prescribing a first derivative on a ball. If using representatives analytic along translations, take an approximation as in Lemma~\ref{analyticT}, retaining the strict inequality. Use the graded commutative test
\[
 A=\R[t,\epsilon,\zeta]/(t^2,t\epsilon),\qquad
 |t|=0,\quad|\epsilon|=|\zeta|=-1,\quad
 \partial\epsilon=t,\quad\partial t=\partial\zeta=0 .
\]
Set $\Phi=t\chi$, $s=0$ and keep $a$ fixed. The moment $M_y$ is zero since $t^2=0$. Write $G=(t w,0)$. Project $(0,ir_U)$ by $P_y$, then orthogonally off the real span of $P_y u_U,P_y u_{I_CU}$ in the pair metric. Call the result $v(t)$. The Gram matrix is invertible at $t=0$ by~\eqref{unified}. At that point $v(0)=(0,ir_U)$ since gauge and translation variations have zero field component.

Use $\eta_y=\epsilon w+\zeta v(t)$ and $\eta_s=0$. Then $\partial\eta=G$. The vector $w$ at $t=0$ is complex gauge horizontal by differentiation of $R_y^*g_y=0$. It is orthogonal to the translations by differentiating the translation invariance of $\mathcal E$ at the solution. Thus $t\epsilon=0$ and the definition of $v(t)$ give~\eqref{common} and $\mu=0$. On these fields
\[
 u_{I_C U}=i u_U-2i(0,t r_U),
\]
since $F_a^{0,2}=0$. The equality $\mu(I_CU)=0$ now gives $\operatorname{Im}(u_U,\eta_y)_y=2\operatorname{Im}((0,t r_U),\eta_y)_y$. Hence
\[
 \mu_{\rm I}(U)=-4\ell\,t\zeta\,\|r_U\|^2\ne0,\qquad
 t\zeta=\partial(\epsilon\zeta).
\]
Thus on this presentation the uncorrected primitive fails strict horizontality. Its contraction has precisely the kind of homotopical vanishing used in the proof.

\paragraph{Tangent and obstruction representatives.}
Fix a stationary solution. In the following calculation $s=M_y=g_y=0$. Write $R=R_y$, $\Delta=R^*R$, $P=P_y$ and let $Dg$ denote the real derivative of $g_y$. The horizontal linearization of the stationary equation represents the reduced tangent complex after deleting the two translation directions in both degrees, by Propositions~\ref{potential} and~\ref{positive}. The equation here is $-G=0$.

\begin{prop}\label{sign10}
On harmonic representatives the deformation and obstruction spaces are both represented as real spaces by
\begin{equation}\label{harm10}
 K_{\rm red}=\{u:R^*u=0,\ Dg(u)=0,\ u\perp_{\R} \tau(L)\},
\end{equation}
with zero scalar component. The operator~\eqref{J10} acts by $i$ in degree zero and by $-i$ in degree one. On the horizontal two-term complex it has a representative
\begin{equation}\label{chain10}
 (u,s_1)\longmapsto(iPu,0),\qquad
 (v,s_2)\longmapsto(-iPv,0),
\end{equation}
respectively. Its square is homotopic to $-\id$ by contraction of an explicit invertible summand.
\end{prop}
\begin{proof}
The holomorphic Hessian of $W$ is complex bilinear. Differentiating $(w,g_y)_y=dW(w)$ with the pairing linear in $w$ gives $Dg(iu)=-iDg(u)$. Also $R^*Dg=0$ by~\eqref{kahform} at a solution, and $Dg R=0$ by complex gauge invariance of $W$ at a critical point.

The real gauge horizontality condition is that $R^*u$ be Hermitian. Thus $u=Pu+Rh$ for a unique trace-free Hermitian $h$, since $\Delta$ is invertible and preserves the Hermitian subspace. In these coordinates
\begin{equation}\label{block10}
 DG(u,s_1)=\big(-\sqrt2 Dg(Pu)-iRs_1,\ 2i\Delta h\big).
\end{equation}
Indeed the moment derivative at $Pu$ vanishes and at $Rh$ is $-2\Delta h$. On the summand $(Rh,s_1)$ the inverse of~\eqref{block10} takes $(Rb,e)$ to
\[
 \big(R\Delta^{-1}(e/(2i)),\,ib\big)
\]
for Hermitian $b$ and skew $e$. It has the required orders by elliptic regularity as in Section~\ref{stationform}. Negate the inverse for $-DG$.

At the solution each $\tau_U$ is horizontal and in the kernel by Section~\ref{red}. Consequently~\eqref{block10} puts it in $\ker R^*$ with zero scalar component. Since $F_a^{0,2}=0$ and $\bar\partial_a\Phi=0$,
\[
 \tau_{I_C U}=i\tau_U
\]
in the pair coordinates. Removing the real plane therefore removes a complex line. The orthogonal complement is preserved by $i$ and by $Dg$, the latter by real self-adjointness and vanishing on the plane. This proves the claimed kernel and, by the self-adjoint identification using the metric, the same description of the cokernel. It also shows that~\eqref{chain10} is a chain map. Its square plus the identity is projection to the invertible block. The inverse just given with the sign for $-DG$, extended by zero, is the chain homotopy.

To identify this map with~\eqref{J10}, evaluate on an ordinary harmonic variation $u$ followed by a witness variation $\epsilon v$ of degree zero with $|\epsilon|=-1$. At the solution with zero witness both $A_z(u)$ and the restriction of $\mu_{\rm I}$ to this witness variation vanish, by orthogonality to the complex translation line. Equations~\eqref{primitive}, \eqref{imaginary10} and~\eqref{horizontal10} give
\begin{equation}\label{pair10}
 (\omega_{\rm R}+i\omega_{\rm I})(u,\epsilon v)
      =2\ell\,\epsilon\,(u,v)_y .
\end{equation}
The $\delta F$ terms have zero exterior derivative. The remaining sign is that of $-\delta p\wedge\delta u$ in Section~\ref{forms}. Multiplication by $i$ on $u$ and by $-i$ on $v$ each multiply the right hand side by $i$. This proves the two signs by nondegeneracy. At the point the split Fredholm complex retracts to kernel and cokernel by the inverse on the complementary image. Hence equality there identifies the homotopy class of the endomorphism. The splittings can be taken invariant under the finite group of lifts, by the invariant metric or by averaging.
\end{proof}

Multiplication by $i$ on every unconstrained pair variation does not even preserve the real slice. For nonzero Hermitian $h$, the vector $Rh$ is horizontal at the solution and orthogonal to the translation plane. But $iRh=R(ih)$ is a nonzero unitary gauge vector. The projection in~\eqref{chain10} removes precisely this difficulty. On the harmonic spaces the same sign in both degrees would make~\eqref{pair10} complex antilinear in the obstruction variable. For instance at $g=1$, $r=k=2$ the reduced slice has complex dimension seven by Proposition~\ref{cotopen}, so the distinction is visible already at zero field.

There is also a normalization check before removing the plane. On $\tau_U,\epsilon\tau_{I_C U}$ the real pairing vanishes and the imaginary pairing is
\[
 -4\pi^2 k\ell\,\epsilon\,|U|^2 ,
\]
by~\eqref{unified} and the second-slot convention. This computation fixes the choice between the holomorphic enhancement and its conjugate once the orientation of $C$ and the convention for $\Phi$ are fixed.

\subsection{The zero field and the dual obstruction cone}\label{chart6}

We turn to the local geometry needed to compute the virtual class. First take $r=2$ and $g\ge2$, with the notation of Section~\ref{pairnum}. The description of the zero-field stratum also gives a local model for the gauge equation.

\begin{lemma}\label{sign6}
The restriction of $\nu_{Y_{\rm H}}$ to $Y_0$ is the constant $-1$, even at obstructed stable bundles.
\end{lemma}
\begin{proof}
Work first before fixing $a_*$. Where the underlying bundle is stable, the pair space is the dual obstruction cone over the stable bundle moduli. Here are the scheme structure and dimension in this assertion. Work \'etale locally with a universal bundle $\mathcal E$ and let $\pi$ be projection from the product with $Z$ to the parameter scheme. The usual fixed determinant deformation complex is
\[
 R\pi_*\operatorname{End}_0(\mathcal E)[1].
\]
Its dual gives the perfect obstruction theory for bundles by~\cite[Theorem~4.1 and Corollary~4.3]{HT}. Simplicity removes the trace-free degree-zero endomorphisms and the surface has no higher cohomology above degree two. Thus the displayed complex can be represented in degrees $0,1$ by $D^0\to D^1$ with rank difference $4k$ by Riemann--Roch. By relative Serre duality the family of traceless fields is the kernel of $(D^1)^\vee\to(D^0)^\vee$ on every base change. Its representing scheme is the relative spectrum of the symmetric algebra of $\operatorname{coker}(D^0\to D^1)$. This description is independent of a scalar twist of the universal bundle.

By Jiang--Thomas~\cite[Proposition~5.5]{JT}, the Behrend function of this cone on its zero section equals $(-1)^{4k}=1$. The statement is local, using a critical chart for the cone, and requires no properness here. The isogeny trivialization of Section~\ref{pairnum} is \'etale over $\mathcal P_k$, while projection $C\times Y_{\rm H}\to Y_{\rm H}$ is smooth of relative dimension one. The smooth pullback rule~\cite[Proposition~1.5]{Be} therefore gives the claimed minus sign.
\end{proof}

There is a direct reason for the appearance of the dual cone in the gauge problem. We give the local statement on the tests of Section~\ref{tests}. It also exhibits the field directions retained by the derived reduction when the bundle space is obstructed.

\begin{prop}\label{dualchart}
At a point $(E,0)$ with $E$ stable, let $H^j=H^j(Z,\operatorname{End}_0 E)$ in this proposition. There is a holomorphic Kuranishi map $\kappa:U\to H^2$ for bundles in a translation slice, with $U$ open about zero in a complex hyperplane of $H^1$. The reduced real analytic derived quotient has the local chart
\begin{equation}\label{critical6}
 \left[\mathbf{Crit}_{\R}\left(2\sqrt2\,\ell\,
          \operatorname{Re}\xi(\kappa(u))\right)/\Gamma\right],
 \qquad (u,\xi)\in U\times(H^2)^\vee ,
\end{equation}
taken as a germ at $(0,0)$. Here $\ell=\sqrt N$ and $\Gamma$ is the finite group of lifts, divided by scalars if rigidifying. In particular the complex dimensions of the two spaces of variables differ by $4k-1$.
\end{prop}
\begin{proof}
Use the ASD connection $a$ at the point, put $D=\bar\partial_a$, and represent cohomology harmonically. In the complex gauge slice write the holomorphic structure variable as $D+A$ with $D^*A=0$. The elliptic translation directions at the centre form a complex line $T_1$ in $H^1$. Indeed their representatives are the $(0,1)$ parts of $\iota_U F_a$ for real constant vectors $U$ on $C$. They are harmonic by the ASD and Coulomb equations, and contraction with a $(1,1)$ form identifies the complex structure on these vectors with multiplication by $i$ on their $(0,1)$ parts. Their real Gram matrix is positive by~\eqref{unified}. Require $A\perp T_1$. Put
\[
 A=u+v,\qquad u\in H^1\ominus T_1,\qquad
 v\in\operatorname{im}D^*\subset\Omega^{0,1}.
\]
Under the complex bilinear integral pairing with $(0,2)$ forms split a $(2,0)$ field as $\xi+\psi$, dual to the harmonic and exact summands respectively.

Before imposing the moment equation, write the full fields in this slice as
\[
 (y,s)=\big(\exp(q)\cdot(D+A,\xi+\psi),s\big),
\]
where $q$ is trace-free Hermitian of Sobolev order $m+1$ and the other variables have order $m$. We use the complex gauge convention with infinitesimal action $R_y q$ on the Dolbeault operator and the field, with the unitary connection reconstructed from its $(0,1)$ part. Before removing $T_1$, adjoining a unitary gauge gives a local coordinate system. Its differential at the centre is the Hodge splitting into $\ker D^*$ and $D$ of the complex endomorphisms, and $D$ is injective on trace-free zero-forms. The inverse function theorem applies. Removing $T_1$ now gives transverse phase conditions by the Gram computation. The proof of Proposition~\ref{quotstack} applies with these conditions, since they are analytic coordinates with an invertible displacement derivative. The reference, harmonic projections and elliptic inverses can be used on the translation-analytic presentation of Lemma~\ref{analyticT} by transporting their defining equations. All splittings commute with $\Gamma$.

For the gradient in these coordinates identify $q$ with $Dq$ in the real summand $D(\text{Hermitian})$ and use the fixed centre metric. Pulling the differential of the slice parametrization back on covectors identifies the moving target $\mathcal W_z$ with the fixed slice target in order $m-1$. Here are the operator details. The adjoint of this derivative is bounded in that order. The only first derivative on a coordinate beyond multiplication comes from differentiating the gauge exponential in the connection. In the $Dq$ coordinate it acts after the fixed inverse $(D^*D)^{-1}D^*$, which gains one derivative. In the adjoint the derivative first lands in order $m-2$ and the adjoint inverse gains one order. Multiplication by the Sobolev coefficients and the fixed Hodge projections is bounded at the indicated orders. At the centre the slice image is the orthogonal complement to gauge and translations, since $D^*D$ preserves Hermitian and skew endomorphisms there. Thus the restricted adjoint is an isomorphism there and remains so nearby. The target change is analytic and carries the equation $-G$ to the gradient of the restricted $-\mathcal E$. This checks the witness transformation as well as the zero set.

By~\eqref{kahform}, complex gauge invariance of $W$ makes this potential
\[
 \ell\left(2\sqrt2\,\operatorname{Re}\int_Z
  \tr\big((\xi+\psi)\wedge(DA+A\wedge A)\big)-(s,-iM_y)_s\right).
\]
The $s$ equation imposes $M_y=0$. Its derivative in $q$ at the origin is $-2D^*D$, an isomorphism from order $m+1$ to $m-1$ on Hermitian zero-forms. In the $Dq$ coordinate this is a first-order isomorphism, and the transposed block on $s$ is also invertible from order $m$ to $m-1$ by the same Hodge splitting. Thus the two normal equations solve for $q$ and $s=0$.

For the remaining holomorphic pairing, the $\psi$ equation is the exact projection of $DA+A\wedge A$ equal to zero. Its derivative in $v$ is $D:\operatorname{im}D^*\to\operatorname{im}D$ in the corresponding orders, an isomorphism. Solve for $v=v(u)$ and denote the harmonic curvature by $\kappa(u)$. The $v$ equation solves for $\psi$ by the transposed isomorphism under the integral pairing. The normal gradient block is therefore invertible. On its graph the potential is exactly the function in~\eqref{critical6}, and the remaining rows are its differential since the normal rows vanish. Eliminating the block with its witnesses by Lemma~\ref{charttest} gives the asserted chart. Finally $h^1-h^2=4k$ by simplicity and Riemann--Roch. Removing $T_1$ gives the claimed difference.
\end{proof}

In particular the holomorphic equations in these coordinates are $\kappa(u)=0$ and $\xi\,d\kappa(u)=0$. The real part in~\eqref{critical6} gives both real components of these equations. This is a local derived comparison at the zero field. Formula~\eqref{weights6} uses the intrinsic algebraic function of the pair slice. We do not identify that integral with a degree obtained by integrating a virtual cycle over the noncompact gauge stack.

\subsection{Scaling and the Behrend function}\label{scaling}

Now let $g\ge2$, $r\ge2$ and $k>0$. Use the pair space $\mathcal P_k$ and slice $Y_{\rm H}$ of Section~\ref{allweights}. We compute the intrinsic Behrend function at all fixed points of $\Phi\mapsto t\Phi$, including those where the field is nonzero. The argument uses a potential of weight one and the parity of the tangent dimension.

Let $z=(E,\Phi)$ be a point of $\mathcal P_k$ fixed by scaling. We work before imposing the inverse determinant of cohomology. Choose a holomorphic family of automorphisms $g_t$ of the underlying bundle, multiplicative in $t\in\C^*$, for which
\begin{equation}\label{lift7}
 (D',\Psi)\longmapsto
 (g_t^{-1}D'g_t,\ t\,g_t^{-1}\Psi g_t)
\end{equation}
fixes $(\bar\partial_E,\Phi)$. To justify the choice, the group of pairs $(t,g)$ satisfying the fixed-point condition is a linear algebraic group surjecting onto $\C^*$ with scalar kernel $\C^*$ by simplicity. Here we allow general linear lifts. Its identity component surjects by dimension, contains the kernel and has trivial unipotent radical. Its derived semisimple group is contained in the scalar kernel and is trivial. Thus it is a torus, and the extension splits on character lattices. The determinant of each lift is constant on the surface. Its conjugation preserves the fixed determinant problem and scalar changes do not affect~\eqref{lift7}. In particular the induced weights are integral, even if a chosen determinant-one lift would require taking roots.

\begin{lemma}\label{circlecrit}
At $z$ the analytic germ of $\mathcal P_k$, with its scheme structure, is the critical germ of a holomorphic function $f$ on the complex tangent space $V=T_z\mathcal P_k$. The action on $V$ is linear and
\[
 f(0)=0,\qquad df(0)=d^2 f(0)=0,\qquad f(tu)=t f(u)\quad(t\in S^1),
\]
where $tu$ denotes the action with all its weights.
\end{lemma}
\begin{proof}
We give the stationary slice argument of~\cite[Lemmas~2.6 and 2.9]{Xing} with the equivariance made explicit. Use a Hermitian metric invariant under the compact circle of lifts, obtained by averaging. On the complex affine space of Dolbeault operators and canonical-line-valued fields with fixed determinant and zero trace use the function
\[
 W(D',\Psi)=\int_Z\tr(\Psi\wedge (D')^2).
\]
It is gauge invariant and transforms by $t$ under~\eqref{lift7}. The derivative is the integral pairing with the two holomorphic equations $( (D')^2,D'\Psi )$, by integration by parts. Denote the infinitesimal complex gauge operator at $z$ by $R$, and take the affine slice with direction $\ker R^*$. It is circle invariant. Simplicity implies that $R^*R$ is invertible on trace-free endomorphisms. Thus in the orders of Section~\ref{tests} the slice and the complex gauge directions are complementary also at nearby fields. Restricting $dW$ to the slice gives the same analytic ideal of equations since the other components vanish identically by gauge invariance. More explicitly, projection along the new gauge directions $R_{z'}$ is
\[
 1-R_{z'}(R^*R_{z'})^{-1}R^* .
\]
Its adjoint preserves target order $m-1$ by the elliptic inverse from $m-2$ to $m$.

The Hessian on this slice is a symmetric Fredholm operator to represented covectors of order $m-1$. Indeed the deformation complex is the Dolbeault resolution of
\begin{equation}\label{twoterm7}
 \mathcal C_z=\left[
 \operatorname{End}_0 E\xrightarrow{[\Phi,\ \cdot\ ]}
 \operatorname{End}_0 E\otimes K_Z\right]
\end{equation}
in sheaf degrees $0,1$. The coupled differential is elliptic since the bracket has order zero, and exterior duality identifies the equation terms with the cotangent terms. Hodge decomposition identifies the slice kernel with $\mathbb H^1(\mathcal C_z)$ and the cokernel with its dual. In particular the Hessian on the orthogonal complement of its kernel is invertible to the covectors on that complement. This complex splitting is invariant under the compact circle. Solve for the complementary variable by requiring the derivative on the complement to vanish. By uniqueness the resulting holomorphic graph is equivariant, since multiplication of the derivative by a nonzero scalar preserves that condition. Restricting $W$ to this graph gives $f$ with the asserted weight and vanishing Hessian. The chain rule gives its derivative ideal after eliminating the invertible equations.

For the identification of germs, a local \'etale universal family gives a holomorphic map to the slice after choosing the central identification of the reference fibre. One can construct the smooth trivializations holomorphic in the parameters by patching local frames with a fixed partition of unity, followed by determinant correction near the identity. The gauge inverse theorem then applies. On marked local Artin tests the slice gives a unique representative since there are no infinitesimal trace-free stabilizers. Conversely integrable Dolbeault data over such a test have smooth coefficients in the slice by elliptic regularity, inductively over the nilpotent filtration. Local holomorphic frames are obtained at each square-zero step by solving the $\bar\partial$ equation for the frame correction. They algebraize by coherent comparison on the projective surface, including the endomorphism and determinant data. This identifies the completed germs, as in~\cite[Lemma~2.9]{Xing}. The convergent map is then an isomorphism of analytic germs. Indeed in minimal ambient embeddings its differential is invertible, and after the ambient inverse theorem equality of the two completed ideals implies equality of the analytic ideals. The scalar centre acts trivially. This verifies the identification including nilpotents, and identifies $V$ with the Hessian kernel above.
\end{proof}

We recall why only fixed points contribute to Euler integrals. For a $\C^*$-action on a quasi-projective scheme of finite type the stabilizer incidence over the nonfixed open is quasi-finite, so its fibre cardinalities are uniformly bounded by constructibility. For every sufficiently large prime $p$ the group $\mu_p$ acts freely there. Each invariant constructible subset of the open therefore has compactly supported Euler characteristic divisible by every such $p$, by multiplicativity for finite coverings. It has characteristic zero. Apply this to every level of an invariant constructible function.

\begin{prop}\label{signall7}
At every scaling fixed point of $\mathcal P_k$ one has $\nu_{\mathcal P_k}=1$. At every scaling fixed point of $Y_{\rm H}$ one has $\nu_{Y_{\rm H}}=-1$. Consequently
\begin{equation}\label{weightresult}
 d_{r,k}=e_{r,k} .
\end{equation}
The same equality of integrals holds on any scaling-invariant constructible subset with the ambient weight. No pointwise constancy away from the fixed locus is required.
\end{prop}
\begin{proof}
First suppose $f$ in Lemma~\ref{circlecrit} is a nonzero germ. Choose a small invariant Hermitian ball. On the Milnor tube over a small circle the maps $u\mapsto e^{2\pi i s}u$, using the given action for $0\le s\le1$, transport the fibres round the circle and end at the identity. This is the weight-one monodromy argument of Jiang~\cite[Proposition~5.1]{Jiang}, and uses no positivity of the individual weights. A'Campo's Lefschetz theorem~\cite[Theorem~2.8]{Maxim} gives Lefschetz number zero for the first monodromy at a critical point, including a nonisolated one. Thus the Milnor fibre has Euler characteristic zero. For the zero germ the fibre is empty. The analytic critical-locus formula~\cite[Proposition~4.2(c) and Theorem~4.7]{JS} now gives $\nu_{\mathcal P_k}(z)=(-1)^{\dim_\C V}$.

To compute the parity, let $F_j$ be the weight-$j$ bundle for conjugation on $\operatorname{End}_0 E$ in~\eqref{lift7}. The trace pairing gives $F_j^\vee=F_{-j}$. The weight-$j$ part of~\eqref{twoterm7} is
\[
 \mathcal C_j=[F_j\longrightarrow K_Z F_{j-1}].
\]
The zeroth hypercohomology vanishes by stability. Serre duality pairs $\mathbb H^i(\mathcal C_j)$ with $\mathbb H^{3-i}(\mathcal C_{1-j})$, so the third group vanishes too. Write $v_j=\dim\mathbb H^1(\mathcal C_j)$. Then
\[
 -v_j+v_{1-j}=\chi(\mathcal C_j)=\chi(F_j)-\chi(F_{1-j}).
\]
The involution $j\mapsto1-j$ has one index $\le0$ in each pair. Summing modulo two over those representatives gives
\[
 \dim_\C V\equiv\sum_j\chi(F_j)=\chi(\operatorname{End}_0 E)=-2rk
 \pmod 2 .
\]
Here $\chi(\mathcal O_Z)=0$. This proves the first sign. The isogeny trivialization and smooth pullback in Lemma~\ref{sign6} prove the second one. Scaling preserves the Behrend function. The nonfixed parts of each level set have zero Euler characteristic by the prime-order argument above, proving~\eqref{weightresult} and its restriction statement.
\end{proof}

\subsection{The symmetric obstruction theory and its degree}\label{degree9}

Write $Y=Y_{\rm H}$ for the classical scalar rigidification of $t_0\mathbf U$. This is the quasi-projective slice of Sections~\ref{logdeg} and~\ref{allweights}. In the former case take $B_0=C$ throughout. We work with Chow groups over $\C$ with rational coefficients. We keep the distinction between a class on an open scheme, its extensions to completions and the sign used to compare with the real calculation.

\begin{prop}\label{descpot9}
There is a natural $G_k$-equivariant symmetric perfect obstruction theory on $Y$, of virtual dimension zero. It descends to $[Y/G_k]$ and its pullback along the scalar gerbe is the theory of $\mathbf U$ on its truncation.
\end{prop}
\begin{proof}
Let $i:t_0\mathbf U\to\mathbf U$ and $\pi:t_0\mathbf U\to Y$ be the natural maps. The truncation morphism
\[
 i^*\mathbb L_{\mathbf U}\longrightarrow \mathbb L_{t_0\mathbf U}
\]
is a perfect obstruction theory by Lemma~\ref{qs9} and~\cite[Corollary~1.3]{STV}. Here pullback is derived. Its source has amplitude $[-1,0]$, and the map induces an isomorphism on $h^0$ and a surjection on $h^{-1}$. The shifted symplectic form $\delta\lambda_{\mathbf D}$ gives the symmetric self-duality with shift one by~\cite[\S3.2]{PTVV}. All constructions commute with the finite action since that action is induced from the bundle slice.

The relative cotangent of $\pi$ vanishes, locally by the calculation for $B\mu_r$ in characteristic zero. Thus $\mathbb L_{t_0\mathbf U}=\pi^*\mathbb L_Y$. For the source, the scalar band acts by conjugation on the trace-free pair complex, hence trivially. To see this in families, on a neutralization with universal bundle one may tensor it by the scalar character line. This line cancels from both terms of~\eqref{twoterm7} and their differential. The position and the dual summand removed in~\eqref{coordinates9} have trivial action as well. Equivalently the source is a direct summand of the restricted pair cotangent complex in that product description.

Pullback along $\pi$ identifies complexes downstairs with complexes of weight zero. Indeed on a neutralization the pushforward is the exact invariants functor and the unit and counit on these objects are isomorphisms. The assertion is local on $Y$ and applies also to maps and dualities. It therefore descends the obstruction theory, its symmetry and the group compatibilities. The amplitude and cohomology assertions can be checked after the same faithfully flat pullback. Finally $Y\to[Y/G_k]$ is finite \'etale, so the equivariant theory gives the stated quotient theory.
\end{proof}

For a proper completion $j:Y\hookrightarrow\overline Y$ let
\begin{equation}\label{gamma9}
 \gamma_{\overline Y}
     =\big\{c_*^{\,\overline Y}(j_!\nu_Y)\big\}_0
       \ \in A_0(\overline Y).
\end{equation}
Here $j_!$ means extension of a constructible function by zero, $c_*$ denotes the Chern--Schwartz--MacPherson transformation and braces select dimension zero. Compute Behrend's function on $Y$ with its scheme structure before passing to the reduction for constructible functions and cycles. One can equivalently use completions of $Y_{\rm red}$, since reduction does not change the Chow groups. We require the open to be dense. This is the component on a completion of the class of a constructible function in Aluffi's construction~\cite[\S4 and Theorems~5.1--5.2]{Al9}.

\begin{prop}\label{csm9}
The classes~\eqref{gamma9} satisfy
\begin{equation}\label{restriction9}
 j^*\gamma_{\overline Y}=[Y]^{\rm vir},
 \qquad
 \deg\gamma_{\overline Y}=\chi_c(Y,\nu_Y).
\end{equation}
For every proper refinement $f:\overline Y'\to\overline Y$ restricting to the identity on $Y$, one has $f_*\gamma_{\overline Y'}=\gamma_{\overline Y}$.
\end{prop}
\begin{proof}
By Proposition~\ref{descpot9} and Behrend's cycle formula~\cite[Proposition~4.16]{Be}, the virtual class on the open is the dimension-zero part of $c_*^Y(\nu_Y)$. To check restriction, express the function as a sum of local Euler obstructions of irreducible subvarieties with integer coefficients. One can take the distinguished cycle of~\cite[\S1]{Be}. Close the subvarieties in $\overline Y$. The same sum of Euler obstructions of their closures differs from $j_!\nu_Y$ by a function supported on the boundary. The class of this difference is supported there by proper pushforward along the closed inclusion. Each Euler obstruction gives the Chern--Mather class of the closure, which restricts to the corresponding class on the open since the Nash blowup and its tautological bundle restrict there. This proves the first assertion.

Proper pushforward of constructible functions is integration over fibres with Euler characteristic. Thus $f_*j'_!\nu_Y=j_!\nu_Y$, as the function is zero off $Y$ and the restriction of $f$ is the identity. Proper functoriality of $c_*$ and passage to dimension zero give compatibility. Applying the same argument to the structure map of $\overline Y$ gives the degree, using additivity of $\chi_c$ on complex constructible sets.
\end{proof}

\paragraph{The normalization.}
For a single orbit label, with the scalar band retained, define the complex count attached to~\eqref{gamma9} by
\[
 D^{\C}_{r,k}=\frac{\deg\gamma_{\overline Y}}{rk^2}.
\]
The denominator is the order of the scalar band times the degree of the translation cover. Indeed a point with translation stabilizer of order $h$ has $k^2/h$ representatives and full stabilizer of order $rh$, even for a nonsplit extension. The slice function is invariant and this calculation applies on the finite stabilizer strata. In the proper case this is also the degree of the virtual class on the gerbe quotient, by flat pullback of the obstruction theory to the finite cover and the factor $1/r$ for a scalar gerbe. Alternatively one can first integrate on the proper scheme by~\cite[Theorem~4.18]{Be}.

For $g\ge2$ equations~\eqref{rankcount} and~\eqref{weightresult} now say
\begin{equation}\label{sign9}
 -D^{\C}_{r,k}=d_{r,k}=e_{r,k}.
\end{equation}

For $g\le1$ the nonempty slice is smooth of dimension $d=2rk-1$ by Proposition~\ref{cotopen}. If $\overline Y$ is smooth with simple normal crossings boundary $D$, then
\[
 \gamma_{\overline Y}
   =(-1)^d c_d\big(T_{\overline Y}(-\log D)\big)\cap[\overline Y].
\]
In fact $\nu_Y=(-1)^d$, and inclusion-exclusion for the smooth closed intersections of boundary components gives the logarithmic Chern class by the adjunction calculation of Proposition~\ref{logcount}. Thus
\[
 -D^{\C}_{r,k}=d_{\log}(C)/r .
\]
This agrees with the real tangent orientation in Sections~\ref{logdeg} and~\ref{logboundary}.

In the nonproper case the first equality of~\eqref{restriction9} alone cannot give a degree. Even for the smooth affine line with its shifted cotangent theory the open virtual class is zero in $A_0(\mathbb A^1)$, whereas~\eqref{gamma9} gives degree $-1$ on $\mathbb P^1$. The prescription uses the function on the open and its extension by zero, as in the nonproper convention of~\cite[Remark~4.20]{Be}. It gives no obstruction theory on the boundary. In higher genus~\eqref{sign9} is a statement about the signed complex count. We have not identified a virtual degree of a compactified real gauge problem.

\section{Logarithmic and compact degrees in low genus}\label{lowcounts}

\subsection{A logarithmic extension on the boundary}\label{logboundary}

Return to $g\le1$ and the notation of Section~\ref{logdeg}. For one orbit label we first rigidify the centre. We use the translation group $B_0=C$ or, in the flat elliptic case, also the full abelian surface $B_0=A$. Thus $b=\dim_\C B_0$ and the quotient is $[Y/G_0]$ with $G_0=B_0[k]$.

Choose a smooth projective $G_0$-equivariant compactification $\overline Y$ of $Y$ with simple normal crossing boundary $D=\bigcup_i D_i$. Such a compactification is obtained by taking the closure of the graph of all translates of a quasi-projective embedding in a product of projective spaces, resolving and principalizing the boundary ideal away from the open~\cite[Theorems~1.0.1--1.0.3]{Wlod}. Define the compact model to be the derived zero locus of the zero section of the real bundle
\begin{equation}\label{logobs}
 \big(T_{\overline Y}(-\log D)_{\R}\big)^\vee
 \quad\text{on}\quad [\overline Y/G_0]_{\R}.
\end{equation}
The logarithmic tangent sheaf consists of vector fields tangent to each boundary component. At a crossing with coordinates $z_1\cdots z_j=0$ it has generators $z_i\partial_{z_i}$ for $i\le j$ and $\partial_{z_i}$ otherwise. This defines an equivariant bundle even when components are permuted. On the open,~\eqref{logobs} recovers~\eqref{cotident}.

\begin{prop}\label{logcount}
The real virtual degree of~\eqref{logobs} with the orientation of~\eqref{cleanEuler} is
\begin{equation}\label{lognum}
 d_{\log}(B_0)=\frac{\chi_c(Y)}{k^{2b}} .
\end{equation}
It is independent of the compactification within this prescription. For $g=1$, $d_{\log}(C)=0$.
\end{prop}
\begin{proof}
For a zero section the virtual degree is the integral of the Euler class of its target. The real dual is oriented by a positive metric identification with the real bundle, and the minus sign in the primitive preserves orientation in even real dimension. The resulting Euler class is the top Chern class of the complex logarithmic tangent bundle. Integration on the finite quotient divides by $|G_0|$. On $\overline Y$ the normal restriction sequence for the components gives
\[
 c(T_{\overline Y}(-\log D))=c(T_{\overline Y})\prod_i(1+[D_i])^{-1}.
\]
Expand each inverse as $1-[D_i]/(1+[D_i])$. For $I$ a subset of components, the product of the selected fractions with $c(T_{\overline Y})$ is the pushforward of $c(T_{\cap_{i\in I} D_i})$ by adjunction. The empty intersection convention here is $\overline Y$ for $I=\varnothing$. Integrating top degrees and using Gauss--Bonnet gives the alternating sum of the Euler characteristics of the intersections, which is $\chi_c(Y)$ by additivity.

For $g=1$ on the slice for $C$ alone the second determinant coordinate still gives a morphism to $\operatorname{Pic}^k(\Sigma)$. Algebraic translations of $\Sigma$ preserve the polarization class even for a nonflat metric. After the degree $k^2$ isogeny the slice is a product of $\Sigma$ with the simultaneous fibre. Its Euler characteristic vanishes, proving the last assertion.
\end{proof}

We use $d_{\log}$ for the rigidified answer. With the orbit label fixed and the central gerbe retained, every open stabilizer order is multiplied by $r$. We assign the weight $d_{\log}/r$ in this convention, without requiring a gerbe extension to the boundary. Summing over all $r$ labels restores $d_{\log}$. This is integration with reciprocal stabilizer weights, which can differ from the Euler characteristic of the coarse quotient. The construction specifies a boundary obstruction bundle. We make no assertion that the ordinary shifted symplectic form extends over that boundary, or that the noncompact differential equation by itself has a proper virtual class.

\begin{prop}\label{firstopen}
For $g=0$ and $k=1$ the rigidified translation quotient is nonempty and noncompact in every rank, and $d_{\log}(C)=0$.
\end{prop}
\begin{proof}
In~\eqref{modline} the determinant coordinate is $\mathcal O_C(x)$ since $Rp_{C*}E=V$. Hence the slice fixes $x$ and the isomorphism class of $V$. The admissible projective injections in Proposition~\ref{unitruled} form an open subset of $\mathbb P\operatorname{Hom}(\C^2,V_x)$ since the hyperplane incidence projects from a proper parameter curve. They map bijectively to $Y$ by the elementary modification, a morphism obtained using local choices of representatives. It is a homeomorphism by invariance of domain, since both are smooth of complex dimension $2r-1$. This is a nonempty proper open of the connected projective space and therefore noncompact. The map to the Grassmannian of image planes is a locally trivial $\operatorname{PGL}_2$ bundle over the permissible planes. Its fibre has Euler characteristic zero, for example by projecting to the first column line with fibre $\mathbb A^1\times\C^*$. Now use~\eqref{finitequot} and~\eqref{lognum} with $k=1$.
\end{proof}

\subsection{The ruled surface in rank two}\label{ruled}

Take $Z=C\times\mathbb P^1$, $r=2$, and write $\alpha=1/\sqrt N$. We compute $\chi_c(Y)$ on the slice with fixed inverse determinant of cohomology $a_*\in\operatorname{Pic}^k(C)$. In this subsection $D$ denotes an integer. In all counts $\mathbf1_S$ equals one if the condition $S$ holds and zero otherwise. Divisors of positive integers are taken positive, empty sums are zero and $\binom nj=0$ for $j<0$ or $j>n$ when $n\ge0$. Let
\[
 I_\alpha(k)=\sum_{\substack{D,e\ge1\\2De=k}}
 \frac{(2D+1){\bf1}_{e>\alpha D}-(2D-1){\bf1}_{e\ge\alpha D}}{e}.
\]
\begin{prop}\label{rulenum}
For one orbit label, $\chi_c(Y)=2k^2 I_\alpha(k)$. With the scalar stabilizer the logarithmic degree of the two-direction quotient is $I_\alpha(k)$.
\end{prop}

For comparison, the generating series in Mozgovoy~\cite[Theorem~1.1]{Moz} concern semistability along the ruling fibres. We impose strict product slope stability, fix both determinant classes and work on the bundle open.
Scale the second factor algebraically by $\C^*$. This preserves the polarization and the determinant of cohomology, regardless of the chosen metric on the sphere. By the prime-order argument of Section~\ref{scaling}, only the fixed locus contributes to $\chi_c(Y)$.

A fixed stable bundle admits a linearization after forgetting the determinant trivialization. The group of lifts is an algebraic extension of $\C^*$ by the scalar $\C^*$. The lines of homomorphisms to the translates form a line bundle by simplicity and base change, and the lifts are its complement of zero. This connected group is a torus, since its unipotent radical maps trivially to the quotient and is trivial in the kernel. The extension splits by the character lattices. Two splittings differ by a character.

Trivialize along the open orbit by the action, with fibre a bundle $V$ on $C$ of trivial determinant. At each end $i=0,\infty$, in the local parameter $u$ vanishing there, the extension across that end is a lattice of the form
\begin{equation}\label{lattice}
 u^{-a_i}V[u]+u^{-a_i-n_i}L_i[u],\qquad a_i\in\Z,\quad n_i\ge0 .
\end{equation}
For positive width $n_i$ the flag $L_i\subset V$ is a line subbundle. For width zero omit the second term. To see this, locally on $C$ lift a homogeneous basis modulo $u$ to homogeneous sections. They form a frame near the zero section and everywhere by invariance. In the open trivialization these are powers of $u$ times a frame of $V$. The two pole orders are locally constant, and the higher pole subspace when distinct is intrinsic. Conversely these lattices are locally free. Character changes shift the $a_i$ oppositely and allow us to set $a_0=0$.

Put $d_i=\deg L_i$ when $n_i>0$ and omit terms of width zero. Trivial determinant along $\mathbb P^1$ gives
\[
 n_0+n_\infty=2D,\qquad a_0+a_\infty=-D,
\]
where $a_0,a_\infty$ are the lattice exponents. Relative to $V\boxtimes\mathcal O(-D)$ the added layers at $i$ are $n_i$ copies of $L_i$ supported on that fibre. Taking the second Chern character and the determinant of the pushforward to $C$ yields
\begin{equation}\label{flagdata}
 k=-\sum_i n_i d_i,\qquad a_*=\bigotimes_i L_i^{-n_i}.
\end{equation}
In particular $D>0$. A line subbundle $M\subset V$ has saturated extension of slope
\begin{equation}\label{flagtest}
 \deg M-\alpha D+\alpha\sum_{i:\,L_i=M} n_i.
\end{equation}
This follows at the generic points of the two end divisors. Coincidence at isolated points has no effect on the slope. Stability is equivalent to strict negativity for every such $M$. Indeed a destabilizing subsheaf has a scaling limit in the projective Quot scheme with the same Hilbert polynomial for an auxiliary integral polarization. Its numerical Chern classes are constant by flatness. Saturating the invariant limit can only increase the degree, and on the open orbit it comes from a line subbundle of $V$.

We count isomorphism classes of the flagged data, as required on the rigidified slice. Here is the constructibility convention for the counts below. Picard varieties with normalized line bundles, symmetric powers with their universal divisors, and extensions or restriction maps give algebraic parameter spaces. One can stratify the bases for constant cohomology ranks and make local choices of frames and splittings on these strata. Saturation of the lines and stability of the resulting family are open conditions. Scalar quotients below are projectivizations or open subsets thereof, and additive quotients are obtained by removing vector subspaces. Local representatives followed by~\eqref{lattice} give constructible maps to the moduli space. When the parameters classify the points bijectively they give the same $\chi_c$, by integration along the fibres. We will also subtract unstable flagged objects before mapping to the stable moduli. Their parameter descriptions are compared by the same rule, using the unique maximal positive line in an unstable $V$.

If just one flag is present or both flags coincide, call the line $L$. There are $2D+1$ ordered choices of widths. Equations~\eqref{flagdata}--\eqref{flagtest} require
\[
 \deg L=-e,\qquad k=2De,\qquad e>\alpha D,\qquad L^{-2D}=a_* .
\]
There are $(2D)^2$ choices for $L$. For each, the nonsplit extensions of $L^{-1}$ by $L$ with this flag are parametrized by $\mathbb P H^1(C,L^2)$, of Euler characteristic $2e$. The split extension fails the slope test on $L^{-1}$.

We must still delete extensions having a line of degree $l\ge\alpha D$. In that case the maximal such line $U$ is unique and $V=U\oplus U^{-1}$ since $H^1(U^2)=0$. The projection $L\to U^{-1}$ has zero divisor $B$ of degree $e-l$. It is nonzero since $L$ is saturated and different from $U$. Empty $B$ would split the flagged extension. Thus $U=L^{-1}(-B)$ with $B$ nonempty. In the splitting, $L$ is the graph of a meromorphic section of $U^2$ with exact polar divisor $B$. The exact orders express saturation. Automorphisms add an arbitrary holomorphic section and rescale. All principal parts are attained, again by $H^1(U^2)=0$.

For a divisor of length $j$ supported at $s$ points, exact principal parts have $s$ leading coefficients nonzero. Modulo scaling the space is $(\C^*)^{s-1}\times\C^{j-s}$ after choices of coordinates. Its Euler characteristic is zero unless $s=1$, and the one-point divisors vary over $C$, also of Euler characteristic zero. Thus the deletion contributes zero. The total for these widths at fixed $D,e$ is
\begin{equation}\label{oneflag}
 (2D+1)(2D)^2\,2e\,{\bf1}_{e>\alpha D}.
\end{equation}

Now $n_0,n_\infty>0$ and $L_0,L_\infty$ are different as subbundles. Impose first the individual flag tests
\[
 d_i<\alpha(D-n_i),\qquad d=-d_0-d_\infty>0 .
\]
All discrete data are bounded for fixed $k$. Indeed, order the ends temporarily so $n_0\ge n_\infty$. Then $d_0\le-1$ and
\[
 k=-(n_0-n_\infty)d_0+n_\infty d\ge n_0 .
\]
For fixed widths both degrees are bounded above and their weighted sum is fixed.

The determinant of $L_0\oplus L_\infty\to V$ cuts out a divisor $B$ of degree $d$, with $L_0L_\infty=\mathcal O(-B)$. Given the abstract lines and $B$, the remaining datum is an isomorphism of their restrictions to $B$ up to a common ratio of constants. Indeed $V^\vee$ is the kernel of the difference of the two restrictions of $L_0^\vee\oplus L_\infty^\vee$ to $B$ using that identification. Locally both projections are onto by saturation, so the image of $V^\vee$ is exactly such a graph modulo the determinant ideal. Conversely the kernel gives both saturated lines.

The isomorphisms modulo scalars have Euler characteristic zero unless $B$ has one support point, by the preceding units calculation. If $n_0\ne n_\infty$, for each $B$ the slice equation then leaves $(n_0-n_\infty)^2$ choices of $L_0$ and the point varies over $C$. If $n_0=n_\infty$, whenever the slice condition holds, $L_0$ varies over the whole $\operatorname{Pic}^{d_0}(C)$. In both cases the count before testing other lines is zero.

A failure of the remaining tests again gives $V=U\oplus U^{-1}$, $\deg U=l\ge\alpha D$. Neither flag equals $U$, by the individual tests. Write them as graphs with polar divisors $D^{\rm pole}_i$, possibly empty. Then
\[
 L_i=U^{-1}(-D^{\rm pole}_i),\qquad
 a_*=U^{2D}\otimes\mathcal O(n_0D^{\rm pole}_0+n_\infty D^{\rm pole}_\infty).
\]
For each pair of divisors there are $(2D)^2$ choices for $U$, and $l\le\min(-d_0,-d_\infty)$. After quotienting by simultaneous addition of $H^0(U^2)$ we have the two sets of principal parts and a relative holomorphic section in a vector space of dimension $2l$, all up to simultaneous scaling. This description follows by splitting the principal-part sequences as vector spaces.

If poles occur, the count vanishes unless just one pair consisting of an end and a support point carries poles. With one such pair the support varies over $C$ and the count is again zero. When $D^{\rm pole}_0=D^{\rm pole}_\infty\ne0$ the excluded diagonal of identical graphs has zero total Euler characteristic by the same single-divisor computation. For $D^{\rm pole}_0=D^{\rm pole}_\infty=0$ the relative section must be nonzero, leaving $\mathbb P^{2l-1}$. Here $d_0=d_\infty=-l$, $k=2Dl$, and the individual inequalities hold for every one of the $2D-1$ positive width pairs since $|D-n_i|<D$. Subtracting this unstable part gives the net contribution
\begin{equation}\label{twoflag}
 -(2D-1)(2D)^2\,2l\,{\bf1}_{l\ge\alpha D}.
\end{equation}
Adding~\eqref{oneflag} and~\eqref{twoflag} and dividing by $2k^2$ proves Proposition~\ref{rulenum}. The weak inequality in the subtracted term records equality of slopes. For example $k=2$ leaves only $D=e=1$, giving $-1$ at $\alpha=1$ and $2$ at $\alpha<1$. Odd $k$ gives zero even when there are stable bundles.

\subsection{Four translations on the flat five-torus}\label{og}

Let $A=C\times\Sigma$ be the abelian surface for $g=1$ with both metrics flat, and take the full translation group $A$. We compute the logarithmic degree at $r=k=2$. The actual product polarization can lie on several walls simultaneously. We will compute on an auxiliary polarization and remove the lost bundles one wall at a time.

Use the origins of the elliptic curves to normalize the two determinant coordinates of Section~\ref{logdeg}. For torsion-free $E$ of trivial determinant they amount to the sum in $A$ of a zero-cycle representing $c_2(E)$. In particular we can take $Y$ to have sum zero. Here and below we also use this description on the moduli of semistable sheaves.

To see the assertion integrally, in the Grothendieck group of the surface write
\[
 [E]-r[\mathcal O_A]=\sum_j m_j[\mathcal O_{z_j}].
\]
Indeed one can first pass to the double dual, then twist by a very ample multiple $H_0$ making the bundle globally generated. Taking $r-1$ general sections leaves the ideal of a finite scheme tensored with the determinant. Untwisting, the line terms minus $r[\mathcal O_A]$ are a Laurent polynomial in $[\mathcal O_A(H_0)]$ with a double zero at $1$. The square of $1-[\mathcal O_A(-H_0)]$ is represented by a finite complete intersection. The formula for the Chern class of a point gives $c_2(E)=-\sum_j m_j[z_j]$ in the Chow group. Pushing to either elliptic curve and taking the inverse determinant gives exactly the associated divisor class on that factor. This also agrees, up to inversion and the chosen origin, with the determinant of the Fourier transform used in~\cite{Yos}. The transform of a point is the corresponding Poincar\'e line on the dual abelian surface, and the rank term is fixed. Sums are additive for these classes and are unchanged under passage to the associated graded.

Let $H$ denote the product class and take $H'$ on a sufficiently close general rational ray as in Section~\ref{logdeg}. Scale it to a primitive integral class. Use a translation-invariant positive representative of its ray, so the abelian surface remains flat for the auxiliary ASD problem. For rank two, a saturated rank-one subsheaf and its quotient have the form $LI_U,L^{-1}I_V$ with
\begin{equation}\label{wall2}
 D=c_1(L),\qquad k=-D^2+|U|+|V| .
\end{equation}
Here $U,V$ are finite schemes and bars denote length. At $k=2$, a nonzero perpendicular class has square $-2$ by the Hodge index theorem and evenness. Choose $H'$ avoiding all these walls. Every properly polystable sheaf for Gieseker stability at $H'$ thus has two factors of vector $(1,0,-1)$ by equality of reduced Hilbert polynomials. This is the genericity required for $2(1,0,-1)$ in~\cite[Definitions~1.5 and 2.1]{PR}.

For $r=k=2$ write $K'$ for the projective Gieseker fibre at $H'$ with trivial determinant and sum zero. We use the following facts about the six-dimensional O'Grady resolution $\widetilde K'\to K'$ from~\cite[Theorem~1.6]{PR} and~\cite[\S2, Theorem~2.3 and Corollary~6.8]{MRS}. The resolution is obtained by blowing up the reduced singular locus. The singular locus of properly semistable classes is
\[
 S=(A\times\widehat A)/\{\pm1\},\qquad \widehat A=\operatorname{Pic}^0(A),
\]
with deep stratum $\Omega$ the $256$ two-torsion points of the product modulo sign. Indeed the factors are $I_zL$ and $I_{-z}L^{-1}$. Over $S\setminus\Omega$ the resolution fibre is $\mathbb P^1$, and over $\Omega$ it is the Lagrangian Grassmannian of planes in a symplectic four-space, a smooth three-dimensional quadric. Their Euler characteristics are $2$ and $4$. The smooth resolution has Euler characteristic $1920$.

The ordinary quotient $S$ has Euler characteristic $128$, since the complement of the fixed points has a free involution. Thus the Gieseker stable part of the fibre has
\begin{equation}\label{stableog}
 \chi_c(K'^{\,s})=1920-2(128-256)-4\cdot256=1152 .
\end{equation}
We next isolate the locally free part inside this stable locus.

Nagai~\cite[\S1, Theorem~1.3]{Nagai} describes fibres over the Donaldson--Uhlenbeck boundary under a Picard rank one hypothesis. A product has Picard rank at least two. We compute the stable part directly at $H'$ before returning to $H$.
\begin{lemma}\label{nonfree}
The non-locally-free part of $K'^{\,s}$ has compactly supported Euler characteristic $512$. The remaining bundles are exactly the slope-stable bundles in the fibre for $H'$.
\end{lemma}
\begin{proof}
A stable locally free sheaf is slope semistable. An equal-slope saturated line is locally free by the depth lemma, and has first Chern class zero by~\eqref{wall2} and genericity. Its Euler characteristic zero is greater than the reduced constant term $-1$ of $E$, which contradicts Gieseker stability. The converse follows from slope stability.

Now let $E$ be stable with $V=E^{\vee\vee}\ne E$, $Q=V/E$. The bundle $V$ is slope semistable, by intersecting subsheaves with $E$. Bogomolov's inequality gives $0\le c_2(V)[A]=2-\operatorname{length}Q\le1$. Slope stability of $V$ is impossible. In charge zero a stable bundle would give an irreducible flat connection on a torus, and charge one is excluded by~\cite[Corollary~1.4]{BB}. Thus there is a saturated line $L$ of slope zero in $V$. Its class is zero by~\eqref{wall2}. For $\operatorname{length}Q=1$, the line intersected with $E$ has Euler characteristic at least $-1$, again impossible. It follows that
\[
 0\longrightarrow L\longrightarrow V\longrightarrow L^{-1}\longrightarrow0,
 \qquad L\in\widehat A,\qquad \operatorname{length}Q=2 .
\]
For any such $V$, stability of the kernel of $V\to Q$ is equivalent to requiring that every degree-zero subline map onto $Q$. Indeed a subsheaf of equal slope extends upon double dualizing to a line mapping into $V$. Its map to one of the two factors is nonzero and hence an isomorphism, by equality of degrees. The intersection with the kernel has Euler characteristic minus the image length, which must be strictly less than $-1$.

Consequently $Q$ is a line on a length-two scheme $B$, isomorphic to $\mathcal O_B$. Its cycle must have sum zero. To check the last claim, the sum of $c_1(L)^2$ is zero for $L\in\widehat A$. Inversion pulls $L$ back to $L^{-1}$, so this sum is two-torsion, and taking a square root of $L$ makes it zero. The possibilities for $B$ are a distinct pair $\{z,-z\}$ with Euler characteristic $(0-16)/2=-8$ for the parameter space, or a double point with a tangent direction at a two-torsion point, with total Euler characteristic $16\cdot2=32$. Their union has Euler characteristic $24$.

\paragraph{Two distinct line classes.}
If $L^2\ne\mathcal O$, all cohomology of $L^2$ vanishes, as follows for example from the flat unitary description. Hence $V=L\oplus L^{-1}$ and these are its only degree-zero sublines. The two restrictions of the quotient map must be generators on $B$. Modulo automorphisms of $V$ and $Q$ the parameter is $\mathcal O_B^*/\C^*$ on global sections, isomorphic to $\C^*$ for a distinct pair and to $\mathbb A^1$ for a double point. The unordered line classes vary in $(\widehat A\setminus\widehat A[2])/\{\pm1\}$, of Euler characteristic $-8$. The contribution is
\[
 -8\cdot32=-256 .
\]

\paragraph{Coincident line classes.}
For $L^2=\mathcal O$ the split bundle is impossible, since some constant linear combination has zero residue at a support point. The nonsplit bundles are parametrized by $\mathbb P H^1(\mathcal O_A)=\mathbb P^1$, with unique degree-zero subline. Normalize the quotient on this line to the restriction $L\to L|_B$. Its extensions to $V$ form an affine space under $H^0(\mathcal O_B)$ since the bundle sequence splits over $B$. The remaining unipotent automorphisms translate by the constants. After dividing by them the space is an affine line. The total contribution is
\[
 16\cdot 2\cdot24=768 .
\]
Every isomorphism of kernels extends functorially to the double dual, so there are no additional identifications. These parameter counts apply to constructible strata by using the universal finite scheme and local frames, as in Section~\ref{ruled}. In the first case one may first order the line classes and then divide by two since that covering is free. Summing proves the lemma.
\end{proof}

\paragraph{Restoring the product class.}
Equations~\eqref{stableog} and Lemma~\ref{nonfree} give $1152-512=640$ for the slope-stable bundle slice at $H'$. Define
\[
 m(H)=\tfrac12\#\{D\in\operatorname{NS}(A):D\cdot H=0,\ D^2=-2\}.
\]
\begin{prop}\label{ogcount}
On the actual product surface the slice has $\chi_c(Y)=640-64m(H)$, where
\begin{equation}\label{mformula}
 m(H)={\bf1}_{N=1}+\tfrac12\#\operatorname{Iso}_{\rm gp}(C,\Sigma).
\end{equation}
The isomorphisms here are holomorphic group isomorphisms. For one label the logarithmic degree after quotient by $A$ and rigidification is $40-4m(H)$.
\end{prop}
\begin{proof}
Each bundle stable for $H'$ is semistable for $H$ by the nearby-wall argument. If it loses stability, a saturated equal-slope line must have $D\ne0$ since it has strictly negative $H'$ degree. Formula~\eqref{wall2} forces an extension
\begin{equation}\label{wallext}
 0\longrightarrow L\longrightarrow E\longrightarrow L^{-1}\longrightarrow0,
 \qquad c_1(L)=D,\quad D^2=-2,\quad D\cdot H'<0 .
\end{equation}
This extension is nonsplit. Conversely every nonsplit extension here is $H$-semistable with a unique equal-slope saturated line. Another such line would map nontrivially to the quotient and hence isomorphically, splitting the sequence. It is stable for $H'$ since the unique equal-slope line has negative $H'$ degree and there is no intervening wall. This also proves disjointness when the product class lies on several walls.

Neither $L^2$ nor $L^{-2}$ has a section since its $H$ degree is zero and its class nonzero. Thus $h^1(L^2)=4$ by Riemann--Roch and the extensions for fixed $L$ give $\mathbb P^3$. Translation acts simply transitively on $\operatorname{Pic}^{D}(A)$. Indeed the map $x\mapsto t_x^*L\otimes L^{-1}$ to the dual torus induces contraction with $D$ on the integral lattices, as seen from the mixed first Chern class of the pullback by addition. The determinant of this alternating matrix is $(D^2/2)^2=1$. The sum of $c_2$ changes under translation by $-2x$, so exactly $16$ choices of $L$ have sum zero for the extension. Each unordered wall pair therefore removes $16\cdot4=64$.

To enumerate the walls, a line class has two fibre degrees $a,b$ and a mixed part given by a homomorphism $\gamma:C\to\Sigma$, using $\Sigma\simeq\widehat\Sigma$. Indeed after removing its restrictions to the axes the line is normalized there, hence is a pullback of the Poincar\'e line via $(\gamma,\id)$. The normalized Poincar\'e class on $\Sigma^2$ is the diagonal minus the two axes, with square $-2$. Consequently
\[
 D\cdot H=a+\alpha b,\qquad D^2/2=ab-\deg\gamma ,
\]
where the zero map has degree zero. Orthogonality gives $ab\le0$, so the only possibilities are $ab=-1$ with $\gamma=0$, or $a=b=0$ with $\gamma$ an isomorphism. The first gives a single pair exactly for $N=1$. This proves~\eqref{mformula}. Finally divide by $|A[2]|=16$.
\end{proof}

For the unit square five-torus, $\Sigma$ is square and $C$ has periods $\alpha,i$. At $N=1$ there are four group isomorphisms after choosing one, from the four units in $\Z[i]$. For $N>1$ a rectangular lattice with these periods has only two shortest vectors, so cannot be similar to the square lattice. The rigidified answer changes from $28$ to $40$. Retaining the scalar stabilizer gives $14$ and $20$ respectively. The quotient by $C$ alone has zero logarithmic degree in both cases.

Here are the logarithmic values for $r=k=2$ at one label. In the elliptic rows the metric on $\Sigma$ is the unit square metric. The two columns differ by the order of the scalar centre.
\begin{center}
\small
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}llrr@{}}
\hline
Surface factor and reduction & Direction & Rigidified & With $\mu_2$\\
\hline
Sphere, $C$ & $N=1$ & $-2$ & $-1$\\
Sphere, $C$ & $N>1$ & $4$ & $2$\\
Square elliptic curve, $C$ & All rational & $0$ & $0$\\
Square elliptic curve, $A$ & $N=1$ & $28$ & $14$\\
Square elliptic curve, $A$ & $N>1$ & $40$ & $20$\\
\hline
\end{tabular*}
\end{center}

\subsection{Dependence on the extension at infinity}\label{extensions}

Keep $A$ flat and divide by all four translations. There is a second construction whenever a smooth projective $A[k]$-equivariant compactification $P$ of the slice is given. Take the ordinary real shifted cotangent of $[P/A[k]]_\R$. It extends both the derived open and its primitive by Proposition~\ref{cotopen}, and has real virtual degree
\begin{equation}\label{ordinarycompact}
 d(P)=\chi(P)/k^4 .
\end{equation}
This follows from the same real Euler orientation as in Proposition~\ref{logcount}, using the ordinary tangent bundle. Even the requirement of extending the exact shifted symplectic structure in this way does not determine a unique number.

\begin{prop}\label{twodegrees}
For $r=k=2$ there are smooth projective completions of the same slice giving $d(P)=120$ and $125$ respectively. For coprime $r,k\ge2$, the Gieseker fibre for a sufficiently close general polarization gives
\begin{equation}\label{cprime}
 d(P)=\frac{(rk)^3}{k^4}\sum_{j\mid rk}j .
\end{equation}
These are rigidified degrees at one orbit label.
\end{prop}
\begin{proof}
In the first case take $P=\widetilde K'$ of Section~\ref{og}. It is irreducible and the actual stable bundle slice is a nonempty open by Sections~\ref{exist} and~\ref{logdeg}. The $A[2]$ action lifts to the blowup since it preserves the reduced singular centre. Thus $d(P)=1920/16=120$. A deep point represented by $(I_z L)^{\oplus 2}$ with $z\in A[2]$, $L\in\widehat A[2]$ has a free orbit under translation by $A[2]$, since $z$ changes. Pick a point of the resolution over it and blow up its orbit of $16$ points. This equivariant modification is disjoint from $Y$. Each point is replaced by $\mathbb P^5$, increasing the Euler characteristic by $5$. The resulting degree is $(1920+16\cdot5)/16=125$.

In the coprime case the Mukai vector $(r,0,-k)$ is primitive of square $2rk\ge 6$. Choose the general polarization as in Section~\ref{logdeg}. The projective fibre of the determinant and sum map is smooth, irreducible and deformation equivalent to the zero-sum fibre in the Hilbert scheme of $rk$ points of an abelian surface by Yoshioka~\cite[Theorem~0.2(1)]{Yos}. The sum convention was checked in Section~\ref{og}. Again $Y$ is a nonempty open and translations by $A[k]$ act on the completion. The Euler characteristic of the generalized Kummer fibre for $n$ points is $n^3\sum_{j\mid n}j$ by G\"ottsche's formula~\cite[Theorem~1.1]{Gul}. Equation~\eqref{ordinarycompact} gives~\eqref{cprime}.
\end{proof}

For example the compact degrees at $(r,k)=(2,3)$ and $(3,2)$ are $32$ and $162$. Their numerators agree but the translation subgroups have different orders. At $(2,2)$ the degree $120$ is independent of the wall count in~\eqref{mformula}, whereas the open logarithmic degree records that count. The two completions in Proposition~\ref{twodegrees} show why a numerical theory on the noncompact solution space needs a boundary prescription. For $g\ge2$ the field $\Phi$ can no longer be eliminated by Lemma~\ref{lowvanish}. The critical charts and the Hamiltonian quotient still apply there. The logarithmic construction above uses a clean bundle locus and does not give a degree for the full higher-genus stack.

\section{Rank two in higher genus at small charge}\label{small}

\subsection{Nilpotent fields and their Euler contribution}\label{nilfields}\label{later6}

Assume $g\ge2$, $r=2$, $k>0$ and fix one orbit label. We use the stable pair space of Section~\ref{pairnum} and the product degree $d_C+\alpha d_\Sigma$. To count the locus with nonzero field by scaling, we must distinguish nonzero solutions from nonzero fixed points.

A nonzero field at a fixed point of the scaling action is nilpotent since its determinant has weight two. The kernel $L$ is a saturated line. It is the only invariant line at the generic point. A lift of scaling by a number different from one preserves this line and acts by different scalars on the kernel and quotient. Indeed the induced automorphisms on the two rank-one sheaves are constant scalars, and their ratio is the scaling factor. The two eigenprojections therefore split the bundle, including at the apparent singularities of the quotient. Conversely the following split pairs are fixed.
\begin{equation}\label{fixed6}
 E=L\oplus L^{-1},\qquad
 0\ne\Phi:L^{-1}\longrightarrow L K_Z,\qquad \deg_\omega L<0 .
\end{equation}
The possible sections for fixed $L$ are projectivized by the diagonal automorphisms. In the determinant-one group the ratio is a square, which gives the same projective space over $\C$.

Put $d=d_C(L)$ and $m=-d_\Sigma(L)$. Restriction of the section to general fibres gives $d\ge0$ and $m\le g-1$. If $d=0$, then $L^2$ is trivial on a general elliptic fibre. Thus $\gamma$ in~\eqref{mixed6} is constant, giving $k=0$ for the split bundle. For positive charge the necessary conditions are
\begin{equation}\label{fixbound}
 1\le d<\alpha m,\qquad 2\le m\le g-1,\qquad
 k=2(dm+\deg\gamma).
\end{equation}

\begin{prop}\label{localize6}
If $k=2$, if $k$ is odd, or if $\sqrt N\ge g-1$, then
\[
 d_k=e_k=\frac{\chi_c(Y_0)}{2k^2}.
\]
\end{prop}
\begin{proof}
There are no nonzero fixed points by~\eqref{fixbound}. For each invariant constructible stratum off the fixed locus, the large-prime argument of Section~\ref{scaling} gives zero Euler characteristic. Apply it to each level of the intrinsic Behrend function, which is preserved by automorphisms, as well as to the constant function. Lemma~\ref{sign6} computes the remaining contribution. This uses the ambient Behrend function throughout, including on the zero section.
\end{proof}

The disappearance of the nonzero-field contribution is compatible with many genuine nonzero fields. For every $k\ge2$ choose $M$ with $M^2=K_\Sigma$ and set $L=p_\Sigma^*M^{-1}$. Take $W$ to consist of $k$ distinct points on the same elliptic fibre. There are locally free extensions
\[
 0\longrightarrow L\longrightarrow E\longrightarrow I_W L^{-1}\longrightarrow0 .
\]
Indeed the residue sequence~\eqref{res6} below applies to any reduced finite set. Evaluation of $K_Z L^{-2}=p_\Sigma^*K_\Sigma^2$ there has rank one and no zero component. A functional annihilating its image can be chosen with every coefficient nonzero. This produces the required extension. The inclusion of $I_W L^{-1}$ in $L K_Z=L^{-1}$ defines a nonzero nilpotent field by composing with the quotient and the inclusion of $L K_Z$ in $E K_Z$. Its kernel $L$ has negative slope and is the only saturated invariant line. This proves stability. These pairs are not scaling fixed, since the quotient by the kernel fails to be locally free at $W$. Translation can arrange any prescribed $a_*$.

The mechanism of Proposition~\ref{localize6} has a sharp limit already in rank two. Keep $g\ge2$. To isolate this limit use the ordinary Euler contribution
\[
 e_k^{\ne0}=\frac{\chi_c(Y_{\rm H}\setminus Y_0)}{2k^2}.
\]
\begin{prop}\label{firstmono}
In charge four,
\begin{equation}\label{fourmono}
 e_4^{\ne0}={\bf1}_{N<4}\,2^{2g}\binom{2g-2}{4}.
\end{equation}
More generally, if there is no nonconstant morphism $\Sigma\to\widehat C$, then
\begin{equation}\label{allmono}
 e_k^{\ne0}
 =2^{2g}\!
 \sum_{\substack{d,m\ge1,\ 2dm=k\\d<\alpha m,\ m\le g-1}}
 \frac1d\binom{2g-2}{2m}.
\end{equation}
\end{prop}
\begin{proof}
By localization for the constant function it suffices to count~\eqref{fixed6}. Under the hypothesis in the second assertion, $L=P\boxtimes M$ with $\deg P=d$ and $\deg M=-m$. The same conclusion holds for $k=4$ without that hypothesis. Indeed~\eqref{fixbound} then forces $d=1$, $m=2$ and $\deg\gamma=0$. The strict inequality is $1<2\alpha$ in this case.

For a given $d,m$, the determinant slice fixes $P^{2m}=a_*$, with $(2m)^2$ choices. The unique kernel recovers $L$, and the sections in~\eqref{fixed6} up to scale give a projective space with Euler characteristic
\[
 h^0(C,P^2)\,h^0(\Sigma,K_\Sigma M^2)
 =2d\,h^0(\Sigma,K_\Sigma M^2).
\]
The parameter description is algebraic after stratifying by the dimension of sections. The map $M\mapsto K_\Sigma M^2$ has degree $2^{2g}$ onto the Picard variety of degree $j=2g-2-2m$. By the Abel map the integral of the second factor $h^0$ over the $M$ parameter is $2^{2g}\chi(\operatorname{Sym}^j\Sigma)$. The generating series for these Euler characteristics is $(1-t)^{2g-2}$. Indeed the space of $s$ ordered distinct points has Euler characteristic $\chi(\Sigma)(\chi(\Sigma)-1)\cdots(\chi(\Sigma)-s+1)$ by forgetting one point at a time. Assign positive multiplicities at the points and divide by $s!$. Summing the resulting binomial series in $t/(1-t)$ proves the identity. Since $j$ is even, the desired coefficient is $\binom{2g-2}{2m}$.

Finally $(2m)^2\,2d/(2k^2)=1/d$ when $k=2dm$. This gives~\eqref{allmono} and the charge-four specialization, with a zero binomial coefficient when $g=2$.
\end{proof}

For $g=3$ the nonzero-field term equals $64$ for $N=1,2$ and vanishes for $N\ge4$. Proposition~\ref{signall7} identifies the same contribution with the signed integral using the ambient Behrend function. At charge two only the zero-field term remains. We compute it next.

\subsection{Constant elliptic spectrum}\label{constant}

We begin the calculation of $\chi_c(Y_0)$ on the zero-field bundle slice for $r=k=2$ and $g\ge2$. The curve $C$ is held fixed during the calculation. Use the auxiliary product degree $d_C+\beta d_\Sigma$ with $0<\beta<1$ and denote the corresponding bundle slice by $Y_{<}$. We treat the endpoint $\beta=1$ in Section~\ref{endwall}. All bundles in the computation have trivial determinant.

For a saturated line $L\subset E$ write $a=d_C(L)$, $b=d_\Sigma(L)$. It is locally free by saturation. There is a finite scheme $W$ with
\begin{equation}\label{lineineq}
 0\longrightarrow L\longrightarrow E\longrightarrow I_W L^{-1}\longrightarrow0,
 \qquad 2=-2ab+2\deg\gamma+|W| .
\end{equation}
Here $\gamma:\Sigma\to\widehat C$ is the family of restrictions of $L$ with a constant subtracted. This is the mixed-class formula of Section~\ref{pairnum}. A line with $a>0$ cannot have negative degree for $\beta\le1$, since $b<-a/\beta$ would give $-2ab>2$. A line with $a<0$ cannot destabilize for $\beta<1$ by the same inequality. Hence stability is independent of $\beta$ in this open interval. It requires absence of lines with $a>0$ and strict negativity of $b$ for $a=0$.

On a general $C$ fibre a stable $E$ for this interval is semistable. Otherwise the unique maximal positive line on the generic fibre extends by saturation, which is impossible by~\eqref{lineineq}. A semistable rank-two bundle of degree zero on $C$ has a degree-zero subline by the last argument of Proposition~\ref{gap}. Its unordered pair of line factors here is $\{P,P^{-1}\}$. Distinct factors split because a nontrivial flat line has no cohomology. Call this pair the elliptic spectrum. It concerns the bundle along $C$, independently of the Higgs field.

We record the algebraic variation of this spectrum. Let $\mathcal P$ be the normalized Poincar\'e bundle on $C\times\widehat C$ and let $q:C\times\widehat C\times\Sigma\to\widehat C\times\Sigma$ forget $C$. Use the two-term complex
\begin{equation}\label{theta6}
 Rq_*(E\otimes\mathcal P^\vee).
\end{equation}
One obtains equal ranks by twisting on $C$ by a sufficiently large divisor and restricting to that divisor. Its determinant of the differential gives a nonzero section of the inverse determinant line. On each semistable fibre its divisor is $P+P^{-1}$ with multiplicities. Indeed $R p_{\widehat C*}\mathcal P=\mathcal O_0[-1]$. The degree-zero direct image vanishes by torsion-freeness and generic vanishing, and the higher image is supported at zero with length one by $\chi(\mathcal P)=-1$, from the square $-2$ of its class. Apply this fact to a line filtration of the fibre.

By the see-saw principle the determinant section therefore lies in
\begin{equation}\label{thetaline}
 H^0(\widehat C,\mathcal O(2[0]))\otimes H^0(\Sigma,B),\qquad \deg B=2 .
\end{equation}
The class on $\widehat C$ is constant on the dense set of semistable fibres, hence everywhere. Restriction to a point of $\widehat C$ gives the inverse determinant of Lemma~\ref{pushgap}, of degree two. A tensor of rank one is exactly the case of constant generic spectrum. A tensor of rank two defines a moving pair, treated in Section~\ref{moving}. In particular these are constructible cases in algebraic families. We use the constructible counting convention of Section~\ref{ruled}, with the reduced parameter strata for ordinary Euler characteristics.

\paragraph{One line of sections.}
Fix a constant factor $P$. Put $V_P=p_{\Sigma*}(E\otimes P^{-1})$. Its generic rank is the number of independent maps from $P$ on a general fibre. Whenever this rank is positive, the two degree bounds in Lemma~\ref{pushgap} applied with $\Phi=0$ at polarization $\beta$ are equalities at $k=2$, so $\deg V_P=-1$.

First suppose the rank is one, and write $M=V_P$. The evaluation $P\boxtimes M\to E$ is saturated. It is saturated generically on the elliptic fibres by semistability, and a vertical divisorial zero would enlarge the direct image. Absence of a divisorial zero suffices for a line in a bundle on a smooth surface, by the depth lemma. Thus~\eqref{lineineq} holds with $L=P\boxtimes M$ and $|W|=2$. Write $\Delta$ for the scheme-theoretic image of $W$ on $\Sigma$. The slice condition is
\begin{equation}\label{slicep}
 a_* = P^2\otimes\mathcal O_C\bigl((p_C)_*[W]\bigr).
\end{equation}
Indeed the two line terms contribute $P^{\chi(M^{-1})-\chi(M)}=P^2$ to the inverse determinant, and the ideal subtracts the finite quotient.

We claim that $|\Delta|=2$. For $P^2\ne\mathcal O$ the other line of sections is $V_{P^{-1}}=M^{-1}(-\Delta)$ by projection and vanishing of the cohomology of $P^2$. Its degree is $-1$. For $P^2=\mathcal O$ the boundary map
\[
 M^{-1}(-\Delta)\longrightarrow M\otimes H^1(C,\mathcal O_C)
\]
is generically injective since $V_P$ has rank one, again forcing $|\Delta|=2$. Thus $W$ is a graph of a map $\Delta\to C$.

Conversely, with $|\Delta|=2$ every locally free extension of this form is stable for $0<\beta<1$. Its general elliptic fibre is semistable by the extension. Any line with $a=0$ restricts there to one of the two constant factors, hence is the product of that factor and a line on $\Sigma$. If it maps into $L$, its second degree is at most $-1$. Otherwise its map to $I_W L^{-1}$ bounds that degree by $\deg M^{-1}(-\Delta)=-1$. For $P^2=\mathcal O$ its direct image cannot have rank two, since that would give an extension of $M^{-1}(-\Delta)$ by $M$ of degree $-2$, contrary to Lemma~\ref{pushgap}.

The local-to-global sequence and Serre duality give
\begin{equation}\label{res6}
 0\longrightarrow H^1(L^2)\longrightarrow\operatorname{Ext}^1(I_W L^{-1},L)
 \longrightarrow H^0(W,K_Z L^{-2}|_W)^\vee
 \longrightarrow H^0(Z,K_Z L^{-2})^\vee .
\end{equation}
The last arrow is dual to restriction. A length-two scheme in a smooth surface is a local complete intersection. The residue must generate the dualizing module at every support point, up to the line twists. Indeed a regular sequence $(u,v)$ for the ideal gives the one relation $(-v,u)$ in its presentation. In the extension the extra entry in this relation lifts the residue, and the middle term is free exactly when this entry is a unit. For a double point this says the functional does not vanish on the socle.

For $P^2\ne\mathcal O$ both outer cohomology groups in~\eqref{res6} vanish. For fixed $P,W$, the projective residue choices are $\C^*$ for two points and $\mathbb A^1$ for a double point. These counts are independent of $M\in\operatorname{Pic}^{-1}(\Sigma)$, whose Euler characteristic is zero. We have counted each bundle twice by marking a factor, since each evaluation is intrinsic and the two factors differ. The contribution remains zero.

For $P^2=\mathcal O$ the restriction in~\eqref{res6} is evaluation of $K_\Sigma M^{-2}$ on $\Delta$. Its cokernel has dimension
\[
 h^0(M^2(\Delta))=
 \begin{cases}1&M^2\simeq\mathcal O_\Sigma(-\Delta),\\0&\text{otherwise}.\end{cases}
\]
The line of degree $2g$ being evaluated is base point free. Hence in the first case the unique projective residue generates at both points or is nonzero on the socle. The lifts modulo scalars form an affine space under $H^1(L^2)$, of Euler characteristic one. The extension line is recovered by evaluation, so no further quotient is needed.

For reduced $\Delta$, fixing the sum in~\eqref{slicep} leaves an elliptic curve of graph values, giving zero. For $\Delta=2z$ the value in $C$ has four choices and its derivative is arbitrary in an affine line. There are four choices of $P$ and $2^{2g}$ square roots $M$. The resulting contribution is
\begin{equation}\label{constantcontrib}
 4\cdot 2^{2g}\cdot4\,\chi(\Sigma)=16\cdot2^{2g}(2-2g).
\end{equation}

\paragraph{Two independent sections.}
It remains to consider $V=V_P$ of rank two. Then $P^2=\mathcal O$, and after twisting by $P^{-1}$ the evaluation of $V$ is generically an isomorphism. Its determinant vanishes on one fibre $C\times\{z\}$ since $\deg V=-1$. Along this smooth simple divisor the evaluation has rank one everywhere, since a rank-zero matrix would have determinant in the square of the maximal ideal. Thus the twisted bundle is an inverse elementary modification of $p_\Sigma^*V$ along a line
\[
 R\hookrightarrow V_z\otimes\mathcal O_C,\qquad \deg R=-2 .
\]
Indeed the quotient is that line up to the constant normal factor, and its degree is the second Chern character of the modification. Here $\det V=\mathcal O_\Sigma(-z)$. Every subline of $V$ has negative degree by stability of $E$, so $V$ is stable.

Conversely such a modification of a stable $V$ is stable for $\beta<1$. A degree-zero line on a general elliptic fibre must be trivial after the twist, so the candidate subsheaf is pulled back from $\Sigma$. It maps to $V$ by adjunction since $H^0(R)=0$, and has negative degree. The slice condition fixes $R$ since $a_*=R^{-1}P^{2g-2}=R^{-1}$ by the modification sequence. For fixed $P,z,V,R$, saturated embeddings modulo scalars are projective frames of $H^0(C,R^{-1})$, a space of dimension two with base point free complete linear system. The parameter space is isomorphic to $\operatorname{PGL}_2$ since $V$ is simple. Its Euler characteristic is zero. This exhausts the constant case.

In these counts one can work locally on Picard varieties and on the stable curve bundle space with universal families, or use the intrinsic maps given by evaluation to those spaces. The cohomology spaces and residue kernels used above form vector bundles after stratification by ranks. Projectivization accounts for the two line automorphisms through their ratio. In the graph calculation the sum condition depends only on the support cycle, also over a double point. Thus the fibre computations apply to $\chi_c$ without any local triviality assumption on the total moduli space.

\begin{prop}\label{obdim6}
Assume $N>1$, so the actual slice is $Y_{<}$. On the stratum giving~\eqref{constantcontrib}, with $\Delta=2z$, set $h=h^0(K_\Sigma(-2z))$. Then
\[
 h^2(Z,\operatorname{End}_0 E)=h,\qquad
 \dim_\R T^0\mathbf Q_2\big|_{(E,0)}=14+4h .
\]
Here $T^0$ denotes degree-zero tangent cohomology, before taking any coarse quotient. In particular $h\ge g-2$, with equality unless $2z$ moves in a pencil.
\end{prop}
\begin{proof}
On the general elliptic fibre the extension of $P$ by itself is nonsplit since $V_P$ has rank one. Every trace-free endomorphism there kills the subline and has image in it. Indeed the subline is unique and the two induced scalars must agree to preserve a nonzero extension class. These two vanishing conditions extend over the whole surface, since their targets $E$ and $I_W L^{-1}$ are torsion-free. Thus, locally over $\Sigma$, the endomorphisms in question are precisely the maps $I_W L^{-1}\to L$ followed by inclusion and preceded by projection. The dual of $I_W$ is $\mathcal O_Z$ by extension across codimension two. It follows that
\[
 p_{\Sigma*}\operatorname{End}_0 E=M^2=\mathcal O_\Sigma(-2z).
\]
Serre duality gives the assertion on $h^2$. The map $\kappa$ of Proposition~\ref{dualchart} has zero derivative at zero by harmonic projection. The potential~\eqref{critical6} therefore has zero Hessian there. The two complex variable spaces have dimensions $7+h$ and $h$, giving the stated real dimension. Finally Riemann--Roch gives $h=g-3+h^0(\mathcal O_\Sigma(2z))$.
\end{proof}

For $g=2$ and $N>1$ the dimension is $18$ for bundles with $z$ one of the six ramification points of the canonical map and $14$ for all other $z$ on this stratum. The two subsets have the same ambient weight by Lemma~\ref{sign6}. This illustrates why replacing the pair space by the regular ASD locus would discard part of the count.

\subsection{Moving spectrum and the endpoint wall}\label{moving}\label{endwall}

Write $h:\widehat C\to\widehat C/\{\pm1\}\simeq\mathbb P^1$ for the double cover given by the linear system $|2[0]|$, and $R_C$ for its four branch values. Define $b(C,\Sigma)=0$ if $g>2$. For $g=2$ let
\begin{equation}\label{exception}
 b(C,\Sigma)=\#\{f:\Sigma\to\widehat C/\{\pm1\}:\ \deg f=2,\
                         R_C\subset\operatorname{Br}(f)\}.
\end{equation}
These are actual morphisms, with no division by automorphisms. In genus two every degree-two pencil is canonical by Riemann--Roch. After choosing the canonical map one only needs to count the projective identifications that carry a four-element subset of its six branch values onto $R_C$. There are finitely many.

\begin{prop}\label{movingvalue}
The contribution of the rank-two tensors in~\eqref{thetaline} to $\chi_c(Y_{<})$ is $8b(C,\Sigma)$.
\end{prop}
\begin{proof}
Two independent sections of a degree-two line on $\Sigma$ have no common zero, since a base point would give a degree-one pencil. Hence each tensor here cuts out
\[
 D=\widehat C\times_{\mathbb P^1}\Sigma,\qquad f:\Sigma\to\mathbb P^1,\quad\deg f=2 .
\]
The identification of the pencil on $\widehat C$ with the target of $h$ sends each divisor to its common image under $h$. No elliptic fibre of $E$ is unstable, since a positive subline would have a section under every flat twist and the determinant section would vanish on that entire parameter fibre. The curve $D$ is integral. Its two double covers of $\mathbb P^1$ have distinct function fields over the base, by the different genera. At common branch values the equation is locally $u^2=v^2$, giving one ordinary node each. Elsewhere $D$ is smooth.

\paragraph{The relative transform.}
The cokernel $F$ of the differential in~\eqref{theta6} is a rank-one torsion-free sheaf on $D$. The differential is injective as a sheaf map, the determinant annihilates its cokernel, and the length-one free resolution excludes point torsion by depth. The simple generic determinant gives rank one. Conversely, write $u:D\to\Sigma$ and $w:D\to\widehat C$ for the projections. For such an $F$ set
\begin{equation}\label{inversetransform}
 E=(\id_C\times u)_*
     \big((\id_C\times w)^*\mathcal P\otimes\operatorname{pr}_D^*F\big).
\end{equation}
This is locally free of rank two. Indeed $F$ is finite flat of degree two over the smooth curve $\Sigma$ by torsion-freeness, and tensoring with a line preserves flatness over the base after pullback. Each elliptic restriction has a filtration by the corresponding degree-zero lines, by a composition series on the finite fibre.

We recall why the two constructions are inverse, specializing Mukai inversion~\cite[Theorem~2.2]{Mukai} to elliptic curves with the two dual kernels. The convolution of the Poincar\'e and dual Poincar\'e kernels over the middle elliptic curve is the pullback under the difference map of the derived pushforward of a Poincar\'e bundle. By the calculation before~\eqref{thetaline} and flat base change this gives $\mathcal O_{\rm diag}[-1]$ in either order, using $C=\widehat{\widehat C}$. The projection formula gives the same identity with $\Sigma$ as parameter. The shift cancels because~\eqref{theta6} has its only cohomology in degree one. These operations identify isomorphism classes in families after the indicated constant-rank stratifications.

The two factors on each elliptic fibre have product $\mathcal O_C$, so $\det E$ comes from $\Sigma$. Restricting to $\{0\}\times\Sigma$ gives $\det u_*F$. Also the second projection $w$ has degree two. The determinant section restricted to a general point of $\widehat C$ thus has degree two on $\Sigma$. With $\det E$ trivial this says $c_2(E)[Z]=2$ by Riemann--Roch. Every such bundle is stable for the open interval of Section~\ref{constant}. Its generic elliptic fibre is semistable, and a line of elliptic degree zero would select a rational section of $D\to\Sigma$, contradicting integrality. Negative elliptic degrees are harmless by~\eqref{lineineq}.

\paragraph{The two determinant conditions.}
Fix $f$ and let $\nu:R\to D$ be the normalization. A rank-one torsion-free sheaf is described by a line $J$ on $R$ and, at a subset of the nodes, a nonzero identification of the two fibres of $J$. Indeed take $J$ to be the pullback modulo torsion. In the two branch rings the image of $F$ generates on each branch, so it contains the conductor times $J$. Modulo the conductor its image in the two-dimensional residue space projects onto each coordinate. It is the whole space or the graph of a nonzero scalar. Conversely these choices give all the sheaves. The global scalars on the connected normalization do not change the identifications.

At each glued node one subtracts one skyscraper from $\nu_*J$ in the Grothendieck group. Thus both $\det u_*F$ and $(\det Rp_{C*}E)^{-1}$ are independent of the gluing scalars. If at least one node is glued, the parameter torus has Euler characteristic zero. Without gluings, the degree of $J$ is fixed by $\chi(J)=2(1-g)$, and for $T\in\operatorname{Pic}^0(R)$ the effect of $J\mapsto JT$ is computed by the two norm maps
\begin{equation}\label{normpair}
 \lambda=(\operatorname{Nm}_{u\nu},\operatorname{Nm}_{w\nu}):
 \operatorname{Pic}^0(R)\longrightarrow
 \operatorname{Pic}^0(\Sigma)\times\operatorname{Pic}^0(\widehat C),
\end{equation}
where for a finite map $f$ of smooth curves we take $\operatorname{Nm}_f\mathcal O(D)=\mathcal O(f_*D)$. Identify $\operatorname{Pic}^0(\widehat C)$ with $\widehat C$ by $\iota(\mathcal O([P]-[Q]))=P\otimes Q^{-1}$. The multipliers of the two coordinates $(\det u_*F,a(E))$ are
\[
 \big(\operatorname{Nm}_{u\nu}T,\ \iota(\operatorname{Nm}_{w\nu}T)^{-1}\big).
\] In fact twisting $J$ by a point $z$ adds a skyscraper at $u\nu(z)$ to the first pushforward and adds the line $\mathcal P_{w\nu(z)}$ on $C$ to the class of $E$. Taking point differences proves the assertion.

Put $j=|R_C\cap\operatorname{Br}(f)|$. The normalized double cover of $\Sigma$ has $2(4-j)$ simple branch points. Riemann--Hurwitz gives
\[
 g(R)=2g+3-j,\qquad
 \dim\ker\lambda\ge g+2-j .
\]
If the lower bound is positive then every nonempty fibre is a finite union of translates of a positive-dimensional abelian variety and has Euler characteristic zero. Only $g=2$ and $j=4$ remain. In this case both sides of~\eqref{normpair} have dimension three. The dual homomorphism for the principal polarizations is the sum $\psi$ of the two pullbacks. Each cross norm of a pullback vanishes on degree-zero classes. Indeed over general points the correspondence is pullback of pushforward through $\mathbb P^1$, which has trivial degree-zero Picard group. Thus
\[
 \lambda\psi=[2]\times[2],\qquad
 (\deg\lambda)^2=2^{6}.
\]
Here pullback and norm are dual by integration of one-forms against cycles, and dual isogenies have the same lattice index. Hence $\lambda$ is onto of degree eight. Each exceptional map contributes eight points.

These fibre calculations integrate over the space of $f$. The determinant divisor gives an algebraic map on the moving stratum. The normalization data for fixed branch coincidences can also be taken in families by separating the two branches at the common ramification sections, after locally ordering them. Relative line bundles and the graph descriptions give constructible parametrizations as in Section~\ref{ruled}. The only nonzero fibres for Euler integration occur at the finite set~\eqref{exception}. This proves the proposition.
\end{proof}

\paragraph{The endpoint wall.}
It remains to pass from the auxiliary interval to $\beta=1$. A stable bundle in the interval that becomes strictly semistable at the endpoint must have a line of degrees $(-1,1)$, by~\eqref{lineineq}. The mixed term and $W$ both vanish. Hence it is a nonsplit extension
\[
 0\longrightarrow L\longrightarrow E\longrightarrow L^{-1}\longrightarrow0,
 \qquad L=P\boxtimes M,\quad \deg P=-1,\quad\deg M=1 .
\]
Conversely such an extension is semistable at the endpoint, and $L$ is its only equal-slope saturated line. Any other would map isomorphically to the quotient and split the extension. It is stable just below the endpoint by the first-wall argument of Section~\ref{logdeg}, and hence throughout the interval by~\eqref{lineineq}. Conversely an endpoint-stable bundle is stable in that interval.

The inverse determinant coordinate is $P^{-2}$, with four roots for fixed $a_*$. For each $P,M$ the projectivized extension space has Euler characteristic
\[
 h^1(Z,L^2)=2h^0(\Sigma,M^2).
\]
The square map from $\operatorname{Pic}^1(\Sigma)$ has degree $2^{2g}$. The Abel map from $\operatorname{Sym}^2\Sigma$ to $\operatorname{Pic}^2(\Sigma)$ has fibre over a line $J$ of Euler characteristic $h^0(J)$, including empty fibres. Therefore the lost part of the slice has Euler characteristic
\begin{equation}\label{lost6}
 8\cdot2^{2g}\chi(\operatorname{Sym}^2\Sigma)
 =8\cdot2^{2g}\binom{2g-2}{2}.
\end{equation}
The last equality follows by separating the diagonal from the unordered distinct pairs. This calculation includes the canonical pencil in genus two. It removes the bundles that become strictly semistable at the endpoint.

Combining~\eqref{constantcontrib}, Proposition~\ref{movingvalue} and~\eqref{lost6} gives
\begin{equation}\label{total6}
 \chi_c(Y_0)=16\cdot 2^{2g}(2-2g)+8b(C,\Sigma)
             -{\bf1}_{N=1}\,8\cdot2^{2g}\binom{2g-2}{2}.
\end{equation}
Here we have used $\alpha=N^{-1/2}$ only after completing the argument for fixed $C$. The factor $C$ itself changes with the direction in the metric of Section~\ref{intro}. Dividing by $2\cdot2^2=8$ to retain the centre gives

\[
 d_2=e_2=
 2^{2g}\left(2(2-2g)-{\bf1}_{N=1}\binom{2g-2}{2}\right)+b(C,\Sigma).
\]

\paragraph{An example in genus two.}
Let $\Sigma$ be the double cover of $\mathbb P^1$ with branch set
\[
 S=\{0,\infty,1,-1,i,-i\}.
\]
The fifteen four-element subsets have two types. Omitting an opposite pair from $\{0,\infty\}$, $\{1,-1\}$, $\{i,-i\}$ gives three harmonic quadruples, with a cross ratio $-1$. The other twelve have a cross ratio $i$ up to reordering. This follows by applying $z\mapsto iz$ and $z\mapsto(z-1)/(z+1)$, which preserve $S$ and act transitively on each kind of omitted pair. Representatives of the remaining sets are $\{0,\infty,1,-1\}$ and $\{0,\infty,1,i\}$.

For every rectangular lattice here the branch quadruple of the elliptic quotient has real cross ratios. Conjugation fixes the four two-torsion points and descends to a real structure on the sphere with fixed points. The square elliptic curve has harmonic quadruple, since the double cover branched at $0,\infty,\pm1$ has equation $y^2=x^3-x$ and an order-four automorphism fixing the origin. Its lattice is a rank-one module over the Gaussian integers and hence square up to similarity. For $N>1$ the two shortest nonzero vectors of the rectangular lattice rule out such an automorphism. For $N=1$ each harmonic subset admits eight projective identifications with $R_C$, since the permutations give three different cross ratios. Consequently $b(C,\Sigma)$ is $24$ at $N=1$ and zero otherwise. Formula~\eqref{total6} gives the two centre-weighted values
\[
 \begin{array}{c|rrr|r}
 &\text{constant spectrum}&\text{moving spectrum}&\text{endpoint correction}&\text{total}\\ \hline
 N=1&-64&24&-16&-56\\
 N>1&-64&0&0&-64
 \end{array}
\]
The extra $24$ is essential. A comparison using only the endpoint wall would predict the wrong sign for the change of the count.

For comparison, the same normalization gives $-896$ and $-512$ for every genus-three curve at $N=1$ and $N>1$, respectively. In the latter case the bundles contributing to~\eqref{constantcontrib} already have nonzero obstruction space by Proposition~\ref{obdim6}.

\section{The initial chamber in rank two}\label{ranktwo}

\subsection{Modifications and the constant spectrum}\label{tower7}

From here on $r=2$, $g\ge2$ and $k\ge2$. Keep the complex elliptic curve $C$ fixed and give $Z$ the product degree $a+\beta b$, $0<\beta\le1$, as in Section~\ref{constant}. Here $a,b$ are the degrees along $C,\Sigma$. Until we specialize to the Haydys--Witten value $\beta=\alpha$, the slices $Y_{\rm H},Y_0$ and the numbers $e_k,d_k$ use stability for this $\beta$. We write $e_k(C,\Sigma,\beta)$ when the parameters vary. The proof of~\eqref{fixbound} gives the same bound with $d<\beta m$. In the numerical formulas $\delta$ is a number, independent of the exterior differential used earlier. Put
\[
 n=2g-2,\qquad \delta=2^{2g}.
\]
We first take $0<\beta<2/k$. By~\eqref{fixbound} no nonzero fixed field occurs. We can therefore compute both integrals by counting bundles on the slice, dividing by $2k^2$. We will separate the calculation into constant and nonconstant spectra, allowing the spectrum to be undefined on some of the original elliptic fibres.

The general form of~\eqref{lineineq} for a saturated line is
\begin{equation}\label{top7}
 k=-2ab+2\deg\gamma+|W|.
\end{equation}
For $a>0$ a negative slope would force $-2ab>2a^2/\beta>k$. For $a<0$ a nonnegative slope would force $-2ab\ge2a^2/\beta>k$. As in Section~\ref{constant}, stability is therefore equivalent to generic semistability on the elliptic fibres and $b<0$ for all lines with $a=0$. For this last test we can include nonsaturated injections, since saturation cannot decrease either degree.

Write $C_z=C\times\{z\}$, with inclusion $i_z$. Whenever a fibre is unstable take its unique negative Harder--Narasimhan quotient $\mathcal L$ of degree $-h$, $h>0$, and replace the bundle by the kernel of its map to $i_{z*}\mathcal L$. The kernel is locally free by the elementary local description in a frame adapted to the quotient. Its determinant loses $C_z$ and its negative second Chern character, evaluated on $Z$, decreases by $h$. The latter integer stays nonnegative. Indeed the determinant remains pulled back from $\Sigma$, and a general flat twist along $C$ is acyclic on the generic fibre. The pushforward in degree zero to $\Sigma$ vanishes by torsion-freeness. Riemann--Roch thus identifies the integer with the length of the higher direct image.

There are finitely many bad fibres by openness. Operations at distinct points commute and the process terminates with a bundle $V$ semistable along every elliptic fibre. Write $l_z$ for the number of steps at $z$, $D=\sum l_z z$, $l=\deg D$, and index the steps at each point in reverse order. Then
\begin{equation}\label{terminal7}
 \det V=p_\Sigma^*\mathcal O_\Sigma(-D),\qquad
 s=-\operatorname{ch}_2(V)[Z]=k-\sum_{z,i}h_{zi}\ge0 .
\end{equation}
An inverse step on a current bundle $U$ is a choice of a subbundle $\mathcal L\hookrightarrow U_z=U|_{C_z}$ up to scalar, of degree $-h$. Allow a simple pole with residue in that line, using a trivialization of the normal line. The enlarged bundle $U'$ fits into
\[
 0\to U\to U'\to i_{z*}\mathcal L\to0,\qquad
 0\to Q=U_z/\mathcal L\to U'_z\to\mathcal L\to0 .
\]
The second sequence splits by positive degree of $Q\mathcal L^{-1}$, so the forward step recovers exactly this modification. A map from a line of elliptic degree zero into $U'$ factors through $U$ since there is no map to $\mathcal L$ on the fibre. Thus the whole stability test can be made on $V$. The slice condition becomes
\begin{equation}\label{coor7}
 a(V)\otimes\bigotimes_{z,i}\mathcal L_{zi}^{-1}=a_* .
\end{equation}
Here $a(V)$ denotes the same inverse determinant of cohomology along $\Sigma$ as for $E$. The identity follows by multiplicativity applied to each inverse step.

Fix the isomorphism classes of all the negative lines. Initially keep an identification of the terminal bundle. No quotient by its automorphisms has yet been taken.

\begin{lemma}\label{heights7}
At a point with $l_z>0$ the Euler characteristic of the successive choices vanishes unless all the negative lines there are isomorphic. For a common line of degree $-h$, the characteristic is $h$ if $V_z$ is a nonsplit self-extension and zero if it is split.
\end{lemma}
\begin{proof}
After the first step the fibre is $Q\oplus\mathcal L$. A new line $\mathcal L'$ must project nontrivially to $\mathcal L$, since a negative line in $Q$ alone cannot be saturated. Up to scalar this projection is determined by an effective divisor $B$ with $\mathcal L'=\mathcal L(-B)$. The other entry is a section of $Q\mathcal L^{-1}(B)$ nonzero at every point of the support of $B$. Restriction to $B$ is surjective by $H^1(Q\mathcal L^{-1})=0$. If $B\ne0$ these choices have Euler characteristic zero by the nonzero values at the support. If $B=0$ the choices form an affine space. Each resulting fibre again splits and is determined up to isomorphism by the negative line, since the fibre determinant is trivial. Integration backwards therefore proves the assertion about subsequent steps, also for a prescribed first embedding.

For the first step put $F=V_z$. All nonzero maps $\mathcal L\to F$ modulo scalar have Euler characteristic $2h$ by semistability and Riemann--Roch. Stratify by the common zero divisor $J$ of degree $j\le h$. For $0<j<h$ the saturated choices from $\mathcal L(J)$ have constant Euler characteristic as $J$ varies. Indeed translations of $C$ act transitively on lines of a given nonzero degree and preserve the isomorphism class of $F$. This last assertion follows from its line filtration and uniqueness of a nonsplit self-extension of a given flat line. The integral is zero since $\chi(\operatorname{Sym}^j C)=0$. For $j=h$, the source $\mathcal L(J)$ must be a flat factor $P$. The corresponding divisors form $|P\mathcal L^{-1}|$ of Euler characteristic $h$, and the residual choice contributes $h^0(FP^{-1})$. Summing over distinct factors subtracts $2h$ for a split bundle and $h$ otherwise. This proves the lemma.
\end{proof}

For each $V$ we must take the quotient of the choices by $G_V=\operatorname{Aut}(V)/\C^*$. This action is free, since an automorphism preserving the choices extends to the final stable bundle and is scalar there. Conversely any isomorphism descends through the canonical forward operations. We do not divide Euler characteristics by those of groups with zero Euler characteristic.

We spell out the constructibility convention for this argument. The operations can be performed on reduced strata of families. Negative quotients and inverse embeddings are relative Quot data, with the line and saturation conditions imposed on locally closed sets. One can select the unique negative quotient that is locally free of rank one on an unstable fibre, since its kernel has positive degree. Marking the distinct bad points in order only introduces a finite permutation cover, which is removed after integration. There are at most $k$ steps and their degrees are bounded by~\eqref{terminal7}. The transforms below, kernels, images and restrictions to finite schemes commute with base change on flattening strata. Starting on an \'etale atlas with a family, this gives constructible graphs to the indicated parameter spaces of isomorphism classes. They descend by uniqueness of the data. For fixed terminal data, the maps from inverse choices to the stable scheme have precisely the indicated orbits as fibres. Thus for groups of Euler characteristic one the fibre formula applies directly. For other groups we use a marked frame below or compare quotient fibres by equivariant isomorphisms. These comparisons are constructible by the graphs of the isomorphisms on choices. This uses ordinary Euler integration on complex varieties as in Section~\ref{ruled}.

Here is a useful detail when the terminal bundles themselves have no chosen coarse space. The relation of having isomorphic terminal bundles is constructible on the stable parameter strata, by the relative isomorphism schemes on the atlases. If every class of a constructible equivalence relation on a quasi-projective constructible set has Euler characteristic zero, so does the entire set. Indeed stratify by class dimension $d$. A general linear section of codimension $d$ in a projective embedding meets any given class in a finite nonempty set. This condition is constructible in the class representative and section. Finitely many sections suffice to cover all representatives, by choosing one working at the generic point of each component and using Noetherian induction. Such a section can be chosen over $\C$, since the condition for a given generic class contains a dense open in the space of sections over its field of definition. Stratify further by the first working section and intersection cardinality $b$. On each resulting saturated stratum integrate the relation with the second coordinate on that section. The two orders give $b$ times the stratum characteristic and zero, respectively. We use this observation for the indecomposable case below.

\paragraph{Constant spectrum.}
Apply~\eqref{theta6} to $V$. The determinant section has no entire parameter fibre in its divisor and the degree on $\Sigma$ is $s$ by the same Riemann--Roch calculation. Thus the spectrum is constant exactly when $s=0$. In this case $l>0$. The transform is a sheaf finite flat of degree two over $\Sigma$ supported on the constant divisor. Indeed injectivity of the differential on each elliptic parameter fibre gives flatness of its cokernel over $\Sigma$. The convolution proof of~\eqref{inversetransform} applies unchanged, including for a doubled section. Put $W_0=V|_{\{0\}\times\Sigma}$, the pushforward of this sheaf.

\begin{prop}\label{const7}
For $0<\beta<2/k$ the contribution of constant spectrum to either normalized integral is
\begin{equation}\label{arith7}
 A_k^0=-2\delta n\sum_{lh=k}\frac{(-1)^l}{h}
               \sum_{t=1}^{\lfloor l/2\rfloor}\binom{n+1}{l-2t},
\end{equation}
where $l,h$ are positive and out-of-range binomial coefficients are zero.
\end{prop}
\begin{proof}
For distinct factors the bundle is
\[
 V=(P\boxtimes M)\oplus(P^{-1}\boxtimes M'),\qquad
 MM'=\mathcal O_\Sigma(-D),\quad P^2\ne\mathcal O_C .
\]
Mark one of the factors, a double cover of the data. Both degrees on $\Sigma$ must be negative, and this suffices. Indeed an elliptic-degree-zero line mapping to $V$ must select one of these constant factors and is itself external by see-saw. For fixed degrees $a(V)$ depends only on $P$ by taking cohomology of the two summands. The isomorphism class of $M$ varies over its whole Picard variety. At fixed modification points and negative lines the quotient fibres have the same Euler characteristic for every $M$. Trivialize the two base lines on sufficiently thick neighbourhoods of the modification points. This identifies the choices equivariantly for the relative scalar group $\C^*$. Only finitely many jets are needed, since $l_z$ steps allow at most a pole of order $l_z$ and the resulting lattice is determined modulo the original one. The Picard variety has Euler characteristic zero.

For a doubled section $P\in\widehat C[2]$, a local parameter at $P$ identifies the transform with a bundle $W_0$ on $\Sigma$ and an endomorphism $u$ with $u^2=0$. The elliptic fibre is nonsplit exactly where $u(z)\ne0$, by the equivalence on the elliptic curve. The elliptic-degree-zero lines to be tested are $P\boxtimes K'$ for lines $K'$ mapping into $\ker u$. This follows by the same generic factor test and by applying the transform to the inclusion. By a filtration with factors supported on the reduced section,
\[
 \det W_0=\mathcal O_\Sigma(-D),\qquad a(V)=P^{-\chi(W_0)}.
\]

\paragraph{A nonzero endomorphism.}
For $u\ne0$ write $K=\ker u$, $\deg K=-t$ with $t\ge1$ by stability. The image in $K$ is $K(-R)$ for an effective divisor $R$. Thus
\[
 0\to K\to W_0\to K(-R)\to0,\qquad
 \deg R=l-2t,\qquad K^2=\mathcal O_\Sigma(-D+R).
\]
There are $\delta$ choices of $K$. For fixed $K,R$ the extension classes form the affine space $H^1(\mathcal O_\Sigma(R))$. The image identification is part of $u$, so changing the identification of $K$ scales both ends together and does not projectivize the extension space. The group $G_V$ is the additive group $H^0(\mathcal O_\Sigma(R))$ of shears. It has Euler characteristic one.

Lemma~\ref{heights7} requires $R$ disjoint from $D$ and a common negative line $\mathcal L_z$ at each point. With at least two points the equation~\eqref{coor7} cuts out a translate of the kernel of the product of the powers $l_z$ on elliptic Picard varieties. This kernel has positive dimension, and the Euler characteristic of the choices above each tuple is constant. We are left with $D=lz$ and $lh=k$. There are four choices of $P$ and $l^2$ choices of $\mathcal L_z$ from~\eqref{coor7}. The embedding choices contribute $h$. Finally $\chi(\Sigma)=-n$ and
\[
 \chi_c(\operatorname{Sym}^{l-2t}(\Sigma\setminus\{z\}))
       =(-1)^l\binom{n+1}{l-2t}
\]
by the configuration calculation of Section~\ref{later6}. Multiplying these factors and dividing by $2k^2$ gives~\eqref{arith7}.

\paragraph{The zero endomorphism.}
Here every line of $W_0$ must have negative degree. At one marked point the first embedding is a pair of sections of $P\mathcal L^{-1}$ without common zero, modulo common scale. Such sections are independent, since $h>0$. Over the space of generating two-planes this is a projective frame with group $\operatorname{PGL}_2$. At the marked point $z$ let $\rho_z:G_V=\operatorname{Aut}(W_0)/\C^*\to\operatorname{PGL}((W_0)_z)$ be projective evaluation and set $H=\operatorname{im}\rho_z$. The kernel of $\rho_z$ is unipotent. Indeed, after a scalar correction any element is the identity at the marked point, hence has characteristic polynomial $(X-1)^2$ everywhere. It acts freely on the remaining choices over the frame and has Euler characteristic one. Consequently we may integrate the remaining choices as in Lemma~\ref{heights7}, replacing the frame factor by $\chi_c(\operatorname{PGL}_2/H)$. More explicitly, over a frame orbit one fixes a representative and then quotients the other choices by the kernel. The Euler characteristic before this last quotient is independent of the representative by the proof of the lemma. If there is another modified point, its first split fibre already gives zero.

For indecomposable $W_0$ every endomorphism has a single eigenvalue, since distinct eigenvalues would split the bundle. Hence $H$ is unipotent and the frame quotient has Euler characteristic zero. For split $W_0=A\oplus B$, both degrees are negative and $AB=\mathcal O_\Sigma(-D)$. For nonisomorphic summands $H$ is the diagonal torus if both off-diagonal evaluations vanish, and a Borel subgroup otherwise. The frame quotient has Euler characteristic two in both cases, by projection to the projective line with point or affine-line fibre. All other factors are independent of the line classes by the frame description and~\eqref{coor7}. For unequal degrees, ordering by degree leaves the integral over a Picard variety, hence zero. For equal degrees and distinct lines the unordered choices have Euler characteristic $-\delta/2$, by removing the $\delta$ square roots and dividing by two. For identical summands the $\delta$ roots have full projective group as image, giving frame quotient a point. The sum is $2(-\delta/2)+\delta=0$. These splitting strata are constructible, for example by the direct-sum families on Picard varieties and uniqueness of the unordered summands. This exhausts the doubled section and proves the proposition.
\end{proof}

\subsection{Moving spectra and isogenies in the first interval}\label{move7}

Use the notation $h:\widehat C\to\mathbb P^1$ of Section~\ref{moving}. For $s>0$ let $b_s(C,\Sigma)=0$ when $g>2$. In genus two define
\begin{equation}\label{maps7}
 b_s(C,\Sigma)=\#\left\{f:\Sigma\to\mathbb P^1\ \left|\
 \begin{array}{l}
 \deg f=s,\quad D_f=\widehat C\times_{\mathbb P^1}\Sigma\ \text{integral},\\
 \text{its normalization is \'etale over }\Sigma
 \end{array}\right.\right\}.
\end{equation}
The target and the quotient map $h$ are fixed. In particular $b_2=b(C,\Sigma)$ by Section~\ref{moving}. We prove finiteness below.

\begin{prop}\label{moved7}
For $0<\beta<2/k$ the contribution of moving spectrum to either normalized integral is $2b_k(C,\Sigma)/k$. Thus throughout that interval
\begin{equation}\label{sum7}
 d_k=e_k=A_k^0+\frac{2}{k}b_k(C,\Sigma).
\end{equation}
\end{prop}
\begin{proof}
The determinant section of $V$ in~\eqref{terminal7} defines a morphism $f:\Sigma\to\mathbb P^1$ of degree $s$ when $s>0$. Indeed the two coefficients in the elliptic pencil have no common zero. By~\eqref{inversetransform} the terminal bundle is equivalent to a rank-one torsion-free sheaf $F$ on $D_f$. The same resolution and convolution as in Section~\ref{moving} apply because the generic determinant has simple zeros. The reduced curve $D_f$ is either integral or a union of the graphs of two maps $\pm\gamma:\Sigma\to\widehat C$. In the latter case the two generic sections extend over the smooth base by properness.

\paragraph{Varying the line on the normalization.}
Let $\nu:R\to D_f$ be the normalization and $u:R\to\Sigma$, $w:R\to\widehat C$ its projections. Put $J=\nu^*F/\text{torsion}$. There are inclusions
\[
 \mathfrak c\,\nu_*J\subset F\subset\nu_*J,
\]
where $\mathfrak c$ is the conductor of the normalization. Indeed $F$ generates $J$ over the normalization, and multiplying the coefficients in any such expression by the conductor puts them in the original local ring. For fixed $J$ the remaining choices are submodules in finite-dimensional quotients with the generation condition on the branches. We integrate first at fixed $f$, modification points, heights, negative line classes, multidegree of $J$ and lengths of the local quotients $\nu_*J/F$. These are constructible data. For a fixed $f$ one works on a single curve and formation of the pullback modulo torsion commutes with base change on flattening strata. The degrees are bounded there since the family comes from the finite type stable space by the bounded steps of Section~\ref{tower7}.

The two determinant conditions on $J$ vary under tensoring by $\operatorname{Pic}^0(R)$ through
\[
 \lambda=(\operatorname{Nm}_u,\operatorname{Nm}_w):
 \operatorname{Pic}^0(R)\longrightarrow
 \operatorname{Pic}^0(\Sigma)\times\operatorname{Pic}^0(\widehat C).
\]
As in~\eqref{normpair}, a twist by $T\in\operatorname{Pic}^0(R)$ multiplies $a(E)$ by $\iota(\operatorname{Nm}_w T)^{-1}$. The fixed losses at singular points contribute constant factors by additivity, as do the modifications by~\eqref{coor7}.

For precision, the Euler characteristic of the remaining choices is constant along each coset of $\ker\lambda$. Represent a multidegree-zero line in the kernel by a divisor on $R$ avoiding the inverse images of all singularities and modification points. Such representatives exist by writing a line as the difference of two sufficiently ample divisors. The divisor descends on the smooth locus and gives a line on $D_f$ trivial near the excluded points. Tensoring by this line preserves all local modules there, identifies the modification choices and preserves automorphisms. It also preserves the stability test. In the integral case a line of elliptic degree zero would give a section of the generic double cover, impossible. In the split case such a line must generically choose one of the two graphs. The maximal subsheaf of $F$ supported on that graph is the kernel of restriction to the other component modulo torsion. It is a line on the graph. Its inverse transform tests the largest possible base degree for this choice, since any such line map factors through it by the transform. Tensoring changes the line on the graph by a degree-zero line. Thus the stability inequalities are unchanged. The inverse tensor operation gives the inverse comparison, also on isomorphism classes.

If $R$ is disconnected the kernel has dimension at least $2g-(g+1)=g-1$. If connected it has dimension at least $g(R)-(g+1)\ge g-2$ by Riemann--Hurwitz. A positive-dimensional kernel gives zero Euler characteristic by integration over $J$. The only remaining case is $g=2$ and a connected \'etale cover $u$.

\paragraph{Tangencies and the remaining modifications.}
In this case the orders of $f$ over every branch value of $h$ are even. In particular $s$ is even. At order $2m$ the local equation is $y^2=x^{2m}$ in analytic coordinates. The two branches have common base parameter $x$, and the ring is the pairs in $\C[[x]]^2$ agreeing modulo $x^m$. After trivializing $J$, its submodule $F$ projects onto both branch rings. The kernels on the two axes are ideals containing $(x^m)$, and the two quotient modules are isomorphic by the induced graph. Both ideals are therefore $(x^j)$ for the same $0\le j\le m$. For $j>0$ the graph is multiplication by a unit of $\C[x]/(x^j)$, giving Euler characteristic zero. This factor survives as a parameter before integration because the connected normalization has only common scalar automorphisms of $J$. The modification fibres have constant Euler characteristic as that unit varies. Scaling one local branch by a lift of the ratio of two units identifies the modules over the local ring and hence the elliptic bundles over the required finite base neighbourhoods. All these bundles pass the generic stability test.

Consequently only $F=\nu_*J$ contributes. Since $u$ is \'etale, the elliptic fibres of $V$ are then all split, even at the tangencies. Its automorphisms are scalar, so Lemma~\ref{heights7} kills every nonempty modification sequence. We obtain $s=k$.

\paragraph{The degree of the two norms.}
Here $\chi(J)=2(1-g)$ fixes the degree of $J$. Both sides of $\lambda$ have dimension three. Its dual is the sum $\psi$ of the pullbacks and $\lambda\psi=[2]\times[k]$, since the cross correspondences factor through $\mathbb P^1$ on generic divisors, as in Section~\ref{moving}. Hence
\[
 (\deg\lambda)^2=2^4 k^2,\qquad \deg\lambda=4k.
\]
Both determinant conditions can therefore be met, in exactly $4k$ ways per map. The spectrum gives a constructible map to the space of morphisms by the determinant pencil, so these fibre calculations integrate over $f$. The next lemma shows the exceptional set is finite. Dividing by $2k^2$ gives the stated term. Proposition~\ref{const7} now gives~\eqref{sum7}.
\end{proof}

Let $S$ be the six branch values of the canonical pencil of a genus-two curve. For each four-element subset $T\subset S$ let $F_T$ be the elliptic double cover of the pencil line branched at $T$, with a ramification point as origin. Denote by $\operatorname{Isog}_j$ the set of origin-preserving isogenies of degree $j$, counting distinct morphisms.

\begin{lemma}\label{isog7}
The number $b_k$ is finite, vanishes at odd $k$, and in genus two satisfies
\begin{equation}\label{isogval7}
 b_{2j}(C,\Sigma)=2\sum_{\substack{T\subset S\\|T|=4}}
           \#\operatorname{Isog}_j(F_T,\widehat C).
\end{equation}
\end{lemma}
\begin{proof}
The normalization $R_T$ of the fibre product of $\Sigma$ and $F_T$ over the pencil line is a connected \'etale double cover of $\Sigma$. Its class is the difference of the two ramification points on $\Sigma$ over $S\setminus T$. Indeed adjoining the square root of a ratio of linear forms at those two values gives the same quadratic extension, since the product of the two branch equations is a square times that ratio. Its divisor on $\Sigma$ is twice the stated difference. These fifteen classes are nonzero and distinct. An equality for distinct pairs, after using the order-two property, would either identify two points or give a degree-two pencil with a fibre of two distinct ramification points. Both are impossible by uniqueness of the canonical pencil. This exhausts the nontrivial two-torsion, hence all connected \'etale double covers by the trace decomposition of a double cover.

For a map counted by~\eqref{maps7}, identify its normalization over $\Sigma$ with $R_T$. The projection $w:R_T\to\widehat C$ is anti-invariant under the deck involution over $\Sigma$. Its differential lies in the one-dimensional anti-invariant subspace of holomorphic differentials, spanned by the pullback from $F_T$ under the degree-two projection $\pi:R_T\to F_T$. Thus $w$ is invariant up to translation under the deck involution of $\pi$. This translation is zero since $\pi$ has ramification, by Riemann--Hurwitz. Consequently
\[
 w=\varphi\circ\pi+c,\qquad
 \varphi:F_T\to\widehat C\ \text{an isogeny},\qquad c\in\widehat C[2].
\]
Here anti-invariance forces $2c=0$ because the involution over $\Sigma$ induces inversion on $F_T$. Conversely each such map gives a map $f$ by descent of $h\circ w$. It recovers $R_T$ as the normalization since $w$ separates a general pair over $\Sigma$. Its degree is $\deg w=2\deg\varphi$. Two choices over the same cover yield the same $f$ precisely up to the free sign change $w\mapsto-w$. The four translations therefore give the factor two in~\eqref{isogval7}. Finiteness follows since the kernel of a degree-$j$ isogeny lies in $F_T[j]$ and each quotient admits only finitely many origin-preserving identifications with $\widehat C$.
\end{proof}

Take $S=\{0,\infty,\pm1,\pm i\}$ and the square target $N=1$. To evaluate $b_4$ one needs the three quotients by a subgroup of order two for each source. In the equation $y^2=x(x-1)(x-\lambda)$ translate the chosen root to zero and write the cubic as $x^3+a x^2+b x$. The map
\[
 (x,y)\longmapsto (x+a+b/x,\ y(1-b/x^2))
\]
gives the quotient with coefficients $-2a,a^2-4b$ by substitution and degree two. The short Weierstrass formula gives its invariant
\[
 j'=16(a^2+12b)^3/\big(b(a^2-4b)^2\big).
\]
For the three harmonic subsets $\lambda=-1$ this yields $1728,287496,287496$. For the other twelve, $\lambda=i$, it yields $10976,-11528\pm118792i$. Only the first quotient in the harmonic case is square. It has four identifications with the square target. Hence $b_4=2\cdot3\cdot4=24$.

Formula~\eqref{sum7} recovers $-2\delta n+b_2$ at charge two and gives $2\delta n(n+1)$ at charge three. We next determine which values persist past the initial interval.

\section{Wall-crossing and the geometry of the curve}\label{wallsection}

\subsection{Extensions and the wall formula}\label{masterwall}

Allow $k=1$ again. Keep $Z=C\times\Sigma$ fixed, with $g\ge2$, and vary the degree
$\deg_\beta=d_C+\beta d_\Sigma$ for $0<\beta\le1$.
We count the rank-two pairs of Section~\ref{pairnum} at one orbit label,
with the centre retained. By Proposition~\ref{signall7} we can compute
$d_k(\beta)=\chi_c(Y_{\rm H}(\beta))/(2k^2)$ using only the scaling
fixed locus. We will compare the stable bundles and the nonzero fixed
fields separately. The main calculation concerns bundles with a
rank-one quotient singular at a finite scheme. We first do it without
imposing the position $a(E)=a_*$.

For $j\ge0$ let $Z^{[j]}$ be the Hilbert scheme of length-$j$ subschemes
$V\subset Z$, with ideals $I_V$. We take $Z^{[0]}$ to be a point. Put
\[
 s(V)=\sum_{x\in\operatorname{Supp}V}
       \dim_\C\operatorname{soc}\mathcal O_{V,x},\qquad
 \operatorname{soc}\mathcal O_{V,x}
    =\{u\in\mathcal O_{V,x}:\mathfrak m_x u=0\},
\]
where $\mathfrak m_x$ is the maximal ideal of $\mathcal O_{Z,x}$.
In particular $s(\varnothing)=0$. For a line bundle $A$ on $Z$ and
an integer $h\ge0$ define, using coefficient extraction in the variable $t$,
\begin{equation}\label{defFwall}
 F_h(A)=[t^h]\sum_{j=0}^h t^j
   \int_{Z^{[j]}}(1-t)^{s(V)}h^0(Z,A\otimes I_V)\,\dd\chi_c .
\end{equation}
The integral acts on the coefficients. In particular $F_0(A)=h^0(Z,A)$.

\begin{lemma}\label{residuewall}
Fix a line bundle $L$ on $Z$ and let $A=K_ZL^{-2}$. For $h>0$,
$F_h(A)$ is the compactly supported Euler characteristic of the
space of extensions with locally free middle term
\begin{equation}\label{wallsequence}
 0\longrightarrow L\longrightarrow E\longrightarrow I_W L^{-1}
    \longrightarrow0,\qquad W\in Z^{[h]},
\end{equation}
where the extension classes for each $W$ are taken up to a nonzero
scalar. The sum in~\eqref{defFwall} includes all $V$, even those which
are not local complete intersections.
\end{lemma}
\begin{proof}
We impose local freeness by integrating over subspaces of the socles,
then reverse the order of integration. As in~\eqref{res6}, the ideal
sequence and Serre duality give
\[
 0\to H^1(L^2)\to\operatorname{Ext}^1(I_WL^{-1},L)
 \to H^0(W,A|_W)^\vee
 \xrightarrow{\operatorname{ev}_W^\vee}H^0(Z,A)^\vee ,
\]
where $\operatorname{ev}_W$ is restriction. We call the image of an
extension in the third space its residue. Over each nonzero projective
residue in the kernel the lifts form an affine space modelled on
$H^1(L^2)$ after choosing a representative.

In the regular local ring $R=\mathcal O_{Z,x}$, a finite-colength ideal
$I$ has minimal number of generators
\begin{equation}\label{wallgenerators}
 \mu(I)=\dim_\C I/\mathfrak m_x I
       =1+\dim_\C\operatorname{soc}(R/I).
\end{equation}
For $I\ne R$ tensor the Koszul resolution of the residue field with
$R/I$. The three homology dimensions are $1,\mu(I)$ and the socle
dimension, by the ideal sequence in degree one. The alternating sum
is zero. For $I=R$ the formula holds directly.

A locally free middle term gives two generators of $I_{W,x}$ at
each support point. Conversely two minimal generators form a regular
sequence since the ideal has height two. In their Koszul presentation,
a local extension adds one entry to the relation. The middle term is
free exactly when that entry is a unit. In terms of the residue this
means that the local functional generates the dual of
$\mathcal O_{W,x}$ as a module, after trivializing $A$. Indeed the
Koszul resolution identifies the local extension module with a free
rank-one module over $\mathcal O_{W,x}$, and duality identifies it with
the indicated dual. A functional generates precisely when its kernel
contains no nonzero ideal, by testing injectivity of multiplication
into the dual. Every nonzero ideal meets the socle. Thus, in this
case of a one-dimensional socle, the functional must be nonzero on it.

For each $x\in\operatorname{Supp}W$ choose a subspace
$S_x\subseteq\operatorname{soc}\mathcal O_{W,x}$ and set
$S=\bigoplus_x S_x$. Require the projective residue $[\lambda]$ to
annihilate $S\otimes A$, with weight $(-1)^{\dim S}$. For fixed
$[\lambda]$ let $c_x$ be the kernel dimension of its restriction to
the socle at $x$ twisted by $A$. Integrating over all the subspaces
gives
\[
 \prod_x\sum_{i=0}^{c_x}(-1)^i
     \chi_c(\operatorname{Gr}(i,c_x))=\prod_x(1-1)^{c_x},
\]
by the affine cells of the Grassmannian of $i$-planes, with $0^0=1$.
Only one-dimensional socles with nonzero restrictions survive.
By~\eqref{wallgenerators} this excludes every failure of the local
complete intersection condition. The surviving residues give exactly
the desired weight since the affine fibres have characteristic one.

Each $S_x$ is an ideal. Define $V\subseteq W$ by
$\mathcal O_V=\mathcal O_W/S$ and put $j=|V|$. Residues annihilating
$S\otimes A$ are now functionals on $H^0(V,A|_V)$ vanishing on the
image of restriction from $Z$. Their projective space has Euler
characteristic
\begin{equation}\label{wallrank}
 j-h^0(Z,A)+h^0(Z,A\otimes I_V).
\end{equation}
Fix $V$ and sum the choices of $W,S$ with weight $(-t)^{h-j}$,
allowing the final length to vary. At $x\in\operatorname{Supp}V$ the
quotient $I_{V,x}/I_{W,x}=S_x$ is killed by $\mathfrak m_x$.
Every $i$-dimensional quotient of $I_{V,x}/\mathfrak m_x I_{V,x}$
gives such an ideal by taking the inverse image of the kernel.
The Grassmannians of quotients therefore give the factor
$(1-t)^{\mu(I_{V,x})}$. Outside the support one may add distinct
simple points, each of weight $-t$. If the complement has Euler
characteristic $c$, its ordered configurations of $i$ points have
characteristic $c(c-1)\cdots(c-i+1)$ by successively forgetting a
point. Division by $i!$ gives the factor $(1-t)^c$. Since
$\chi_c(Z)=0$, the product of all factors is $(1-t)^{s(V)}$
by~\eqref{wallgenerators}.

For $j>0$ each level set of $s(V)$ on $Z^{[j]}$ has Euler
characteristic zero. Indeed translation by a point of any prime
order $p>j$ in $C$ generates a free action there, since an invariant
nonempty support would contain at least $p$ points. The characteristic
is divisible by every such $p$. Apply this argument only to the first
two terms of~\eqref{wallrank}, which are constant at fixed $L,j$.
For $j=0$ these terms give no positive coefficient. The last term,
with the length of $V$ recorded by $t^j$, gives~\eqref{defFwall}.

All these integrations use constructible sets. For each coefficient
we need only finitely many lengths. Stratify by support multiplicities
and temporarily order the distinct support points. On the universal
finite schemes the socles are simultaneous kernels of multiplication
by two local parameters. These kernels and the restrictions of the
ideals to the point graphs are vector bundles on constant-rank strata.
The subspaces and quotients above are thus relative Grassmannians.
Both descriptions record the same incidence $V\subseteq W$, with
the quotient of ideals killed at each support point by its maximal
ideal. Passing back to unordered supports divides by the degree of
the free ordering cover. This justifies the exchange of integrals also
in families of $L$. Indeed on Picard varieties we may use normalized
line bundles and stratify further for cohomology and base change.
The displayed exact sequence then consists of vector bundles with
maps of constant rank, by taking kernels and images in local complexes
computing cohomology and Ext. On affine charts one can choose
representatives of projective classes and lift them to extensions,
since higher cohomology on the parameter chart vanishes.
\end{proof}

We now use $b$ for a wall position in $(0,1]$ and $a,m$ for positive
integers with $a/m=b$. The line destabilizing a bundle
as $\beta$ increases has degrees $(-a,m)$. Fix $z_0\in\Sigma$ and the
origin in $C$. With the Poincar\'e line $\mathcal P$ on
$C\times\widehat C$ normalized on both axes, write
\begin{equation}\label{walldata}
 \begin{aligned}
 L&=(P\boxtimes M)\otimes(\id_C,\gamma)^*\mathcal P,
 & P&\in\operatorname{Pic}^{-a}(C),\quad M\in\operatorname{Pic}^m(\Sigma),\\
 e&=\deg\gamma,\qquad h=k-2am-2e,
 & A&=K_ZL^{-2}.
 \end{aligned}
\end{equation}
Here $(\id_C,\gamma)(x,z)=(x,\gamma(z))$ for a morphism
$\gamma:\Sigma\to\widehat C$ with $\gamma(z_0)=0$, of degree zero
if constant. This description is unique by restriction to the two
axes and the see-saw principle, as in~\eqref{mixed6}.

Choose one $P=P_0$ for each $a$. For $h\ge0$ put
\begin{equation}\label{wallB}
 B_h(b,k)=
 \sum_{\substack{a,m,\gamma\\
                  a/m=b,\ 2am+2e=k-h}}
 \frac{1}{2a^2}\int_{\operatorname{Pic}^m(\Sigma)} F_h(A)\,\dd\chi_c .
\end{equation}
The sum runs over the data of~\eqref{walldata}, including all
multiples of the reduced fraction allowed by the length condition. The sum is finite. Indeed $2am+2e\le k$, and the
pullback by $\gamma$ of an invariant differential of area one on
$\widehat C$ has squared norm $e$ for the area pairing
$\frac i2\int_\Sigma \omega\wedge\bar\omega$. Its periods belong to
the fixed period lattice, so bounded norm allows finitely many period
vectors. The periods determine the holomorphic differential, and
integration from $z_0$ determines $\gamma$.

Write $d_1^0=0$ and $d_k^0=A_k^0+2b_k(C,\Sigma)/k$ for $k\ge2$
as in~\eqref{sum7}. Let $d_k(b-)$ and $d_k(b+)$ denote the adjacent
chamber values, using only the former at $b=1$. Put
\[
 \mathcal S_g=\{a/m\mid a,m\in\Z,\ 1\le a\le m\le g-1\}.
\]

\begin{prop}\label{wallproof}
For $g\ge2$, $k\ge1$ and $0<\beta\le1$ the rank-two count at one
orbit label with the centre retained is
\begin{equation}\label{masterjump}
 d_k(\beta)=d_k^0
 -\sum_{\substack{b\in\mathcal S_g\\ b<\beta}}\ \sum_{h>0} B_h(b,k)
 -\sum_{h\ge0} B_h(\beta,k).
\end{equation}
At $0<b\le1$ the individual differences are
\begin{equation}\label{wallvalues}
 \begin{aligned}
 d_k(b)-d_k(b-)&=-\sum_{h\ge0}B_h(b,k),\\
 d_k(b+)-d_k(b)&=B_0(b,k) &&(b<1),\\
 \Delta_b d_k:=d_k(b+)-d_k(b-)&=-\sum_{h>0}B_h(b,k) &&(b<1).
 \end{aligned}
\end{equation}
Only data satisfying
\begin{equation}\label{effbound}
 1\le a\le m\le g-1,\qquad e\le a(g-1-m),\qquad 2am+2e\le an
\end{equation}
can contribute. Over all charges the set of positions where the
count differs from at least one adjacent chamber value is exactly
$\mathcal S_g$. In particular $d_k(\beta)=d_k^0$ for every $k$ on
$0<\beta<1/(g-1)$.
\end{prop}

\begin{proof}
We classify the fixed points that enter or leave the stable locus,
then replace the position constraint by a constraint on $P$. This
allows us to apply Lemma~\ref{residuewall} with $W$ unrestricted.

\paragraph{Objects at a wall.}
For a stable bundle approaching a wall from below, a line that
violates strict stability there must have degree zero by continuity.
It has degrees $(-a,m)$ since its slope increases through zero.
A saturated line subsheaf is locally free by the depth lemma and
the quotient has the form in~\eqref{wallsequence}. By~\eqref{mixed6},
$c_1(L)^2=-2am-2e$, giving $|W|=h$ in~\eqref{walldata}. On approach
from above the extension has $L$ and $L^{-1}$ interchanged.
These are the only possible changes. In fact a line of identically
zero slope cannot occur in an adjacent stable bundle. The remaining
slope tests with a zero in $(0,1]$ have only finitely many possible
zeros by $2am\le k$. Thus strict stability at a wall persists nearby.

Conversely any such extension with locally free middle term is
semistable at the wall, since both end terms are semistable of
slope zero. A second saturated line of slope zero would differ at
the generic point and hence map nontrivially to the quotient.
Composition with the inclusion into its double dual is an isomorphism,
since its zero divisor has degree zero for an ample class. This forces
$W=\varnothing$ and splits the extension. The split bundle is unstable
on both sides. Every nonsplit extension therefore has a unique wall
line and is stable on the indicated side by the same finite test.
These descriptions count each bundle once. The ideal is recovered
from the quotient inside its double dual and the only end automorphisms
are scalars. Their ratios run through $\C^*$ even with determinant
one. The projectivized extension strata admit constructible maps to the rigidified stable loci, induced locally by the affine charts above. Together these strata are bijective on isomorphism classes by uniqueness of the wall line. Integration
along the fibres of these constructible maps gives the required Euler
characteristics. The common stable open cancels in the comparison. Indeed the two
moduli functors coincide on families stable for both polarizations,
so their rigidifications have isomorphic opens.

For $b<1$, by~\eqref{fixed6} and~\eqref{fixbound}, a nonzero scaling fixed field
changing stability here has
\[
 E=L^{-1}\oplus L,\qquad 0\ne\Phi:L\longrightarrow L^{-1}K_Z,
 \qquad [\Phi]\in\mathbb P H^0(Z,A),\qquad h=0 .
\]
Here $L^{-1}$ takes the role of the kernel in~\eqref{fixed6}.
Its degree is $a-\beta m$, so these pairs enter
only above the wall. The opposite map would require a section of
$K_Z L^2$, of negative degree on $C$. None of the changing objects
is stable at equality. At $b=1$ a kernel of degree zero would have positive degree to the left, so no nonzero fixed field changes there.

\paragraph{The two slices.}
For each of the three strata just described let $X$ denote its
parameter space before fixing the position, for given $a,m,\gamma$.
In each case use $P=L|_{C\times\{z_0\}}$, taking the inverse of the
wall line when that line is $L^{-1}$. Write $X_{a_*}$ and $X_{P_0}$
for the respective fibres of $a(E)$ and $P$. Pullback by $t_x$
changes the two coordinates by $-kx$ and $ax$, respectively, by
Section~\ref{logdeg}. The normalized $\gamma$ is unchanged because
all elliptic restrictions of $L$ shift by the same amount. The mixed
factor may alter the free parameter $M$.
Consider the incidence
\[
 \{(y,x)\in X_{a_*}\times C:P(t_x^*y)=P_0\}.
\]
Projection to $y$ gives $a^2$ choices. Projection to $t_x^*y$ in
$X_{P_0}$ gives $k^2$ choices by applying the inverse translation.
Indeed the two conditions are pullbacks of the corresponding
multiplication maps on $C$. We count the displacements themselves
even when a translation stabilizer is present. Hence
\begin{equation}\label{wallslices}
 \frac{\chi_c(X_{a_*})}{2k^2}=\frac{\chi_c(X_{P_0})}{2a^2}.
\end{equation}
This also proves independence of the choice of $P_0$.

\paragraph{The three contributions.}
For each $h>0$, integrating over $M$ and summing the lower
contributions gives~\eqref{wallB} by Lemma~\ref{residuewall}. The upper extension term vanishes already
at fixed $L$, since $H^0(K_ZL^2)=0$. For $h=0$ the lower extensions,
upper extensions and new fixed fields have respective weights
\[
 h^1(L^2)=h^0(A)-\chi(L^2),\qquad
 h^1(L^{-2})=-\chi(L^{-2}),\qquad h^0(A).
\]
Here $\chi$ denotes sheaf Euler characteristic. We used Serre duality
and the vanishing of $H^0(L^{\pm2})$ by restriction to a factor.
Riemann--Roch makes each $\chi(L^{\pm2})$ constant on
$\operatorname{Pic}^m(\Sigma)$, which has Euler characteristic zero.
Thus after~\eqref{wallslices} and summation the length-zero lower
term gives $B_0(b,k)$, and the upper extension term gives zero.
For $b<1$ the new field term contributes exactly $B_0(b,k)$.
This cancellation takes place after integration. At the wall the
new fields are excluded by strict stability. This proves~\eqref{wallvalues}.

\paragraph{The range of the formula.}
Every nonzero contribution requires a section of $A$ by
\eqref{defFwall}. Restriction to a general $\Sigma$ fibre gives
$n-2m\ge0$. Every irreducible curve $D$ in $Z$ has nonnegative
self-intersection. A fibre of $p_\Sigma$ has square zero. Otherwise
let $u$ be the degree of the projection of the normalization to
$\Sigma$. By adjunction and Riemann--Hurwitz,
\[
 D^2=2p_a(D)-2-un\ge0 ,
\]
where the arithmetic genus dominates the genus of the normalization.
Distinct components have nonnegative intersection, so this also
holds for any effective divisor. Applying it to a divisor of $A$
gives $0\le c_1(A)^2=8(a(g-1-m)-e)$, as claimed
in~\eqref{effbound}. In particular the possible triples $a,m,\gamma$
are finite independently of $k$.

Starting with~\eqref{sum7} and adding the differences
in~\eqref{wallvalues} gives~\eqref{masterjump}, also at $\beta=1$
where only the loss from the left is used. At $k=1$ the proof of
Proposition~\ref{gap} applies for every positive product degree.
Finally take $b=a/m\in\mathcal S_g$ in lowest terms and $k=2am$.
Only these $a,m$ with $e=h=0$ occur. Then
$A=P_0^{-2}\boxtimes(K_\Sigma M^{-2})$ and $h^0(P_0^{-2})=2a$.
The map $M\mapsto K_\Sigma M^{-2}$ has degree $\delta$ on Picard
varieties. Integrating by the Abel map as in Section~\ref{nilfields}
gives
\[
 d_{2am}(b-)-d_{2am}(b)=
 \frac{\delta}{a}\chi_c(\operatorname{Sym}^{n-2m}\Sigma)
 =\frac{\delta}{a}\binom n{2m}>0 .
\]
For $b<1$ the two adjacent chamber values agree at this charge.
This proves exactness for the convention that includes the value on
the wall itself.
\end{proof}

\subsection{Divisors and local links}\label{walllinks}

The factor $h^0(Z,A\otimes I_V)$ in~\eqref{defFwall} allows us to integrate first over a linear system. This separates the variation of the divisor from the local calculation at each of its points. We give two ways to do the local calculation. One uses the defining equation in the surface and works particularly well for components with multiplicity. The other uses ideals in the curve ring and relates the answer for a reduced divisor to its local links.

Let $|A|=\mathbb P H^0(Z,A)$, with the empty set allowed. For $F\in|A|$ write $F^{[j]}$ for its Hilbert scheme of length-$j$ subschemes and $F_x^{[j]}$ for the punctual locus supported at $x$. In length zero both spaces consist of the empty subscheme. Throughout we integrate formal series coefficient by coefficient. We have
\begin{equation}\label{curvewall}
 \begin{aligned}
  \sum_{h\ge0} F_h(A)t^h
     &=\int_{|A|}\mathcal H_F(t)\,\dd\chi_c,\\
  \mathcal H_F(t)
     &=\sum_{j\ge0}t^j\int_{F^{[j]}}(1-t)^{s(V)}\,\dd\chi_c .
 \end{aligned}
\end{equation}
Indeed, in the incidence $V\subset F$ over $Z^{[j]}\times |A|$ the fibre over $V$ is the projectivization of the kernel of restriction to $V$. Its Euler characteristic is $h^0(Z,A\otimes I_V)$, also when the kernel is zero. The fibre over $F$ is $F^{[j]}$ with the same socle weight. This proves~\eqref{curvewall} by constructible pushforward, including $h=0$.

For $x\in Z$ put
\[
 H_x(t)=\sum_{j\ge0}t^j\int_{F_x^{[j]}}(1-t)^{s(V)}\,\dd\chi_c,
 \qquad z_{F,x}(t)=(1-t)H_x(t).
\]
In particular $H_x=1$ off $F$. For any truncation in $t$ stratify $Z$ into finitely many locally closed sets $T$ on which the truncated series are constant, with values denoted by $H_T$ and $z_{F,T}$. Such stratifications exist by projecting the punctual incidence to $Z$ and stratifying by socle dimension. To that order,
\begin{equation}\label{eulerprodwall}
 \mathcal H_F(t)=\prod_T H_T(t)^{\chi_c(T)}
                 =\prod_T z_{F,T}(t)^{\chi_c(T)} .
\end{equation}
In fact the punctual schemes at distinct points determine their union uniquely, and the socle dimensions add. For $l$ ordered distinct points of $T$ the integral of the product of their positive-length series is
\[
 \chi_c(T)(\chi_c(T)-1)\cdots(\chi_c(T)-l+1)(H_T-1)^l .
\]
The first factor follows by forgetting the points successively. The second follows by taking the punctual fibres at fixed points. Dividing by $l!$ for the free ordering cover and summing gives the binomial expansion even for negative Euler characteristic. The extra factors $1-t$ in the last product of~\eqref{eulerprodwall} cancel since $\chi_c(Z)=0$. These arguments also work over the linear system, using the universal divisor at each finite order.

\begin{lemma}\label{soclewall}
Let $R=\widehat{\mathcal O}_{Z,x}$ with maximal ideal $\mathfrak m$, and let $f\in R$ be a local equation of $F$. For $r>0$ let $\mathcal I_r(f)$ be the locus of ideals $I$ of colength $r$ in $R$ generated by a regular sequence of length two for which $f\bmod I$ is a nonzero element of $\operatorname{soc}(R/I)$. Then
\begin{equation}\label{localreswall}
 z_{F,x}(t)=1-\sum_{r\ge1}t^r\chi_c(\mathcal I_r(f)).
\end{equation}
In particular, for regular parameters $u,w$ and $i,j\ge0$,
\begin{equation}\label{monomialwall}
 f=u^iw^j\ \text{up to a unit}
 \quad\Longrightarrow\quad z_{F,x}(t)=1-t^{(i+1)(j+1)} .
\end{equation}
\end{lemma}
\begin{proof}
Write $\ell$ for module length in the local calculations. A punctual subscheme on $F$ corresponds to an ideal $J\supseteq(f)$ of finite colength in $R$. The surface generator count~\eqref{wallgenerators} gives
\[
 1+\dim\operatorname{soc}(R/J)=\dim J/\mathfrak mJ ,
\]
including $J=R$. Thus the factor in $z_{F,x}$ attached to $J$, apart from $t^{\ell(R/J)}$, expands as the Euler integral over quotients of $J/\mathfrak mJ$, with weight $(-t)^d$ for a quotient of dimension $d$. This uses the binomial Euler characteristic of a Grassmannian. The inverse image of the kernel is an ideal $I$ with $\mathfrak mJ\subseteq I\subseteq J$ and $\ell(R/I)=\ell(R/J)+d$.

Fix $I$ of colength $r>0$ instead. The choices of $J$ are exactly the subspaces $S=J/I$ of $\operatorname{soc}(R/I)$ containing the class of $f$, since every such subspace is an ideal in the quotient. Sum $(-1)^{\dim S}$ by Euler integration. If $f\bmod I=0$, the sum is zero since the socle has positive dimension $c$. If the class is outside the socle, the choices are empty. For a nonzero class in the socle, passing to the quotient by its span gives $-(1-1)^{c-1}$. This is $-1$ precisely for $c=1$, and otherwise zero. By the surface generator count, $c=1$ means $I$ has two minimal generators, necessarily a regular sequence in the regular local ring of dimension two. The empty quotient contributes one. All these incidences use finite jets since a quotient of length $r$ is killed by $\mathfrak m^r$. On constant-rank strata the subspaces and quotients vary in Grassmann bundles. This proves~\eqref{localreswall}.

Multiplication of $f$ by a unit does not affect its socle condition. For a monomial equation, scale the two parameters with positive integral weights separating the monomials modulo $\mathfrak m^r$. The locus $\mathcal I_r(f)$ is invariant, so only fixed ideals contribute to its Euler characteristic by the finite-order argument of Section~\ref{scaling}. The fixed ideals are monomial. In a monomial quotient the socle has basis the standard monomials maximal under divisibility. For $u^iw^j$ to be the unique one, the standard monomials must be exactly its divisors. The ideal $(u^{i+1},w^{j+1})$ is a complete intersection of the required colength, proving~\eqref{monomialwall}.
\end{proof}

\begin{prop}\label{curvegenswall}
For $x\in F$ let $\mathcal O=\widehat{\mathcal O}_{F,x}$ with maximal ideal $\mathfrak n$. For an ideal $I$ of finite colength write $\mu_{\mathcal O}(I)=\dim_\C I/\mathfrak n I$, including $\mu_{\mathcal O}(\mathcal O)=1$. Put
\[
 G_x(t,u)=\sum_{j\ge0}t^j\int_{F_x^{[j]}} u^{\mu_{\mathcal O}(I)}\,\dd\chi_c .
\]
Then $H_x(t)=G_x(t,1-t^2)$, also for nonreduced germs.
\end{prop}
\begin{proof}
This time take ideals $\mathfrak n I\subseteq J\subseteq I\subseteq\mathcal O$ in the curve ring. Integrate $t^{\ell(\mathcal O/J)}y^{\ell(I/J)}$ over these flags. At fixed $J$, the choices of $I/J$ are the subspaces of $\operatorname{soc}(\mathcal O/J)$. At fixed $I$ they are the quotients of $I/\mathfrak n I$, and $\ell(\mathcal O/J)=\ell(\mathcal O/I)+\ell(I/J)$. The same Grassmannian calculation gives
\[
 \sum_{r\ge0}t^r\int_{F_x^{[r]}}(1+y)^{s(V)}\,\dd\chi_c
      =G_x(t,1+ty).
\]
Take $y=-t$. The change of weights combines different lengths. For example, at a smooth point the maximal ideal has one generator in the curve ring and its inverse image has two in the surface ring.
\end{proof}

\paragraph{Reduced divisors.}
Suppose now that $F$ is reduced. Let $L_x$ be its oriented link at $x$, obtained by intersecting the plane curve germ in local coordinates with a small sphere, and $\mu_x$ its Milnor number, the dimension of the quotient by the two partial derivatives of a local equation. Use the HOMFLY polynomial $P(L;v,s)$ of~\cite[\S1.1]{Maulik}, with $P(\bigcirc;v,s)=(v-v^{-1})/(s-s^{-1})$. Our Jones specialization is
\[
 J_L(t)=\frac{P(L;t,\sqrt t)}{P(\bigcirc;t,\sqrt t)} .
\]
Thus the two-component unlink has value $\sqrt t+1/\sqrt t$.

For clarity, one can use a polynomial plane model here. At a singular point the gradient ideal of the reduced equation $f$ contains a power $\mathfrak m^N$ in the analytic local ring, since the critical point is isolated. For a Taylor polynomial $p$ with $p-f\in\mathfrak m^{N+2}$ write $p-f=b\nabla f$ and $\nabla(p-f)=D\nabla f$ with $b$ a row in $\mathfrak m^2$ and $D$ a matrix in $\mathfrak m$. Along $f_\lambda=f+\lambda(p-f)$ the vector field with components $-b(1+\lambda D)^{-1}$ cancels $\partial_\lambda f_\lambda$. Its local flow for $0\le\lambda\le1$ gives a holomorphic change of coordinates fixing the origin. This preserves the link and the finite jets used for punctual ideals. Polynomial factors invertible at the origin may be discarded.

Maulik's theorem~\cite[Theorem~1.1]{Maulik}, proving the formula of Oblomkov and Shende~\cite[Conjecture~$2'$]{OS}, gives
\[
 P(L_x;v,s)=(v/s)^{\mu_x-1}G_x(s^2,1-v^2).
\]
By Proposition~\ref{curvegenswall}, setting $v=t$ and $s=\sqrt t$ gives
\[
 H_x(t)=t^{(1-\mu_x)/2}P(L_x;t,\sqrt t)
       =(1+t)t^{-\mu_x/2}J_{L_x}(t).
\]
A smooth point contributes $1+t$ by~\eqref{monomialwall}. Separating the finitely many singular points in~\eqref{eulerprodwall} therefore gives
\begin{equation}\label{linkwall}
 \mathcal H_F(t)=(1+t)^{\chi_c(F)}
       \prod_{x\in\operatorname{Sing}F}t^{-\mu_x/2}J_{L_x}(t).
\end{equation}
The local series shows that each normalized factor has integral powers of $t$. For a multiple component one must retain the multiplicity in~\eqref{curvewall}.

\paragraph{A node and a cusp.}
At a node $uw=0$ one has $\mu_x=1$. Formula~\eqref{monomialwall} gives $H_x=1+t+t^2+t^3$, so $J_{L_x}=\sqrt t(1+t^2)$ in our convention. At the cusp $w^2=u^3$ use $\mathcal O=\C[[z^2,z^3]]$. Scaling $z$ preserves the generator count, so again we need only monomial ideals. In colengths zero and one these are the unit and maximal ideals. For $j\ge2$ the possibilities are $(z^j)$ and $(z^{j+1},z^{j+2})$. Indeed if $z^b$ is the least power in a proper monomial ideal then all powers from $b+2$ on belong to it, leaving only $z^{b+1}$ optional. Thus, in agreement with~\cite[Examples~4--5]{OS},
\[
 G_x(t,u)=u+tu^2+\frac{t^2}{1-t}(u+u^2),\qquad
 H_x(t)=1+t+t^2-t^4 .
\]
Here $\mu_x=2$, so the trefoil has $J_{L_x}(t)=t+t^3-t^4$. The local factor for use on the surface is $z_{F,x}(t)=1-t^3-t^4+t^5$.

\subsection{The first wall and defects of length two}\label{wall7}

We evaluate two families of terms in~\eqref{masterjump}. The first allows arbitrary defect length at the smallest position in $\mathcal S_g$. The second fixes the length at two and allows every wall position. We use $t$ as a formal variable, independently of the circle coordinate, and put
\[
 D_\beta(t)=\sum_{k\ge1}d_k(\beta)t^k,\qquad
 D^0(t)=\sum_{k\ge1}d_k^0t^k .
\]

\paragraph{Divisors supported on fibres of $p_C$.}
For $1\le a\le g-1$ let $\mathcal V_a(t)$ sum the contributions to
$\sum_{k\ge1}\sum_{h\ge0} B_h(a/(g-1),k)t^k$
from the single pair $(a,m)=(a,g-1)$. Let $\mathcal H^{\rm vert}_a$ be its part with $h=0$. Thus the sign in the loss from the lower chamber is still to be applied.

\begin{prop}\label{verticalseries}
Put $d=2a$. Then
\begin{equation}\label{verticalwall}
 \begin{aligned}
 \mathcal V_a(t)
 &=\frac{\delta t^{an}}{2a^2}\,d^2[x^d]\log\left(
  1+\sum_{r\ge1}\frac{x^r}{(1+t+\cdots+t^r)^n}\right),\\
 \mathcal H^{\rm vert}_a(t)&=\frac{\delta}{a}t^{an}.
 \end{aligned}
\end{equation}
In particular, for $g\ge3$ and $b=1/(g-1)$,
\begin{equation}\label{firstwalljump}
 \Delta_b d_k
 =\delta[t^{k-n}]\left(\frac{1}{(1+t)^{2n}}
                 -\frac{2}{(1+t+t^2)^n}\right)
 \qquad (k>n).
\end{equation}
At $k=n$ the adjacent values agree and the value on the wall is lower by $\delta$. For $k\ne n$ the wall value equals the upper value.
\end{prop}
\begin{proof}
By~\eqref{effbound}, $e=0$. The factor $K_\Sigma M^{-2}$ has degree zero, so a section requires $M^2=K_\Sigma$. There are $\delta$ choices. The remaining linear system is $|P_0^{-2}|$ on $C$. For one support point of multiplicity $r$, the corresponding copy of $\Sigma$ contributes
\[
 \left(\frac{1-t^{r+1}}{1-t}\right)^{-n}
\]
by~\eqref{monomialwall} and $\chi_c(\Sigma)=-n$.

Order the $l$ distinct points of a divisor with positive multiplicities $r_1,\ldots,r_l$ summing to $d$. After subtracting the first point, the other $l-1$ points are distinct and nonzero on $C$. Their ordered configuration has Euler characteristic $(-1)^{l-1}(l-1)!$. The fixed divisor class determines the first point up to the $d^2$ choices in a fibre of multiplication by $d$. Sum over ordered multiplicity lists and divide by $l!$ for the orderings of the support. This gives the logarithm in~\eqref{verticalwall}. The prefactor records the roots, the charge $an$ before adding points and the slice~\eqref{wallslices}. Taking the constant term inside the coefficient extraction gives $d^2[x^d]\log(1/(1-x))=d$.

At the first wall only $(1,g-1)$ contributes. The pencil of degree two on $C$ has four double divisors by Riemann--Hurwitz. The complement in $\mathbb P^1$ has Euler characteristic $-2$. Thus
\[
 \mathcal V_1(t)=\delta t^n
 \left(-\frac{1}{(1+t)^{2n}}+\frac{2}{(1+t+t^2)^n}\right).
\]
Subtracting $\mathcal V_1$ and adding $\mathcal H^{\rm vert}_1$ for the passage between chambers proves the assertions.
\end{proof}

The linear coefficient in~\eqref{firstwalljump} vanishes. The quadratic coefficient gives the first nonzero jump, $\delta n(n+2)$ at $k=n+2$. For $g=3$ we obtain
\[
 \begin{array}{c|rrrrr}
 k&5&6&7&8&9\\ \hline
 \Delta_{1/2}d_k&0&1536&-7680&23040&-53760 .
 \end{array}
\]

\begin{lemma}\label{shortdefect}
If $A=A_C\boxtimes A_\Sigma$ with $\deg A_C=2a>0$, then $F_h(A)=0$ for $0<h<2a$.
\end{lemma}
\begin{proof}
Let $V$ have length $0<j\le h$ and let $B$ be its scheme-theoretic image in $C$. Since $\mathcal O_B$ injects into $p_{C*}\mathcal O_V$, the length of $B$ is at most $j$. Hence $H^1(C,A_C(-B))=0$ and restriction to $B$ is surjective. Trivialize $A_C$ on this finite scheme. The evaluation image on $V$ is the $\mathcal O_B$-span of the restrictions of the sections of $A_\Sigma$. Its dimension is invariant under translating $V$ along $C$, independently of the trivialization. Now the whole integrand in~\eqref{defFwall} is translation invariant, so the prime-order argument of Lemma~\ref{residuewall} applies. The empty subscheme gives no positive power.
\end{proof}

\begin{prop}\label{lengthtwowall}
Let $b=a/m\in(0,1]$ be in lowest terms. At $k=2am+1$ the value on the wall and all adjacent values agree. The same holds at $k=2am+2$ if $a\ge2$. For $a=1$ and $k=2m+2$,
\begin{equation}\label{lengthtwoformula}
 d_{2m+2}(1/m)-d_{2m+2}(1/m-)
 =\delta\left[n\binom{n+1}{2m+1}
       +n(n+1)\binom{n+2}{2m+2}\right].
\end{equation}
For $m\ge2$ this is also the jump between chambers.
\end{prop}
\begin{proof}
In these two charges no higher multiple of the fraction can occur. A nonconstant $\gamma$ would have degree one, impossible for $g\ge2$. Thus $h=1$ or $2$, and Lemma~\ref{shortdefect} leaves only $a=1$, $h=2$. There is no term of length zero. Put $A_C=P_0^{-2}$ and $T=K_\Sigma M^{-2}$. The pencil of $A_C$ defines a double cover $f:C\to\mathbb P^1$. Write $r_z$ and $r_{zw}$ for the ranks of evaluation of $H^0(T)$ at $z$ and at a pair of distinct points $z,w$ of $\Sigma$, respectively.

For two distinct surface points, an admissible projective residue has both coordinates nonzero. Its Euler contribution is one if both evaluations are nonzero and proportional, and zero otherwise. Indeed, if both evaluations vanish the choices form $\C^*$. Over a fixed unordered pair $\{z,w\}$ of distinct base points, proportionality of the base evaluations with both nonzero has indicator $r_z+r_w-r_{zw}$. The elliptic coordinates must belong to $C\times_{\mathbb P^1}C$. This is the union of the diagonal and the graph of the involution, meeting at four points, of Euler characteristic $-4$. Over a single base point $z$ remove the diagonal and divide by two for the order of the distinct elliptic coordinates. This gives $-2r_z$.

For a double point at $(x,z)$ the projective residue contributes one precisely when the evaluation image misses the socle, meaning its intersection with the socle is zero. For zero image the choices form an affine line. For a transverse line the annihilator gives one point. If $r_z=1$, the allowed tangent lines are those in the kernel of the differential of the projective product map. The Segre embedding makes the two differentials independent. The Euler characteristic of the allowed directions is therefore
\[
 \mathbf1_{\dd f_x=0}+\mathbf1_{\dd[\,T\,]_z=0},
\]
where $[\,T\,]$ is the map of the linear system near $z$. The second term integrates to zero over $C$. For $r_z=0$ only the derivative in the base direction can contribute to evaluation, and the condition is again independent of $x$. The double points thus give $4r_z$, leaving $2r_z$ after adding the reduced pairs over $z$.

For any fixed effective divisor $D_i$ of degree $i$ on $\Sigma$, the square map on the Picard variety followed by the Abel calculation gives
\[
 \int_{\operatorname{Pic}^m(\Sigma)}h^0(T(-D_i))\,\dd\chi_c
 =\delta\chi_c(\operatorname{Sym}^{n-2m-i}\Sigma)
 =\delta(-1)^i\binom n{2m+i}.
\]
We take negative symmetric powers to be empty. Subtract the value with $D_i=z$ from the value with $D_i=0$ to integrate $r_z$. Taking the second difference at $0,z,w,z+w$ integrates $r_z+r_w-r_{zw}$. The results are $\delta\binom{n+1}{2m+1}$ and $\delta\binom{n+2}{2m+2}$, respectively. Single points and unordered distinct pairs on $\Sigma$ have Euler characteristics $-n$ and $n(n+1)/2$. Multiplying by $2$ and $-4$, respectively, and then by $-1/2$ from~\eqref{wallvalues} and~\eqref{wallslices} proves~\eqref{lengthtwoformula}.
\end{proof}

\paragraph{Small charges and the actual metric.}
At $k=3$ the only possible wall is $1$, with length one. At $k=4$ the fraction $1/2$ has length zero, while the endpoint $1$ has length two. Put
\begin{equation}\label{endcor7}
 B_g^{\rm end}=\delta\left[n\binom{n+1}3+n(n+1)\binom{n+2}4\right].
\end{equation}
Propositions~\ref{wallproof} and~\ref{lengthtwowall} give
\begin{equation}\label{wallvalue7}
 d_3(\beta)=2\delta n(n+1),\qquad
 d_4(\beta)=d_4^0-\mathbf1_{\beta=1/2}\delta\binom n4
                       +\mathbf1_{\beta=1}B_g^{\rm end}.
\end{equation}
The term at $1/2$ is zero in genus two. Here and below a binomial coefficient with lower index outside the range is zero.

For the actual direction, $\beta=1/\sqrt N$ cannot equal $1/2$ because $p^2+q^2=4$ has no primitive solution. The endpoint occurs precisely for the coordinate directions. More generally $d_k=d_k^0$ for $\sqrt N>g-1$ in every charge, by Proposition~\ref{wallproof}, and for $\sqrt N>k/2$ by~\eqref{sum7}. In genus three the wall $1/2$ gives two different phenomena,
\[
 \begin{array}{c|rrr}
 k&d_k(1/2-)&d_k(1/2)&d_k(1/2+)\\ \hline
 4&-5888&-5952&-5888\\
 6&-21248/3&-16640/3&-16640/3 .
 \end{array}
\]
Indeed~\eqref{arith7} gives $d_6^0=-512(1/3-5/2+16)$. Only the fractions $1/2,1$ can contribute in this genus. For $m=2$ the length-two calculation gives $64$ square roots $M^2=K_\Sigma$. Per root the two types of reduced pairs and the double points contribute $-40,8,-16$, giving a jump $-64(-40+8-16)/2=1536$. Thus the left and right chamber values occur for $N=5$ and $N=2$, respectively, each evaluated on its own elliptic curve. At charge four the separate terms for the actual directions are
\[
 \begin{array}{c|rr|r}
 N&\text{zero field}&\text{nonzero field}&d_4=e_4\\ \hline
 1&15808&64&15872\\
 2&-5952&64&-5888\\
 \ge5&-5888&0&-5888
 \end{array}
\]
The first change of the nonzero-field term can thus be invisible in the total. In genus two the result is $-288+128\,\mathbf1_{N=1}+b_4(C,\Sigma)/2$. The elliptic factor in this formula is the orbit quotient for the given direction.

\subsection{Hyperelliptic curves and branch values}\label{detectwall}

Let $g\ge3$. Take the primitive direction $(p,q)=(g-3,1)$, and put
\[
 \beta_*=\frac1{\sqrt{(g-3)^2+1}},\qquad D_*(t)=D_{\beta_*}(t).
\]
We keep its elliptic curve $C$ fixed. We will compute $D_*$ for all charges.
One wall introduces a linear system of bidegree $(2,2)$. Its sections of
tensor rank two detect the hyperelliptic pencil of $\Sigma$, and their
singular divisors detect how its branch values are placed.

Indeed the possible pairs $(a,m)$ in~\eqref{effbound} up to and including
$\beta_*$ satisfy $a/\beta_*\le m\le g-1$. They are
\[
 (1,g-1),\quad (1,g-2),\qquad
 \text{and also }(2,g-1)\text{ for }g=3,4 .
\]
For $a=1$ the least integer allowed is $g-2$. For $a=2$ use
$4/\beta_*^2-(g-1)^2=(g-3)(3g-13)$ and check $g=3,4$ directly.
Already $3/\beta_*>g-1$ for all $g\ge3$. When $g=3$ the last two
pairs lie on the endpoint wall $1$. For $g\ge4$ each listed wall lies
strictly below $\beta_*$.

The terms with $m=g-1$ are given by~\eqref{verticalwall}.
For $(a,m)=(1,g-2)$, the bound~\eqref{effbound} gives $e\le1$.
A degree-one map $\Sigma\to\widehat C$ would be an isomorphism, so $e=0$.
Thus $h=k-(n-2)$. With $P=P_0$ as in~\eqref{wallB} we have
\[
 A=K_ZL^{-2}=A_C\boxtimes A_\Sigma,\qquad
 A_C=P_0^{-2},\quad A_\Sigma=K_\Sigma M^{-2},\qquad
 \deg A_C=\deg A_\Sigma=2 ,
\]
with $P_0\in\operatorname{Pic}^{-1}(C)$ fixed. The map
$M\mapsto A_\Sigma$ from $\operatorname{Pic}^{g-2}(\Sigma)$ to
$\operatorname{Pic}^2(\Sigma)$ has degree $\delta$ and is \'etale.
We first integrate $\mathcal H_F(t)$ of~\eqref{curvewall} over
$A_\Sigma$ and $F\in|A|$, restoring this factor $\delta$ at the end.

\paragraph{Decomposable sections.}
By the product formula for sections we work in
$H^0(A_C)\otimes H^0(A_\Sigma)$. A rank-one section up to scale is
specified by a divisor in $|A_C|$ and one in $\operatorname{Sym}^2\Sigma$.
The latter determines $A_\Sigma$ together with the section up to scale,
even when the line has several independent sections.

For the two divisors let $\lambda=(\lambda_i)_{i=1}^r$ and
$\rho=(\rho_j)_{j=1}^s$ denote the multiplicity partitions, each in
$\{(1,1),(2)\}$. The corresponding value of $\mathcal H_F(t)$ is
\begin{equation}\label{gridseries}
 \begin{aligned}
 G_{\lambda,\rho}(t)
   &=(1-t)^{r(n+s)}
      \prod_{i=1}^r(1-t^{\lambda_i+1})^{-n-s}
      \prod_{j=1}^s(1-t^{\rho_j+1})^{-r}\\
   &\qquad{}\cdot
      \prod_{i=1}^r\prod_{j=1}^s
      (1-t^{(\lambda_i+1)(\rho_j+1)}).
 \end{aligned}
\end{equation}
In fact the complement of the fibres has characteristic $(-r)(-n-s)$.
Deleting their intersections leaves open fibres of characteristics
$-n-s$ and $-r$. Each intersection has local equation
$u^{\lambda_i}v^{\rho_j}=0$ in product coordinates. This gives the
four factors by~\eqref{eulerprodwall} and~\eqref{monomialwall}.

The degree-two pencil on $C$ has four double divisors by
Riemann--Hurwitz. On $\Sigma$ the ordered distinct pairs have
characteristic $n^2+n$. Consequently the rank-one integral is
\begin{equation}\label{gridtotal}
 \begin{gathered}
 R_g^{(1)}(t)=\sum_{\lambda,\rho} c_\lambda f_\rho G_{\lambda,\rho}(t),\\
 (c_{(1,1)},c_{(2)})=(-2,4),\qquad
 (f_{(1,1)},f_{(2)})=\left(\binom{n+1}2,-n\right).
 \end{gathered}
\end{equation}
In particular $R_g^{(1)}(0)=2\binom n2$.

\paragraph{Two double covers.}
The line $A_\Sigma$ admits two independent sections only when they
give a hyperelliptic pencil. A base point would give a degree-one
map to a projective line. Two inequivalent pencils of degree two
would give a birational map onto a curve of bidegree $(2,2)$ in
$\mathbb P^1\times\mathbb P^1$, of arithmetic genus one by adjunction.
Indeed the only other possible degree onto the image is two, in which
case the image has bidegree $(1,1)$ and identifies the pencils.
This proves uniqueness and also excludes three independent sections,
since distinct two-planes of sections would give inequivalent pencils.

Write $B_0=2g+2$ for the number of hyperelliptic branch values,
distinguishing this integer from the wall term $B_0(b,k)$.
For $X=C$ and, in the hyperelliptic case, $X=\Sigma$ with its unique
pencil, write
\[
 V_X=H^0(A_X),\qquad
 f_X:X\longrightarrow\mathbb P_X^1=\mathbb P(V_X^\vee)
\]
for the map by evaluation and $S_X$ for its branch values.
The sets have sizes $4$ and $B_0$, respectively.
In the hyperelliptic case put
\[
 \mathcal I=\operatorname{Isom}(\mathbb P^1_C,\mathbb P^1_\Sigma),
 \qquad
 m_{\rm br}(C,\Sigma)=
 \#\{\psi\in\mathcal I\mid \psi(S_C)\subseteq S_\Sigma\}.
\]
This is finite since three distinct images determine $\psi$.
Every degree-two line on $C$ is a translate of every other one,
so the number is independent of $P_0$. For nonhyperelliptic $\Sigma$
put $m_{\rm br}(C,\Sigma)=0$. Let $\epsilon_\Sigma$ be one for
hyperelliptic $\Sigma$ and zero otherwise.

\begin{lemma}\label{pencilintegral}
Put $U=t+t^2+t^3$. The integral over the rank-two sections up to
scale, before restoring the $\delta$ roots, is
\[
 R^{(2)}_{C,\Sigma}(t)=
 \epsilon_\Sigma(1+t)^{-2B_0}
 \left(4B_0(B_0-1)(B_0-2)U^3+m_{\rm br}(C,\Sigma)U^4\right).
\]
\end{lemma}
\begin{proof}
We need only consider the hyperelliptic pencil. An invertible tensor
defines an isomorphism $V_C^\vee\to V_\Sigma$. Sending each image
line to its annihilator in $V_\Sigma^\vee$ gives $\psi\in\mathcal I$.
This identifies projectivized invertible tensors with $\mathcal I$,
since in dimension two the annihilator map is a projective isomorphism.
The zero divisor $F$ has equation $\psi f_C(x)=f_\Sigma(z)$ for
$(x,z)\in C\times\Sigma$. Thus each projective isomorphism contributes
once, including those related by automorphisms of the branch sets.

Put $j=|\psi(S_C)\cap S_\Sigma|$. Each common value gives a node
with local equation $u^2-v^2=0$, and elsewhere at least one map is
unramified. Counting fibres of sizes four, two and one gives
\[
 \chi_c(F)=4(2-4-B_0+j)+2(4+B_0-2j)+j=-2B_0+j .
\]
The smooth locus has characteristic $-2B_0$. Using~\eqref{monomialwall}
on the complement, the smooth part and the nodes gives
\[
 \mathcal H_F(t)=(1-t)^{2B_0-j}(1-t^2)^{-2B_0}(1-t^4)^j
                =(1+t)^{-2B_0}(1+U)^j .
\]
To integrate $\binom ji$, choose $i$ distinct source branch values
as a subset and specify distinct images in $S_\Sigma$. For $i=0,1,2$
the remaining choices are torsors for $\operatorname{PGL}_2$, the
affine group of a line and $\C^*$, respectively. These have
characteristic zero, as is also seen by varying the remaining images
of an ordered triple. For $i=3$ there is one map per specification,
giving $\binom43 B_0(B_0-1)(B_0-2)$. For $i=4$ the integral is
$m_{\rm br}(C,\Sigma)$. A map matching all four values contributes
four times to the cubic coefficient and once to the quartic coefficient
in $U$. This proves the formula.
\end{proof}

\begin{prop}[All charges in the direction $(g-3,1)$]\label{detectproof}
With the above notation put
\[
 \mathcal U(t)=\frac{\delta}{2}t^{n-2}
        \left(R_g^{(1)}(t)+R_{C,\Sigma}^{(2)}(t)\right).
\]
For $g\ge3$ the series at $\beta_*$ satisfies
\begin{equation}\label{detecttotal}
 \begin{aligned}
 D_*={}&D^0-\mathcal V_1+\delta t^n
        -\mathcal U+\mathbf1_{g\ge4}\delta\binom n2 t^{n-2}\\
       &-\mathbf1_{g\in\{3,4\}}\mathcal V_2
         +\mathbf1_{g=4}\frac{\delta}{2}t^{2n}.
 \end{aligned}
\end{equation}
For a hyperelliptic $\Sigma$ and a nonhyperelliptic curve of the same
genus, with the same $C$, the difference is
\begin{equation}\label{branchseries}
 D_*^{\rm hyp}-D_*^{\rm nonhyp}
 =-\frac{\delta t^{n-2}}{2(1+t)^{2B_0}}
   \left(4B_0(B_0-1)(B_0-2)U^3+m_{\rm br}(C,\Sigma)U^4\right).
\end{equation}
\end{prop}
\begin{proof}
For each pair $(a,m)$ in the list,~\eqref{masterjump} subtracts the
whole series of losses on reaching the wall and restores its
$h=0$ term only on passing it. For $m=g-1$ these two series are
$\mathcal V_a$ and $\mathcal H^{\rm vert}_a$ of~\eqref{verticalwall}.
For $(1,g-2)$ the loss is $\mathcal U$ by~\eqref{curvewall},
\eqref{gridtotal} and Lemma~\ref{pencilintegral}. Here $\delta$ counts
the roots and $1/(2a^2)=1/2$ is the translation and centre weight.
The term with $h=0$ is $\delta\binom n2 t^{n-2}$. At $g=3$ both
$(1,g-2)$ and $(2,g-1)$ reach equality, so neither term of length zero
is restored. This gives~\eqref{detecttotal}. The initial series
depends only on $g$ by~\eqref{sum7} for $g>2$. The same holds for the
vertical contributions and~\eqref{gridtotal}. Subtraction proves
\eqref{branchseries}.
\end{proof}

\paragraph{The first two differences.}
The first nonzero coefficient of~\eqref{branchseries} occurs at
$n-2+3=2g-1$. Hence
\[
 d_{2g-1}^{\rm hyp}-d_{2g-1}^{\rm nonhyp}
    =-2^{2g+1}(2g+2)(2g+1)(2g).
\]
For two hyperelliptic curves $\Sigma_i$ of genus $g$, put
$m_i=m_{\rm br}(C,\Sigma_i)$ for $i=0,1$. Only the quartic term in $U$
can differ, so the first possible difference is
\[
 d_{2g}(\Sigma_1)-d_{2g}(\Sigma_0)=-2^{2g-1}(m_1-m_0).
\]
A general set of $B_0$ branch values has $m_0=0$, since each ordered
quadruple must avoid just a prescribed cross ratio. Instead prescribe
four values projectively equivalent to $S_C$ and choose the others
generally. Every other four-element subset has a free point, so its
matching condition cuts out a proper closed subset of the configuration
space. This gives $m_1>0$. These sets are realized by double covers
branched at the specified points. This proves Theorem~\ref{maindetect}.

\paragraph{Genus three at the endpoint.}
Here $(p,q)=(0,1)$ and $\theta=\pi/2$. For clarity the low coefficients
of~\eqref{gridseries} at $n=4$ are
\[
 \begin{array}{cc|r|rr}
 \lambda&\rho&c_\lambda f_\rho&[t^3]G_{\lambda,\rho}&[t^4]G_{\lambda,\rho}\\ \hline
 (1,1)&(1,1)&-20&-412&1683\\
 (1,1)&(2)&8&-218&695\\
 (2)&(1,1)&40&-26&12\\
 (2)&(2)&-16&-4&-25
 \end{array}
\]
For example the first row uses
$(1-t)^{12}(1-t^2)^{-16}(1-t^4)^4$.
The weighted sums are $5520$ and $-27220$.
At charge five~\eqref{arith7} gives $512(\binom53+\binom51)=7680$,
and the first wall gives zero change. The cubic coefficient of
$R_{C,\Sigma}^{(2)}$ for a hyperelliptic curve is $4\cdot8\cdot7\cdot6=1344$.
Thus at the endpoint
\[
 d_5^{\rm nonhyp}=7680-32\cdot5520=-168960,\qquad
 d_5^{\rm hyp}=7680-32(5520+1344)=-211968 .
\]

For charge six choose $\Sigma_i$ to be the smooth projective model
of $y^2=\prod_{a\in S_i\setminus\{\infty\}}(x-a)$ with
\[
 S_0=\{\infty,0,1,3,4,9,10,12\},\qquad
 S_1=\{\infty,0,1,2,5,6,13,14\}.
\]
These are genus-three double covers, with the eighth branch at infinity.
On the square elliptic curve use the pencil $|2[0]|$, the quotient by
inversion. Multiplication by $i$ descends to a nonidentity involution
of the pencil line fixing the image of $0$. It fixes one more branch
value and exchanges the remaining two. Sending the fixed values to
$0,\infty$ and one exchanged value to $1$ gives
$S_C=\{\infty,0,1,-1\}$.

Here is a short check of the match counts. For four ordered real
values $a<b<c<d$ use the cross ratio
$(c-a)(d-b)/((d-a)(c-b))$, with its limit for $d=\infty$.
It exceeds one, so of the three cross ratios $-1,1/2,2$ of $S_C$
only $2$ works. For $d=\infty$ we need $a+c=2b$. The only triple
is $(0,1,2)$ in $S_1$. For finite $d$ put $r=b-a$, $s=c-b$.
Test the increasing triples with $r>s$ and keep the integral candidates
\[
 d=c+\frac{s(r+s)}{r-s}
\]
up to the largest finite value in the set. They are $6,7$ for $S_0$
and $8$ for $S_1$, all absent. Each matching unordered quadruple gives
$24/3=8$ isomorphisms, since the permutations act transitively on
the three cross ratios and a prescribed ordered triple has a unique
projective map. Thus $m_0=0$ and $m_1=8$.

The initial coefficient at charge six is $-21248/3$ and the first
wall adds $1536$. The quartic coefficient of $R^{(2)}_{C,\Sigma_i}$
is $1344(3-16)+m_i$. Formula~\eqref{detecttotal} therefore gives
\[
 \begin{aligned}
 d_6(\Sigma_i)&=-21248/3+1536-32\big(-27220-17472+m_i\big),\\
 d_6(\Sigma_0)&=4273792/3,\qquad d_6(\Sigma_1)=4273024/3 .
 \end{aligned}
\]
The second value is lower by $256$ at the same genus, charge and direction.

\section{Finite translations and derived fixed points}\label{finite}

A translation can fix a point of the coarse moduli scheme even if it has no determinant-preserving lift of the same order. From now on $\Gamma\le C[k]$ is a translation subgroup. Its full group of lifts at a fixed point $z$ is denoted by $G_z$. We keep the lifts and track the central extension through descent. The obstruction disappears for odd-order subgroups.

\subsection{Odd-order stabilizers and denominators}\label{odd7}

There are two different finite groups in the normalized counts. The scalar centre fixes every stable object. A translation in $C[k]$ can also fix an isomorphism class. We identify the odd-order part of the latter phenomenon and use it to explain denominators in~\eqref{sum7}.

Fix $r=2$, $g\ge2$, $k>0$ and $0<\beta\le1$. Write $\mathfrak Y_k(C,\beta,a_*)$ for the stack before scalar rigidification of the slice $Y_{\rm H}$ in~\eqref{pairfibre}. Thus a trivialization of the determinant of the bundle is part of the data, and $a_*$ fixes a point of the Picard scheme, with no trivialization of the determinant of cohomology. Let $\Gamma\subset C[k]$ have odd order $m$, put $\bar C=C/\Gamma$ and let $\pi:C\to\bar C$ be the quotient. Write $\Pi=\pi\times\id_\Sigma$. Use the product degree $\bar a+(\beta/m)\bar b$ downstairs, where $\bar a,\bar b$ are the degrees along $\bar C,\Sigma$, respectively.

\begin{prop}\label{oddprop7}
Let $Y_{\rm H}^\Gamma$ be the fixed subscheme of the rigidified slice. It is empty unless $m\mid k$. When $m\mid k$, pullback gives an equivalence of classical stacks
\begin{equation}\label{desc7}
 \coprod_{\pi^*\bar a_*=a_*}
 \mathfrak Y_{k/m}(\bar C,\beta/m,\bar a_*)
 \ \simeq\
 \mathfrak Y_k(C,\beta,a_*)\times_{Y_{\rm H}}Y_{\rm H}^\Gamma .
\end{equation}
The union has $m$ indices in $\operatorname{Pic}^{k/m}(\bar C)$. The equivalence restricts to the zero field. After rigidification it identifies the disjoint union of the corresponding schemes with the fixed subscheme.
\end{prop}
\begin{proof}
First consider a geometric point fixed after rigidification. Determinant-preserving lifts of translations to the pair form a central extension of $\Gamma$ by $\mu_2$, by simplicity. Each element of odd order $d$ has a unique lift whose $d$-th power is the identity, since changing the sign changes that power. Commutators lie in the central kernel and their $d$-th powers are trivial by taking the commutator with the $d$-th power of a lift. Thus all lifts commute and the odd-order lifts form the unique splitting.

The same argument works in families. The stable determinant stack over the rigidified space is a $\mu_2$-gerbe. Indeed local universal families exist \'etale locally, and two local lifts of the same moduli map differ by a line on the base with a square trivialization, by simplicity and the determinant. Over a test mapping to the fixed subscheme the translated family is therefore locally isomorphic to the given family, with determinant-preserving isomorphisms a $\mu_2$-torsor. The power condition chooses a unique section locally, and these sections glue and satisfy the group law by the preceding argument. All arrows respect this canonical linearization. Effective descent along the finite \'etale torsor $\Pi$ now gives a pair downstairs, including the determinant trivialization, since $\Pi^*K_{\bar C\times\Sigma}=K_Z$. It follows that $m\mid k$.

Stability descends since the degree of a pulled-back line is $m\bar a+\beta\bar b$. We check that it also ascends. For a stable pair downstairs suppose the pullback admits a saturated invariant line of nonnegative slope. Two distinct such lines are generically independent. Their determinant maps nontrivially to $\mathcal O_Z$, so both slopes must be zero and the map is an isomorphism by ampleness. The bundle then splits as their sum. The summands cannot be isomorphic, since their product is trivial and that would give $k=0$. Any further nonnegative line would project isomorphically to one summand by the same degree argument and could not map nontrivially to the other. There are thus at most two such lines. An odd-order group preserves each one, so a nonnegative invariant line descends, contradicting stability.

Finally flat base change gives $a(\Pi^*\bar E)=\pi^*a(\bar E)$. This isogeny on the Picard torsors has degree $m$ since its linear part is dual to $\pi$. The possible values downstairs split the parameter base into open and closed pieces. Pullback and the canonical descent are inverse, also over nonreduced tests. The scalar groups correspond identically, giving the assertion after rigidification.
\end{proof}

\paragraph{Deformations.}
At a descended pair the trace-free complex~\eqref{twoterm7} is pulled back from the corresponding complex downstairs. Thus before imposing $a_*$ there is a natural quasi-isomorphism
\[
 R\Gamma(\bar C\times\Sigma,\mathcal C_{\bar z})[1]
 \simeq \big(R\Gamma(Z,\mathcal C_z)[1]\big)^\Gamma .
\]
Indeed finite pushforward is exact and averaging projects $\Pi_*\mathcal O_Z$ onto the structure sheaf. The differential of the determinant coordinate is compatible by base change and the differential of $\pi^*$ on Picard varieties is invertible. Thus the identification persists on the homotopy fibres of these differentials. This calculation compares the natural deformation complexes. Equation~\eqref{desc7} concerns classical stacks and does not require a global comparison of derived enhancements.

For example, let $k=2p_0$ for an odd prime $p_0$, and take $g\ge3$. For each of the $p_0+1$ subgroups $\Gamma$ of order $p_0$ the downstairs charge is two and $\beta/p_0<1$. Proposition~\ref{oddprop7} and the charge-two formula give
\begin{equation}\label{primefix7}
 \chi_c(Y_{\rm H}^\Gamma)=\chi_c(Y_0^\Gamma)=-16p_0\delta n .
\end{equation}
This uses the first interval on $\bar C$, valid for any elliptic curve. Distinct such fixed loci are disjoint, since the subgroup they generate has order $p_0^2$ which does not divide $2p_0$. Every point outside their union has trivial stabilizer under $C[p_0]$. On the union, scaling localization and Proposition~\ref{signall7} compute the ambient weighted contribution from the same ordinary Euler characteristics. Including the central weight, the union contributes
\[
 \frac{p_0+1}{2(2p_0)^2}(-16p_0\delta n)
       =-2\delta n\frac{p_0+1}{p_0}
\]
to both integrals. The remaining Euler characteristic is divisible by $p_0^2$ by the free action. Hence for every $p_0\nmid n$ the reduced denominator of either normalized integral is divisible by $p_0$, even away from the first interval. For example, in genus three at charge six with $\sqrt N>3$, formula~\eqref{sum7} gives $-21248/3$. The three-primary denominator is accounted for by the order-three fixed loci.

There is also a uniform sign for $g\ge3$ when $0<\beta<2/k$ and $k\ge2$. Define
\[
 c_l=\sum_{t=1}^{\lfloor l/2\rfloor}\binom{n+1}{l-2t}
     =\sum_{i=0}^{l-2}\binom ni.
\]
The equality follows by expanding $x^2(1+x)^{n+1}/(1-x^2)$. Thus $c_l$ is nondecreasing, positive for $l\ge2$ and constant from $l=n+2$ on. By~\eqref{sum7},
\[
 -\frac{k\,d_k}{2\delta n}
   =\sum_{l\mid k}(-1)^l l c_l .
\]
For odd $k$ the right hand side is strictly negative. For even $k$, pair every odd divisor $l$ with $2l$. Each pair has strictly positive sum and all remaining terms are positive. Consequently $d_k$ is positive for odd charge and negative for even charge in this interval. This sign uses the normalization~\eqref{weights6}. The endpoint in genus three and charge four shows why the interval matters.

\subsection{Extensions and descent for arbitrary subgroups}\label{even8}

We continue with $g\ge2$, $r=2$, $k>0$, one orbit label and $0<\beta\le1$. For a finite subgroup $\Gamma\subset C[k]$ put
\[
 m=|\Gamma|,\qquad \bar C=C/\Gamma,\qquad
 R=\ker(\pi^*:\operatorname{Pic}^0\bar C\to\operatorname{Pic}^0 C)
       =\operatorname{Hom}(\Gamma,\C^*),\qquad S=R[2].
\]
Here $\pi:C\to\bar C$ is the quotient, $\Pi=\pi\times\id_\Sigma$, and the character identification is descent of the trivial line. We distinguish two moduli problems. In the first, an isomorphism class of pairs is fixed by translations. In the second, a pair comes with a compatible family of determinant-preserving lifts of the translations. When $m$ is even, a class in the first problem may have no such lifts satisfying the group law.

The scalar obstruction for a simple object and the freedom to change a linearization by a character are familiar in equivariant moduli~\cite[\S1.4, Lemma~1]{Ploog}. Beckmann and Oberdieck~\cite[Lemma~2.6 and Examples~3.14--3.15]{BO} illustrate the distinction on elliptic curves, including the obstruction for a degree-two line under the full two-torsion group. Here we retain the determinant trivialization. The obstruction then records powers of lifts as well as commutators. We will use a line with an obstruction of its own to describe the fixed classes even when the lifts do not commute.

Write $\mathfrak Y=\mathfrak Y_k(C,\beta,a_*)$ and $Y=Y_{\rm H}$ as in Section~\ref{odd7}, and consider
\begin{equation}\label{pullgerbe8}
 \mathfrak F_\Gamma=\mathfrak Y\times_Y Y^\Gamma .
\end{equation}
For an object $z$ of this stack the lifts of the translations form an extension
\[
 1\longrightarrow\mu_2\longrightarrow G_z\longrightarrow\Gamma\longrightarrow1 .
\]
Over a test scheme the fibre over $\gamma$ is the torsor of determinant-preserving isomorphisms $t_\gamma^*z\to z$. Multiplication is $(\gamma,u)(\gamma',u')=(\gamma+\gamma',u\circ t_\gamma^*u')$. This is a finite \'etale group over the test, including over nonreduced bases, by the gerbe description in Section~\ref{odd7}. By type we mean the extension up to isomorphisms inducing the identity on both end groups. Types are locally constant. The commutator is an alternating pairing on $\Gamma/2\Gamma$ with values in $\mu_2$. Denote the trivial pairing by $\epsilon=0$. The only other possibility, denoted by $\epsilon=1$, occurs when $C[2]\subseteq\Gamma$, since $\Gamma$ has at most two generators.

For $\epsilon=0$ put $H=\mathcal O_C$. For $\epsilon=1$ choose any line $H$ of degree $m/2$ on $C$. Choose a line $D$ on $\bar C$ with $\pi^*D\simeq H^2$, so $\deg D=\epsilon$. We use the same letters for pullbacks from the elliptic factors. Define $G_D$ to consist of lifts of translations to $H$ whose induced maps on the tensor square $H^2$ are the canonical descent maps for $\pi^*D$. Fixing an identification $\pi^*D\simeq H^2$ does not affect this group, since any two such identifications differ by a constant scalar.

\begin{lemma}\label{ext8}
For each available $\epsilon$, the $G_D$ give all extension types with that commutator. Their types are indexed by the roots $D$ modulo tensoring by $R^2$. There are $|S|$ types, and each has automorphism group $S$ as an extension. Only $\epsilon=0$ with $D\in R^2$ gives the split extension.
\end{lemma}
\begin{proof}
In the second case write $\Gamma\simeq\Z/a\oplus\Z/b$ with $a\mid b$ and $a$ even. Then $b\mid m/2$, so all the translations preserve the class of $H$. Each lift to $H$ can be adjusted by a scalar to satisfy the condition on $H^2$, leaving two choices. If the lifts commuted, choose lifts of the cyclic generators and multiply them by scalars to make their powers one. This would linearize $H$ and force $m\mid\deg H$ by descent. Thus $G_D$ has nontrivial commutator. For $H=\mathcal O_C$ all lifts commute.

Fix lifts of the cyclic generators. Besides the commutator, the extension is determined by the powers of these lifts at their respective orders. For an odd order the sign can be changed by changing the lift. For an even order the sign is intrinsic. These data suffice by writing each element in ordered powers times a central sign and commuting the generators to multiply. Changing $D$ by the line of a character multiplies the prescribed square maps by that character, up to the convention of taking inverses. At a generator of even order $d$ the resulting change of the $d$-th power is the character value raised to $d/2$. These signs vary independently, and the common kernel is $R^2$. Finally two identifications of extensions differ by a homomorphism to $\mu_2$, proving the assertions.
\end{proof}

Suppose $m\mid k$ and set $j=k/m$, $\tau=\beta/m$. Write $\mathfrak X_j(D,A)$ for the stack of locally free stable pairs $(F,\Psi)$ on $\bar C\times\Sigma$ with
\begin{equation}\label{down8}
 \det F\simeq D,\qquad c_2(F)[\bar C\times\Sigma]=j,\qquad
 \tr\Psi=0,\qquad a(F)=(\det Rp_{\bar C*}F)^{-1}=A .
\end{equation}
The first isomorphism is specified. The last equality is in the Picard scheme. The field is canonical-line-valued and stability uses the product degree $\bar a+\tau\bar b$. The determinant $D$ has degree $\epsilon$ on $\bar C$ and $A$ has degree $j+(g-1)\epsilon$, by Riemann--Roch. Write $X_j(D,A)$ for the scalar rigidification. The construction in Section~\ref{pairnum} applies here as well. For instance at equality of slopes the class $2c_1(L)-c_1(F)$ of an invariant line $L$ has square at least $-4j$, by taking the length in the quotient. The same Hodge index argument gives the requisite finite walls.

\begin{lemma}\label{ascend8}
For $j>0$, stability of the pair in~\eqref{down8} is equivalent to stability of its pullback, or of that pullback tensored by $H^{-1}$, at degree $a+\beta b$.
\end{lemma}
\begin{proof}
Pullback multiplies degrees by $m$ and a line twist preserves slope differences. A destabilizing line below would pull back to one above. Conversely take a saturated invariant line of slope at least that of the pullback. If all translations in $\Gamma$ preserve the line it descends. Otherwise take a distinct translate. The two lines are generically independent by saturation. Their determinant maps nontrivially to the determinant of the pullback, so both have the mean slope and this map has no zero divisor by ampleness. Thus the pullback splits into two lines. Since translations act trivially on cohomology, the two first Chern classes coincide. This implies $4c_2-c_1^2=0$, whereas its integral is $4mj$. This is the two-line case of the mechanism for Galois pullback in~\cite[Lemma~2.13]{PW}, with the argument here valid directly for the real product class.
\end{proof}

\begin{prop}\label{class8}
If $m\nmid k$ then $Y^\Gamma$ is empty. Otherwise let $\mathfrak F_{\Gamma,D}$ denote the part of~\eqref{pullgerbe8} with type $G_D$. For one representative $D$ of each type there is an equivalence
\begin{equation}\label{descent8}
 \mathfrak F_{\Gamma,D}\simeq
 \left[\left(\coprod_{\pi^* A=a_*H^n}\mathfrak X_j(D,A)\right)\Big/S\right],
 \qquad n=2g-2 .
\end{equation}
Here $S$ acts by tensoring with the corresponding lines on $\bar C$. It preserves each $A$ and acts freely on the rigidified schemes. Replacing both stacks by their scalar rigidifications gives the corresponding isomorphism of schemes.
\end{prop}
\begin{proof}
Mark $z$ by an isomorphism of extensions $G_D\to G_z$. The markings form an $S$-torsor by Lemma~\ref{ext8}. The diagonal action on $E\otimes H$ factors through $\Gamma$ since the two central signs cancel. The determinant is $\pi^*D$ with its specified descent. Effective descent therefore gives a pair $(F,\Psi)$ with specified determinant $D$ on the product downstairs. The twist leaves the second Chern number unchanged since $c_1(E)=0$ and $c_1(H)^2=0$. It follows that $m\mid k$. By base change and the projection formula,
\[
 \pi^*a(F)=a(E\otimes H)=a_*H^n ,
\]
because the Euler characteristic along $\Sigma$ is $-n$. The $m$ solutions $A$ give open and closed pieces since $\pi^*$ on these Picard torsors is finite \'etale of degree $m$.

Conversely pull back $F$ and tensor by $H^{-1}$. The specified determinant and the chosen identification of $\pi^*D$ with $H^2$ give the determinant trivialization. Acting on the pullback by its descent maps and on $H^{-1}$ by the inverse-dual lifts $(u^{-1})^\vee$ for $u\in G_D$ gives a marking. These constructions are inverse by descent and Lemma~\ref{ascend8}. They apply to families, since the marking torsor and the two determinant conditions commute with base change. A change of marking twists $F$ by a character line $B\in S$, with the canonical trivialization of $B^2$ given by the character construction. This fixes $A$ since $B^n=\mathcal O$. Descent of the marked stack along the torsor proves~\eqref{descent8}.

If tensoring by $B$ fixes a geometric point of the rigidification, an isomorphism pulls back to an automorphism using the character trivialization upstairs. By simplicity it is scalar. A nonzero scalar cannot intertwine the original descent and one changed by a nontrivial character. Hence the action is free after rigidification. The residual scalar groups agree, proving the last assertion.
\end{proof}

\paragraph{Euler characteristics of the types.}
For fixed $\epsilon,j,\bar C,\tau$ the rigidified schemes in~\eqref{down8} have the same Euler characteristic for all $D,A$. Indeed translation by $x$ and tensoring by a flat line $B$ change the two labels, in additive Picard coordinates, by the matrix
\[
 \begin{pmatrix}-\epsilon&2\\-j-(g-1)\epsilon&n\end{pmatrix}
 \binom{x}{B}.
\]
Its determinant is $2j$, so the changes are transitive. Write $U_\epsilon(\bar C,j,\tau)=\chi_c(X_j(D,A))$, suppressing $\Sigma$. Suppose $m\mid k$. For each available commutator $\epsilon$ let $Y^\Gamma_{(\epsilon)}$ be the union of all type strata $Y^\Gamma_D$ with this commutator. Here $\epsilon=1$ is available only for $C[2]\subseteq\Gamma$. The parentheses distinguish the commuting locus $Y^\Gamma_{(0)}$ from $Y_0^\Gamma$, the fixed locus in the zero-field slice. Then
\begin{equation}\label{types8}
 \chi_c(Y^\Gamma_D)=\frac{m}{|S|}U_\epsilon(\bar C,j,\tau),\qquad
 \chi_c(Y^\Gamma_{(\epsilon)})=m U_\epsilon(\bar C,j,\tau).
\end{equation}
In particular $U_0=2j^2 e_j(\bar C,\Sigma,\tau)$ with the conventions of~\eqref{weights6}. The types are invariant under field scaling, hence the same values compute the integrals with weight $-\nu_Y$ by Proposition~\ref{signall7}. This uses the ambient function on $Y$ throughout.

\subsection{Homotopy fixed points before and after moment reduction}\label{fixedder8}\label{fixed9}

We now lift~\eqref{descent8} from the classical determinant stacks to derived stacks. We first describe homotopy fixed points of the determinant fibre and then remove the excess odd direction of~\eqref{excess9}.

Use the derived affine tests and the rigidified Picard functor of Section~\ref{picconventions}. For a finite group $G$ acting on a stack $X$ write $X^{hG}$ for the limit over $BG$.

Write $\mathbf M$ for the following enhancement of $\mathfrak Y$. Take a rank-two vector bundle on $Z\times T$ with a specified identification of its determinant with the prescribed line. The field is a section in the space associated to
\[
 R\Gamma(Z\times T,\operatorname{End}_0 E\otimes K_Z).
\]
Thus we use the full mapping space from the structure sheaf, keeping all homotopies. Impose stability and the Chern numbers on geometric fibres and take the fibre of the inverse determinant of cohomology at $a_*$ in the rigidified Picard space of $C$. Use the same construction downstairs, written $\mathbf M_j(D,A')$ for the labels in~\eqref{down8}, with $A'$ denoting the second label. In this subsection $\mathbf Y$ denotes the rigidification of $\mathbf M$ by the central $\mu_2$. Concretely it is the stack quotient by $B\mu_2$ acting by tensoring with lines from the test equipped with a square trivialization. The map $\mathbf M\to\mathbf Y$ is a $B\mu_2$-torsor and its classical restriction is precisely the gerbe used in~\eqref{pullgerbe8}.

For a stack $\mathbf B$ of the pairs just defined let $\mathbf X$ denote its scalar rigidification. There is a Cartesian square of spaces
\begin{equation}\label{gerbe8}
 \begin{matrix}
 \mathbf B(T)&\longrightarrow&\mathbf B(T_0)\\
 \downarrow&&\downarrow\\
 \mathbf X(T)&\longrightarrow&\mathbf X(T_0).
 \end{matrix}
\end{equation}
Indeed, over an object of $\mathbf X$ the stack of lifts is a $\mu_2$-gerbe. \'Etale locally trivialize it. The assertion reduces to the equivalence on $\mu_2$-torsors, since finite \'etale algebras lift uniquely up to contractible choice across the Postnikov steps. Equivalently, in local \'etale presentations the invertible Jacobian solves the lifting equations at every square-zero step. These local equivalences glue by descent. In particular the higher infinitesimal information on the two sides of the gerbe is the same.

\begin{lemma}\label{inflate8}
Let $G\to\Gamma$ be a surjection of finite groups, and suppose $G$ acts on such a $\mathbf X$ through $\Gamma$ by translations preserving its labels. Then inflation is an equivalence
\[
 \mathbf X^{h\Gamma}\ \longrightarrow\ \mathbf X^{hG}.
\]
\end{lemma}
\begin{proof}
On ordinary affine tests $\mathbf X$ is a sheaf of sets and the assertion is immediate. We give the lifting argument to avoid applying this observation to an automorphism stack. Across a square-zero Postnikov step with ideal $I$ the lifts of a point are the paths from an obstruction to zero in the space of its deformation complex tensored with $I$ and shifted by one. For these pairs the complex before the last determinant condition is
\[
 R\Gamma(Z\times T_{\rm old},
 [\operatorname{End}_0 E\to\operatorname{End}_0 E\otimes K_Z])[1]
\]
with the bracket differential of~\eqref{twoterm7}. For the slice take the fibre of the differential to the Picard tangent. In the displayed formula tensor with the ideal over the old base when forming the lifting problem.

To see this obstruction description, lift transition matrices and the local field on an affine cover. For the determinant use frames adapted to the prescribed line. Errors in the cocycle and in intertwining the local fields lie in the additive ideal and form total degree two in the unshifted complex. Corrections change the errors by a total differential, with infinitesimal conjugation acting by the bracket. Taking the totalization with the internal differential of the ideal gives the same description with all higher homotopies. Equivalently a Postnikov extension is the pullback of two sections of the split extension by $I[1]$. On the split extension the linearized frame and section equations give the indicated complex with coefficients in $I[1]$. A lift identifies the two sections. This pullback calculation can be made in local frames, where matrices and section spaces preserve these pullbacks, and then descended. Taking the fibre of the inverse determinant coordinate adds its differential. At complex points this is minus the trace after pushforward and projection to the rigidified Picard tangent, by~\cite[Proposition~3.2]{STV}. For a rigidified object the endomorphism complex is obtained from local lifts, since scalar changes act trivially on it. By~\eqref{gerbe8} rigidification has no effect on the calculation.

For an equivariant old point take homotopy fixed points of this path diagram. Inflation on the linear terms is a quasi-isomorphism. In characteristic zero averaging computes derived invariants by ordinary invariants, and the additional kernel acts trivially on the inflated terms. Thus the obstruction paths, including the case of an empty space, agree for the two groups. Induction proves the assertion on bounded tests. Taking limits proves it with our convention on general tests.
\end{proof}

For the type $G_D$ use the classical extension of the object on $T_0$. Denote the corresponding open and closed part of $\mathbf Y^{h\Gamma}$ by $(\mathbf Y^{h\Gamma})_D$.

\begin{prop}\label{derivedprop8}
In the notation of Proposition~\ref{class8}, for $m\mid k$ there is an equivalence of derived stacks
\begin{equation}\label{derived8}
 \mathbf M\times_{\mathbf Y}(\mathbf Y^{h\Gamma})_D
 \ \simeq\
 \left[\left(\coprod_{\pi^*A'=a_*H^n}\mathbf M_j(D,A')\right)\Big/S\right].
\end{equation}
It restricts to~\eqref{descent8}. When $m\nmid k$ the homotopy fixed stack of $\mathbf Y$ is empty.
\end{prop}
\begin{proof}
Let $\mathbf M'$ be the stack on the original surface with determinant $\pi^*D$ carrying its canonical descent action, second coordinate $a_*H^n$, charge $k$ and the same polarization. Write $\mathbf Y'$ for its rigidification. Tensoring by $H$ gives a $G_D$-equivariant equivalence
$\mathbf M\simeq\mathbf M'$ when both actions on the stacks are pulled back from translations by $\Gamma$. The equivariance maps use the individual lifts on $H$, whose tensor squares give exactly the prescribed action on the determinant. Their composition law holds in $G_D$. This equivalence passes to the rigidifications. Applying Lemma~\ref{inflate8} to both of them gives
\begin{equation}\label{twist8}
 \mathbf Y^{h\Gamma}\simeq\mathbf Y^{hG_D}
 \simeq(\mathbf Y')^{hG_D}\simeq(\mathbf Y')^{h\Gamma}.
\end{equation}
The comparison respects evaluation without the actions, using the same twist. No inflation equivalence for $\mathbf M$ is used.

On the left of~\eqref{derived8}, choose in addition a marking of the classical object on $T_0$ by $G_D$. By~\eqref{gerbe8} this marked space is the pullback over $Y(T_0)^\Gamma$ of the classical marked space along $\mathbf Y(T)^{h\Gamma}\to Y(T_0)^\Gamma$. By the classical diagonal construction a marking is exactly a genuine $\Gamma$-linearization of the twisted classical pair with its prescribed determinant. Indeed twisting the other way recovers a lift for each element of $G_D$. The underlying rigidified fixed point changes by the classical part of~\eqref{twist8}. Thus the marked space is
\[
 (\mathbf Y'(T))^{h\Gamma}
 \times_{(\mathbf Y'(T_0))^{h\Gamma}}
 (\mathbf M'(T_0))^{h\Gamma}
 \ \simeq\ (\mathbf M'(T))^{h\Gamma},
\]
by taking the limit of~\eqref{gerbe8} for the primed stacks.

Descent along $\Pi$ identifies the last space with the indicated union of downstairs pair spaces. In fact the \v Cech nerve of the torsor is the action nerve, and vector bundles, their determinant identifications and section spaces satisfy \'etale descent. Stability is tested on geometric points by Lemma~\ref{ascend8}. For the last coordinate one must impose the fibre of $\pi^*$ on Picard spaces. The comparison from the Picard space downstairs to the homotopy fixed Picard space upstairs has differential the pullback on $H^1(\mathcal O)$, an isomorphism onto invariants by averaging. On ordinary points it is the usual pullback of classes. Hence its fibre at the prescribed fixed class is the same finite set of roots on all Postnikov steps. This keeps the determinant of cohomology as a Picard class throughout. Finally changing the marking acts by the character line in $S$, since multiplication of descent maps by central signs is canonically trivial after rigidification, and on the ordinary test it is the change of marking. The Cartesian square~\eqref{gerbe8} after taking fixed points identifies these actions also on derived tests. Quotienting by the torsor of markings proves~\eqref{derived8}. Emptiness follows already on classical points.
\end{proof}

In contrast, $\mathbf M^{h\Gamma}$ itself parametrizes genuine determinant-preserving linearizations. Its image in the rigidified fixed locus has split type only. At a noncommuting type~\eqref{derived8} can be nonempty even though no such linearization exists.

\paragraph{Moment reduction on the fixed locus.}
We can now remove the excess direction of~\eqref{excess9} from both sides of Proposition~\ref{derivedprop8}. The point requiring care is the degree-one determinant downstairs. Ordinary translation on $\bar C$ need not preserve that determinant.

Use the algebraic conventions above, with $g\ge2$, $r=2$, $0<\beta\le1$ and $m=|\Gamma|$ dividing $k$. The splitting of Proposition~\ref{split9} works at any such $\beta$ since translation preserves the degree. Put $j=k/m$, $n=2g-2$ and $S=(\ker\pi^*)[2]$ on degree-zero lines. For the type represented by $D$ of degree $\epsilon$ write $\mathbf B_j(D)$ for the bundle stack on $\bar C\times\Sigma$ of charge $j$ with determinant identified with $D$. Write $a'$ for its inverse determinant of cohomology along $\Sigma$ and put
\[
 \mathbf D_j(D,A')=\mathbf B_j(D)\times_{a',\operatorname{Pic}^{j+(g-1)\epsilon}(\bar C)}\{A'\},
 \qquad
 \mathbf U_j(D,A')=\big(T^*[-1]\mathbf D_j(D,A')\big)^s.
\]
Here the degree parameter is $\beta/m$. Let $\mathbf X$ be the scalar rigidification of $\mathbf U$. Label the parts of $\mathbf X^{h\Gamma}$ by the classical extension type, as for $\mathbf Y^{h\Gamma}$.

\begin{prop}\label{fixedred9}
There is a natural equivalence for each type
\begin{equation}\label{fixedspan9}
 \mathbf U\times_{\mathbf X}(\mathbf X^{h\Gamma})_D
 \ \simeq\
 \left[\left(\coprod_{\pi^*A'=a_*H^n}\mathbf U_j(D,A')\right)\Big/S\right].
\end{equation}
The primitive pulled back from $\mathbf U$ corresponds to $m$ times the downstairs cotangent primitive. Both use unaveraged Serre trace. The closed derivatives satisfy the same formula.
\end{prop}
\begin{proof}
We first split the tangent complex of the bundle stack with prescribed determinant downstairs.

\paragraph{The corrected infinitesimal action.}
Write $\bar{\mathfrak c}=\operatorname{Lie}\bar C$. For the universal first-order displacement $s$ at zero of $\bar C$ choose a line $L_s$ with
\[
 L_s^2\simeq D\otimes(t_s^*D)^{-1},\qquad L_0\simeq\mathcal O ,
\]
with the identity square at zero. The marked square root exists uniquely up to unique marked isomorphism. On transition functions reducing to one, squaring acts on increments by multiplication by two. The same calculation on changes of frame proves uniqueness and compatibility with pullback. Thus
$F\mapsto t_s^*F\otimes L_s$ gives a map $\bar{\mathfrak c}\otimes\mathcal O\to\mathbb T_{\mathbf B_j(D)}$ with the given determinant identification. Only first-order translations are needed.

The virtual rank for pushforward along $\Sigma$ is $-n$. In additive Picard coordinates the variation of $a'$ is consequently
\begin{equation}\label{correct9}
 -\big(j+(g-1)\epsilon\big)s+n\,\epsilon s/2=-j s.
\end{equation}
Indeed the translation of the degree-$\epsilon$ determinant gives $[L_s]=\epsilon s/2$, and the inverse determinant contributes the positive exponent $n$. Since $j>0$, this splits the tangent triangle over the fibre of $a'$. Dualizing and taking sections of the shift gives
\begin{equation}\label{downsplit9}
 \mathbf M_j(D,A')\simeq
      \bar{\mathfrak c}^{\,\vee}[-1]\times\mathbf U_j(D,A') ,
\end{equation}
with linear stack notation for the first factor. The ambient shifted cotangent over the bundle stack is the pair stack by the same trace-free duality as in~\eqref{basecot9}. The first coordinate in~\eqref{downsplit9} evaluates the field on the corrected tangent vector, before rescaling by the inverse of~\eqref{correct9}. Restriction to variations along the fibre gives the other covector. Stability again depends only on geometric points. The splitting commutes with tensoring by a character line $B$ of order dividing two. Indeed $t_s^*B\otimes B^{-1}$ with its square and marking is canonically trivial by the marked root argument. These identifications respect products by uniqueness.

\paragraph{The two covectors.}
On the cover by markings in the proof of Proposition~\ref{derivedprop8} the map forgetting the fixed structure takes the downstairs bundle $F$ to $\Pi^*F\otimes H^{-1}$, and the field to its pullback. For a first-order displacement $y$ upstairs set $s=\pi(y)$. There is a marked isomorphism
\[
 \pi^*L_s\simeq H\otimes(t_y^*H)^{-1}
\]
since the squares agree by $\pi^*D\simeq H^2$. Thus the corrected variation downstairs gives exactly ordinary translation upstairs. On arbitrary variations the map of trace-free endomorphisms is pullback, since the twisting line is fixed. Pairing a pulled back field and variation by the Serre trace multiplies the pairing by $m$. Indeed the trace along the finite \'etale cover composed with pullback is multiplication by $m$, compatibly with base change. With $\xi,\bar\xi$ the two covector coordinates, we obtain
\begin{equation}\label{factor9}
 \xi=m(\dd\pi)^*\bar\xi,\qquad
 \lambda_{\rm up}|_{\rm marked}=m\,\lambda_{\rm down}|_{\rm marked}.
\end{equation}
The latter denotes the pullback identity for the ambient pair primitives, evaluated on variations of the marked family. Both identities are compatible with the character action. In particular the first is an invertible linear change of odd coordinate.

\paragraph{Taking the fibre.}
In~\eqref{excess9} the finite translation group acts trivially on $V$. The splitting is also compatible with the scalar gerbe since tensoring by a line from the test leaves the adjoint complex and the translation variation unchanged. Consequently $\mathbf Y\simeq V\times\mathbf X$ equivariantly. The map $V\to V^{h\Gamma}$ is an equivalence by averaging the group cochains with values in the linear complex on each test. Thus the fibre at $\xi=0$ of the left hand side of~\eqref{derived8} is exactly the left hand side of~\eqref{fixedspan9}. On the right, base change of the finite quotient commutes with this fibre. Equations~\eqref{downsplit9} and~\eqref{factor9} identify it with the claimed quotient. The ambient primitive restricts on each side to evaluation on the bundle variations tangent to the determinant fibre. These are the cotangent primitives of the two reduced stacks. Restricting the second identity of~\eqref{factor9} and descending gives the result.
\end{proof}

In particular, for $\Gamma=C[2]$ and $k=4$ the noncommuting types use $j=1$ and $\epsilon=1$. The coefficient in~\eqref{correct9} is then $-1$, independent of $g$, and the trace factor in~\eqref{factor9} is four. This describes the homotopy fixed locus after scalar rigidification, with the gerbe pulled back. Genuine determinant-preserving linearizations on the original bundle still require a split extension. We have used no real gauge equation for the degree-one determinant downstairs.

\section{Exact stabilizers and the coarse quotient}\label{coarseorbits}

The fixed locus for a subgroup includes points with larger stabilizers. To recover the contribution from a single stabilizer we first compute the missing degree-one term, then separate the extension types and finally count the translation orbits.

\subsection{The degree-one determinant contribution}\label{degreeone8}

Continue with $r=2$, $g\ge2$ and product degree $a+\beta b$ with $0<\beta\le1$. Descent for noncommuting lifts leaves a degree-one determinant on the quotient elliptic curve.

Let $\bar C$ be any elliptic curve, $D$ a line of degree one on it, and $j\ge1$. On $\bar C\times\Sigma$ take the slice~\eqref{down8} at product degree $\bar a+\tau\bar b$. Recall that $n=2g-2$ and $\delta=2^{2g}$.

\begin{prop}\label{oddvalue8}
If $0<\tau<1/(2j)$, then
\begin{equation}\label{oddformula8}
 U_1(\bar C,j,\tau)=-4\delta n j^2
                      \sum_{\substack{h\mid j\\h\ {\rm odd}}}\frac1h .
\end{equation}
The same formula holds for the Euler characteristic of the zero-field locus. In particular it applies to every noncommuting part of a fixed locus in the first interval $0<\beta<2/k$.
\end{prop}
\begin{proof}
A saturated line $L\subset F$ of degrees $(a,b)=(d_{\bar C}(L),d_\Sigma(L))$ has quotient $I_W D L^{-1}$. By~\eqref{mixed6} the charge is
\begin{equation}\label{oneineq8}
 j=-(2a-1)b+2\deg\gamma+|W|.
\end{equation}
The slope inequality is $a-\tfrac12+\tau b<0$. For $a\ge1$ this inequality would imply $-(2a-1)b>(2a-1)^2/(2\tau)>j$. For $a\le0$ its failure would give $-(2a-1)b\ge(2a-1)^2/(2\tau)>j$. Thus bundle stability is equivalent to stability on the generic elliptic fibre. Indeed an unstable generic fibre has its unique maximal line and this extends by saturation. At a nonzero scaling fixed pair the argument of~\eqref{fixed6} gives a split bundle with a nonzero section of $K_Z L^2 D^{-1}$, using here the canonical line of the downstairs surface. Its restriction to a general elliptic fibre forces $a\ge1$, incompatible with stability of the invariant kernel $L$. Euler localization therefore reduces the calculation to bundles.

\paragraph{The final bundle after the modifications.}
On an unstable fibre take the unique low-degree quotient $\mathcal L$, of degree at most zero, and set $h=1-2\deg\mathcal L$. The elementary kernel of Section~\ref{tower7} decreases the number
\[
 \Delta(F)=\left(c_2(F)-\tfrac14 c_1(F)^2\right)[\bar C\times\Sigma]
\]
by $h/2$. In fact the determinant loses one elliptic fibre, its square decreases by two and the second Chern character decreases by $\deg\mathcal L$. To see that the process stops, first note that any stable rank-two bundle on $\bar C$ with determinant $D$ is the same bundle $U$ up to isomorphism. Riemann--Roch and stability give one section, and it has no zeros since a subline of degree at least one is impossible. This gives the unique nonsplit extension of $D$ by $\mathcal O_{\bar C}$ since $h^1(D^{-1})=1$. Conversely the nonsplit extension is stable, as a subline of degree at least one would split it.

Every intermediate bundle $V$ has stable generic fibre of determinant $D$. The line $p_{\Sigma*}\operatorname{Hom}(U,V)$, with $U$ pulled back, evaluates to an isomorphism after tensoring with $U$ over the good fibres. On a bad fibre the induced map from $U$ is nonzero by the base change injection for $H^0$. One can see this injection by multiplication by a local parameter on the base. Its composite with the quotient $\mathcal L$ vanishes by stability of $U$. Hence evaluation factors through the elementary kernel. The pushforward line for the kernel is unchanged, by this same vanishing. The determinant divisor of evaluation loses the selected fibre at each step. This proves termination.

With all fibres stable the evaluation is an isomorphism everywhere. Thus for modification divisor $D_\Sigma$ of length $l$ the terminal bundle and its discriminant satisfy
\[
 V=U\boxtimes M,\qquad M^2=\mathcal O_\Sigma(-D_\Sigma),\qquad
 \Delta(V)=0,\qquad \sum_i h_i=2j .
\]
In particular $l$ is even. Its automorphisms are scalar. Every inverse sequence yields a stable bundle by the generic fibre criterion.

\paragraph{Choosing the inverse steps.}
For fixed $\mathcal L$ of degree $(1-h)/2$ the first saturated embeddings into $U$ modulo scalar have Euler characteristic $h$. All nonzero maps modulo scalar contribute $h$ by Riemann--Roch and stability. Those with common zero divisor of length $s>0$ contribute zero. Indeed $s\le(h-1)/2$, and induction on $h$ gives constant characteristic $h-2s$ for the saturated choices from $\mathcal L(J)$ over $J\in\operatorname{Sym}^s\bar C$. This last symmetric power has Euler characteristic zero. At $h=1$ all nonzero maps are saturated, starting the induction.

The new fibre splits as $D\mathcal L^{-1}\oplus\mathcal L$, since $\deg(D\mathcal L^{-2})=h>0$. At a further step at the same point the projection to $\mathcal L$ is nonzero by saturation. If it has a nonempty zero divisor $B$, the other entry has arbitrary nonzero values at the support of $B$, by the surjection onto $B$ coming from $H^1(D\mathcal L^{-2})=0$. These choices have Euler characteristic zero. For $B=0$ the new line is again $\mathcal L$ and the choices are affine. Thus exactly as in Lemma~\ref{heights7} we can integrate backwards at fixed line classes.

The last determinant condition is
\[
 A=D^{g-1+l/2}\otimes\bigotimes_i\mathcal L_i^{-1}.
\]
With two or more distinct modified fibres the kernel of the product of powers on the remaining elliptic line classes has positive dimension, giving zero. Only $D_\Sigma=lz$ with a common line and $lh=2j$ contributes. The root for $\mathcal L$ has $l^2$ choices, $M$ has $\delta$ choices, and $z$ contributes $-n$. The constructibility argument of Section~\ref{tower7} applies since the heights are bounded by $2j$. Thus
\[
 U_1=-\delta n\sum_{\substack{lh=2j\\h\ {\rm odd}}}l^2h,
\]
which is~\eqref{oddformula8}. For a noncommuting type $m\ge4$ and $j=k/m$, so $\tau=\beta/m<2/(m^2j)<1/(2j)$ in the stated first interval.
\end{proof}

\subsection{Realizing the stabilizer and its group of lifts}\label{exact8}

Here and below a stabilizer is the subgroup of translations fixing an isomorphism class in $Y$. It is the full translation stabilizer in $C$, since the determinant of cohomology already forces it to lie in $C[k]$. We call it exact when distinguishing equality with a given subgroup from containment.

\begin{prop}\label{realize8}
For every $0<\beta\le1$ a subgroup $\Gamma\subset C[k]$ of order $m$ occurs as the exact stabilizer of a point of $Y$ precisely under the following conditions,
\[
 m\mid k,\qquad
 \begin{cases}
 k/m\ge2 &\text{for commuting lifts},\\
 C[2]\subseteq\Gamma &\text{for noncommuting lifts}.
 \end{cases}
\]
The two lines are alternative cases. Every extension type of the indicated commutator occurs, already for zero fields.
\end{prop}
\begin{proof}
Necessity follows from Proposition~\ref{class8} and Lemma~\ref{ext8} except for excluding $j=k/m=1$ in the commuting case. A flat determinant downstairs can be made trivial by a flat square root twist. Proposition~\ref{gap} then applies, since its pair proof only uses positivity of the two coefficients of the product degree.

We construct stable bundles $F$ downstairs. A sufficient condition for exactness is that
\begin{equation}\label{notwist8}
 t_y^*F\simeq F\otimes B,\quad y\in\bar C,\quad B\in\operatorname{Pic}^0\bar C
 \qquad\Longrightarrow\qquad y=0 .
\end{equation}
Indeed if a translation $x$ preserves $\Pi^*F\otimes H^{-1}$, then $\Pi^*(t_{\pi(x)}^*F)$ differs from $\Pi^*F$ by a flat twist from $C$. Lift that twist to a line on $\bar C$ by surjectivity of $\pi^*$ on flat lines. After this adjustment the two pullbacks are isomorphic. The two linearizations on the same simple pullback differ by a character, which gives one more flat line downstairs. This proves the implication from~\eqref{notwist8}. The condition is preserved by translation and flat twist. Thus we may arrange both prescribed labels by the matrix following Proposition~\ref{class8}, without losing exactness.

\paragraph{Commuting lifts.}
Suppose $j\ge2$. Choose distinct points $z,w\in\Sigma$ and nonisomorphic lines $M,M'$ of degree $-1$ with $MM'=\mathcal O_\Sigma(-z-w)$. Choose $P\in\operatorname{Pic}^0\bar C$ with $P^4\ne\mathcal O$. Begin with
\[
 V=(P\boxtimes M)\oplus(P^{-1}\boxtimes M').
\]
Make one inverse modification at each point as in Section~\ref{tower7}, with lines of degrees $-1$ and $-(j-1)$ respectively. Each embedding can be chosen with two nonzero components without common zeros. In degree $-1$ the two zero divisors are distinct points since $P\ne P^{-1}$. In lower degrees both systems are base point free. The resulting $F$ has trivial determinant and charge $j$.

Its generic elliptic fibre is semistable, and a line of elliptic degree zero maps into $V$ by negativity of the modification quotients, so has negative base degree. For a line of negative elliptic degree the base degree is at most one since $F\subset V(z+w)$. As $\tau\le1$, only degrees $(-1,1)$ at $\tau=1$ could violate stability. Such a line mapping to one summand of $V(z+w)$ would coincide with that summand on a general $\Sigma$ fibre by equality of degrees. By see-saw its base factor would be $M(z+w)$ or $M'(z+w)$, so the other component must vanish. The nonzero component is pulled back from $\bar C$ as a map between the elliptic factors and has a nonzero generic residue at $z$ in just one summand. This is incompatible with the chosen residue line. Thus $F$ is stable even at the endpoint.

The unordered elliptic factors $\{P,P^{-1}\}$ in~\eqref{notwist8} force $B=\mathcal O$ because $P^4\ne\mathcal O$. The distinguished negative quotient at $z$ has degree $-1$ and must be preserved by $t_y$, which forces $y=0$.

\paragraph{Noncommuting lifts.}
Here $m\ge4$ and $j\ge1$. Start with $U\boxtimes M$ of Section~\ref{degreeone8} with $M^2=\mathcal O_\Sigma(-z-w)$. Make inverse modifications at $z,w$ with lines of degrees zero and $1-j$. Such embeddings exist by the first-step calculation in Proposition~\ref{oddvalue8}. The odd heights $1,2j-1$ give charge $j$, and the determinant is $D$. A line in the resulting $F$ has elliptic degree at most zero by generic stability and base degree at most one by the inclusion in $U\boxtimes M(z+w)$. Its slope is at most $\tau\le1/4<1/2$. In~\eqref{notwist8} the canonical low-degree quotient on the fibre at $z$ has degree zero. Since its class is translation invariant, $B$ is trivial. The determinant of degree one now forces $y=0$. This proves sufficiency in both cases.
\end{proof}

\begin{prop}\label{max8}
For $k\ge2$ the largest stabilizer order is $k$ if $4\mid k$, and $k/p$ otherwise, where $p$ is the least prime divisor of $k$. If $4\mid k$ the loci with stabilizer order $k$ have total Euler characteristic
\begin{equation}\label{maxvalue8}
 -4\delta n k\,\sigma_1(k/4),\qquad
 \sigma_1(a)=\sum_{d\mid a}d .
\end{equation}
These statements hold for all $0<\beta\le1$.
\end{prop}
\begin{proof}
An order-$k$ subgroup can occur only by the noncommuting case. Such subgroups contain $C[2]$ and, under quotient by $C[2]$, correspond to subgroups of order $k/4$ in an elliptic curve. An elliptic curve has $\sigma_1(d)$ subgroups of order $d$ by counting index-$d$ sublattices in a rank-two lattice via triangular normal form, or dually the corresponding overlattices. Every such order-$k$ subgroup is in $C[k]$. Its fixed locus has Euler characteristic $-4\delta n k$ by~\eqref{types8} and~\eqref{oddformula8} with $j=1$ and $\tau\le1/4$. Two different subgroups of this order cannot fix the same point by divisibility. If $4\nmid k$, the largest proper divisor $k/p$ is attained by a cyclic subgroup using Proposition~\ref{realize8}.
\end{proof}

Suppose $C[2]\subseteq\Gamma$, $j=k/m$ is integral and $\beta/m<1/(2j)$. Let $W_\Gamma$ be the locus with exact stabilizer $\Gamma$ and nontrivial commutator. Then
\begin{equation}\label{exactanti8}
 \chi_c(W_\Gamma)=
 \begin{cases}
 -4\delta n k j &\text{if }j\text{ is a power of two, including }1,\\
 0 &\text{otherwise}.
 \end{cases}
\end{equation}
The loci in the second line are nonempty by Proposition~\ref{realize8}.

Indeed a nontrivial alternating pairing on a stabilizer $\Lambda\supseteq\Gamma$ restricts nontrivially to $\Gamma$ exactly when $[\Lambda:\Gamma]$ is odd. This follows by testing surjectivity onto $\Lambda/2\Lambda$. For each odd $d\mid j$ there are $\sigma_1(d)$ overgroups of index $d$, by counting subgroups of $\bar C$. Every such group lies in $C[k]$, and the strict interval hypothesis continues to hold for it. Write $j=2^v u$ with $u$ odd. By~\eqref{types8} and~\eqref{oddformula8},
\[
 \chi_c(Y^\Gamma_{(1)})=-4\delta n k\,2^v\sigma_1(u).
\]
Decompose this locus by exact stabilizer. When $u=1$ no larger group contributes. For $u>1$ induction on $u$ leaves only the $\sigma_1(u)$ overgroups of index $u$ among the strictly larger groups. Their combined characteristic is the entire displayed number, proving~\eqref{exactanti8}.

For example take $k=12$, $\Gamma=C[2]$ and $(p,q)=(1,6)$. Then $j=3$ and $\beta=1/\sqrt{37}$. The noncommuting fixed part has characteristic $-192\delta n$. Each of the four overgroups of index three contributes $-48\delta n$, leaving zero for the exact stratum. The two modifications of degrees zero and $-2$ in the proof of Proposition~\ref{realize8} still give points of that exact stratum.

\subsection{Exact strata and the orbit count}\label{counts8}

We first calculate the exact commuting stratum. This separates the role of an elliptic isogeny in the determinant count from its role in the stabilizer. We then compute the ordinary Euler characteristic of the coarse translation quotient, in which an orbit with a larger stabilizer still counts once.

Let $V_\Gamma$ denote the locus in $Y$ with exact stabilizer $\Gamma$ and trivial commutator, allowing nonsplit central extensions. Let $\mu$ be the arithmetic M\"obius function and put
\[
 c_l=\sum_{i=0}^{l-2}\binom ni,\qquad
 P(j)=\sum_{l\mid j}\mu(j/l)(-1)^l c_l .
\]
For $s\ge1$ set $v_2(s)=\max\{a\in\Z_{\ge0}:2^a\mid s\}$. Write $t=|\Gamma[2]|$ and define
\[
 L(j,t)=\begin{cases}
 \tfrac12\big(\mathbf1_{v\ge2}-(t-1)\big)& j=2^v,\ v\ge1,\\
 0&\text{otherwise}.
 \end{cases}
\]

\begin{prop}\label{commexact8}
Let $k\ge2$, $m\mid k$, $j=k/m$ and $0<\beta<2/k$. Then
\begin{equation}\label{comval8}
 \chi_c(V_\Gamma)=-4\delta n k j\big(P(j)+L(j,t)\big)
                 +4k\,\mathbf1_{j=2}b_2(\bar C,\Sigma).
\end{equation}
Together with~\eqref{exactanti8} this gives the Euler characteristic of every exact stabilizer stratum.
\end{prop}
\begin{proof}
For an overgroup $\Lambda\supseteq\Gamma$ of order dividing $k$, set $d=|\Lambda/\Gamma|$ and $s=j/d$. By~\eqref{types8}, \eqref{sum7} and~\eqref{oddformula8} the full fixed locus $Y^\Lambda$ has characteristic
\begin{align*}
 &-4\delta n k\sum_{l\mid s}(-1)^l l c_l
       +4k\, b_s(C/\Lambda,\Sigma)\\
 &\hspace{20mm}{}-4\delta n k\,\mathbf1_{C[2]\subseteq\Lambda}\,
                      2^{v_2(s)}\sigma_1(s_{\rm odd}),
\end{align*}
where $s_{\rm odd}$ is the odd part of $s$. For $s=1$ the first line is zero by the charge-one gap. We invert the relation between fixed and exact stabilizers in the subgroup lattice, treating the three summands separately. Subgroups with order not dividing $k$ have empty fixed locus.

Write $\mu_{\rm sub}(B)$ for the M\"obius function from the trivial subgroup to a finite abelian group $B$. It is defined by $\mu_{\rm sub}(0)=1$ and sum zero over the subgroups of any nontrivial group. Thus a fixed term at $\Lambda$ enters the exact characteristic at $\Gamma$ with multiplier $\mu_{\rm sub}(\Lambda/\Gamma)$. Indeed for any point of larger stabilizer the sum over intermediate groups is zero. The multiplier factors over primes since subgroups split into their primary parts. For a prime $p$ the only nonzero values in positive $p$-power order here are $-1$ on $\Z/p$ and $p$ on $(\Z/p)^2$. The latter follows by counting $p+1$ lines. For a non-elementary $p$-group of rank at most two induction leaves the sum over its proper subgroup of $p$-torsion, which is zero.

\paragraph{The divisor sum.}
Overgroups of index $d$ correspond to subgroups of order $d$ in $\bar C$, with no further constraint when $d\mid j$. The sum of their multipliers is the inverse of $\sigma_1$ under Dirichlet convolution. Indeed its prime-power series is $1-(p+1)x+px^2=(1-x)(1-px)$. Since $\sigma_1$ is the convolution of the constant one with the identity function, inversion of the first sum gives
\[
 \sum_{l\mid j}(j/l)\mu(j/l)(-1)^l l c_l=jP(j).
\]

\paragraph{The moving term.}
In genus two with $j$ even use~\eqref{isogval7} on $\bar C$. For each subset $T$ and isogeny $\varphi:F_T\to\widehat{\bar C}$ of degree $j/2$, the contribution to $b_s(C/\Lambda,\Sigma)$ occurs precisely when $\Lambda/\Gamma$ is a subgroup of $\ker\widehat\varphi$. Indeed this is the condition that the dual isogeny factor through $\bar C\to C/\Lambda$, and the factorization is then unique. Dualizing back gives the required degree $s/2$. The multiplier sum over this kernel is zero unless $j=2$. The factor two of~\eqref{isogval7} is common to all terms. For odd $j$ or $g>2$ all moving terms vanish.

\paragraph{The nontrivial commutator term.}
Inverting the last term requires counting only overgroups containing $C[2]$. This constraint is purely on the two-primary part of the overgroup. The odd part of the multiplier sum again inverts $\sigma_1$, so the answer is zero unless $j=2^v$. At index one the condition is $t=4$. At index two there are $t-1$ qualifying overgroups. In fact the image of $C[2]$ in $\bar C$ has order $4/t$ and must lie in the chosen order-two subgroup. At index four only the full two-torsion in $\bar C$ has nonzero multiplier, namely two, and it contains the image in question. Thus after taking out $-4\delta n k j$ the correction to the total exact characteristic is
\[
 \mathbf1_{t=4}-\tfrac12(t-1)\mathbf1_{v\ge1}
                       +\tfrac12\mathbf1_{v\ge2}.
\]
Subtracting the exact noncommuting locus~\eqref{exactanti8} removes the first term. This gives $L(j,t)$ and proves~\eqref{comval8}.
\end{proof}

Write $Q_k=Y/C[k]$ for the coarse quotient of the rigidified slice. For the ordinary Euler characteristic of the quotient of either exact stratum one multiplies its characteristic by $m/k^2$, since the residual group acts freely. There is also a short formula for the whole space.

\begin{prop}\label{coarse8}
For $0<\beta\le1$,
\begin{equation}\label{burn8}
 \chi_c(Q_k)=
 2\sum_{m\mid k}\frac{\phi(m)}m
  \sum_{\substack{\Gamma\subset C\\\Gamma\ {\rm cyclic},\ |\Gamma|=m}}
                 e_{k/m}(C/\Gamma,\Sigma,\beta/m),
\end{equation}
where $\phi$ is Euler's totient function. In the first interval $0<\beta<2/k$ for $k\ge2$ this simplifies to
\begin{equation}\label{coarseval8}
 \chi_c(Q_k)=-4\delta n k\sum_{l\mid k}\frac{(-1)^l c_l}{l}
                        +2 b_k(C,\Sigma).
\end{equation}
\end{prop}
\begin{proof}
Sum the Euler characteristics of the fixed loci of individual elements and divide by $k^2$. On each exact stratum this gives precisely the orbit factor above. A cyclic group has only the commuting part, with $\phi(m)$ generators at order $m$. Equation~\eqref{types8} proves~\eqref{burn8}.

For $0<\beta<2/k$, all the terms use the first interval or the charge-one gap. Let $J_2(m)$ denote the number of elements of exact order $m$ in the elliptic curve. Then $\sum_{m\mid d}J_2(m)=d^2$. Substitution of~\eqref{arith7} gives constant-spectrum contribution
\[
 -\frac{4\delta n}{k}\sum_{l\mid k}(-1)^l l c_l\sum_{m\mid k/l}J_2(m)
 =-4\delta n k\sum_{l\mid k}(-1)^l c_l/l.
\]
For the moving term use the isogeny factorization in the previous proof with initial group zero. For each isogeny of degree $k/2$ in~\eqref{isogval7}, summing $\phi(m)$ over cyclic subgroups of order $m$ of its dual kernel counts every kernel element once, giving $k/2$. The coefficient from~\eqref{burn8} and~\eqref{sum7} is $4/k$, giving $2b_k$. This also holds when the moving term is absent.
\end{proof}

\paragraph{Charges two and four.}
At charge two the action is free by Proposition~\ref{realize8}, so $\chi_c(Q_2)=2d_2$. At charge four the following statements hold at every $0<\beta\le1$. There are no order-four cyclic stabilizers. The three order-two subgroups $\Gamma_i$ have pairwise intersection of their fixed loci equal to the full $C[2]$ fixed locus. Put $b_i'=b_2(C/\Gamma_i,\Sigma)$, so $\sum_i b_i'=b_4(C,\Sigma)$ by the degree-two isogeny factorization. The characteristics on the slice are
\[
 \begin{array}{l|r}
 \text{locus}&\chi_c\\ \hline
 Y^{\Gamma_i} & -32\delta n+16b_i'\\
 \text{exactly }\Gamma_i & -16\delta n+16b_i'\\
 \text{exactly }C[2]&-16\delta n\\
 \text{trivial stabilizer}&32d_4+64\delta n-16b_4 .
 \end{array}
\]
Indeed for $|\Gamma|=2$ the downstairs charge is two with $\tau\le1/2$. For $\Gamma=C[2]$ the only surviving term has charge one and degree-one determinant. Equations~\eqref{types8} and~\eqref{oddformula8} give the first and third lines. The remaining lines follow by subtraction. Thus
\begin{equation}\label{coarsefour8}
 \chi_c(Q_4)=2d_4-6\delta n+b_4 .
\end{equation}

The $C[2]$ line splits into four types, each of characteristic $-4\delta n$. The two generators lift to elements $u,v$ with commutator $-1$, so $(uv)^2=-u^2v^2$. If both squares are $-1$ the group of lifts is quaternion of order eight. The other three choices give dihedral groups of order eight, distinct as extensions with fixed quotient. Thus a calculation requiring genuine determinant-preserving linearizations would miss the entire $C[2]$ line.

For the example in~\eqref{exampleintro}, $g=3$ gives $\delta n=256$ and $b_4=0$. Thus $\chi_c(Y^{C[2]})=-4096$, of which each extension type contributes $-1024$. Substitution in~\eqref{coarsefour8} gives $30208$ at $N=1$ and $-13312$ at $N>1$. The degrees in the first column of numbers follow from $\deg\gamma_{\overline Y}=-32d_4$. These are integrals on the slice. The orbit calculation does not identify the intrinsic Behrend function of the coarse quotient.

\newpage

\section*{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
OpenAI Codex (GPT-6) assisted with the literature review, proof development, verification of calculations, and drafting and revision of this manuscript for author review.


\begingroup\normalsize
\begin{thebibliography}{99}\raggedright\setlength{\itemsep}{1.8pt plus .2pt minus .2pt}\setlength{\parskip}{0pt}
\bibitem{Bleher}
M.~Bleher. \href{https://doi.org/10.3842/SIGMA.2026.028}{A family of instanton-invariants for four-manifolds and their relation to Khovanov homology}. \emph{SIGMA} \textbf{22} (2026), 028. \href{https://arxiv.org/abs/2412.13285v5}{arXiv:2412.13285v5}.
\bibitem{BB}
P.~J.~Braam and P.~van Baal. \href{https://doi.org/10.1007/BF01257416}{Nahm's transformation for instantons}. \emph{Comm. Math. Phys.} \textbf{122} (1989), 267--280.

\bibitem{Corlette}
K.~Corlette. \href{https://doi.org/10.4310/jdg/1214442469}{Flat $G$-bundles with canonical metrics}. \emph{J. Differential Geom.} \textbf{28} (1988), 361--382.

\bibitem{Dem}
J.-P.~Demailly. \href{https://people.math.harvard.edu/~demarco/Math274/Demailly_ComplexAnalyticDiffGeom.pdf}{\emph{Complex analytic and differential geometry}}. Online book, 21 June 2012.

\bibitem{HL}
D.~Huybrechts and M.~Lehn. \href{https://doi.org/10.1017/CBO9780511711985}{\emph{The geometry of moduli spaces of sheaves}}. Second edition. Cambridge University Press, 2010.

\bibitem{PTVV}
T.~Pantev, B.~To\"en, M.~Vaqui\'e and G.~Vezzosi. \href{https://doi.org/10.1007/s10240-013-0054-1}{Shifted symplectic structures}. \emph{Publ. Math. Inst. Hautes \'Etudes Sci.} \textbf{117} (2013), 271--328. \href{https://arxiv.org/abs/1111.3209v4}{arXiv:1111.3209v4}.
\bibitem{Taylor}
G.~Taylor. \href{https://doi.org/10.1016/S0166-8641(01)00031-1}{A topological existence proof for $\mathrm{SO}(n)$-anti-self-dual connections}. \emph{Topology Appl.} \textbf{118} (2002), 275--291.
\bibitem{UY}
K.~Uhlenbeck and S.-T.~Yau. \href{https://doi.org/10.1002/cpa.3160390714}{On the existence of Hermitian--Yang--Mills connections in stable vector bundles}. \emph{Comm. Pure Appl. Math.} \textbf{39} (1986), S257--S293. \href{https://doi.org/10.1002/cpa.3160420505}{A note on our previous paper}. \emph{Ibid.} \textbf{42} (1989), 703--707.
\bibitem{W}
E.~Witten. \href{https://doi.org/10.4171/QT/26}{Fivebranes and knots}. \emph{Quantum Topol.} \textbf{3} (2012), 1--137. \href{https://arxiv.org/abs/1101.3216v2}{arXiv:1101.3216v2}.
\bibitem{Xing}
Y.~Xing. \href{https://hexagonmath.org/2612.08939v3}{A derived Kobayashi--Hitchin correspondence and virtual degrees for Haydys--Witten fields on mapping tori}. Hexagon preprint \href{https://hexagonmath.org/pdf/2612.08939v3}{hexagon:2612.08939v3} (2026).
\bibitem{Gul}
M.~G.~Gulbrandsen. \href{https://doi.org/10.1007/s11512-006-0032-7}{Computing the Euler characteristic of generalized Kummer varieties}. \emph{Ark. Mat.} \textbf{45} (2007), 49--60.
\bibitem{MRS}
G.~Mongardi, A.~Rapagnetta and G.~Sacc\`a. \href{https://doi.org/10.1112/S0010437X1700803X}{The Hodge diamond of O'Grady's 6-dimensional example}. \emph{Compos. Math.} \textbf{154} (2018), 984--1013. \href{https://arxiv.org/abs/1603.06731v1}{arXiv:1603.06731v1}.
\bibitem{Moz}
S.~Mozgovoy. \href{https://arxiv.org/abs/1302.4134v1}{Invariants of moduli spaces of stable sheaves on ruled surfaces}. Preprint, arXiv:1302.4134v1 (2013).
\bibitem{Nagai}
Y.~Nagai. \href{https://arxiv.org/abs/1007.1546}{Birational geometry of O'Grady's six dimensional example over the Donaldson--Uhlenbeck compactification}. Preprint, arXiv:1007.1546 (2010).
\bibitem{PR}
A.~Perego and A.~Rapagnetta. \href{https://arxiv.org/abs/1008.0190v1}{Deformation of the O'Grady moduli spaces}. Preprint, arXiv:1008.0190v1 (2010).
\bibitem{Wlod}
J.~W{\l}odarczyk. \href{https://arxiv.org/abs/math/0401401v1}{Simple Hironaka resolution in characteristic zero}. Preprint, arXiv:math/0401401v1 (2004).
\newpage
\bibitem{Yos}
K.~Yoshioka. \href{https://arxiv.org/abs/math/0009001v2}{Moduli spaces of stable sheaves on abelian surfaces}. Preprint, arXiv:math/0009001v2 (2001).
\bibitem{AGP}
L.~\'Alvarez-C\'onsul and O.~Garc\'ia-Prada. \href{https://doi.org/10.1007/s00220-003-0853-1}{Hitchin--Kobayashi correspondence, quivers, and vortices}. \href{https://arxiv.org/abs/math/0112161v2}{arXiv:math/0112161v2} (2002).
\bibitem{Be}
K.~Behrend. \href{https://arxiv.org/abs/math/0507523v2}{Donaldson--Thomas invariants via microlocal geometry}. Preprint, arXiv:math/0507523v2 (2005).
\bibitem{HT}
D.~Huybrechts and R.~P.~Thomas. \href{https://arxiv.org/abs/0805.3527v2}{Deformation-obstruction theory for complexes via Atiyah and Kodaira--Spencer classes}. Preprint, arXiv:0805.3527v2 (2013).
\bibitem{JT}
Y.~Jiang and R.~P.~Thomas. \href{https://doi.org/10.1090/jag/690}{Virtual signed Euler characteristics}. \href{https://arxiv.org/abs/1408.2541v2}{arXiv:1408.2541v2} (2016).
\bibitem{Nes}
D.~Nesterov. \href{https://doi.org/10.1112/mod.2024.5}{On quasimap invariants of moduli spaces of Higgs bundles}. \emph{Moduli} \textbf{1} (2024), e6, 1--28.
\bibitem{TT}
Y.~Tanaka and R.~P.~Thomas. \href{https://doi.org/10.1090/jag/738}{Vafa--Witten invariants for projective surfaces I. Stable case}. \href{https://arxiv.org/abs/1702.08487v4}{arXiv:1702.08487v4} (2018).
\bibitem{Mukai}
S.~Mukai. \href{https://doi.org/10.1017/S002776300001922X}{Duality between $D(X)$ and $D(\widehat X)$ with its application to Picard sheaves}. \emph{Nagoya Math. J.} \textbf{81} (1981), 153--175.
\bibitem{Jiang}
Y.~Jiang. \href{https://arxiv.org/abs/2609.22469v3}{Local monodromy, Behrend function and Hilbert scheme of points on $\C^3$}. Preprint, arXiv:2609.22469v3 (2026).
\bibitem{Maxim}
L.~G.~Maxim. \href{https://people.math.wisc.edu/~lmaxim/vanishing.pdf}{Notes on vanishing cycles and applications}. Notes dated 15 July 2020.
\bibitem{JS}
D.~Joyce and Y.~Song. \href{https://arxiv.org/abs/0810.5645v6}{A theory of generalized Donaldson--Thomas invariants}. Preprint, arXiv:0810.5645v6 (2010).
\bibitem{Ploog}
D.~Ploog. \href{https://arxiv.org/abs/math/0508625v1}{Equivariant autoequivalences for finite group actions}. Preprint, arXiv:math/0508625v1 (2005).
\bibitem{BO}
T.~Beckmann and G.~Oberdieck. \href{https://arxiv.org/abs/2006.13899v2}{Equivariant categories of symplectic surfaces and fixed loci of Bridgeland moduli spaces}. Preprint, arXiv:2006.13899v2 (2020).
\bibitem{PW}
A.~Patel and D.~Weissmann. \href{https://arxiv.org/abs/2601.08597v1}{Stratifying moduli spaces of Higgs bundles and the Hitchin morphism}. Preprint, arXiv:2601.08597v1 (2026).
\bibitem{STV}
T.~Sch\"urg, B.~To\"en and G.~Vezzosi. \href{https://arxiv.org/abs/1102.1150v4}{Derived algebraic geometry, determinants of perfect complexes, and applications to obstruction theories for maps and complexes}. Preprint, arXiv:1102.1150v4 (2011).
\bibitem{Cal9}
D.~Calaque. \href{https://arxiv.org/abs/1612.08101v2}{Shifted cotangent stacks are shifted symplectic}. Preprint, arXiv:1612.08101v2 (2017).
\bibitem{AC9}
M.~Anel and D.~Calaque. \href{https://arxiv.org/abs/2106.06625v3}{Shifted symplectic reduction of derived critical loci}. Preprint, arXiv:2106.06625v3 (2023).
\bibitem{Al9}
P.~Aluffi. \href{https://arxiv.org/abs/math/0507029v2}{Limits of Chow groups, and a new construction of Chern--Schwartz--MacPherson classes}. Preprint, arXiv:math/0507029v2 (2006).
\bibitem{Stacks10}
The Stacks Project Authors. \emph{The Stacks Project}. \href{https://stacks.math.columbia.edu/tag/01Q3}{Tag 01Q3, Proposition~28.27.13} and \href{https://stacks.math.columbia.edu/tag/0FJW}{Tag 0FJW, Determinants of complexes}. Online reference, 2026.
\bibitem{EG}
G.~Ellingsrud and L.~G\"ottsche. \href{https://arxiv.org/abs/alg-geom/9410005v2}{Variation of moduli spaces and Donaldson invariants under change of polarization}. arXiv:alg-geom/9410005v2 (1994).
\bibitem{OS}
A.~Oblomkov and V.~Shende. \href{https://arxiv.org/abs/1003.1568v2}{The Hilbert scheme of a plane curve singularity and the HOMFLY polynomial of its link}. arXiv:1003.1568v2 (2012).
\bibitem{Maulik}
D.~Maulik. \href{https://arxiv.org/abs/1210.6323v1}{Stable pairs and the HOMFLY polynomial}. arXiv:1210.6323v1 (2012).
\end{thebibliography}
\endgroup
\end{document}